\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,enumitem,longtable,multirow,float,etoolbox,aliascnt}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing,patterns,matrix,backgrounds}
\usepackage{xurl}

\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{remark}[theorem]{Remark}

\theoremstyle{definition}

\newtheorem{research}{Question}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\newcounter{argumentindex}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}\stepcounter{argumentindex}\label{argument:\arabic{argumentindex}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}

\newcommand{\Id}{\operatorname{id}}

\hypersetup{pdftitle={Exact complete contraction of quantum channels},pdfauthor={Eren Ercan}}
\title[Complete contraction of quantum channels]{Exact complete contraction of quantum channels}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
We compute the complete and conditional contraction coefficients of every finite-dimensional quantum channel for relative entropy and max-relative entropy by semidefinite optimization of its Choi matrix. Both deficits multiply under tensor products. For relative entropy the deficit is a harmonic Choi invariant. For max-relative entropy it is the reciprocal of projective robustness relative to replacement channels. We characterize strict contraction, compute the optimal uniform exponential rate of a channel semigroup from its conditional Choi matrix, and derive cutoff profiles for products of unequal channels.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}

How much distinguishability must a noisy quantum channel erase when
the input is correlated with an arbitrary reference? The answer
depends on the divergence and on what information the reference
retains. This paper gives exact formulas at relative entropy and
max-relative entropy, identifies the support transition between
them, and computes the corresponding optimal rates for continuous
quantum dynamics.

For a divergence $D_*$ and a channel
$\Phi=\mathcal N\otimes\operatorname{id}_Q$, the complete coefficient
optimizes
\[
 \frac{D_*(\Phi\rho\Vert\Phi\sigma)}{D_*(\rho\Vert\sigma)}
 \quad\text{over all finite }Q\text{ and }\rho_Q=\sigma_Q.
\]
The conditional coefficient instead optimizes the ratio of the
differences
\[
 \Delta_*(\rho\Vert\sigma)
   =D_*(\rho\Vert\sigma)-D_*(\rho_Q\Vert\sigma_Q),
\]
without requiring equal reference marginals. Both state arguments
are optimized. Section~\ref{r9cq:universal} and the conventions
below distinguish these quantities from ordinary and
mutual-information contraction.

\subsection{Two exact Choi invariants}

Let $J$ be the unnormalized Choi matrix of
$\mathcal N:\mathcal L(A)\to\mathcal L(B)$, with
$\operatorname{Tr}_B J=I_A$. Replace $B$ by the effective output
$\operatorname{supp}\mathcal N(I_A)$ and put
\[
 K=\{b\in B:b\otimes A\subseteq\operatorname{supp}J\}.
\]
Let $M$ be the compression of $J^+$ to $K\otimes A$. Define
\begin{align*}
 \Theta(\mathcal N)
  &=\min_{\pi\in\mathcal D(A)}
       \operatorname{Tr}_K\bigl(
          \operatorname{Tr}_A[M(I_K\otimes\pi)]\bigr)^{-1},\\
 \kappa(\mathcal N)
  &=\max\{c:\ cJ\preceq Y\otimes I_A\preceq J,\ Y=Y^*\},
\end{align*}
with $\Theta=0$ when $K=0$.
Theorems~\ref{r9cq:exact} and~\ref{r15q:max-exact} prove
\begin{align*}
 \eta_{\rm c}^{D}(\mathcal N)
    &=\eta_\Delta^{D}(\mathcal N)=1-\Theta(\mathcal N),\\
 \eta_{\rm c}^{\max}(\mathcal N)
    &=\eta_\Delta^{\max}(\mathcal N)=1-\kappa(\mathcal N).
\end{align*}
Both are finite semidefinite programs with exact dual certificates.
A reference of dimension at most $(\dim A)^2$ suffices for the
first coefficient and at most $\dim B$ for the second. For nonconstant
channels, faithful approaching pairs may be used; equality of both marginals is also
available with the stated finite reference enlargements.

For arbitrary channels $\mathcal N_1,\mathcal N_2$,
\begin{align*}
 \Theta(\mathcal N_1\otimes\mathcal N_2)&=\Theta(\mathcal N_1)\Theta(\mathcal N_2),\\
 \kappa(\mathcal N_1\otimes\mathcal N_2)&=\kappa(\mathcal N_1)\kappa(\mathcal N_2).
\end{align*}
Moreover $0\le\kappa\le\Theta\le1$. The reciprocal $\kappa^{-1}$
is channel projective robustness specialized to replacement
channels. The proof credits its resource-theoretic definition and
identifies it with complete max-relative-entropy contraction.
It also proves the exact fixed-reference-marginal diameter
\[
 \sup_{Q,\,\rho_Q=\sigma_Q}
 D_{\max}(\Phi\rho\Vert\Phi\sigma)=-\log\kappa.
\]
An order-interval argument gives the stronger nonlinear inequality
\[
 \Delta_{\max}(\Phi\rho\Vert\Phi\sigma)
 \le-\log\!\left[\kappa+(1-\kappa)
                         e^{-\Delta_{\max}(\rho\Vert\sigma)}\right].
\]
The dual program provides the sharp boundary witnesses and proves
tensorization for all channels, including singular ones.

The harmonic theorem has a different operator mechanism. A
Stinespring operator constructed from $J^+$ gives a common variance
center and a mixed-resolvent inequality. Integration gives the
relative-entropy upper bound. Purified Choi compressions give
matching boundary quadratic forms. This proves the exact coefficient
for regular and endpoint Petz metrics, while a reference-flag
construction extends the conditional identity to every Petz metric
and every nonaffine operator-convex Petz quasi-entropy.

\subsection{A sharp change at R\'enyi order one}

For sandwiched R\'enyi divergence,
Theorem~\ref{r15q:renyi-phase} gives the complete support classification
\[
\begin{array}{c|c}
\text{order}&\text{strict complete or conditional contraction}\\ \hline
1/2\le\alpha\le1&K\ne0\\
1<\alpha\le\infty&J>0.
\end{array}
\]
Below one, a reset minorization gives a concave power bound and the
local regular metric proves necessity. Above one, a single event
in the Choi kernel preserves the leading divergence of an explicit
faithful pair. A full Choi support permits two-sided reset comparison,
which gives a nonlinear bound together with a uniform conditional
cap and hence a strict global coefficient.

The discontinuity is exact for
$\mathcal N_t=t\operatorname{id}+(1-t)\mathcal R_{|0\rangle\langle0|}$,
$0<t<1$, on a space of dimension at least two:
\[
 \eta_{{\rm c},\alpha}(\mathcal N_t)
 =\eta_{\Delta,\alpha}(\mathcal N_t)
 =\begin{cases}t,&1/2\le\alpha\le1,\\1,&1<\alpha\le\infty.\end{cases}
\]
The classical order transition and its Z-channel example are due to
Vandenbroucque--Esposito--Gastpar~\cite{R15VEG}. The theorem here
classifies arbitrary quantum channels with arbitrary quantum side
information. The exact endpoint coefficient adds a finite Choi
optimization to this support classification.

\subsection{Exact rates and the effect of locality}

Let $\mathcal L$ be a Lindblad generator on $\mathbb C^d$, $d\ge2$, and put
\[
 P=I-|\Omega\rangle\langle\Omega|/d,
 \qquad C=PJ(\mathcal L)P.
\]
Writing $\mathcal W=\operatorname{span}\{I,L_j\}$ for any jump
presentation, let $K_1$ be its full output-row support. Compressing
$C^+$ to $K_1\otimes A$ gives the harmonic functional
$\mathfrak g(C)$ in~\eqref{r15d:rate-functional}.
Theorems~\ref{r15d:exact-rate} and~\ref{r15m:thm:exact-rate} prove
\begin{align*}
 \gamma_D(\mathcal L)
 &=\lim_{t\downarrow0}\frac{\Theta(e^{t\mathcal L})}{t}
   =\mathfrak g(C),\\
 \gamma_{\max}(\mathcal L)
 &=\lim_{t\downarrow0}\frac{\kappa(e^{t\mathcal L})}{t}
   =\mathfrak h(C),
\end{align*}
where
\[
 \mathfrak h(C)=\max_{c,Z}\left\{c:
 \begin{array}{l}
 c|\Omega\rangle\langle\Omega|\preceq Z\otimes I,\\
 P(Z\otimes I)P\preceq C,\quad Z\succeq0
 \end{array}\right\}.
\]
Here $\gamma_*$ is the best constant in
$\eta_{{\rm c},*} (e^{t\mathcal L})\le e^{-\gamma_*t}$ for every $t\ge0$;
the corresponding conditional coefficient has the same value.
The first rate is positive exactly when $K_1\ne0$; the second is
positive exactly when $\mathcal W=\mathcal L(A)$.
Both rates depend only on $C$, so adding any Hamiltonian leaves
them unchanged. No stationary-state or reversibility assumption
is used.

The exact criterion gives a general locality theorem. If every
jump is a linear combination of operators supported on proper
subsets of a multipartite system, then $\gamma_D=0$, even with
an arbitrary global Hamiltonian. A tensor product of traceless
local unitaries annihilates the jump span and excludes a full row.
For $k$-local jumps and Hamiltonian terms on $n$ sites,
\[
 1-\eta_{\rm c}^D(e^{t\mathcal L})=O(t^{\lceil n/k\rceil}).
\]
This lower bound on the onset order is optimal. A weighted
interaction-cover bound also gives order at least $2n-1$ when
noise acts at one end of a nearest-neighbor chain.

The general weighted filtration uses products of jumps and drift
commutators, with a jump of weight one and a commutator of weight
two. The first filtration space containing a full row determines
the exact integer order of the complete relative-entropy contraction deficit. It decides
strict contraction at all positive times by a finite computation.
The tensor law then determines complete relative-entropy cutoff. For every primitive
semigroup, slow spectral modes and their Jordan blocks give the
center, window and all subsequential profiles. A nonconstant slow
phase amplitude precludes a full-sequence profile under bounded
recentering and a convergent positive window. An exact driven-qubit
example exhibits fourth-order onset and each spectral regime.

\subsection{Two contraction times for every primitive dynamics}

The exact max-relative formula has a linear expansion near a faithful
replacement channel, with a uniform quadratic error. If
$J=\sigma\otimes I+E$ and
$\widehat E=(\sigma^{-1/2}\otimes I)E(\sigma^{-1/2}\otimes I)$,
then Lemma~\ref{r15p:linear-expansion} gives
\[
 \eta_{\rm c}^{\max}(\mathcal N)
  =2\min_{Y=Y^*}\|\widehat E-Y\otimes I\|_\infty
                                    +O(\|\widehat E\|_\infty^2).
\]
The relative-entropy coefficient is quadratic at the same replacement
channel. For every fixed primitive semigroup, this difference and
the two tensor laws give distinct contraction times for $n$ copies.
If $\lambda>0$ is its slowest decay rate and $m$ is one less than
the largest Jordan-block size on that spectral line, then at any
fixed contraction levels in $(0,1)$,
\begin{align*}
 T_n^D&=\frac{\log n+2m\log\log n}{2\lambda}+O(1),\\
 T_n^{\max}&=\frac{\log n+m\log\log n}{\lambda}+O(1).
\end{align*}
Thus $T_n^{\max}/T_n^D\to2$ for every such semigroup
(Corollary~\ref{r15p:two-scales}). This comparison holds even when
oscillating slow phases prevent a single limiting profile. Theorem
\ref{r15p:max-cutoff} gives every subsequential max-relative profile;
its amplitude is the quotient norm in the displayed expansion.

\subsection{Conserved information and proof organization}

For a conserved observable algebra
$\bigoplus_j(I_{A_j}\otimes\mathcal L(C_j))$, the same theory applies
after subtracting the information retained by that algebra. One
global reduced Choi matrix keeps the cross-sector coherences.
Its sector harmonic values give the relative-entropy coefficient;
a block replacement order interval gives the max-relative-entropy
coefficient. The Rényi support transition uses this whole reduced
matrix. Noiseless multiplicities do not change the answers.

The proofs first establish the harmonic channel theorem and its
metric consequences, then the max-relative theorem and the Rényi
transition. Covariant and reset families give explicit formulas.
The generator theorems and weighted filtration lead to locality;
the linear and quadratic expansions give the two cutoff times and
their profiles. The final sections and appendices give complete
proofs of the classical, preparation-channel and mutual-information
comparisons used to distinguish the coefficient conventions.

\section{Contraction coefficients and conventions}
\label{r10:sec:conventions}

All Hilbert spaces are finite dimensional, and all logarithms are
natural. Write $\mathcal D(A)$ for the density operators on $A$.
For a channel $\mathcal N:\mathcal L(A)\to\mathcal L(B)$ and a
reference $Q$, abbreviate
$\widehat{\mathcal N}=\mathcal N\otimes\operatorname{id}_Q$.
The ordinary relative-entropy coefficient is
\[
 \eta_D(\mathcal N)=\sup_{\rho,\sigma}
     \frac{D(\mathcal N\rho\Vert\mathcal N\sigma)}
          {D(\rho\Vert\sigma)}.
\]
The complete coefficient allows a quantum reference and equal
reference marginals:
\[
 \eta_{\rm c}(\mathcal N)=
 \sup_{\substack{Q,\rho_{AQ},\sigma_{AQ}\\\rho_Q=\sigma_Q}}
 \frac{D(\widehat{\mathcal N}\rho\Vert\widehat{\mathcal N}\sigma)}
      {D(\rho\Vert\sigma)}.
\]
The conditional coefficient permits arbitrary reference marginals
and subtracts their divergence. Put
\[
 \mathfrak D_{A|Q}(\rho\Vert\sigma)
 =D(\rho_{AQ}\Vert\sigma_{AQ})-D(\rho_Q\Vert\sigma_Q),
 \qquad \mathfrak D=\mathfrak D_{A|Q},
\]
and define
\[
 \eta_\Delta(\mathcal N)=
 \sup_{Q,\rho,\sigma}
 \frac{\mathfrak D_{B|Q}(\widehat{\mathcal N}\rho
                              \Vert\widehat{\mathcal N}\sigma)}
      {\mathfrak D_{A|Q}(\rho\Vert\sigma)}.
\]
Every supremum uses finite displayed divergences and a strictly
positive denominator; an empty supremum is zero. Both state
arguments and the finite reference dimension are optimized.
These are the globally optimized conventions in~\cite{R6HG}.
Fixed-state or fixed-point-algebra decay constants have additional
reference restrictions.

For a quantum channel $\mathcal N:A\to B$, define
\begin{align}
 \eta_{\rm MI}(\mathcal N)
 &=\sup_{\substack{R,\rho_{AR}\\ I(A:R)_\rho>0}}
       \frac{I(B:R)_{(\mathcal N\otimes\Id_R)\rho}}
            {I(A:R)_\rho},\label{r9mi:definition}\\
 \eta_D^p(\mathcal N)
 &=\sup_{\substack{R,\rho_{AR},\sigma_A\\
              0<D(\rho_{AR}\Vert\sigma_A\otimes\rho_R)<\infty}}
       \frac{D((\mathcal N\otimes\Id_R)\rho_{AR}
                    \Vert\mathcal N(\sigma_A)\otimes\rho_R)}
            {D(\rho_{AR}\Vert\sigma_A\otimes\rho_R)}.
       \label{r9mi:product}
\end{align}
The suprema range over arbitrary finite reference systems.
These are the mutual-information and globally optimized
product-reference coefficients of \cite[Definitions 2 and 6]{R6HG}.
They satisfy $\eta_D^p=\eta_{\rm MI}$ by \cite[Lemma 5]{R6HG}.
The optimization over $\sigma_A$ in \eqref{r9mi:product} matters:
this is a different problem from contraction of
$D(\rho_{AR}\Vert I_A/(\dim A)\otimes\rho_R)$ toward a fixed-point algebra,
as studied in \cite[Definition 3.7 and Eq.~(44)]{R8GaoZhao}.

\begin{lemma}[Product references and mutual information]\label{index:lemma-1001}
\label{r9mi:product-equality}
For every finite-dimensional quantum channel,
$\eta_D^p(\mathcal N)=\eta_{\rm MI}(\mathcal N)$.
\end{lemma}
\begin{proof}
We reproduce the argument of \cite[Lemma 5]{R6HG} for completeness.
The inequality $\eta_{\rm MI}\leq\eta_D^p$ follows by taking
$\sigma_A=\rho_A$. Also $\eta_D\leq\eta_{\rm MI}$: given a
finite-divergence pair $\rho,\sigma$, attach a classical flag with
state
\[
 \xi_q=(1-q)|0\rangle\langle0|\otimes\sigma
                  +q|1\rangle\langle1|\otimes\rho.
\]
Its mutual information is
$qD(\rho\Vert\sigma)-D((1-q)\sigma+q\rho\Vert\sigma)
 =qD(\rho\Vert\sigma)+o(q)$, and the same identity holds after
the channel. Taking $q\downarrow0$ proves the claim.
The remainder is $o(q)$ because relative entropy is differentiable
at its positive reference on $\operatorname{supp}\sigma$ and has
zero first derivative along this trace-zero direction.

Finally the relative-entropy chain rule gives
\[
 D(\rho_{AR}\Vert\sigma_A\otimes\rho_R)
 =I(A:R)_\rho+D(\rho_A\Vert\sigma_A).
\]
The first term contracts by $\eta_{\rm MI}$ and the second by
$\eta_D\leq\eta_{\rm MI}$. Apply the same chain rule at the output
to obtain $\eta_D^p\leq\eta_{\rm MI}$.
\end{proof}

For a classical channel $W$, we write $\eta_{\rm cl}=\eta_D$
and $\eta_{\rm p}=\eta_D^p$. More generally $\eta_{\rm p}$ is
used for the product-reference coefficient when its arguments
are unambiguous. Direct restrictions give
\begin{equation}\label{r6e:chain}
 0\leq\eta_D\leq\eta_D^p=\eta_{\rm MI}
      \leq\eta_{\rm c}\leq\eta_\Delta\leq1.
\end{equation}
The last two coefficients coincide by Theorem~\ref{r9cq:exact}.
For a classical channel, or a preparation channel, input dephasing
leaves both the output and reference marginals unchanged and can
only decrease the full or conditional input divergence. Thus its
measure-and-prepare realization has the same coefficients as its
classical--quantum input formulation.

\section{An exact finite formula for every quantum channel}
\label{r9cq:universal}

Let $\mathcal N:\mathcal L(A)\to\mathcal L(B)$ be a quantum
channel, with $d=\dim A$.  We use the unnormalized Choi operator
\[
 J_{BA}=(\mathcal N\otimes\operatorname{id}_A)
       (|\Omega\rangle\langle\Omega|),\qquad
 |\Omega\rangle=\sum_{a=1}^d|a\rangle|a\rangle,
 \qquad \operatorname{Tr}_B J=I_A.
\]
We restrict $B$ to $\operatorname{supp}\mathcal N(I_A)$, deleting
only unreachable output directions.  The complete coefficient
$\eta_{\rm c}$ optimizes the relative-entropy ratio over arbitrary
finite quantum references $Q$ and state pairs with equal $Q$
marginals.  The conditional coefficient $\eta_\Delta$ permits
different reference marginals and subtracts their relative entropy
from both numerator and denominator.  All displayed relative
entropies are finite, denominators are positive, and both state
arguments are optimized globally.  Empty suprema are zero.
Define the rectangular support
\begin{equation}\label{r9cq:rectangular-support}
 K=\{b\in B:b\otimes A\subseteq\operatorname{supp}J\}.
\end{equation}
This is a linear subspace.  When $K\ne\{0\}$ put
\[
 M=\left.(P_K\otimes I_A)J^+(P_K\otimes I_A)\right|_{K\otimes A},
 \qquad
 S_\pi=\operatorname{Tr}_A[M(I_K\otimes\pi)],
 \quad \pi\in\mathcal D(A).
\]
Partial-trace cyclicity on $A$ shows that
$S_\pi=\operatorname{Tr}_A[(I\otimes\sqrt\pi)M
(I\otimes\sqrt\pi)]$ is positive definite.  Set
\begin{equation}\label{r9cq:theta}
 \Theta(\mathcal N)=
 \begin{cases}
 \displaystyle\min_{\pi\in\mathcal D(A)}
             \operatorname{Tr}_K S_\pi^{-1},&K\ne\{0\},\\
 0,&K=\{0\}.
 \end{cases}
\end{equation}
The space $K$ is fixed before the minimization, even if an
optimizing $\pi$ is singular.

\begin{theorem}[Universal Choi formula]\label{index:theorem-1001}\label{r9cq:exact}
Every finite quantum channel satisfies
\begin{equation}\label{r9cq:exact-formula}
 \boxed{\quad
 \eta_{\rm c}(\mathcal N)=\eta_\Delta(\mathcal N)
                       =1-\Theta(\mathcal N).
 \quad}
\end{equation}
If $J>0$, the formula is
\begin{equation}\label{r9cq:faithful}
 \eta_{\rm c}(\mathcal N)=\eta_\Delta(\mathcal N)
 =1-\min_{\pi\in\mathcal D(A)}
   \operatorname{Tr}_B
   \left(\operatorname{Tr}_A[J^{-1}(I_B\otimes\pi)]\right)^{-1}.
\end{equation}
Both coefficient values are unchanged when the quantum reference
dimension is restricted to $d^2$.  For nonconstant channels, the
suprema are approached within this bound by strictly positive state
pairs with both input and reference marginals equal.  Constant
channels have coefficient zero, with the empty-supremum convention
covering $d=1$.
\end{theorem}

\subsection{Convex duality and a finite semidefinite program}

\begin{lemma}[The operator-valued reverse radius]\label{index:lemma-1002}\label{r9cq:dual}
For $K\ne\{0\}$,
\begin{equation}\label{r9cq:radius}
 \Theta(\mathcal N)^{-1}
 =\min_{\tau\in\mathcal D(K)}
   \left\|\operatorname{Tr}_B[J^+(\tau^2\otimes I_A)]
   \right\|_\infty .
\end{equation}
Here $\tau$ is embedded in $B$, and the matrix inside the norm is
positive semidefinite.  In addition,
\begin{equation}\label{r9cq:sdp}
 \Theta(\mathcal N)=
 \min_{\substack{\pi\succeq0,\ \operatorname{Tr}\pi=1\\Z=Z^*}}
 \left\{\operatorname{Tr}Z:
   \begin{pmatrix}S_\pi&I_K\\I_K&Z\end{pmatrix}\succeq0\right\}.
\end{equation}
\end{lemma}
\begin{proof}
For $\pi\in\mathcal D(A)$ and $\tau\in\mathcal D(K)$, Cauchy--Schwarz
gives
\[
 1\le\operatorname{Tr}S_\pi^{-1}\,
       \operatorname{Tr}(\tau^2S_\pi)
 \le\operatorname{Tr}S_\pi^{-1}\,
       \left\|\operatorname{Tr}_B[J^+(\tau^2\otimes I_A)]
       \right\|_\infty.
\]
Let $\pi_*$ minimize \eqref{r9cq:theta}, write
$H=S_{\pi_*}^{-1}$ and $\Theta=\operatorname{Tr}H$, and put
\[
 G=\operatorname{Tr}_B[J^+(H^2\otimes I_A)].
\]
The derivative toward any density operator $\pi$ is
$\Theta-\operatorname{Tr}(\pi G)\ge0$.  Thus $G\preceq\Theta I_A$,
while $\operatorname{Tr}(\pi_*G)=\Theta$.  Consequently
$\tau_*=H/\Theta$ attains norm $1/\Theta$ in
\eqref{r9cq:radius}.  The Schur complement gives
\eqref{r9cq:sdp} exactly.
\end{proof}

\subsection{The Stinespring variance upper bound}

We record the upper argument explicitly to separate its operator
content from the sharpness construction.  Choose Kraus operators
$K_\alpha:A\to B$ with
$J=\sum_\alpha|K_\alpha\rangle\!\rangle
\langle\!\langle K_\alpha|$, where vectorization is ordered $B,A$.
Let $V=\sum_\alpha K_\alpha\otimes|\alpha\rangle$ be the
Stinespring isometry, so
$\mathcal N^*(Y)=V^*(Y\otimes I)V$.
For any $\tau\in\mathcal D(K)$ define
\[
 |L_\alpha\rangle\!\rangle
   =(\tau\otimes I_A)J^+|K_\alpha\rangle\!\rangle,
 \qquad W=\sum_\alpha L_\alpha\otimes|\alpha\rangle.
\]
The support condition gives
\[
 \sum_\alpha |L_\alpha\rangle\!\rangle
       \langle\!\langle K_\alpha|=\tau\otimes I_A.
\]
Reading matrix entries therefore yields
\begin{equation}\label{r9cq:cross-stinespring}
 V^*(Y\otimes I)W=\operatorname{Tr}(\tau Y)I_A,\qquad V^*W=I_A.
\end{equation}
With this vectorization convention,
\[
 W^*W=
 \left(\operatorname{Tr}_B[
       (\tau\otimes I_A)J^+(\tau\otimes I_A)]\right)^{\mathsf T}.
\]
The transpose does not change the largest eigenvalue.  If $\tau$
is the optimizer in Lemma~\ref{r9cq:dual}, then
$W^*W\preceq\Theta^{-1}I_A$.
Since $V$ is an isometry and $V^*W=I_A$, one also has
$I_A\preceq W^*W$.  Consequently $0<\Theta\le1$.

Suppose first that $\Theta>0$.  Set $U=W-V$.  Then $V^*U=0$ and
\[
 UU^*\preceq(\Theta^{-1}-1)(I-VV^*).
\]
Writing $z=\mathcal N^*(Y)$ and $c=\operatorname{Tr}(\tau Y)$
in \eqref{r9cq:cross-stinespring} gives the two inequalities
\begin{align}
 \Theta(z-cI)(z-cI)^*
 &\preceq(1-\Theta)
       [\mathcal N^*(YY^*)-zz^*],\label{r9cq:schwarz-left}\\
 \Theta(z-cI)^*(z-cI)
 &\preceq(1-\Theta)
       [\mathcal N^*(Y^*Y)-z^*z].\label{r9cq:schwarz-right}
\end{align}
They remain valid after an arbitrary reference amplification,
with $c=(\operatorname{Tr}_B(\tau\,\cdot)\otimes
\operatorname{id}_Q)(Y)$ and $cI$ replaced by $I_A\otimes c$.

\subsection{A mixed modular inequality}
\label{r10q:mixed-core}

The Stinespring argument controls two different base operators at once.
Write $\theta=\Theta(\mathcal N)$, $\eta=1-\theta$ and
$\Phi=\mathcal N\otimes\operatorname{id}_Q$; as before,
$B=\operatorname{supp}\mathcal N(I_A)$.  All inner products below
are Hilbert--Schmidt inner products, and left and right multiplication
are denoted by $L$ and $R$.

\begin{lemma}[Conditional mixed-resolvent inequality]\label{index:lemma-1003}
\label{r10q:mixed-resolvent}
Let $P,S>0$ on $A\otimes Q$, let $0\le s\le1$, and put
\[
 T=(1-s)L_P+sR_S,\qquad
 T'=(1-s)L_{\Phi(P)}+sR_{\Phi(S)},\qquad
 T_Q=(1-s)L_{P_Q}+sR_{S_Q}.
\]
For every complex operator $H$ on $A\otimes Q$, with
$h=\operatorname{Tr}_A H$, one has
\begin{align}
 &\langle\Phi(H),(T')^{-1}\Phi(H)\rangle
       -\langle h,T_Q^{-1}h\rangle\notag\\
 &\qquad\le\eta\,
       \bigl(\langle H,T^{-1}H\rangle
                   -\langle h,T_Q^{-1}h\rangle\bigr).
 \label{r9cq:conditional-inverse}
\end{align}
Both differences in this inequality are nonnegative.
There is no requirement that $P=S$ or that their traces agree.
\end{lemma}
\begin{proof}
Set $E_A(Z)=I_A\otimes Z$ and $E_B(Z)=I_B\otimes Z$.
The bimodule identities for a reference amplification give
\begin{equation}\label{r9cq:module-identities}
 E_A^*TE_A=E_B^*T'E_B=T_Q,
 \qquad \Phi TE_A=T'E_B.
\end{equation}
Define
$\operatorname{Var}_T(X)=\min_Z\langle X-E_AZ,T(X-E_AZ)\rangle$,
and define $\operatorname{Var}_{T'}$ in the same way.
For $z=\Phi^*(Y)$, weight
\eqref{r9cq:schwarz-left} by $(1-s)P$ and
\eqref{r9cq:schwarz-right} by $sS$, then take traces.  Their
common center is $I_A\otimes c$, where
$c=(\operatorname{Tr}_B(\tau\,\cdot)\otimes\operatorname{id}_Q)(Y)$.
Minimizing the input quadratic form over all centers gives
\[
 \theta\operatorname{Var}_T(z)
 \le\eta\bigl(\langle Y,T'Y\rangle-\langle z,Tz\rangle\bigr).
\]
The identity $E_A^*Tz=E_B^*T'Y$ shows that the optimal squared
mean subtracted from these two quadratic forms is identical.
It follows that
\begin{equation}\label{r9cq:variance}
 \operatorname{Var}_T(\Phi^*Y)
       \le\eta\operatorname{Var}_{T'}(Y).
\end{equation}
If $\theta=0$, the same conclusion follows directly from the two
ordinary Schwarz inequalities for the unital map $\Phi^*$,
with the same weights and the same equality of optimal means.

If $E_A^*H=0$, Cauchy--Schwarz on the quotient by
$\operatorname{ran}E_A$ gives
\[
 |\langle H,X\rangle|^2
 \le\langle H,T^{-1}H\rangle\operatorname{Var}_T(X).
\]
Apply this with $X=\Phi^*Y$, use
\eqref{r9cq:variance}, and take the dual supremum over $Y$.
This proves
\[
 \langle\Phi H,(T')^{-1}\Phi H\rangle
       \le\eta\langle H,T^{-1}H\rangle,
 \qquad E_A^*H=0.
\]
For arbitrary $H$ set
\[
 H_0=H-TE_A T_Q^{-1}h.
\]
Then $E_A^*H_0=0$, and \eqref{r9cq:module-identities} gives
$\Phi H_0=\Phi H-T'E_BT_Q^{-1}h$.
Expanding the two squared norms gives precisely
\eqref{r9cq:conditional-inverse}.  Each difference is the squared
inverse norm of the corresponding recentered operator, proving
nonnegativity as well.  All recenterings occur in the complex
operator space; they need not preserve Hermiticity.
\end{proof}

\subsection{Every operator-convex Petz quasi-entropy}
\label{r10q:quasi-entropy-upper}

For an operator-convex function $g:(0,\infty)\to\mathbb R$ with
$g(1)=0$, define its Petz quasi-entropy on faithful states by
\begin{equation}\label{r10q:quasi-definition}
 \mathcal Q_g(\rho\Vert\sigma)
 =\langle\sigma^{1/2},
           g(L_\rho R_\sigma^{-1})\sigma^{1/2}\rangle.
\end{equation}
The normalization and orientation agree with
\cite[Sections~2.2--2.4]{R7HR}; this is the standard
Petz family, rather than an optimized or maximal quantum
$f$-divergence.  Adding an affine multiple of $x-1$ to $g$ does
not change \eqref{r10q:quasi-definition} for states.

\begin{theorem}[A common conditional bound for all Petz quasi-entropies]\label{index:theorem-1002}
\label{r10q:all-quasi-upper}
For every such $g$ and every finite quantum reference,
\begin{align}
 &\mathcal Q_g(\Phi\rho\Vert\Phi\sigma)
       -\mathcal Q_g(\rho_Q\Vert\sigma_Q)\notag\\
 &\qquad\le(1-\Theta(\mathcal N))
       \bigl[\mathcal Q_g(\rho\Vert\sigma)
                   -\mathcal Q_g(\rho_Q\Vert\sigma_Q)\bigr].
 \label{r10q:quasi-conditional}
\end{align}
It holds for faithful state pairs and extends to boundary pairs
whenever the input quasi-entropy is finite.
\end{theorem}
\begin{proof}
The operator-convex integral representation
\cite[Proposition~2.1]{R7HR}, after a change of variable,
is
\begin{equation}\label{r10q:compact-loewner}
 g(x)=g'(1)(x-1)
   +\int_{[0,1]}
        \frac{(x-1)^2}{(1-s)x+s}\,\mu(ds),
 \qquad \mu\ge0,\quad \mu([0,1])=\frac{g''(1)}2.
\end{equation}
The measure is finite.  Its mass at $s=0$ represents
$(x-1)^2/x$, and its mass at $s=1$ represents $(x-1)^2$;
neither endpoint is discarded.
Writing $H=\rho-\sigma$, the commutation of left and right
multiplication gives the exact identity
\begin{equation}\label{r10q:quasi-resolvent}
 \mathcal Q_g(\rho\Vert\sigma)
  =\int_{[0,1]}
       \langle H,[(1-s)L_\rho+sR_\sigma]^{-1}H\rangle\,\mu(ds).
\end{equation}
For example,
$(L_\rho R_\sigma^{-1}-I)\sigma^{1/2}=H\sigma^{-1/2}$,
which verifies the identity for each kernel in
\eqref{r10q:compact-loewner}.  Integrating
Lemma~\ref{r10q:mixed-resolvent}, with $P=\rho$ and $S=\sigma$,
proves \eqref{r10q:quasi-conditional}.

For boundary states use the standard lower-semicontinuous extension
of the Petz quasi-entropy.  Mix both arguments with the same
faithful state with weight $\varepsilon$.  Joint convexity gives
an upper limit bounded by the unsmoothed finite value, while lower
semicontinuity gives the reverse inequality.  Thus the input,
output and marginal quasi-entropies all converge to their finite
values.  Passing to the limit proves the stated extension.
\end{proof}

Taking $g(x)=x\log x$ gives Umegaki relative entropy.  Consequently
\eqref{r10q:quasi-conditional} proves the universal
relative-entropy upper bound directly, without an additional
integration along a state segment.  Sharpness is supplied by the
purified Choi construction in the next part of the proof.

For the sharpness argument, the logarithmic Hessian at a faithful
$R$ is
\[
 D(R+tH\Vert R)
   =\frac{t^2}{2}\int_0^1
      \langle H,[(1-s)L_R+sR_R]^{-1}H\rangle\,ds+o(t^2)
 \quad(\operatorname{Tr}H=0).
\]
This follows by differentiating $\operatorname{Tr}R\log R$ twice;
in an eigenbasis its kernel is the divided difference of the logarithm.

\subsection{A purified Choi construction attains the lower bound}

Suppose $d\ge2$ and $J>0$.  Fix $\pi\in\mathcal D(A)$ of rank
$r$, and choose a unit vector $v\in A_0\otimes R$, with
$A_0\simeq A$, $\dim R=r$, and
$\operatorname{Tr}_R|v\rangle\langle v|=\pi$.
Set $Q=A_0\otimes R$, $F=v^\perp\subset Q$, and
\[
 D_0=|\Omega\rangle\langle\Omega|_{AA_0}\otimes I_R,\qquad
 D=J_{BA_0}\otimes I_R.
\]
Compression according to $Q=F\oplus\mathbb Cv$ gives blocks
\begin{equation}\label{r9cq:choi-blocks}
 D_0=\begin{pmatrix}A_0'&X\\X^*&C_0\end{pmatrix},
 \qquad
 D=\begin{pmatrix}V&Z\\Z^*&C\end{pmatrix}.
\end{equation}
The displayed block decompositions use isometries on the reference
only, so the second block matrix is the channel image of the first.
Since $\operatorname{Tr}_A D_0=I_Q$,
\begin{equation}\label{r9cq:input-block-identities}
 \operatorname{Tr}_A X=0,\qquad
 \operatorname{Tr}C_0=\operatorname{Tr}C=1.
\end{equation}

The input Schur complement vanishes:
\begin{equation}\label{r9cq:input-zero-schur}
 C_0=X^*(A_0')^+X.
\end{equation}
To verify this without a singular-limit shortcut, let
$G:R\to A\otimes A_0\otimes R$ be
$Gw=|\Omega\rangle\otimes w$, and write $G_F,G_v$ for its two
reference compressions.  The map $G_F$ is injective: otherwise a
nonzero vector $|\Omega\rangle\otimes w$ would lie in
$A\otimes\mathbb Cv$.  Across $A\,|\,A_0R$ the former has
Schmidt rank $d$, while every nonzero vector in the latter of
that form has Schmidt rank one.  Since $d\ge2$, this is impossible.
Now
\[
 A_0'=G_FG_F^*,\quad X=G_FG_v^*,\quad C_0=G_vG_v^*,
 \quad G_F^*(G_FG_F^*)^+G_F=I_R,
\]
which proves \eqref{r9cq:input-zero-schur}.

The ordinary block-inverse identity at the output gives
\begin{equation}\label{r9cq:output-schur}
 C-Z^*V^{-1}Z
 =\left[(I_B\otimes\langle v|)
        (J^{-1}\otimes I_R)(I_B\otimes|v\rangle)\right]^{-1}
 =S_\pi^{-1}.
\end{equation}
Therefore the inverse-energy quotient of these blocks is
\begin{equation}\label{r9cq:sharp-rld}
 \frac{\operatorname{Tr}Z^*V^{-1}Z}
      {\operatorname{Tr}X^*(A_0')^+X}
 =1-\operatorname{Tr}S_\pi^{-1}.
\end{equation}

Here is its realization by genuine relative-entropy state pairs.
First replace $A_0'$ by $A_0'+\delta I_{A\otimes F}$, with
$\delta>0$.  On $A\otimes(F\oplus\mathbb C)$ take the base matrix
and Hermitian tangent
\[
 R_{\delta,\varepsilon}=
 \begin{pmatrix}A_0'+\delta I&0\\0&\varepsilon I_A/d\end{pmatrix},
 \qquad
 H=\begin{pmatrix}0&X\\X^*&0\end{pmatrix}.
\]
Normalize both $R_{\delta,\varepsilon}$ and
$R_{\delta,\varepsilon}+tH$ by their common trace.  They are
strictly positive for sufficiently small $|t|$, and
\[
 \operatorname{Tr}_A H=0,\qquad \operatorname{Tr}_QH=0.
\]
Thus both marginals agree.  First let $t\to0$.  Next let
$\varepsilon\downarrow0$ and divide the two logarithmic Hessians
by $2\log(1/\varepsilon)$.  The off-diagonal divided differences
converge respectively to
\[
 \operatorname{Tr}X^*(A_0'+\delta I)^{-1}X,\qquad
 \operatorname{Tr}Z^*
 [V+\delta\,\mathcal N(I_A)\otimes I_F]^{-1}Z.
\]
The output lower block $\varepsilon\mathcal N(I_A/d)$ is
faithful because $J>0$.  Finally let $\delta\downarrow0$.
The input limit is one by \eqref{r9cq:input-zero-schur}, and
the output limit is \eqref{r9cq:sharp-rld}.  Optimizing $\pi$
proves $\eta_{\rm c}\ge1-\Theta$ in the faithful Choi case.
The reference dimension is $dr\le d^2$ throughout.

\subsection{Singular Choi operators and the fixed-support convention}

For $\delta>0$ define the channel
\[
 \mathcal N_\delta(X)=
   \frac{\mathcal N(X)+\delta\operatorname{Tr}(X)I_B}
        {1+\delta\dim B},
 \qquad J_\delta=\frac{J+\delta I_{BA}}{1+\delta\dim B}.
\]
It is obtained by depolarizing the output of $\mathcal N$.
Fix a faithful $\pi\in\mathcal D(A)$.  The inverse expansion is
\[
 \operatorname{Tr}_A[(J+\delta I)^{-1}(I_B\otimes\pi)]
 =\delta^{-1}T_\pi+B_\pi+O(\delta),
\]
where
$T_\pi=\operatorname{Tr}_A[P_{\ker J}(I_B\otimes\pi)]$ and
$B_\pi=\operatorname{Tr}_A[J^+(I_B\otimes\pi)]$.
Faithfulness of $\pi$ implies
\[
 \ker T_\pi
 =\{b:b\otimes A\subseteq\operatorname{supp}J\}=K.
\]
The leading term is strictly positive on $K^\perp$.  Block inversion
on $K\oplus K^\perp$ consequently proves
\[
 \left(\operatorname{Tr}_A[
       J_\delta^{-1}(I_B\otimes\pi)]\right)^{-1}
 \longrightarrow
 \begin{cases}
 P_KS_\pi^{-1}P_K,&K\ne\{0\},\\
 0,&K=\{0\}.
 \end{cases}
\]
For every fixed such $\pi$, the faithful-Choi construction supplies
state pairs of reference dimension at most $d^2$.  Their ratio
under $\mathcal N$ is at least their ratio under
$\mathcal N_\delta$, by output data processing.  Letting
$\delta\downarrow0$, then approximating an optimizing $\pi$ by
faithful input states, proves the lower bound and the dimension
assertion for singular $J$.  The function
$\operatorname{Tr}S_\pi^{-1}$ is continuous on the closed density
matrix domain because $M>0$.  Both marginal equalities and
strict positivity belong to the input construction and are
unchanged when it is evaluated under $\mathcal N$.

If $d=1$, the channel is constant and the formula gives
$\Theta=1$.  Constant channels in other dimensions also have
$\Theta=1$ and coefficient zero.  Nonconstant channels have
positive ordinary contraction and hence positive complete
contraction, so their lower constructions supply the asserted
nontrivial approximating pairs.  This completes
Theorem~\ref{r9cq:exact}.

\subsection{An optimized reverse channel R\'enyi radius}

For states define the Petz order-two divergence, with natural
logarithms, by
\[
 D_2(\rho\Vert\sigma)=
 \begin{cases}
 \log\operatorname{Tr}(\rho^2\sigma^+),
       &\operatorname{supp}\rho\subseteq\operatorname{supp}\sigma,\\
 +\infty,&\text{otherwise}.
 \end{cases}
\]
Its stabilized channel version is
\[
 D_2(\mathcal R\Vert\mathcal N)=
 \sup_{\psi_{AQ}\ {\rm pure},\ \dim Q=d}
 D_2\bigl((\mathcal R\otimes\operatorname{id})(\psi)
       \Vert(\mathcal N\otimes\operatorname{id})(\psi)\bigr).
\]
Purification and data processing give the same supremum if
arbitrary states and finite references are allowed.  Write
$\mathcal R_\tau(X)=\operatorname{Tr}(X)\tau$ and define the
reverse radius
\[
 \mathfrak R_2^{\leftarrow}(\mathcal N)
   =\inf_{\tau\in\mathcal D(B)}
            D_2(\mathcal R_\tau\Vert\mathcal N).
\]

\begin{corollary}[Relative-entropy contraction from a reverse radius]\label{index:corollary-1001}
\label{r9cq:channel-radius}
Every finite quantum channel satisfies
\[
 \Theta(\mathcal N)=
       \exp[-\mathfrak R_2^{\leftarrow}(\mathcal N)],\qquad
 \eta_{\rm c}(\mathcal N)=\eta_\Delta(\mathcal N)
       =1-\exp[-\mathfrak R_2^{\leftarrow}(\mathcal N)],
\]
where $\exp(-\infty)=0$.
\end{corollary}
\begin{proof}
At order two the geometric R\'enyi state divergence equals the
Petz divergence by trace cyclicity.  The established Choi formula
for geometric channel divergence
\cite[Theorem~3(2), Lemma~5 and Eq.~(25)]{R9FangFawzi} therefore
gives
\[
 \exp D_2(\mathcal R_\tau\Vert\mathcal N)
  =\left\|\operatorname{Tr}_B[
      (\tau\otimes I_A)J^+(\tau\otimes I_A)]\right\|_\infty
  =\left\|\operatorname{Tr}_B[J^+(\tau^2\otimes I_A)]
    \right\|_\infty
\]
when $\operatorname{supp}\tau\subseteq K$, and the divergence
is infinite otherwise.  The support condition follows also by
testing the maximally entangled input.  For a direct normalization
check, a faithful $\pi\in\mathcal D(A)$ gives the unit vector
$|\psi_\pi\rangle=(I_A\otimes\sqrt\pi)|\Omega\rangle$ and
\[
 \exp D_2\bigl(\tau\otimes\pi\,
       \Vert(I_B\otimes\sqrt\pi)J(I_B\otimes\sqrt\pi)\bigr)
   =\operatorname{Tr}[J^+(\tau^2\otimes\pi)].
\]
The supremum of this last expression over faithful $\pi$ is the
displayed operator norm; boundary priors are approached through
faithful ones.  Lemma~\ref{r9cq:dual} and
Theorem~\ref{r9cq:exact} now give the assertion, including
$K=\{0\}$.  The channel-divergence Choi identity is the cited
prior result; its identification with the exact complete
relative-entropy contraction deficit is the conclusion here.
\end{proof}

\subsection{Exact tensor products}

\begin{theorem}[Universal multiplicativity of the contraction deficit]\label{index:theorem-1003}
\label{r9cq:product}
For arbitrary finite quantum channels,
\[
 \Theta(\mathcal N_1\otimes\mathcal N_2)
       =\Theta(\mathcal N_1)\Theta(\mathcal N_2),
 \qquad
 \eta_{\rm c}(\mathcal N_1\otimes\mathcal N_2)
 =1-(1-\eta_{\rm c}(\mathcal N_1))
       (1-\eta_{\rm c}(\mathcal N_2)).
\]
The same identity holds for $\eta_\Delta$.
\end{theorem}
\begin{proof}
First, the rectangular supports satisfy $K_{12}=K_1\otimes K_2$.
One direct verification uses $P_i=P_{\operatorname{supp}J_i}$ and
$T_i=\operatorname{Tr}_{A_i}(I-P_i)$, so $K_i=\ker T_i$ and
$0\preceq T_i\preceq d_i I$.  With the tensor factors reordered,
\[
 \operatorname{Tr}_{A_1A_2}(I-P_1\otimes P_2)
 =d_2T_1\otimes I+(d_1I-T_1)\otimes T_2.
\]
Its kernel is exactly $\ker T_1\otimes\ker T_2$.
If one factor has zero rectangular support, the result follows.
Otherwise the compressed inverse $M$ is $M_1\otimes M_2$.
Product input states $\pi_1\otimes\pi_2$ in the primal program
give $\Theta_{12}\le\Theta_1\Theta_2$.
Product centers $\tau_1\otimes\tau_2$ in the dual
\eqref{r9cq:radius} give
$\Theta_{12}^{-1}\le\Theta_1^{-1}\Theta_2^{-1}$, because the
operator norms multiply.  The inequalities agree.
\end{proof}

\begin{corollary}[A summability test for unequal factors]\label{index:corollary-1002}\label{summability}
For a sequence of finite channels write $a_j=\eta_{\rm c}(\mathcal N_j)$.
The complete coefficient of the first $m$ factors tends to one if and only if some $a_j=1$ or $\sum_j a_j=\infty$. For any finite block $I$ with $\delta=\max_{j\in I}a_j<1$, put $s=\sum_{j\in I} a_j$ and $\eta_I=\eta_{\rm c}(\bigotimes_{j\in I}\mathcal N_j)$. Then
\[
 0\le -\log(1-\eta_I)-s
       \le \frac{\sum_{j\in I}a_j^2}{2(1-\delta)} .
\]
In particular if the largest coefficient tends to zero along a triangular array and the row sums tend to $\lambda<\infty$, the row coefficients tend to $1-e^{-\lambda}$.
\end{corollary}
\begin{proof}
Take logarithms in Theorem~\ref{r9cq:product} and sum
$0\le -\log(1-u)-u=\int_0^u v/(1-v)\,dv\le u^2/(2(1-\delta))$.
For a convergent series with no unit term the supremum of the terms is strictly below one. In an array the sum of squares is at most $\delta s$.
\end{proof}

This is a law for globally optimized coefficients and the
\emph{deficit} $1-\eta$.  It differs from the maximum laws for
fixed-product-reference and stabilized conditional SDPI constants
in \cite[Section~4.2, Theorems~4 and~5]{R6HG}.

\subsection{Biased depolarization}

\begin{corollary}[Depolarization toward an arbitrary faithful state]\label{index:corollary-1003}
\label{r9cq:biased}
Let $d\ge2$, let $\sigma>0$ be a density operator on $\mathbb C^d$,
and put $S=\operatorname{Tr}\sigma^{-1}$.  For the completely
positive range $-1/(S-1)\le t\le1$, define
\[
 \mathcal D_{t,\sigma}(X)
       =tX+(1-t)\operatorname{Tr}(X)\sigma.
\]
Then
\begin{equation}\label{r9cq:biased-formula}
 \boxed{\qquad
 \eta_{\rm c}(\mathcal D_{t,\sigma})
 =\eta_\Delta(\mathcal D_{t,\sigma})
 =\frac{(S-1)t^2}{1+(S-2)t}.
 \qquad}
\end{equation}
For an interior parameter, a primal optimizer is $\pi=\sigma^{\mathsf T}$
and a dual optimizer is $\tau=\sigma$.
\end{corollary}
\begin{proof}
Diagonalize $\sigma=\operatorname{diag}(s_1,\ldots,s_d)$.
The Choi operator is
$J=(1-t)\sigma\otimes I+t|\Omega\rangle\langle\Omega|$.
For an interior parameter, Sherman--Morrison gives
\[
 S_\pi=\frac1{1-t}
     \left(\sigma^{-1}
       -\kappa\sigma^{-1}\pi^{\mathsf T}\sigma^{-1}\right),
 \qquad
 \kappa=\frac{t}{1+(S-1)t}.
\]
Convexity and averaging over diagonal unitary conjugations permit
a diagonal prior $\pi=\operatorname{diag}(p_1,\ldots,p_d)$.
The objective becomes
\[
 (1-t)\sum_{i=1}^d\frac{s_i^2}{s_i-\kappa p_i}.
\]
At $p_i=s_i$, all directional derivatives agree; convexity proves
global optimality.  Its value is $(1-t)/(1-\kappa)$, which yields
\eqref{r9cq:biased-formula}; the dual center follows from
$S_\pi^{-1}/\operatorname{Tr}S_\pi^{-1}=\sigma$.
At $t=1$ the channel is the identity.  At the negative endpoint
$J$ has a one-dimensional kernel generated by
$(\sigma^{-1}\otimes I)|\Omega\rangle$, whose Schmidt rank is $d$;
thus its rectangular support is zero and the coefficient is one.
These agree with the displayed formula.  The positive rank-one
update criterion gives the stated completely positive interval.
\end{proof}

\begin{remark}[Finite optimization]
The program \eqref{r9cq:sdp} has one $d\times d$ density matrix
variable and a $2\dim K$ positive semidefinite block.  It is an
explicit finite SDP in the Choi entries and their compressed
inverse.  For algebraic channel data, exact support computations
and real quantifier elimination imply algebraicity and decidability
of the coefficient.  Numerical SDP tractability is distinct from
claims about exact bit complexity or conditioning near support
changes.
\end{remark}

\section{Sharp quantum Fisher metrics and Petz R\'enyi divergences}
\label{r10q:metric-renyi}

The Choi constant controls an entire family of quantum
distinguishability measures.  We first state the metric conclusion
with the boundary hypothesis that makes the sharpness proof work.
Throughout, $\Theta=\Theta(\mathcal N)$ is the fixed-support Choi
quantity in \eqref{r9cq:theta}, $d=\dim A$, and
$\Phi=\mathcal N\otimes\operatorname{id}_Q$.

\subsection{Regular Petz monotone metrics}

Let $f:(0,\infty)\to(0,\infty)$ be operator monotone with
$f(1)=1$ and $f(x)=xf(x^{-1})$.  The corresponding normalized
Petz monotone metric is
\begin{equation}\label{r10q:metric-definition}
 \mathsf G_R^f(H)
 =\langle H,c_f(L_R,R_R)H\rangle,
 \qquad c_f(x,y)=\frac1{y f(x/y)}=\frac1{x f(y/x)}.
\end{equation}
The base $R$ is a faithful state and $H=H^*$ is a traceless
tangent.  We call the metric \emph{regular} when
$f(0):=\lim_{x\downarrow0}f(x)>0$.
These definitions and the metric--quasi-entropy correspondence
are standard \cite{R7LR,R7HR}.

For an arbitrary finite reference $Q$, put $h=\operatorname{Tr}_A H$.
Define $\eta_{\mathrm c,f}^{\mathrm{met}}(\mathcal N)$ by
maximizing the ratio
\[
 \frac{\mathsf G_{\Phi R}^f(\Phi H)}{\mathsf G_R^f(H)}
 \qquad\text{under } h=0.
\]
Define $\eta_{\Delta,f}^{\mathrm{met}}(\mathcal N)$ by maximizing
\[
 \frac{\mathsf G_{\Phi R}^f(\Phi H)-\mathsf G_{R_Q}^f(h)}
      {\mathsf G_R^f(H)-\mathsf G_{R_Q}^f(h)}
\]
over positive denominators.  Both state bases and tangents are
optimized globally, and empty suprema are zero.

\begin{theorem}[Universal bound and exact regular-metric coefficient]\label{index:theorem-1004}
\label{r10q:regular-metrics}
For every normalized Petz monotone metric,
\begin{equation}\label{r10q:metric-conditional}
 \mathsf G_{\Phi R}^f(\Phi H)-\mathsf G_{R_Q}^f(h)
 \le(1-\Theta)
       [\mathsf G_R^f(H)-\mathsf G_{R_Q}^f(h)].
\end{equation}
If $f(0)>0$, then
\begin{equation}\label{r10q:metric-exact}
 \boxed{\quad
 \eta_{\mathrm c,f}^{\mathrm{met}}(\mathcal N)
 =\eta_{\Delta,f}^{\mathrm{met}}(\mathcal N)
 =1-\Theta(\mathcal N).
 \quad}
\end{equation}
Both coefficient values are unchanged when $\dim Q\le d^2$.
For a nonconstant channel they are approached by faithful bases
and nonzero Hermitian tangents with
$\operatorname{Tr}_A H=\operatorname{Tr}_Q H=0$ within this bound.
\end{theorem}
\begin{proof}
The normalized reciprocal $\kappa=1/f$ has a resolvent
representation.  Equivalently, for a probability measure $\nu$
on $[0,1]$ invariant under $s\mapsto1-s$,
\begin{equation}\label{r10q:metric-integral}
 c_f(L_R,R_R)=
       \int_{[0,1]}[(1-s)L_R+sR_R]^{-1}\,\nu(ds).
\end{equation}
This follows from the standard representation in
\cite[Proposition~2.1(ii)]{R7HR}.  Integrating
Lemma~\ref{r10q:mixed-resolvent} with $P=S=R$ proves
\eqref{r10q:metric-conditional}, including any endpoint masses.

For sharpness first suppose $J>0$ and $d\ge2$.
Use the purified Choi blocks in \eqref{r9cq:choi-blocks}, with
$Q=F\oplus\mathbb Cv$ of dimension $d\operatorname{rank}\pi$.
Set $A_\delta=A_0'+\delta I$ and
$V_\delta=V+\delta\mathcal N(I_A)\otimes I_F$.
The block base and tangent are
\[
 R_{\delta,\varepsilon}
     =\begin{pmatrix}A_\delta&0\\0&\varepsilon I_A/d\end{pmatrix},
 \qquad
 H=\begin{pmatrix}0&X\\X^*&0\end{pmatrix}.
\]
Their output blocks are $V_\delta$,
$\varepsilon\mathcal N(I_A/d)$ and $Z$.
Normalize the base and tangent by the common trace of the base;
homogeneity makes this normalization cancel from the ratio.
For every fixed positive $\lambda,\mu$, regularity gives
\[
 c_f(\lambda,\varepsilon\mu)
       \longrightarrow\frac1{f(0)\lambda}.
\]
Diagonalizing the two diagonal blocks, which are fixed before
$\varepsilon\downarrow0$, therefore gives
\begin{align*}
 \mathsf G_{R_{\delta,\varepsilon}}^f(H)
    &\longrightarrow\frac2{f(0)}
                  \operatorname{Tr}X^*A_\delta^{-1}X,\\
 \mathsf G_{\Phi R_{\delta,\varepsilon}}^f(\Phi H)
    &\longrightarrow\frac2{f(0)}
                  \operatorname{Tr}Z^*V_\delta^{-1}Z.
\end{align*}
Let $\delta\downarrow0$.  The input zero Schur complement
\eqref{r9cq:input-zero-schur} makes the first inverse energy one,
and the output Schur identity \eqref{r9cq:output-schur} makes
the second $1-\operatorname{Tr}S_\pi^{-1}$.
Optimizing $\pi$ proves the lower bound.
The tangent has both partial traces zero by
\eqref{r9cq:input-block-identities} and its off-diagonal block form.

For singular $J$, apply this construction to the faithful-Choi
output regularizations used in the proof of
Theorem~\ref{r9cq:exact}.  Metric data processing makes the same
input tangent ratio for $\mathcal N$ at least its ratio for the
regularized channel.  The fixed-support inverse limit established
there gives $1-\Theta$ without changing the reference dimension
or either partial-trace constraint.  Constant channels give zero;
the empty-supremum convention covers $d=1$.
\end{proof}

This theorem includes the symmetric logarithmic derivative
(SLD, or Bures) metric, the Wigner--Yanase metric, and every
Wigner--Yanase--Dyson metric with $0<\alpha<1$:
\begin{equation}\label{r10q:regular-examples}
 f_{\rm SLD}(x)=\frac{1+x}2,\qquad
 f_{\rm WY}(x)=\frac{(1+\sqrt x)^2}4,\qquad
 f_\alpha(x)=
 \frac{\alpha(1-\alpha)(x-1)^2}
      {(x^\alpha-1)(x^{1-\alpha}-1)}.
\end{equation}
Here $f_\alpha(0)=\alpha(1-\alpha)>0$.
The nonregular BKM metric is sharp by the logarithmic boundary
calculation in Theorem~\ref{r9cq:exact}.
The common upper bound holds for all nonregular metrics as well.
Theorem~\ref{r11q:endpoint-exact} gives exact complete values for the endpoint classes; Theorem~\ref{r13q:all-conditional-metrics} treats every conditional Petz metric.

\subsection{Sharpness for quasi-entropies with regular local metric}

Define $\eta_{\mathrm c}^{\,g}$ and $\eta_\Delta^{\,g}$ from
$\mathcal Q_g$ exactly as for relative entropy: the first imposes
equal reference marginals, and the second subtracts the marginal
quasi-entropy.  Only finite values and positive denominators
enter the ratios, and empty suprema are zero.
For nonaffine operator-convex $g$ with $g(1)=0$, its normalized
local metric is determined by
\begin{equation}\label{r10q:local-f}
 f_g(x)=\frac{g''(1)(x-1)^2}{g(x)+xg(x^{-1})},
 \qquad f_g(1)=1.
\end{equation}
The affine part cancels from this formula.

\begin{corollary}[Exact regular-local-metric quasi-entropies]\label{index:corollary-1004}
\label{r10q:regular-quasi}
If $f_g(0)>0$, then
\[
 \eta_{\mathrm c}^{\,g}(\mathcal N)
   =\eta_\Delta^{\,g}(\mathcal N)=1-\Theta(\mathcal N).
\]
The values are unchanged for $\dim Q\le d^2$; nonconstant channels
admit faithful approximating state pairs with both marginals
equal within this bound.
\end{corollary}
\begin{proof}
The upper bound is Theorem~\ref{r10q:all-quasi-upper}.
For a faithful base $R$ and a Hermitian traceless tangent $H$,
\eqref{r10q:quasi-resolvent} gives
\begin{equation}\label{r10q:quasi-hessian}
 \mathcal Q_g(R+tH\Vert R)
    =\frac{g''(1)}2\,t^2\mathsf G_R^{f_g}(H)+o(t^2).
\end{equation}
Indeed the numerator in each resolvent kernel is $tH$; set
$t=0$ in its inverse to obtain the quadratic term, then
symmetrize the representing measure using $H=H^*$.
This gives exactly \eqref{r10q:local-f}, the usual
metric--quasi-entropy correspondence
\cite[Theorem~5.2 and Section~2.4]{R7HR}.
Take the metric witnesses from
Theorem~\ref{r10q:regular-metrics}, then let $t\to0$.
\end{proof}

\subsection{All Petz R\'enyi orders strictly between zero and one}

For $0<\alpha<1$, use natural logarithms and the Petz convention
\begin{equation}\label{r10q:petz-renyi-definition}
 D_\alpha^{\rm P}(\rho\Vert\sigma)
   =\frac1{\alpha-1}
       \log\operatorname{Tr}(\rho^\alpha\sigma^{1-\alpha}).
\end{equation}
At boundary states this is finite precisely when the trace inside
the logarithm is positive.  Write
\[
 \Delta_\alpha(\rho,\sigma)
 =D_\alpha^{\rm P}(\rho\Vert\sigma)
       -D_\alpha^{\rm P}(\rho_Q\Vert\sigma_Q).
\]
This is a difference of two divergences, not a definition of an
optimized conditional R\'enyi entropy.  Define
$\eta_{\mathrm c,\alpha}^{\rm P}$ and
$\eta_{\Delta,\alpha}^{\rm P}$ using equal reference marginals
and the ratio of these conditional differences, respectively,
with the same finite-value and empty-supremum conventions.

\begin{theorem}[Exact complete and conditional Petz R\'enyi contraction]\label{index:theorem-1005}
\label{r10q:renyi-exact}
For every finite quantum channel and every $0<\alpha<1$,
\begin{equation}\label{r10q:renyi-coefficient}
 \boxed{\quad
 \eta_{\mathrm c,\alpha}^{\rm P}(\mathcal N)
   =\eta_{\Delta,\alpha}^{\rm P}(\mathcal N)
   =1-\Theta(\mathcal N).
 \quad}
\end{equation}
More precisely, for every finite-divergence state pair,
\begin{equation}\label{r10q:renyi-nonlinear}
 \Delta_\alpha(\Phi\rho,\Phi\sigma)
 \le-\frac1{1-\alpha}
       \log\!\left[\Theta+(1-\Theta)
              e^{-(1-\alpha)\Delta_\alpha(\rho,\sigma)}\right]
 \le(1-\Theta)\Delta_\alpha(\rho,\sigma).
\end{equation}
Both coefficient values are unchanged for $\dim Q\le d^2$.
For nonconstant channels they are approached by faithful state
pairs with both input and reference marginals equal within this
bound.  Together with Theorem~\ref{r9cq:exact}, the exact
coefficient formula thus covers $0<\alpha\le1$.
\end{theorem}
\begin{proof}
The operator-convex function
\[
 g_\alpha(x)=
   \frac{1-x^\alpha+\alpha(x-1)}{\alpha(1-\alpha)}
\]
satisfies $g_\alpha''(1)=1$ and
\begin{equation}\label{r10q:power-quasi}
 \mathcal Q_{g_\alpha}(\rho\Vert\sigma)
 =\frac{1-\operatorname{Tr}(\rho^\alpha\sigma^{1-\alpha})}
       {\alpha(1-\alpha)}.
\end{equation}
Its local function \eqref{r10q:local-f} is precisely the regular
Wigner--Yanase--Dyson function $f_\alpha$ in
\eqref{r10q:regular-examples}.
Put $r=1-\alpha$, and abbreviate the input, output and marginal
Petz divergences by $D_{\rm in},D_{\rm out},D_Q$.
Theorem~\ref{r10q:all-quasi-upper} is equivalent to
\[
 e^{-rD_{\rm out}}
       \ge\Theta e^{-rD_Q}+(1-\Theta)e^{-rD_{\rm in}}.
\]
Divide by $e^{-rD_Q}$ and take $-r^{-1}$ times the logarithm
to get the first inequality in \eqref{r10q:renyi-nonlinear}.
Jensen's inequality for the exponential gives the second.
The same argument with contraction factor one under a partial
trace proves $\Delta_\alpha\ge0$.
For boundary pairs of finite divergence, continuity of the
positive matrix powers and of the logarithm gives the same bound
by common faithful smoothing.

For sharpness, \eqref{r10q:quasi-hessian} and
\eqref{r10q:power-quasi} give the exact local normalization
\[
 D_\alpha^{\rm P}(R+tH\Vert R)
       =\frac\alpha2\,t^2\mathsf G_R^{f_\alpha}(H)+o(t^2).
\]
Use the regular-metric witnesses, with both partial traces of
$H$ zero, and then let $t\to0$.  This proves the lower bound and
all witness assertions.  Constant channels give zero directly.
\end{proof}

The same deficit tensor-product law as in
Theorem~\ref{r9cq:product} consequently holds for every coefficient
proved exact above.  Their common value is computed by the single
Choi semidefinite program \eqref{r9cq:sdp}.

\paragraph{The R\'enyi order restriction is substantive.}
Already a classical binary symmetric channel with crossover
probability $1/4$ has $\Theta=3/4$ by the Choi formula and hence
complete relative-entropy coefficient $1/4$,
but a larger Petz order-two coefficient.  For
$p=(9/10,1/10)$ and $q=(1/10,9/10)$, its output pair is
$(7/10,3/10)$ and $(3/10,7/10)$, so
\[
 \frac{D_2^{\rm P}(Wp\Vert Wq)}{D_2^{\rm P}(p\Vert q)}
    =\frac{\log(37/21)}{\log(73/9)}>\frac14.
\]
The strict inequality is certified without numerical logarithms:
$9\cdot37^4-73\cdot21^4=2670336>0$.
This example concerns the logarithmic R\'enyi divergence;
it does not contradict the all-order operator-convex
quasi-entropy bound.  Classical R\'enyi contraction coefficients
and their departures from $f$-divergence contraction were already
studied in \cite{R10JinEspositoGastpar}.

\subsection{Endpoint asymptotics beyond regular metrics}
\label{r11q:endpoint-metrics}

The regularity hypothesis in Theorem~\ref{r10q:regular-metrics}
can be replaced by either of two endpoint scaling laws.
For a positive function $f$, regular variation at zero with index
$a$ means
\begin{equation}\label{r11q:regular-variation}
 \lim_{\varepsilon\downarrow0}
       \frac{f(c\varepsilon)}{f(\varepsilon)}=c^a
 \qquad(c>0).
\end{equation}
No uniform version of this limit is needed below: every matrix
being diagonalized is fixed and finite dimensional before the limit.

\begin{theorem}[Exact contraction for endpoint scaling metrics]\label{index:theorem-1006}
\label{r11q:endpoint-exact}
Let $f$ be normalized, symmetric and operator monotone, as in
\eqref{r10q:metric-definition}.  Suppose that
\eqref{r11q:regular-variation} holds with $a=0$ or $a=1$.
For every finite quantum channel $\mathcal N$,
\begin{equation}\label{r11q:endpoint-coefficient}
 \eta_{\mathrm c,f}^{\mathrm{met}}(\mathcal N)
 =\eta_{\Delta,f}^{\mathrm{met}}(\mathcal N)
 =1-\Theta(\mathcal N).
\end{equation}
Both coefficient values are unchanged when the reference
dimension is at most $d^2$, where $d=\dim A$.
For a nonconstant channel, faithful bases and nonzero tangents
with both partial traces zero approach these values within
this dimension bound.  Constant channels have coefficient zero;
empty suprema are zero.
\end{theorem}
\begin{proof}
The common upper bound is
\eqref{r10q:metric-conditional}.  For the lower bound first
assume that the Choi operator is faithful and $d\ge2$.
Use the purified Choi construction
\eqref{r9cq:choi-blocks}--\eqref{r9cq:sharp-rld}.
For a fixed prior $\pi$ of rank $r$, its reference is
$Q=F\oplus\mathbb Cv$, of dimension $dr\le d^2$.
Write
\[
 A_\delta=A_0'+\delta I_{A\otimes F},\qquad
 V_\delta=V+\delta\mathcal N(I_A)\otimes I_F,
 \qquad C_*=I_A/d,\quad D_*=\mathcal N(I_A/d).
\]
All four diagonal blocks are faithful for $\delta>0$.
The fixed tangent and its output are
\[
 H=\begin{pmatrix}0&X\\X^*&0\end{pmatrix},\qquad
 (\mathcal N\otimes\operatorname{id})(H)
   =\begin{pmatrix}0&Z\\Z^*&0\end{pmatrix}.
\]
Both partial traces of $H$ vanish.

If $a=0$, take the base
$R_{\delta,\varepsilon}=A_\delta\oplus\varepsilon C_*$.
For fixed $\lambda,\mu>0$, symmetry of $f$ and
\eqref{r11q:regular-variation} give
\[
 f(\varepsilon)c_f(\lambda,\varepsilon\mu)
 =\frac{f(\varepsilon)}{\lambda f(\varepsilon\mu/\lambda)}
 \longrightarrow\lambda^{-1}.
\]
If $a=1$, instead take
$R_{\delta,\varepsilon}=\varepsilon A_\delta\oplus C_*$.
The required scalar limit is now
\[
 f(\varepsilon)c_f(\varepsilon\lambda,\mu)
 =\frac{f(\varepsilon)}{\mu f(\varepsilon\lambda/\mu)}
 \longrightarrow\lambda^{-1}.
\]
In either case diagonalization of the two diagonal blocks yields
\begin{align*}
 f(\varepsilon)\mathsf G_{R_{\delta,\varepsilon}}^f(H)
    &\longrightarrow 2\operatorname{Tr}X^*A_\delta^{-1}X,\\
 f(\varepsilon)\mathsf G_{(\mathcal N\otimes\operatorname{id})
                       R_{\delta,\varepsilon}}^f
                   ((\mathcal N\otimes\operatorname{id})H)
    &\longrightarrow 2\operatorname{Tr}Z^*V_\delta^{-1}Z.
\end{align*}
The normalization of the base and tangent by the common trace
of the base cancels from the metric ratio.
Letting $\delta\downarrow0$, the input inverse energy tends to
one and the output inverse energy tends to
$1-\operatorname{Tr}S_\pi^{-1}$, by the input and output Schur
identities.  Optimizing $\pi$ proves the lower bound.

For singular Choi operators, apply the same construction to
the faithful-Choi output regularizations in the proof of
Theorem~\ref{r9cq:exact}.  Metric data processing transfers each
lower witness to $\mathcal N$.  The fixed-support inverse limit
proved there gives $1-\Theta(\mathcal N)$, while preserving the
reference bound, faithfulness of the input base, and the two
partial-trace constraints.  Constant channels are immediate.
\end{proof}

\begin{corollary}[Adjoint metrics and the maximal metric]\label{index:corollary-1005}
\label{r11q:adjoint-metrics}
Define the adjoint function $f^\sharp(t)=t/f(t)$.
If $f$ is normalized, symmetric and operator monotone, then so
is $f^\sharp$.  It exchanges regular-variation indices $a$ and
$1-a$.  Consequently \eqref{r11q:endpoint-coefficient} holds
for every regular metric and its adjoint, for the BKM metric and
its adjoint, and in particular for the RLD metric
\[
 f_{\rm RLD}(t)=\frac{2t}{1+t},\qquad
 \mathsf G_R^{\rm RLD}(H)=\operatorname{Tr}(H^2R^{-1}).
\]
\end{corollary}
\begin{proof}
Symmetry gives $f^\sharp(t)=1/f(t^{-1})$.
If $0<A\preceq B$, inversion reverses the order, applying $f$
preserves it, and a second inversion reverses it again.
This proves operator monotonicity.  Normalization and symmetry
follow directly.  Taking the ratio at $c\varepsilon$ and
$\varepsilon$ proves the assertion about the indices.
A regular $f$ has index zero.  The BKM function
$f_{\rm BKM}(t)=(t-1)/\log t$ has index zero as well.
The adjoint of $f_{\rm SLD}(t)=(1+t)/2$ is $f_{\rm RLD}$.
Finally $c_{\rm RLD}(x,y)=(x^{-1}+y^{-1})/2$; for Hermitian
$H$, the two trace terms agree.
\end{proof}

\begin{corollary}[Quasi-entropies with endpoint local metrics]\label{index:corollary-1006}
\label{r11q:endpoint-quasi}
Let $g$ be nonaffine and operator convex, with $g(1)=0$.
If its normalized local metric function $f_g$ in
\eqref{r10q:local-f} satisfies
\eqref{r11q:regular-variation} with index zero or one, then
\[
 \eta_{\mathrm c}^{\,g}(\mathcal N)
 =\eta_\Delta^{\,g}(\mathcal N)=1-\Theta(\mathcal N).
\]
The coefficient values have the same $d^2$ reference bound.
For nonconstant channels, faithful approximating state pairs with
both marginals equal attain the supremum asymptotically within this bound.
In particular this applies to the Petz quadratic divergence
\[
 \chi^2_{\rm P}(\rho\Vert\sigma)
   =\operatorname{Tr}(\rho^2\sigma^{-1})-1
   =\operatorname{Tr}[(\rho-\sigma)^2\sigma^{-1}]
 \qquad(\sigma>0).
\]
\end{corollary}
\begin{proof}
The upper bound is Theorem~\ref{r10q:all-quasi-upper}.
For the lower bound use
\eqref{r10q:quasi-hessian} and the metric witnesses of
Theorem~\ref{r11q:endpoint-exact}, with both partial traces zero.
For $g(t)=(t-1)^2$, formula \eqref{r10q:local-f} gives
$f_g(t)=2t/(1+t)$.  The quadratic divergence assertion follows.
The finite-value conventions and extension from faithful pairs
are those of the quasi-entropy theorem.
\end{proof}

The exact tensor-product deficit law
of Theorem~\ref{r9cq:product} applies to every coefficient in
this subsection.  These statements do not settle exactness for
metrics with an interior regular-variation index $0<a<1$.
For example $f(t)=\sqrt t$ has index $1/2$; the two block limits
above then contain mixed powers of the two diagonal blocks,
rather than the inverse energy used in the sharpness argument.

\subsection{One strictness criterion for every Petz metric}
\label{r11q:all-metric-strictness-section}

The boundary between strict and non-strict contraction is
independent of the metric, including metrics whose exact value
in the strictly contractive region has not been determined above.

\begin{lemma}[A metric asymptotic at a zero Schur complement]\label{index:lemma-1004}
\label{r11q:zero-schur-metric}
Let $A\succeq0$, $C>0$, and $X$ satisfy
$\operatorname{ran}X\subseteq\operatorname{ran}A$ and
$C=X^*A^+X$.  For $0<\varepsilon$ and $0<\delta<1$, put
\[
 R_{\delta,\varepsilon}
 =\begin{pmatrix}A&(1-\delta)\sqrt\varepsilon X\\
       (1-\delta)\sqrt\varepsilon X^*&\varepsilon C\end{pmatrix},
 \qquad H=\begin{pmatrix}0&X\\X^*&0\end{pmatrix}.
\]
Compute the metric on the fixed support
$\operatorname{ran}A\oplus\operatorname{ran}C$.
Let $f$ be a normalized symmetric operator-monotone function
such that $f(t)/t\to+\infty$ as $t\downarrow0$.
Writing $Y=A^+X$, one has
\begin{equation}\label{r11q:zero-schur-asymptotic}
 \lim_{\delta\downarrow0}
       \delta\,\mathsf G_{R_{\delta,\varepsilon}}^f(H)
 =2\operatorname{Tr}\bigl[C(I+\varepsilon Y^*Y)^{-1}\bigr].
\end{equation}
\end{lemma}
\begin{proof}
On the indicated support, $A$ is invertible.  The Schur
complement of $R_{\delta,\varepsilon}$ is
$\varepsilon[1-(1-\delta)^2]C>0$, so the base is faithful there.
At $\delta=0$ its kernel is the graph of $-\sqrt\varepsilon Y$.
Set
\[
 T_\varepsilon=\binom{-\sqrt\varepsilon Y}{I},\qquad
 G_\varepsilon=T_\varepsilon^*T_\varepsilon
       =I+\varepsilon Y^*Y,\qquad
 W_\varepsilon=T_\varepsilon G_\varepsilon^{-1/2}.
\]
Then $W_\varepsilon$ is an isometry onto this kernel.
The first derivative of the base with respect to $\delta$ is
$-\sqrt\varepsilon H$.  Its compression to the kernel is
\[
 B_\varepsilon
 =-\sqrt\varepsilon W_\varepsilon^*H W_\varepsilon
 =2\varepsilon G_\varepsilon^{-1/2}C
                       G_\varepsilon^{-1/2}>0.
\]

Here is the needed finite-dimensional spectral limit.
If a Hermitian analytic base has a fixed nonzero positive block
and a kernel whose first derivative is $B>0$, the eigenvalues
coming from that kernel are $\delta$ times the eigenvalues of
$B+O(\delta)$.  In analytic spectral coordinates, the corresponding
tangent block converges to its kernel compression $H_0$.
By the homogeneity and continuity of $c_f$, the small--small
part of $\delta\mathsf G$ therefore tends to
$\mathsf G_B^f(H_0)$.  The positive--positive part tends to zero.
For each positive--small cross term its scalar coefficient
has the form
\[
 \delta c_f(\lambda+O(\delta),\delta\mu+O(\delta^2))
 =\frac{\delta}
   {[\lambda+O(\delta)]
      f([\delta\mu+O(\delta^2)]/[\lambda+O(\delta)])}
 \longrightarrow0,
 \qquad \lambda,\mu>0,
\]
by $t/f(t)\to0$.  This proves the spectral limit without any
regular-variation hypothesis.

In the present case
$H_0=-B_\varepsilon/\sqrt\varepsilon$.
Because $f(1)=1$,
\[
 \mathsf G_{B_\varepsilon}^f(H_0)
   =\varepsilon^{-1}\operatorname{Tr}B_\varepsilon
   =2\operatorname{Tr}(CG_\varepsilon^{-1}),
\]
which is \eqref{r11q:zero-schur-asymptotic}.
\end{proof}

\begin{theorem}[Metric-independent strictness]\label{index:theorem-1007}
\label{r11q:all-metric-strictness}
For every finite quantum channel and every normalized Petz
monotone metric,
\begin{equation}\label{r11q:metric-strictness-equivalence}
 \eta_{\mathrm c,f}^{\mathrm{met}}(\mathcal N)<1
 \quad\Longleftrightarrow\quad
 \eta_{\Delta,f}^{\mathrm{met}}(\mathcal N)<1
 \quad\Longleftrightarrow\quad
 K\ne\{0\}
 \quad\Longleftrightarrow\quad
 \Theta(\mathcal N)>0.
\end{equation}
When $K=0$, both coefficients equal one.  They are approached
by faithful bases with input marginal exactly $I_A/d$, and
nonzero Hermitian tangents with both partial traces zero, using
a reference of dimension at most $d^2$.
The assertions include all metrics with an interior
regular-variation index, such as $f(t)=\sqrt t$.
\end{theorem}
\begin{proof}
If $K\ne0$, the fixed-support inverse in
\eqref{r9cq:theta} is uniformly positive on the compact prior
domain, so $\Theta>0$.
The common upper bound \eqref{r10q:metric-conditional} then
makes both coefficients strictly less than one.
It remains to show that $K=0$ gives complete coefficient one;
the conditional coefficient is at least the complete coefficient
and at most one.

First note the exhaustive alternative at zero.
Positive operator-monotone functions are concave.  Thus
$f(t)/t$ increases as $t$ decreases, and has a limit
$L\in(0,+\infty]$.  If $L<+\infty$, then
$f(c\varepsilon)/f(\varepsilon)\to c$.
Theorem~\ref{r11q:endpoint-exact} already gives the desired value
one.  The prescribed-input assertion follows from its construction
with uniform prior, or from the uniform-input identities below.
We may therefore assume $L=+\infty$.

Since $d=1$ gives a constant channel and $K\ne0$, we have $d\ge2$.
Use the purified Choi construction with the uniform prior
$\pi=I_A/d$, a reference copy $A_0\cong A$, and another copy
$R\cong A$.  Put
\[
 v=d^{-1/2}\sum_{a=1}^d|a\rangle_{A_0}|a\rangle_R,
 \qquad Q=A_0\otimes R=F\oplus\mathbb Cv,
 \quad F=v^\perp.
\]
Thus $\dim Q=d^2$.  Decompose
\[
 |\Omega\rangle\langle\Omega|_{AA_0}\otimes I_R
    =\begin{pmatrix}A&X\\X^*&C\end{pmatrix},
 \qquad
 J_{BA_0}\otimes I_R
    =\begin{pmatrix}V&Z\\Z^*&C'\end{pmatrix}
\]
relative to $F\oplus\mathbb Cv$.
The block identities give
\begin{equation}\label{r11q:uniform-zero-schur-blocks}
 C=I_A/d,\quad C'=\mathcal N(I_A/d)>0,\quad
 \operatorname{Tr}C=\operatorname{Tr}C'=1,\quad
 \operatorname{Tr}_A X=0,
 \qquad C=X^*A^+X.
\end{equation}
As always, $B$ has been restricted to the support of
$\mathcal N(I_A)$.

The output also has zero Schur complement.
To see this directly, a positive block matrix
$D=\bigl(\begin{smallmatrix}V&Z\\Z^*&C'\end{smallmatrix}\bigr)$
satisfies
\[
 \operatorname{ran}D\cap(0\oplus B)
   =0\oplus\operatorname{ran}(C'-Z^*V^+Z).
\]
This follows by factoring $D$ into the triangular congruence
of $V\oplus(C'-Z^*V^+Z)$; positivity also gives
$\operatorname{ran}Z\subseteq\operatorname{ran}V$.
For $D=J\otimes I_R$ the same intersection is
$K\otimes\mathbb Cv$: expanding the maximally entangled $v$
in a basis of $R$ shows that $b\otimes v$ lies in
$\operatorname{supp}(J\otimes I_R)$ exactly when every
$b\otimes|a\rangle$ lies in $\operatorname{supp}J$.
Thus $K=0$ gives
\begin{equation}\label{r11q:output-zero-schur}
 C'=Z^*V^+Z.
\end{equation}

Use the bases and tangent of
Lemma~\ref{r11q:zero-schur-metric} with the input blocks
$(A,X,C)$.  Their outputs are the corresponding bases and
tangent with blocks $(V,Z,C')$.
For each fixed $\varepsilon>0$, that lemma gives the limiting
ratio as $\delta\downarrow0$:
\[
 \frac{\operatorname{Tr}
       [C'(I+\varepsilon Z^*(V^+)^2Z)^{-1}]}
      {\operatorname{Tr}
       [C(I+\varepsilon X^*(A^+)^2X)^{-1}]}.
\]
Let $\varepsilon\downarrow0$.  Both traces tend to one,
so the ratio tends to one.

We now specify faithfulness and the order of the limits.
For fixed $\delta,\varepsilon>0$, first replace the input base
by $R_{\delta,\varepsilon}+\kappa I_{A\otimes Q}$ and let
$\kappa\downarrow0$.  The tangent vanishes on the kernel of
the unsmoothed base, and its image vanishes on the kernel of the
unsmoothed output base.  The metrics therefore converge to their
restrictions to the fixed supports used in the lemma.
For clarity, this continuity holds for every Petz metric:
$c_f(x,y)\le(x^{-1}+y^{-1})/2$; under a positive faithful
perturbation the new small eigenvalues are of order $\kappa$,
whereas tangent entries meeting their spectral subspaces are
$O(\kappa)$, so their additional quadratic contributions vanish.
The remaining spectral blocks converge by ordinary continuity.
After taking this smoothing limit, take $\delta\downarrow0$,
and then $\varepsilon\downarrow0$ as above.
All approximating input bases themselves have $\kappa>0$.

Normalize each base and tangent by the trace of the base.
Homogeneity cancels the normalization from the ratio.
The tangent has zero trace over $A$ by
\eqref{r11q:uniform-zero-schur-blocks}, and zero trace over $Q$
because it is off diagonal in $F\oplus\mathbb Cv$.
Moreover, the uniform purified construction gives
\[
 \operatorname{Tr}_Q A=(d-d^{-1})I_A,
 \qquad
 \operatorname{Tr}_Q R_{\delta,\varepsilon}
     =(d-d^{-1}+\varepsilon/d)I_A.
\]
The smoothing adds $\kappa d^2 I_A$ to this marginal.
Thus the normalized input marginal is exactly $I_A/d$ throughout.
This proves all witness assertions for $L=+\infty$.
For $L<+\infty$, the reversed block construction in
Theorem~\ref{r11q:endpoint-exact}, with uniform prior and scalar
faithful regularization, has the same uniform marginal property.
\end{proof}

The theorem determines the full strictness boundary for all
Petz metrics, while \eqref{r10q:metric-conditional} supplies a
common quantitative bound in the strictly contractive region.
Theorem~\ref{r13q:all-conditional-metrics} determines the conditional value throughout that region; the complete geometric value is given in Theorem~\ref{r12q:geometric-exact}.

\begin{corollary}[Strictness for every nonaffine Petz quasi-entropy]\label{index:corollary-1007}
\label{r11q:all-quasi-strictness}
For every nonaffine operator-convex $g$ with $g(1)=0$,
\[
 \eta_{\mathrm c}^{\,g}(\mathcal N)<1
 \quad\Longleftrightarrow\quad
 \eta_\Delta^{\,g}(\mathcal N)<1
 \quad\Longleftrightarrow\quad \Theta(\mathcal N)>0.
\]
If $\Theta=0$, both coefficients equal one, approached by
faithful state pairs with input marginals $I_A/d$ and equal
reference marginals, using a reference of dimension at most $d^2$.
\end{corollary}
\begin{proof}
The common upper bound is
Theorem~\ref{r10q:all-quasi-upper}.  If $\Theta=0$, use the
metric witnesses of Theorem~\ref{r11q:all-metric-strictness}
for the normalized local function $f_g$ and then the local
expansion \eqref{r10q:quasi-hessian}.
For each fixed faithful base, take the state-pair perturbation
parameter to zero before the boundary limits in the metric
construction.  Both tangent partial traces vanish, so the two
state marginals have the asserted equalities.
\end{proof}

\section{An exact separation among complete quantum Fisher metrics}
\label{r12q:geometric-separation}

The common upper bound for all Petz metrics need not be sharp.
Here this distinction can be evaluated exactly, even after optimization
over every finite quantum reference.  Let
\begin{equation}\label{r12q:geometric-definition}
 f_{\rm geo}(x)=\sqrt{x},\qquad
 \mathsf G_R^{\rm geo}(H)
   =\operatorname{Tr}(H R^{-1/2}H R^{-1/2})
   =\|R^{-1/4}H R^{-1/4}\|_2^2.
\end{equation}
As in \eqref{r10q:metric-definition}, the complete coefficient
$\eta_{\mathrm c,\rm geo}^{\rm met}(\mathcal N)$ is the supremum of
$\mathsf G_{(\mathcal N\otimes\mathrm{id})R}^{\rm geo}
 ((\mathcal N\otimes\mathrm{id})H)/\mathsf G_R^{\rm geo}(H)$
over faithful state bases $R$, nonzero Hermitian tangents $H$ with
$\operatorname{Tr}_A H=0$, and arbitrary finite reference systems.
Empty suprema are zero.  Homogeneity permits the use of unnormalized
positive definite bases in the proof.

\begin{theorem}[Exact complete geometric-metric depolarization]\label{index:theorem-1008}
\label{r12q:geometric-exact}
Let $d\ge2$ and $0\le t\le1$, and define
\[
 \mathcal D_t(X)=tX+(1-t)\operatorname{Tr}(X)I_d/d.
\]
Then
\begin{equation}\label{r12q:geometric-formula}
 \boxed{\qquad
 \eta_{\mathrm c,\rm geo}^{\rm met}(\mathcal D_t)
     =\frac{d^2t^2}{2+(d^2-2)t}.
 \qquad}
\end{equation}
The coefficient is unchanged if the reference dimension is restricted
to $d$.  For $t>0$ it is approached by faithful bases and nonzero
tangents satisfying both partial-trace constraints; the base has both
marginals exactly $I_d/d$.

The same formula is the complete coefficient of the geometric
$\chi^2$ divergence
\begin{equation}\label{r12q:geometric-chi-square}
 \chi^2_{\rm geo}(\rho\Vert\sigma)
  =\operatorname{Tr}\bigl((\rho-\sigma)\sigma^{-1/2}
                           (\rho-\sigma)\sigma^{-1/2}\bigr),
\end{equation}
where the state pairs have equal reference marginals.  Faithful
approximating pairs can also have both marginals equal.
\end{theorem}

The divergence in \eqref{r12q:geometric-chi-square} is the
geometric-mean member of the standard monotone $\chi^2$ family
\cite[Section~V-A, equation~(118)]{R12GeorgeTomamichel}.
Its quadratic formula is part of the convention here; the theorem
does not assert the same coefficient after taking a logarithm.

The proof rests on a dimension bound that is independent of the
reference dimension.  We give its weighted version because it also
separates the geometric metric from relative entropy for every
faithful biased depolarizing channel.

\begin{lemma}[Weighted positive purity]\label{index:lemma-1005}
\label{r12q:weighted-purity}
If $K\ge0$ on $A\otimes Q$ and $G\ge0$ on $A$, then
\begin{equation}\label{r12q:weighted-purity-bound}
 \operatorname{Tr}\bigl(K(G\otimes I)K(G\otimes I)\bigr)
 \le \operatorname{Tr}(G^2)
          \operatorname{Tr}\bigl((\operatorname{Tr}_A K)^2\bigr).
\end{equation}
In particular, the right side is
$d\operatorname{Tr}((\operatorname{Tr}_A K)^2)$ when $G=I_d$.
\end{lemma}
\begin{proof}
Write $K=\sum_j|\psi_j\rangle\langle\psi_j|$, and let $A_j$
be the coefficient matrix of $\psi_j$ with the $A$ index as its
row index.  Then
$S_j=\operatorname{Tr}_A|\psi_j\rangle\langle\psi_j|
=(A_j^*A_j)^{\mathsf T}$.  Hilbert--Schmidt Cauchy--Schwarz gives
\[
 |\langle\psi_j|(G\otimes I)|\psi_k\rangle|^2
 =|\operatorname{Tr}(G A_kA_j^*)|^2
 \le\operatorname{Tr}(G^2)\|A_kA_j^*\|_2^2
 =\operatorname{Tr}(G^2)\operatorname{Tr}(S_jS_k).
\]
Sum this inequality over $j,k$.
\end{proof}

\begin{lemma}[A sharp marginal replacement bound]\label{index:lemma-1006}
\label{r12q:replacement-dimension}
Let $R>0$ on $A\otimes Q$, write $\omega=\operatorname{Tr}_A R$,
and let $\tau>0$ be a density operator on $A$.  Put
$S_\tau=\operatorname{Tr}\tau^{-1}$.  For every Hermitian $H$ with
$\operatorname{Tr}_A H=0$,
\begin{equation}\label{r12q:replacement-bound}
 \mathsf G_{\tau\otimes\omega}^{\rm geo}(H)
       \le \frac{S_\tau}{2}\,\mathsf G_R^{\rm geo}(H).
\end{equation}
For $\tau=I_d/d$, the constant $S_\tau/2=d^2/2$ is optimal over
all reference systems, and reference dimension $d$ suffices for
sharpness.
\end{lemma}
\begin{proof}
Set $M=R^{-1/4}HR^{-1/4}$ and write its Jordan decomposition
$M=M_+-M_-$, where $M_\pm\ge0$ and $M_+M_-=0$.  Define
\[
 K_\pm=R^{1/4}M_\pm R^{1/4},\qquad
 S=\operatorname{Tr}_A K_+=\operatorname{Tr}_A K_-.
\]
The equality of the two marginals follows from
$K_+-K_-=H$ and $\operatorname{Tr}_A H=0$.  Whiten only the
reference system:
\[
 \widehat K_\pm=(I\otimes\omega^{-1/4})K_\pm
                         (I\otimes\omega^{-1/4}),\qquad
 \widehat S=\omega^{-1/4}S\omega^{-1/4}.
\]
The two positive operators $\widehat K_\pm$ have marginal
$\widehat S$.  Apply Lemma~\ref{r12q:weighted-purity} with
$G=\tau^{-1/2}$.  The cross term is nonnegative, because it is
the trace of the product of the positive congruences of
$\widehat K_+$ and $\widehat K_-$.  Consequently
\begin{align}
 \mathsf G_{\tau\otimes\omega}^{\rm geo}(H)
 &=\bigl\|(\tau^{-1/4}\otimes I)
             (\widehat K_+-\widehat K_-)
             (\tau^{-1/4}\otimes I)\bigr\|_2^2\notag\\
 &\le 2S_\tau\operatorname{Tr}(\widehat S^2).
 \label{r12q:jordan-output}
\end{align}
On the other hand, orthogonality of $M_+,M_-$ gives
\[
 \mathsf G_R^{\rm geo}(K_++K_-)
   =\operatorname{Tr}(M_++M_-)^2
   =\operatorname{Tr}(M_+-M_-)^2
   =\mathsf G_R^{\rm geo}(H).
\]
Metric data processing under the partial trace therefore implies
\begin{equation}\label{r12q:jordan-input}
 \mathsf G_R^{\rm geo}(H)
 \ge \mathsf G_\omega^{\rm geo}(2S)
 =4\operatorname{Tr}(\widehat S^2).
\end{equation}
Here data processing also applies to the possibly nontraceless
Hermitian operator $K_++K_-$.  To reduce this assertion to the
usual tangent statement, write $K_++K_-=aR+T$ with
$\operatorname{Tr}T=0$.  In the metric at $R$ the two terms are
orthogonal, because $\mathsf G_R^{\rm geo}(R,T)=\operatorname{Tr}T$;
the same holds after any trace-preserving map.  The scalar terms
have equal metric norm.  Combining
\eqref{r12q:jordan-output} and \eqref{r12q:jordan-input} proves
\eqref{r12q:replacement-bound}.

For optimality in the uniform case, take two orthogonal maximally
entangled rank-one projections $P_0,P_1$ on $\mathbb C^d\otimes
\mathbb C^d$, the boundary base $R_0=(P_0+P_1)/2$, and
$H=P_0-P_1$.  On its support,
$\mathsf G_{R_0}^{\rm geo}(H)=4$, whereas
$\mathsf G_{I_{d^2}/d^2}^{\rm geo}(H)=2d^2$.
The faithful bases in \eqref{r12q:faithful-witness} below approach
this ratio.
\end{proof}

\begin{lemma}[Geometric interpolation]\label{index:lemma-1007}
\label{r12q:geometric-interpolation}
Suppose $R,T>0$, $H=H^*$, and
$\mathsf G_T^{\rm geo}(H)\le c\mathsf G_R^{\rm geo}(H)$ for
$c>0$.  Then, for $0<t<1$,
\begin{equation}\label{r12q:interpolation-bound}
 \mathsf G_{tR+(1-t)T}^{\rm geo}(H)
  \le\frac{\mathsf G_R^{\rm geo}(H)}{t+(1-t)/c}.
\end{equation}
\end{lemma}
\begin{proof}
On the Hilbert space of matrices, let
$\mathcal J_R(X)=R^{1/2}XR^{1/2}$.  It is the operator geometric
mean $L_R\#R_R$, so its joint concavity gives
\[
 \mathcal J_{tR+(1-t)T}
       \succeq t\mathcal J_R+(1-t)\mathcal J_T.
\]
For completeness, the geometric mean of positive operators $A,B$
is the largest Hermitian $X$ such that
$\left(\begin{smallmatrix}A&X\\X&B\end{smallmatrix}\right)\ge0$.
This follows by a congruence with $A^{-1/2}$, the Schur complement,
and monotonicity of the square root.  Convexity of the block
positivity condition proves joint concavity.  This is the usual
operator-mean argument \cite{R12KuboAndo}.

The inverse-sum variational identity now gives
\begin{align*}
 \mathsf G_{tR+(1-t)T}^{\rm geo}(H)
 &\le\inf_{H_1+H_2=H}
     \left[\frac{\mathsf G_R^{\rm geo}(H_1)}t+
           \frac{\mathsf G_T^{\rm geo}(H_2)}{1-t}\right]\\
 &\le\min_{a\in\mathbb R}
      \left[\frac{a^2}{t}+
            \frac{c(1-a)^2}{1-t}\right]
          \mathsf G_R^{\rm geo}(H).
\end{align*}
The minimum is $[t+(1-t)/c]^{-1}$, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r12q:geometric-exact}]
Put $T=I_d/d\otimes R_Q$ and $c=d^2/2$ in the last two lemmas.
For $\operatorname{Tr}_A H=0$ the output base is $tR+(1-t)T$
and the output tangent is $tH$.  Hence
\[
 \mathsf G_{(\mathcal D_t\otimes\mathrm{id})R}^{\rm geo}(tH)
 \le\frac{t^2}{t+2(1-t)/d^2}\mathsf G_R^{\rm geo}(H),
\]
with no restriction on the reference dimension.

For the reverse inequality, use the two orthogonal maximally
entangled projections from Lemma~\ref{r12q:replacement-dimension}
and set
\begin{equation}\label{r12q:faithful-witness}
 R_\varepsilon=(1-\varepsilon)(P_0+P_1)/2
                    +\varepsilon I_{d^2}/d^2,
 \qquad H=P_0-P_1,\qquad0<\varepsilon<1.
\end{equation}
Both marginals of $R_\varepsilon$ are $I_d/d$, and both partial
traces of $H$ vanish.  With
$a_\varepsilon=(1-\varepsilon)/2+\varepsilon/d^2$, all the
relevant matrices commute, so
\[
 \frac{\mathsf G_{(\mathcal D_t\otimes\mathrm{id})R_\varepsilon}
                         ^{\rm geo}(tH)}
      {\mathsf G_{R_\varepsilon}^{\rm geo}(H)}
 =\frac{t^2a_\varepsilon}
          {ta_\varepsilon+(1-t)/d^2}
 \longrightarrow\frac{d^2t^2}{2+(d^2-2)t}.
\]
The endpoints are immediate: $t=0$ gives a constant channel and
$t=1$ gives the identity.

Finally, \eqref{r12q:geometric-chi-square} is exactly
$\mathsf G_\sigma^{\rm geo}(\rho-\sigma)$.  Thus the metric
upper bound applies directly to every faithful state pair with
equal reference marginals.  Conversely, a sufficiently small
multiple of any tangent can be added to its faithful base to
give a faithful state pair with precisely the same ratio.
The tangents in \eqref{r12q:faithful-witness} preserve both
marginals.  Finite support-boundary pairs follow by faithful
approximation within their common reference support.
\end{proof}

\begin{corollary}[Strict separation for every faithful reset state]\label{index:corollary-1008}
\label{r12q:biased-separation}
Let $d\ge2$, let $\tau>0$ be a state, and put
$S_\tau=\operatorname{Tr}\tau^{-1}$.  For
$\mathcal D_{t,\tau}(X)=tX+(1-t)\operatorname{Tr}(X)\tau$
with $0\le t\le1$,
\begin{equation}\label{r12q:biased-geometric-upper}
 \eta_{\mathrm c,\rm geo}^{\rm met}(\mathcal D_{t,\tau})
 \le\frac{S_\tau t^2}{2+(S_\tau-2)t}.
\end{equation}
For $0<t<1$ this upper bound is strictly smaller than the exact
complete relative-entropy coefficient:
\begin{equation}\label{r12q:strict-metric-separation}
 \eta_{\mathrm c,\rm geo}^{\rm met}(\mathcal D_{t,\tau})
 <\eta_{\mathrm c}(\mathcal D_{t,\tau})
 =\frac{(S_\tau-1)t^2}{1+(S_\tau-2)t}.
\end{equation}
In particular,
\[
 \eta_{\mathrm c,\rm geo}^{\rm met}(\mathcal D_{1/2})=\frac13
 \quad(d=2),\qquad
 \eta_{\mathrm c}(\mathcal D_{1/2})=\frac38.
\]
\end{corollary}
\begin{proof}
Use Lemmas~\ref{r12q:replacement-dimension} and
\ref{r12q:geometric-interpolation} with
$T=\tau\otimes R_Q$ and $c=S_\tau/2$.  The difference between
the right side of \eqref{r12q:strict-metric-separation} and
the bound in \eqref{r12q:biased-geometric-upper} is
\[
 \frac{(S_\tau-2)t^2(1-t)}
 {[1+(S_\tau-2)t][2+(S_\tau-2)t]}>0,
\]
because $S_\tau\ge d^2\ge4$.
The relative-entropy formula is \eqref{r9cq:biased-formula}.
\end{proof}

\begin{remark}[Scope and comparison]
The metric dependence of ordinary quantum contraction coefficients
is established in \cite{R7HR}.  The distinction here survives
optimization over arbitrary quantum references: the exact geometric
coefficient differs from the complete relative-entropy coefficient,
and hence from all the exact regular and endpoint metric
coefficients established above.  Fixed-base geometric $\chi^2$
coefficients and their maximal-correlation interpretation are
studied in \cite[Section~V-B]{R12GeorgeTomamichel}; that
fixed-base optimization is distinct from the one used here.
The conditional geometric coefficient obtained by subtracting a
nonzero marginal tangent is determined in
Theorem~\ref{r13q:all-conditional-metrics} below.
The complete positive-parameter formula in this section uses
$t\ge0$ essentially.  At the other completely positive endpoint
$t=-1/(d^2-1)$, the Choi rectangular support is zero, so the
all-metric strictness theorem instead gives coefficient one;
the positive-parameter expression would give $1/(d^2-1)$.
\end{remark}

\section{One exact conditional coefficient for every Petz metric}
\label{r13q:conditional-universal}

The sharp complete coefficient can depend on the monotone metric,
as Theorem~\ref{r12q:geometric-exact} shows.  The conditional
coefficient has a different behavior: subtracting the reference
metric restores the same Choi formula for every Petz metric.
We retain the definitions in \eqref{r10q:metric-definition} and
the positive-denominator and empty-supremum conventions there.
As throughout, $B=\operatorname{supp}\mathcal N(I_A)$ and
$d=\dim A$.

\begin{theorem}[Universal conditional metric coefficient]\label{index:theorem-1009}
\label{r13q:all-conditional-metrics}
For every finite quantum channel and every normalized symmetric
operator-monotone function $f$,
\begin{equation}\label{r13q:conditional-formula}
 \boxed{\quad
 \eta_{\Delta,f}^{\mathrm{met}}(\mathcal N)
           =1-\Theta(\mathcal N).
 \quad}
\end{equation}
The value is unchanged when the reference dimension is restricted
to $2d^2$.  For nonconstant channels it is approached by faithful
bases and Hermitian traceless tangents with
$\operatorname{Tr}_QH=0$ within this bound.  No constraint
$\operatorname{Tr}_A H=0$ is asserted for these conditional
witnesses.  Constant channels have coefficient zero, including
$d=1$ under the empty-supremum convention.
\end{theorem}

The bound $2d^2$ is a uniform sufficient bound, not an optimality
claim.  The previous $d^2$ bound still applies to the regular and
endpoint classes already treated.  The proof adds one qubit to
the reference of the purified Choi construction.  Its purpose is
to turn the local deficit of a nonregular operator mean into a
regular metric, while making the marginal error vanish.

\subsection{Regularizing a nonregular operator mean}

For positive scalars put $m_f(x,y)=y f(x/y)$.  For faithful
matrices $P,S$ on the same space define, on the complex
Hilbert--Schmidt space,
\[
 J_f(P,S)=m_f(L_P,R_S),\qquad C_f(P,S)=J_f(P,S)^{-1}.
\]
At $P=S=R$, the quadratic form of $C_f$ is $\mathsf G_R^f$;
we also use this quadratic form for complex, non-Hermitian
operators.  These extensions serve only as off-diagonal blocks
of Hermitian tangents below.

\begin{lemma}[A mean and its regular local deficit]\label{index:lemma-1008}
\label{r13q:mean-deficit}
Suppose $f(0)=0$.  Then $f''(1)<0$, and
\begin{equation}\label{r13q:regular-transform}
 \widehat f(t)=
 \frac{-f''(1)(t-1)^2}{1+t-2f(t)},\quad t\ne1,
 \qquad \widehat f(1)=1
\end{equation}
is a regular normalized symmetric operator-monotone function,
with $\widehat f(0)=-f''(1)>0$.

Let $R>0$, let $H=H^*$ with $\operatorname{Tr}H=0$, and, for
sufficiently small real $z$, set
\[
 P_z=R+zH,\quad S_z=R-zH,\quad
 Y_z=J_f(P_z,S_z)I,\quad q_z=\operatorname{Tr}Y_z,
 \quad M=\operatorname{Tr}R.
\]
Then
\begin{align}
 q_z&=M-z^2 a_R(H)+o(z^2),
 &a_R(H)&=-2f''(1)\mathsf G_R^{\widehat f}(H),
 \label{r13q:affinity-expansion}\\
 Y_z&=R+zV_R(H)+z^2W+o(z^2),
 &V_R(H)^*&=-V_R(H),
 \quad \operatorname{Tr}V_R(H)=0,
 \quad \operatorname{Tr}W=-a_R(H).
 \label{r13q:mean-vector-expansion}
\end{align}
In an eigenbasis of $R$, with eigenvalues $\lambda_i$,
\begin{equation}\label{r13q:first-derivative}
 [V_R(H)]_{ij}=
 \frac{2m_f(\lambda_i,\lambda_j)-\lambda_i-\lambda_j}
      {\lambda_i-\lambda_j}H_{ij},
\end{equation}
where the coefficient is zero when $\lambda_i=\lambda_j$.
\end{lemma}
\begin{proof}
The transform \eqref{r13q:regular-transform} is the inverse of
the regular/nonregular correspondence of
Gibilisco--Hansen--Isola
\cite[Theorem~5.1 and Proposition~6.1]{R13GibiliscoHansenIsola}.
The following integral argument also verifies the constants and
the expansions needed here.

The Kubo--Ando harmonic representation supplies a symmetric
probability measure $\nu$ on $[0,1]$ such that
\begin{equation}\label{r13q:harmonic-mean}
 m_f(x,y)=\int_{[0,1]}
       \frac{xy}{(1-s)y+s x}\,\nu(ds).
\end{equation}
Set $A_f=\int s(1-s)\nu(ds)=-f''(1)/2$.  This number is
strictly positive: otherwise the symmetric measure is supported
on the two endpoints and $f(t)=(1+t)/2$, contradicting $f(0)=0$.
The arithmetic-minus-harmonic identity gives
\begin{equation}\label{r13q:regular-transform-integral}
 c_{\widehat f}(x,y)
 =\frac1{A_f}\int_{[0,1]}
       \frac{s(1-s)}{(1-s)y+s x}\,\nu(ds).
\end{equation}
Thus $1/\widehat f$ is a normalized symmetric operator-monotone
decreasing function, so its reciprocal is a normalized symmetric
operator-monotone function.  The explicit expression
\eqref{r13q:regular-transform} gives
$\widehat f(0)=-f''(1)>0$.

For commuting positive operators $A,B$, one has
\[
 (1-s)A+sB-AB[(1-s)B+sA]^{-1}
   =s(1-s)(A-B)^2[(1-s)B+sA]^{-1}.
\]
Apply this to $A=L_{P_z}$ and $B=R_{S_z}$.  They commute,
and $(A-B)I=2zH$.  Taking the inner product with $I$ gives
the exact identity
\begin{equation}\label{r13q:exact-affinity-deficit}
 q_z=M-4z^2\int_{[0,1]}s(1-s)
  \langle H,[(1-s)R_{S_z}+sL_{P_z}]^{-1}H\rangle\,\nu(ds).
\end{equation}
For fixed faithful $R$ the inverses, and their first two
derivatives for small $z$, are uniformly bounded in $s$.
Equations \eqref{r13q:regular-transform-integral} and
\eqref{r13q:exact-affinity-deficit} prove
\eqref{r13q:affinity-expansion}.  Before taking the trace, the
same identity, symmetry of $\nu$, and commutation give
\[
 Y_z=R-2z\int_{[0,1]}s(1-s)(L_{P_z}-R_{S_z})
          [(1-s)R_{S_z}+sL_{P_z}]^{-1}H\,\nu(ds).
\]
Differentiating at zero proves \eqref{r13q:first-derivative}.
Its coefficient is real and antisymmetric in $i,j$; hence
$V_R(H)^*=-V_R(H)$ and its diagonal entries vanish.
The trace of the second-order term follows from
\eqref{r13q:affinity-expansion}.
\end{proof}

\subsection{A reference flag and the marginal error}

\begin{lemma}[Flag conversion]\label{index:lemma-1009}
\label{r13q:flag-conversion}
Use the notation of Lemma~\ref{r13q:mean-deficit} on $A\otimes Q_0$
and suppose $\operatorname{Tr}_A H=0$.  Put
$\omega=\operatorname{Tr}_A R$, $V_Q=\operatorname{Tr}_A V_R(H)$,
and
\[
 e_R(H)=\mathsf G_\omega^f(V_Q)\ge0.
\]
Let $\Phi=\mathcal N\otimes\operatorname{id}_{Q_0}$.
If $a_R(H)>e_R(H)$, then a family of faithful bases and
Hermitian traceless tangents on $A\otimes Q_0\otimes\mathbb C^2$
gives
\begin{equation}\label{r13q:flag-lower}
 \eta_{\Delta,f}^{\mathrm{met}}(\mathcal N)
 \ge
 \frac{a_{\Phi R}(\Phi H)-e_R(H)}{a_R(H)-e_R(H)}.
\end{equation}
Each tangent in this family has zero input marginal:
$\operatorname{Tr}_{Q_0\otimes\mathbb C^2}\mathcal H_z=0$.
\end{lemma}
\begin{proof}
The final qubit is part of the reference.  Take the unnormalized
base and tangent
\begin{equation}\label{r13q:flag-blocks}
 \mathcal R_z=\begin{pmatrix}P_z&0\\0&S_z\end{pmatrix},
 \qquad
 \mathcal H_z=\begin{pmatrix}0&Y_z\\Y_z^*&0\end{pmatrix}.
\end{equation}
Their common normalization by $2M$ has no effect on a metric
ratio.  The base is faithful for small $|z|$, the tangent is
Hermitian and traceless, and tracing over the flag annihilates
the tangent.  Both diagonal reference blocks of the base are
$\omega$.

Since $Y_z=J_f(P_z,S_z)I$, its mixed inverse norm is $q_z$.
The two off-diagonal blocks have equal norm, by symmetry of $f$.
Consequently the input conditional metric difference, divided
by two before the common normalization, is
\begin{equation}\label{r13q:flag-input}
 D_z=q_z-\mathsf G_\omega^f(\operatorname{Tr}_A Y_z).
\end{equation}
Write $q_z^{\Phi}=\operatorname{Tr}J_f(\Phi P_z,\Phi S_z)I$.
Weighted Cauchy--Schwarz on the output matrix space gives
\[
 \langle\Phi Y_z,C_f(\Phi P_z,\Phi S_z)\Phi Y_z\rangle
 \ge\frac{|\operatorname{Tr}\Phi Y_z|^2}{q_z^\Phi}
 =\frac{q_z^2}{q_z^\Phi}.
\]
The output conditional difference divided by two is therefore
at least $q_z^2/q_z^\Phi-
\mathsf G_\omega^f(\operatorname{Tr}_A Y_z)$.

For the complex extension of the metric,
$C_f(\omega,\omega)\omega=I$ and
$\langle\omega,C_f(\omega,\omega)Z\rangle=\operatorname{Tr}Z$.
Using \eqref{r13q:mean-vector-expansion} and taking real parts
of cross terms yields
\[
 \mathsf G_\omega^f(\operatorname{Tr}_A Y_z)
   =M-2z^2 a_R(H)+z^2e_R(H)+o(z^2).
\]
Together with \eqref{r13q:affinity-expansion}, this proves
\begin{align*}
 D_z&=z^2[a_R(H)-e_R(H)]+o(z^2),\\
 q_z^2/q_z^\Phi-
       \mathsf G_\omega^f(\operatorname{Tr}_A Y_z)
   &=z^2[a_{\Phi R}(\Phi H)-e_R(H)]+o(z^2).
\end{align*}
The first is positive for all sufficiently small nonzero $z$.
Letting $z\to0$ proves \eqref{r13q:flag-lower}.
\end{proof}

\begin{lemma}[The marginal error vanishes in a rare block]\label{index:lemma-1010}
\label{r13q:rare-error}
Let $f(0)=0$.  Fix $A>0$ on $A\otimes F$, and a rectangular
operator $X:A\to A\otimes F$ with $\operatorname{Tr}_A X=0$.
For $\varepsilon>0$ put
\[
 R_\varepsilon=A\oplus(\varepsilon I_A/d),\qquad
 H=\begin{pmatrix}0&X\\X^*&0\end{pmatrix}.
\]
Then
\begin{equation}\label{r13q:rare-error-bound}
 e_{R_\varepsilon}(H)=O(f(\varepsilon))\longrightarrow0,
 \qquad
 a_{R_\varepsilon}(H)\longrightarrow
                    4\operatorname{Tr}X^*A^{-1}X.
\end{equation}
All constants are for the fixed $A,X$; no uniformity as $A$
approaches a singular matrix is needed or claimed.
For a fixed channel and $A>0$, the output obeys
\begin{equation}\label{r13q:rare-output}
 a_{\Phi R_\varepsilon}(\Phi H)
 \longrightarrow4\operatorname{Tr}Z^*V^{-1}Z,
 \qquad V=\Phi A>0,\quad Z=\Phi X,
\end{equation}
on the effective output space.
\end{lemma}
\begin{proof}
Set $\Omega=\operatorname{Tr}_A A>0$.  The reference base is
$\omega_\varepsilon=\Omega\oplus\varepsilon$.
Formula \eqref{r13q:first-derivative} says that the upper-right
block of $V_{R_\varepsilon}(H)$ is $k_\varepsilon(A)X$, where
\[
 k_\varepsilon(\lambda)
 =\frac{2f(u)-1-u}{1-u},\qquad
 u=\frac{\varepsilon}{d\lambda}.
\]
For all sufficiently small $\varepsilon$, uniformly on the
fixed spectrum of $A$,
\[
 k_\varepsilon(\lambda)+1
       =\frac{2[f(u)-u]}{1-u}=O(f(\varepsilon)).
\]
Here concavity and monotonicity of $f$ make
$f(c\varepsilon)$ comparable to $f(\varepsilon)$ for each
fixed $c>0$, and the harmonic-mean bound
$f(u)\ge2u/(1+u)$ implies $u=O(f(u))$.
The constant part cancels after the partial trace because
$\operatorname{Tr}_A X=0$.  Thus the off-diagonal block of
$\operatorname{Tr}_A V_{R_\varepsilon}(H)$ has Hilbert--Schmidt
norm $O(f(\varepsilon))$.  Its diagonal blocks are zero.

For each eigenvalue $\mu$ of the fixed positive matrix $\Omega$,
\[
 c_f(\mu,\varepsilon)
   =\frac1{\mu f(\varepsilon/\mu)}
   =O(1/f(\varepsilon)).
\]
The finitely many cross-block entries therefore give
$e_{R_\varepsilon}(H)=O(f(\varepsilon))$, proving the first
claim.  The second follows from regularity of $\widehat f$:
\[
 \mathsf G_{R_\varepsilon}^{\widehat f}(H)
 \longrightarrow
 \frac{2}{\widehat f(0)}\operatorname{Tr}X^*A^{-1}X.
\]
Since $-2f''(1)=2\widehat f(0)$, the factor becomes four.
The output lower block is
$\varepsilon\mathcal N(I_A/d)>0$ on $B$.  Diagonalizing this
fixed block and $V$ and using the same regular-metric limit
proves \eqref{r13q:rare-output}.  The output limit does not
require its lower block to be scalar.
\end{proof}

\subsection{Proof of the universal conditional formula}

\begin{proof}[Proof of Theorem~\ref{r13q:all-conditional-metrics}]
The upper bound is \eqref{r10q:metric-conditional}.  Regular
$f$ are already covered by Theorem~\ref{r10q:regular-metrics},
so suppose $f(0)=0$.  Constant channels give zero directly;
we henceforth take $d\ge2$ and a nonconstant channel.

First suppose that $J>0$.  Fix a prior $\pi$ of rank $r$ and
use the purified Choi blocks \eqref{r9cq:choi-blocks}.  The old
reference $Q_0=F\oplus\mathbb Cv$ has dimension $dr\le d^2$.
Those blocks satisfy
\[
 \operatorname{Tr}_A X=0,\quad
 \operatorname{Tr}X^*(A_0')^+X=1,\quad
 \operatorname{Tr}Z^*V^{-1}Z=1-\operatorname{Tr}S_\pi^{-1}.
\]
For $\delta>0$ fix
\[
 A_\delta=A_0'+\delta I_{A\otimes F},\qquad
 V_\delta=V+\delta\mathcal N(I_A)\otimes I_F.
\]
Use $R_{\delta,\varepsilon}=A_\delta\oplus
\varepsilon I_A/d$ and the tangent with off-diagonal block $X$.
For each fixed $\delta>0$, Lemma~\ref{r13q:rare-error} shows
that $a_R-e_R>0$ for sufficiently small $\varepsilon>0$.
Apply the flag conversion, taking $z\to0$ first at these fixed
$\delta,\varepsilon$.  Next let $\varepsilon\downarrow0$.
The resulting lower bound is
\[
 \eta_{\Delta,f}^{\mathrm{met}}(\mathcal N)
 \ge\frac{\operatorname{Tr}Z^*V_\delta^{-1}Z}
          {\operatorname{Tr}X^*A_\delta^{-1}X}.
\]
Finally let $\delta\downarrow0$.  The input zero Schur
complement and output Schur identity give
\[
 \eta_{\Delta,f}^{\mathrm{met}}(\mathcal N)
       \ge1-\operatorname{Tr}S_\pi^{-1}.
\]
Optimizing the prior proves the claimed equality for $J>0$.
The reference used throughout is $Q_0\otimes\mathbb C^2$,
of dimension $2dr\le2d^2$.

For clarity, singular Choi operators require a separate outer
limit.  Keep $B=\operatorname{supp}\mathcal N(I_A)$ and, for
$\kappa>0$, use the faithful-Choi output regularization
\[
 \mathcal N_\kappa(X)
 =\frac{\mathcal N(X)+\kappa\operatorname{Tr}(X)I_B}
        {1+\kappa\dim B},\qquad
 J_\kappa=\frac{J+\kappa I_{BA}}{1+\kappa\dim B}.
\]
This channel is a postprocessing of $\mathcal N$.  Metric data
processing therefore makes the numerator of every conditional
ratio for $\mathcal N$ at least that for $\mathcal N_\kappa$;
the subtracted reference term and the denominator are identical.
Fix a faithful prior $\pi$ and apply the preceding construction
to $\mathcal N_\kappa$, retaining the order
$z\to0$, $\varepsilon\downarrow0$, then $\delta\downarrow0$.
The fixed-support inverse limit from the universal Choi theorem
gives, as the outer parameter $\kappa\downarrow0$,
\[
 \left(\operatorname{Tr}_A[
   J_\kappa^{-1}(I_B\otimes\pi)]\right)^{-1}
 \longrightarrow
 \begin{cases}
 P_KS_\pi^{-1}P_K,&K\ne\{0\},\\
 0,&K=\{0\}.
 \end{cases}
\]
Thus the lower bound is $1-\operatorname{Tr}_K S_\pi^{-1}$
when $K\ne\{0\}$ and is one when $K=\{0\}$.
Only after this limit do we approximate an optimizing prior by
faithful priors.  The function
$\pi\mapsto\operatorname{Tr}_K S_\pi^{-1}$ is continuous on
the closed prior simplex, since the fixed compressed inverse
$M$ is positive definite on $K\otimes A$.

Every finite-stage base in this argument is faithful.  Every
finite-stage tangent has zero input marginal by its flag form,
and the same statements hold when a regularized-channel witness
is evaluated under the original channel.  These are properties
of the input operators, not of a limiting singular state.  The
reference bound is unchanged in all outer limits.  This proves
all assertions, including the singular-support boundary.
\end{proof}

\subsection{Quadratic divergences, quasi-entropies, and products}

For the same normalized Petz metric define the monotone quadratic
divergence on faithful states by
\[
 \chi_f^2(\rho\Vert\sigma)
       =\mathsf G_\sigma^f(\rho-\sigma).
\]
This is the standard monotone $\chi^2$ family
\cite[Section~V-A, equation~(118)]{R12GeorgeTomamichel}.
Its conditional coefficient subtracts the same divergence of the
reference marginals.  Only finite values and positive denominators
are used.  This is a quadratic divergence, with no logarithm.

\begin{corollary}[Every conditional monotone quadratic divergence]\label{index:corollary-1009}
\label{r13q:conditional-chi-square}
For every finite quantum channel and every normalized Petz metric,
\[
 \eta_{\Delta,\chi_f^2}(\mathcal N)=1-\Theta(\mathcal N).
\]
The value is unchanged for reference dimension at most $2d^2$.
For nonconstant channels faithful approximating pairs can have
equal input marginals.  Reference marginal equality is not claimed.
\end{corollary}
\begin{proof}
The upper bound is the conditional metric inequality with
$R=\sigma$ and $H=\rho-\sigma$.  Conversely, for any faithful
metric base and traceless Hermitian tangent, the states
$\sigma=R$ and $\rho=R+tH$ are faithful for sufficiently small
nonzero $t$.  The input, output and marginal quadratic divergences
are exactly $t^2$ times the corresponding metric quantities.
Apply Theorem~\ref{r13q:all-conditional-metrics}.  If boundary
pairs with finite quadratic divergences are included, their
usual lower-semicontinuous extensions give the same upper bound
by common faithful smoothing and joint convexity; the lower
bound already uses faithful pairs.
\end{proof}

\begin{corollary}[Every nonaffine operator-convex Petz quasi-entropy]\label{index:corollary-1010}
\label{r13q:conditional-all-quasi}
Let $g$ be a nonaffine operator-convex function on $(0,\infty)$
with $g(1)=0$, and let $\mathcal Q_g$ have the orientation in
\eqref{r10q:quasi-definition}.  Then
\[
 \eta_\Delta^{\,g}(\mathcal N)=1-\Theta(\mathcal N).
\]
The value is unchanged for reference dimension at most $2d^2$;
nonconstant channels admit faithful approximating pairs with
equal input marginals within this bound.
\end{corollary}
\begin{proof}
The upper bound is Theorem~\ref{r10q:all-quasi-upper}.
Nonaffineness implies $g''(1)>0$.  Its normalized local metric
$f_g$ is given by \eqref{r10q:local-f}.  At each fixed faithful
base and tangent the expansion \eqref{r10q:quasi-hessian} holds
for the input, output and reference marginal.  Consequently a
positive conditional metric ratio is the limit, as $t\to0$,
of the conditional $\mathcal Q_g$ ratios of $R+tH,R$.
Apply Theorem~\ref{r13q:all-conditional-metrics} to $f_g$.
The small state-pair parameter is taken to zero for each fixed
finite-stage flag witness; no interchange with its boundary
parameters is used.  Finite boundary divergences satisfy the
same upper bound by Theorem~\ref{r10q:all-quasi-upper}.
\end{proof}

The existing product law for $\Theta$ now immediately gives,
for each of the three conditional coefficient families above,
\begin{equation}\label{r13q:conditional-product}
 \eta_\Delta(\mathcal N_1\otimes\mathcal N_2)
 =1-[1-\eta_\Delta(\mathcal N_1)]
       [1-\eta_\Delta(\mathcal N_2)].
\end{equation}
The same metric or divergence is used on every channel in this
identity.  It concerns globally optimized conditional
coefficients, not fixed-base contraction constants.

\begin{corollary}[An exact complete--conditional separation]\label{index:corollary-1011}
\label{r13q:geometric-conditional-gap}
For $d\ge2$ and $0<t<1$,
\begin{align*}
 \eta_{\mathrm c,\rm geo}^{\mathrm{met}}(\mathcal D_t)
   &=\frac{d^2t^2}{2+(d^2-2)t},\\
 \eta_{\Delta,\rm geo}^{\mathrm{met}}(\mathcal D_t)
   &=\frac{(d^2-1)t^2}{1+(d^2-2)t},
 \qquad
 \eta_{\mathrm c,\rm geo}^{\mathrm{met}}(\mathcal D_t)
       <\eta_{\Delta,\rm geo}^{\mathrm{met}}(\mathcal D_t).
\end{align*}
The same two formulas and strict inequality hold for the complete
and conditional geometric $\chi^2$ coefficients, respectively.
For the qubit depolarizing channel at $t=1/2$, the two exact
values are $1/3$ and $3/8$.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{r12q:geometric-exact} and
\ref{r13q:all-conditional-metrics} with the depolarizing Choi
formula.  After removing positive denominators and $t^2$,
the strict difference is $(d^2-2)(1-t)>0$.
The quadratic-divergence assertions follow from
Theorem~\ref{r12q:geometric-exact} and
Corollary~\ref{r13q:conditional-chi-square}.
\end{proof}

\begin{remark}[Comparison of scopes]
The conditional subtraction convention is that of
\cite{R6HG}; complete--conditional separations for hockey-stick
divergences are already established there in Section~5.1.
The result here gives the exact globally optimized conditional
constant for the entire Petz metric and operator-convex
quasi-entropy families, and evaluates a metric separation
explicitly.  The regularizing transform itself is the prior
result cited in Lemma~\ref{r13q:mean-deficit}.  Fixed-base
monotone $\chi^2$ coefficients and their correlation
interpretation \cite[Sections~V-B and~V-C]{R12GeorgeTomamichel}
use a different optimization.  None of these statements asserts
a universal coefficient for logarithmic higher-order R\'enyi
divergences or for every complete Petz metric.
\end{remark}

\begin{research}\label{index:research-1001}
Which channels attain their complete relative-entropy coefficient with a reference system of dimension strictly smaller than the input dimension, and can the least such dimension be read from the optimal Choi face?
\end{research}

\section{Exact contraction after retaining a conserved algebra}
\label{r14q:conserved-algebra}

Conservation of a nontrivial observable algebra makes an unrestricted
contraction coefficient equal to one.  The relevant information loss
is the part left after retaining that algebra.  The Choi formula extends
to this setting, including coherences between distinct conserved sectors.
The formula depends on the noisy factors and is independent of the
dimensions of the noiseless factors.

\subsection{Channels with a conserved matrix algebra}

Let
\[
 A=\bigoplus_{j=1}^k(A_j\otimes C_j),\qquad
 B=\bigoplus_{j=1}^k(B_j\otimes C_j),\qquad
 n_j=\dim A_j,\quad n=\sum_jn_j.
\]
All factors are nonzero and finite dimensional.  Consider a channel
with Kraus operators
\begin{equation}\label{r14q:module-kraus}
 K_\alpha=\bigoplus_j(K_{\alpha j}\otimes I_{C_j}),
 \qquad \sum_\alpha K_{\alpha j}^*K_{\alpha j}=I_{A_j}.
\end{equation}
The same Kraus index is used in every sector: the maps on off-diagonal
sector blocks are part of the channel and are not discarded.
Delete unreachable directions in each $B_j$, so
$\sum_\alpha K_{\alpha j}K_{\alpha j}^*>0$ on $B_j$.
The retained algebra is the abstract direct sum
$\mathcal C=\bigoplus_j\mathcal L(C_j)$, equipped with the sum of
the ordinary matrix traces.  Its state reductions are
\begin{equation}\label{r14q:retained-reduction}
 \mathcal R_A(X)=\bigoplus_j\operatorname{Tr}_{A_j}(P_jXP_j),
 \qquad
 \mathcal R_B(Y)=\bigoplus_j\operatorname{Tr}_{B_j}(P_jYP_j).
\end{equation}
In particular $\mathcal R_B\mathcal N=\mathcal R_A$.
Write $E_A=\mathcal R_A^*$ and $E_B=\mathcal R_B^*$, so
$E_A(Z)=\bigoplus_j I_{A_j}\otimes Z_j$ and similarly for $B$.
These are unital $*$-homomorphisms, and
\begin{equation}\label{r14q:bimodule}
 \mathcal N(XE_AZ)=\mathcal N(X)E_BZ,
 \qquad \mathcal N(E_AZ X)=E_BZ\mathcal N(X).
\end{equation}
Every map is amplified by the identity on a finite reference $Q$
when a reference is present.

When $A=B$, any channel whose adjoint fixes a prescribed unital
$*$-subalgebra pointwise has this form after choosing its standard
finite-dimensional decomposition.  Indeed that subalgebra lies in
the multiplicative domain of the unital map $\mathcal N^*$:
equality in the two Schwarz inequalities follows because the map
fixes both $Z$ and $Z^*Z$.  The Stinespring intertwining relation
then puts each Kraus operator in its commutant.  Thus
\eqref{r14q:module-kraus} is a structural conservation hypothesis,
not a detailed-balance or unitality hypothesis on $\mathcal N$.

For a normalized symmetric Petz metric, define the conditional
coefficient by optimizing
\begin{equation}\label{r14q:conditional-metric-definition}
 \frac{\mathsf G_{\Phi R}^f(\Phi H)
          -\mathsf G_{\mathcal R_A R}^f(\mathcal R_AH)}
      {\mathsf G_R^f(H)
          -\mathsf G_{\mathcal R_A R}^f(\mathcal R_AH)},
 \qquad \Phi=\mathcal N\otimes\mathrm{id}_Q,
\end{equation}
over faithful state bases, traceless Hermitian tangents, finite
references and positive denominators.  Denote it by
$\eta_{\Delta,f}(\mathcal N\mid\mathcal C)$.
The equal-retained-marginal coefficient
$\eta_{0,f}(\mathcal N\mid\mathcal C)$ imposes
$\mathcal R_AH=0$ and uses the unsubtracted quotient.
For a divergence replace the metric terms by the corresponding
divergences of two states; the equal-marginal constraint is then
$\mathcal R_A\rho=\mathcal R_A\sigma$.
All coefficients optimize both state arguments globally.
Only finite values and positive denominators enter, and an empty
supremum is zero.  Metrics and quasi-entropies on the direct sum
$\mathcal C\otimes\mathcal L(Q)$ are the sums of their block values.

\subsection{A reduced Choi invariant}

Remove only the noiseless multiplicities and put
\[
 \widehat A=\bigoplus_jA_j,\quad
 \widehat B=\bigoplus_jB_j,\quad
 \widehat K_\alpha=\bigoplus_jK_{\alpha j},\quad
 J=\sum_\alpha|\widehat K_\alpha\rangle\!\rangle
                    \langle\!\langle\widehat K_\alpha|.
\]
This is the unnormalized Choi operator of the reduced channel.
It is supported on the matched-sector space
\[
 \mathcal H=\bigoplus_j(B_j\otimes A_j)
       \subseteq\widehat B\otimes\widehat A.
\]
The inverse $J^+$ below is the Moore--Penrose inverse of the
\emph{whole} reduced Choi operator, including its off-diagonal
blocks in this direct sum.  For each sector define
\begin{equation}\label{r14q:sector-support}
 L_j=\{b\in B_j:b\otimes A_j\subseteq\operatorname{supp}J\}.
\end{equation}
If $L_j\ne0$, let $M_j$ be the compression of $J^+$ to
$L_j\otimes A_j$, and set
\begin{equation}\label{r14q:sector-theta}
 \theta_j=\min_{\pi\in\mathcal D(A_j)}
      \operatorname{Tr}_{L_j}
       \left(\operatorname{Tr}_{A_j}
                  [M_j(I_{L_j}\otimes\pi)]\right)^{-1}.
\end{equation}
If $L_j=0$, set $\theta_j=0$.  Finally put
\begin{equation}\label{r14q:algebra-theta}
 \boxed{\qquad \Theta_{\mathcal C}(\mathcal N)=\min_j\theta_j.
 \qquad}
\end{equation}
Each $L_j$ is fixed before its prior is optimized.  Each nonzero
$M_j$ is positive definite, so its prior objective is positive
and continuous on the closed density-matrix domain.

\begin{theorem}[Universal contraction relative to a conserved algebra]\label{index:theorem-1010}
\label{r14q:algebra-main}
Every channel \eqref{r14q:module-kraus} satisfies
\begin{equation}\label{r14q:algebra-formula}
 \boxed{\quad
 \eta_{\Delta,f}(\mathcal N\mid\mathcal C)
       =1-\Theta_{\mathcal C}(\mathcal N)
 \quad}
\end{equation}
for every normalized symmetric Petz monotone metric.  The same
formula holds for every conditional monotone quadratic divergence
and every nonaffine operator-convex Petz quasi-entropy.
Metric quotients use faithful bases.  Divergence quotients may also
include boundary pairs when all input, output and retained
divergences in the displayed difference are finite; this does not
change the coefficient obtained from faithful pairs.
For relative entropy, every regular metric, and the endpoint
metric classes of Theorem~\ref{r11q:endpoint-exact}, the
equal-retained-marginal coefficient has the same value.

A reference of dimension at most $2n\max_j n_j$ suffices for
all conditional coefficients.  For relative entropy and the
regular or endpoint metric classes, $n\max_jn_j$ suffices,
with equal retained marginals.  If the coefficient is positive,
it is approached by faithful bases or pairs with equal
input-system marginals.  The statement is independent of the
noiseless dimensions $\dim C_j$.

The value is zero precisely for channels of the form
\begin{equation}\label{r14q:algebra-reset}
 \mathcal T_\tau(X)=
       \bigoplus_j\tau_j\otimes
                         \operatorname{Tr}_{A_j}(P_jXP_j),
 \qquad \tau_j\in\mathcal D(B_j).
\end{equation}
In the effective output spaces a reset state is faithful.
\end{theorem}

\subsection{Dual centers and the conditional upper bound}

Suppose first that every $L_j\ne0$.  Applying the finite
trace-inverse duality separately in each sector gives
\begin{equation}\label{r14q:sector-dual}
 \theta_j^{-1}=
 \min_{\tau_j\in\mathcal D(L_j)}
 \left\|\operatorname{Tr}_{B_j}
             [M_j(\tau_j^2\otimes I_{A_j})]\right\|_\infty.
\end{equation}
This is the same elementary convex duality as in
Lemma~\ref{r9cq:dual}: at a minimizing prior write
$H=S_\pi^{-1}$; directional derivatives give
$\operatorname{Tr}_{B_j}[M_j(H^2\otimes I)]
\preceq(\operatorname{Tr}H)I$, and the center is
$\tau_j=H/\operatorname{Tr}H$.  In particular the invariant is
computed by $k$ finite semidefinite programs, each using the
block constraint
$\left(\begin{smallmatrix}S_\pi&I\\I&Z\end{smallmatrix}\right)
\succeq0$ and objective $\operatorname{Tr}Z$.

Choose optimizing centers and write
$T=\bigoplus_j(\tau_j\otimes I_{A_j})$ on $\mathcal H$.
Define reduced Kraus vectors by
\[
 |\widehat L_\alpha\rangle\!\rangle
             =T J^+|\widehat K_\alpha\rangle\!\rangle.
\]
They lie in $\mathcal H$, so they unvectorize to
$\widehat L_\alpha=\bigoplus_jL_{\alpha j}$.
The support condition implies
\[
 \sum_\alpha|\widehat L_\alpha\rangle\!\rangle
                    \langle\!\langle\widehat K_\alpha|=T.
\]
Restore the factors $C_j$ and set
\[
 V=\sum_\alpha K_\alpha\otimes|\alpha\rangle,
 \quad
 W=\sum_\alpha\left[\bigoplus_j(L_{\alpha j}\otimes I_{C_j})\right]
                                    \otimes|\alpha\rangle.
\]
Reading the vectorized identity entrywise, including entries
between different sectors, gives
\begin{equation}\label{r14q:cross-identity}
 V^*(Y\otimes I)W=E_A(\varphi_\tau(Y)),\quad V^*W=I_A,
 \quad W^*W\preceq\Theta_{\mathcal C}^{-1}I_A,
\end{equation}
where
\[
 \varphi_\tau(Y)=\bigoplus_j
       \operatorname{Tr}_{B_j}[(\tau_j\otimes I_{C_j})P_jYP_j].
\]
For the last inequality, the $j$th noisy block of $W^*W$ is
the transpose of the positive matrix in
\eqref{r14q:sector-dual}, tensored with $I_{C_j}$.
This calculation also shows $\theta_j\le1$, since on each
sector $V_j^*W_j=I$ and $V_j$ is an isometry.

Put $\theta=\Theta_{\mathcal C}$ and $\eta=1-\theta$.
Exactly as in \eqref{r9cq:schwarz-left}--\eqref{r9cq:schwarz-right},
$U=W-V$ gives, for $z=\mathcal N^*Y$ and
$c=E_A\varphi_\tau(Y)$,
\[
 \theta(z-c)(z-c)^*\preceq
     \eta[\mathcal N^*(YY^*)-zz^*],
 \qquad
 \theta(z-c)^*(z-c)\preceq
     \eta[\mathcal N^*(Y^*Y)-z^*z].
\]
These inequalities survive every reference amplification.

Here are the module identities needed to pass to conditional
metrics.  For $P,S>0$ and $0\le s\le1$, put
\[
 T_s=(1-s)L_P+sR_S,\quad
 T_s'=(1-s)L_{\Phi P}+sR_{\Phi S},\quad
 T_s^{\mathcal C}=(1-s)L_{\mathcal R_AP}
                         +sR_{\mathcal R_AS}.
\]
On the direct-sum retained algebra, \eqref{r14q:bimodule} gives
\begin{equation}\label{r14q:mixed-identities}
 E_A^*T_sE_A=E_B^*T_s'E_B=T_s^{\mathcal C},
 \qquad \Phi T_sE_A=T_s'E_B.
\end{equation}
Weight the two Schwarz inequalities by $(1-s)P$ and $sS$,
take traces, and minimize over all centers in $\operatorname{ran}E_A$.
The optimal mean terms at input and output coincide by
\eqref{r14q:mixed-identities}.  The quotient-variance inequality
and its inverse dual therefore give
\begin{align}\label{r14q:mixed-contraction}
 &\langle\Phi H,(T_s')^{-1}\Phi H\rangle
       -\langle h,(T_s^{\mathcal C})^{-1}h\rangle\notag\\
 &\hspace{10mm}\le\eta\left[
       \langle H,T_s^{-1}H\rangle
       -\langle h,(T_s^{\mathcal C})^{-1}h\rangle\right],
 \qquad h=\mathcal R_AH.
\end{align}
For clarity, the recentered input is
$H_0=H-T_sE_A(T_s^{\mathcal C})^{-1}h$, with
$E_A^*H_0=0$, and its output is the corresponding recentered
output by \eqref{r14q:mixed-identities}; expanding their squared
inverse norms proves the displayed formula.  If $\theta=0$,
ordinary Schwarz gives the same bound with $\eta=1$.
Integrating the metric and operator-convex resolvent representations
proves every asserted conditional upper bound, with endpoint masses
included.  Common faithful smoothing extends the quasi-entropy bound
to finite boundary divergences as in Theorem~\ref{r10q:all-quasi-upper}.

If $\theta=1$, \eqref{r14q:cross-identity} forces $W=V$, so
$\mathcal N^*=E_A\varphi_\tau$ and $\mathcal N=\mathcal T_\tau$.
Conversely a reset has output divergence and metric equal to their
retained counterparts, hence coefficient zero.

\subsection{A sharpness construction retaining every sector}

We use the following elementary shorted-operator fact also at
singular Choi operators.  If
$D=\left(\begin{smallmatrix}V&Z\\Z^*&C\end{smallmatrix}\right)
\succeq0$, put $S=C-Z^*V^+Z$.  Positivity implies
$\operatorname{ran}Z\subseteq\operatorname{ran}V$, and triangular
factorization gives
\begin{equation}\label{r14q:shorted-range}
 \operatorname{ran}D\cap(0\oplus\mathcal B)
       =0\oplus\operatorname{ran}S.
\end{equation}
If $L=\operatorname{ran}S$, compression of $D^+$ to
$0\oplus L$ equals $(S|_L)^{-1}$.
Indeed a solution of $D(x,z)=(0,y)$, with $y\in L$, satisfies
$x=-V^+Zz$ up to $\ker V$ and $Sz=y$; consequently
$\langle(0,y),D^+(0,y)\rangle=\langle y,S^+y\rangle$.
Polarization gives the operator identity.

Suppose $n\ge2$.  Fix a sector $j$ and a faithful prior
$\pi\in\mathcal D(A_j)$.  Let $R_0\cong A_j$ and choose a
unit purification $v\in A_j^{(0)}\otimes R_0$ of $\pi$.
Put
\[
 Q_0=\widehat A^{(0)}\otimes R_0=F\oplus\mathbb Cv,
 \qquad F=v^\perp,
 \qquad \dim Q_0=n n_j.
\]
Choose one unit vector $c_k\in C_k$ in every sector and let
$I_A:\widehat A\to A$, $I_B:\widehat B\to B$ be the
isometries $a\mapsto a\otimes c_k$ and $b\mapsto b\otimes c_k$
on sector $k$.  They intertwine all the Kraus operators.
With $|\Omega\rangle=\sum_{a=1}^n|a\rangle|a\rangle$, use
\begin{equation}\label{r14q:whole-choi-witness}
 D_0=(I_A\otimes I)|\Omega\rangle\langle\Omega|
                      (I_A^*\otimes I)\otimes I_{R_0},
 \qquad D=\Phi(D_0)=(I_B\otimes I)(J\otimes I_{R_0})
                                      (I_B^*\otimes I).
\end{equation}
The maximally entangled vector runs through \emph{all} noisy
sectors.  Only its final reference vector $v$ is restricted to
sector $j$.  Thus the construction retains the off-diagonal
blocks of the global Choi operator.

Compressing by the reference decomposition gives
\[
 D_0=\begin{pmatrix}A_0&X\\X^*&C_0\end{pmatrix},\qquad
 D=\begin{pmatrix}V&Z\\Z^*&C\end{pmatrix},\qquad
 \operatorname{Tr}C_0=\operatorname{Tr}C=1.
\]
The retained input marginal has the explicit form
\begin{equation}\label{r14q:retained-choi-marginal}
 \mathcal R_A(D_0)=\bigoplus_k
 |c_k\rangle\langle c_k|\otimes
               (P_{A_k^{(0)}}\otimes I_{R_0}).
\end{equation}
Since $(P_{A_k^{(0)}}\otimes I)v=\delta_{kj}v$ and $Fv=0$,
its off-diagonal compression vanishes.  Therefore
\begin{equation}\label{r14q:retained-tangent-zero}
 \mathcal R_AX=0,
 \qquad \mathcal R_AH=0,
 \qquad \operatorname{Tr}_{Q_0}H=0,
 \quad H=\begin{pmatrix}0&X\\X^*&0\end{pmatrix}.
\end{equation}
Here the first equality means the off-diagonal reference block
of the reduction, not a partial trace over the noiseless factor.

The input has zero Schur complement:
$C_0=X^*A_0^+X$.  To see this, factor $D_0=GG^*$ where
$Gw=(I_A\otimes I)|\Omega\rangle\otimes w$.
Its compression $G_F$ is injective, since a nonzero such vector
has Schmidt rank $n\ge2$ across $A\mid Q_0$ and cannot lie
in $A\otimes\mathbb Cv$.  Hence
$G_F^*(G_FG_F^*)^+G_F=I$, proving the identity.

At the output, the range intersection in
\eqref{r14q:shorted-range} is precisely
\[
 I_B(L_j)\otimes\mathbb Cv.
\]
Indeed $J$ is supported on $\mathcal H$, forcing the output
sector to be $j$.  Expanding the faithful purification $v$ in
an orthonormal basis of $R_0$ then says that
$b\otimes v\in\operatorname{supp}(J\otimes I_{R_0})$ exactly
when $b\otimes A_j\subseteq\operatorname{supp}J$.
Consequently the shorted-operator fact gives
\begin{equation}\label{r14q:sector-schur}
 C-Z^*V^+Z=
 \begin{cases}
 I_B P_{L_j}S_{j,\pi}^{-1}P_{L_j}I_B^*,&L_j\ne0,\\
 0,&L_j=0,
 \end{cases}
 \qquad S_{j,\pi}=\operatorname{Tr}_{A_j}[M_j(I\otimes\pi)].
\end{equation}
Thus the input inverse energy is one and the output inverse
energy is $1-\operatorname{Tr}S_{j,\pi}^{-1}$, with the trace
interpreted as zero when $L_j=0$.
This argument uses the global Moore--Penrose inverse directly;
it does not replace it by inverses of diagonal Choi blocks.

For $\delta,\varepsilon>0$ take faithful input bases
\begin{equation}\label{r14q:faithful-bases}
 R_{\delta,\varepsilon}
       =(A_0+\delta I_{A\otimes F})\oplus
                                    \varepsilon I_A/\dim A
\end{equation}
and the tangent $H$ in \eqref{r14q:retained-tangent-zero}.
Normalize both by the trace of the base.  At fixed $\delta>0$
the two output diagonal blocks are faithful on the effective
output.  For a regular metric, first let $\varepsilon\downarrow0$;
its off-diagonal kernel tends to $[f(0)\lambda]^{-1}$.
The quotient tends to
\[
 \frac{\operatorname{Tr}Z^*
             [V+\delta\mathcal N(I_A)\otimes I_F]^{-1}Z}
      {\operatorname{Tr}X^*(A_0+\delta I)^{-1}X}.
\]
Then let $\delta\downarrow0$ and use
\eqref{r14q:sector-schur}.  For an endpoint metric with
regular-variation index zero, retain the base
\eqref{r14q:faithful-bases}.  For index one instead use
\[
 \widetilde R_{\delta,\varepsilon}
   =\varepsilon(A_0+\delta I_{A\otimes F})\oplus I_A/\dim A.
\]
The respective scalar limits from
Theorem~\ref{r11q:endpoint-exact} are, for fixed $\lambda,\mu>0$,
\[
 f(\varepsilon)c_f(\lambda,\varepsilon\mu)\longrightarrow\lambda^{-1}
 \quad\text{and}\quad
 f(\varepsilon)c_f(\varepsilon\lambda,\mu)\longrightarrow\lambda^{-1}.
\]
They give the same inverse-energy quotient by finite-dimensional
diagonalization.  BKM is in the index-zero class.  In each case
take $\varepsilon\downarrow0$ before $\delta\downarrow0$.
For relative entropy take the state-pair tangent parameter to
zero before these boundary limits.  Finally approximate a
minimizing prior by faithful priors and minimize over sectors.
This proves the equal-retained-marginal lower bounds, with
reference dimension $n n_j$ and both asserted marginal constraints.

\subsection{Every nonregular conditional metric}

For completeness, the flag argument also survives this reduction;
the point requiring a check is its retained-marginal error.
For a nonregular $f$ use the regular transform $\widehat f$
and the mean vector $Y_z=J_f(R+zH,R-zH)I$ from
Lemma~\ref{r13q:mean-deficit}.  Write
\[
 a_R(H)=-2f''(1)\mathsf G_R^{\widehat f}(H),\qquad
 e_R(H)=\mathsf G_{\mathcal R_AR}^f
                   (\mathcal R_AV_R(H)).
\]
For the base \eqref{r14q:faithful-bases}, fix $\delta>0$.
The upper-right block of $V_R(H)$ is $k_\varepsilon(A_\delta)X$,
where $A_\delta=A_0+\delta I$ and, for
$u=\varepsilon/(\dim A\,\lambda)$,
\[
 k_\varepsilon(\lambda)=\frac{2f(u)-1-u}{1-u},
 \qquad k_\varepsilon(\lambda)+1=O(f(\varepsilon)).
\]
The constant part disappears under $\mathcal R_A$ by
\eqref{r14q:retained-tangent-zero}.  The retained base is
$\mathcal R_A(A_\delta)\oplus\varepsilon\mathcal R_A(I_A/\dim A)$.
Both fixed blocks are faithful in the retained algebra, so the
cross-block metric weights are $O(1/f(\varepsilon))$.
It follows that
\begin{equation}\label{r14q:retained-error}
 e_R(H)=O(f(\varepsilon))\longrightarrow0,
 \quad a_R(H)\longrightarrow4\operatorname{Tr}X^*A_\delta^{-1}X,
 \quad a_{\Phi R}(\Phi H)\longrightarrow
          4\operatorname{Tr}Z^*V_\delta^{-1}Z.
\end{equation}
All constants are for fixed $\delta$; no uniformity at singular
$A_0$ is needed.

On one additional reference qubit use the base
$\operatorname{diag}(R+zH,R-zH)$ and tangent
$\left(\begin{smallmatrix}0&Y_z\\Y_z^*&0\end{smallmatrix}\right)$.
Because $\mathcal R_AH=0$, the two retained base blocks agree.
The flag expansion and weighted Cauchy--Schwarz proof of
Lemma~\ref{r13q:flag-conversion}, with $\mathcal R_A$ in place
of a partial trace, give the lower quotient
\[
 \frac{a_{\Phi R}(\Phi H)-e_R(H)}{a_R(H)-e_R(H)}.
\]
The denominator is positive for small $\varepsilon$ whenever
the limiting inverse energy is positive.  The order is
$z\to0$, then $\varepsilon\downarrow0$, then
$\delta\downarrow0$, and only then the faithful-prior limit.
Equations \eqref{r14q:retained-error} and
\eqref{r14q:sector-schur} prove \eqref{r14q:algebra-formula}.
The flag lies in the reference, so tracing the tangent over the
entire reference gives zero.  No vanishing retained marginal is
claimed for these nonregular conditional tangents.

Quadratic divergences follow exactly from their defining metric
formula.  Every nonaffine operator-convex quasi-entropy has a
normalized local Petz metric and a positive quadratic coefficient;
take its state-pair parameter to zero at each fixed faithful
metric witness.  The common upper bound was already established.
If $n=1$, there is one one-dimensional noisy input factor and the
channel is a reset tensored with the identity, so all the stated
coefficients vanish directly.  This completes the theorem.

\begin{corollary}[Quasi-entropies, Petz R\'enyi, and Chernoff divergence]\label{index:corollary-1012}
\label{r14q:algebra-divergences}
Let $g$ be nonaffine and operator convex.  If its normalized local
metric $f_g$ is regular or belongs to either endpoint class of
Theorem~\ref{r11q:endpoint-exact}, its equal-retained-marginal
quasi-entropy coefficient is also $1-\Theta_{\mathcal C}$.
The same statement holds for monotone quadratic divergences
whose metric is in one of these classes.

For every $0<\alpha<1$, both the equal-retained-marginal and
conditional Petz R\'enyi coefficients equal $1-\Theta_{\mathcal C}$.
Both Chernoff divergence coefficients equal this value as well.
In these statements the conditional difference subtracts the
divergence of the retained reductions.  A reference of dimension
at most $n\max_jn_j$ suffices, and positive coefficients admit
faithful approaching pairs with both the retained and input-system
marginals equal.

More precisely, writing $\theta=\Theta_{\mathcal C}$ and
$\Delta_\alpha=D_\alpha^{\rm P}-D_\alpha^{\rm P}\circ\mathcal R_A$
for the difference on a pair, the finite-divergence bound is
\[
 \Delta_\alpha(\Phi\rho,\Phi\sigma)
 \le-\frac1{1-\alpha}\log\!\left[
      \theta+(1-\theta)e^{-(1-\alpha)\Delta_\alpha(\rho,\sigma)}\right]
 \le(1-\theta)\Delta_\alpha(\rho,\sigma).
\]
For the Chernoff divergence $C$ of
Theorem~\ref{r14c:thm:chernoff-exact}, the corresponding bound is
\[
 \Delta C(\Phi\rho,\Phi\sigma)
 \le-\log\!\left[\theta+(1-\theta)e^{-\Delta C(\rho,\sigma)}\right]
 \le(1-\theta)\Delta C(\rho,\sigma).
\]
Here output conditional differences use $\mathcal R_B$.
These are upper bounds at finite positive gaps, not claims of
sharpness at every prescribed gap.
\end{corollary}
\begin{proof}
For quasi-entropies take the state-pair parameter to zero in
the local identity \eqref{r10q:quasi-hessian}, using the regular
or endpoint metric witnesses above.  A quadratic divergence
uses exactly the same metric quotient.  The common upper
bound is \eqref{r14q:mixed-contraction} integrated against its
representing measure.

For $q_\alpha(\rho,\sigma)=\operatorname{Tr}\rho^\alpha\sigma^{1-\alpha}$,
the quasi-entropy bound gives
\[
 q_\alpha(\Phi\rho,\Phi\sigma)
 \ge\theta q_\alpha(\mathcal R_A\rho,\mathcal R_A\sigma)
              +(1-\theta)q_\alpha(\rho,\sigma).
\]
Dividing by the positive retained affinity and taking logarithms
gives the Petz bound.  Taking the infimum over $0<\alpha<1$
first gives the same affine inequality for the Chernoff
coefficient, because an infimum of a positive weighted sum is
at least the weighted sum of the two infima.  This proves its
bound as well, including finite boundary pairs.  Finally the
local Petz and Chernoff metrics are respectively the regular
Wigner--Yanase--Dyson and Wigner--Yanase metrics; see
Theorems~\ref{r10q:renyi-exact} and \ref{r14c:thm:chernoff-exact}.
Their equal-retained-marginal witnesses prove sharpness with
the stated reference bound and marginal constraints.
\end{proof}

\subsection{Strictness, products, and a sharp noise-algebra factor}

\begin{theorem}[Relative Doeblin criterion and tensor products]\label{index:theorem-1011}
\label{r14q:algebra-doeblin-product}
Let $\nu=\sum_jn_j^2$ and define
\[
 \alpha_{\mathcal C}(\mathcal N)=
 \max\{a\in[0,1]:\mathcal N-a\mathcal T_\tau
                  \text{ is completely positive for some }(\tau_j)_j\}.
\]
Then
\begin{equation}\label{r14q:algebra-doeblin}
 \alpha_{\mathcal C}\le\Theta_{\mathcal C}
             \le\nu\alpha_{\mathcal C}.
\end{equation}
Both constants are optimal.  Strict conditional contraction
for any of the metric or quasi-entropy families above is
equivalent to $L_j\ne0$ for every sector, and to
$\alpha_{\mathcal C}>0$.
For every Petz metric, the equal-retained-marginal coefficient
is strictly less than one under exactly the same condition.

For two such channels and their product retained algebra,
\begin{equation}\label{r14q:algebra-product}
 \Theta_{\mathcal C_1\otimes\mathcal C_2}
                         (\mathcal N_1\otimes\mathcal N_2)
       =\Theta_{\mathcal C_1}(\mathcal N_1)
          \Theta_{\mathcal C_2}(\mathcal N_2).
\end{equation}
Consequently every exact coefficient in
Theorem~\ref{r14q:algebra-main} and
Corollary~\ref{r14q:algebra-divergences} obeys the corresponding
multiplicative-deficit law.
\end{theorem}
\begin{proof}
A feasible minorization decomposes the channel into $a\mathcal T_\tau$
and a channel of weight $1-a$.  Joint convexity and data processing,
subtracting the retained relative entropy, imply
$\alpha_{\mathcal C}\le\Theta_{\mathcal C}$.
Positive minorization exists exactly when every $L_j\ne0$:
one direction follows from Choi support inclusion; for the other
choose states supported in each $L_j$ and a sufficiently small
common coefficient.

For the upper comparison first suppose $J>0$ on $\mathcal H$.
Put $X=J^{-1}$ and $W_j=\operatorname{Tr}_{A_j}X_{jj}$.
Weighted block Cauchy--Schwarz, followed by the partial-trace
bound \eqref{r10:qd:partial-trace-bound}, gives
\[
 X\preceq\bigoplus_j\frac\nu{n_j^2}X_{jj}
       \preceq\bigoplus_j\frac\nu{n_j}W_j\otimes I_{A_j}.
\]
For the first inequality use weights $n_j^2/\nu$, whose sum is
one, in a Gram factorization of $X$.
Inversion makes
$\bigoplus_j T_j\otimes I_{A_j}\preceq J$, with
$T_j=(n_j/\nu)W_j^{-1}$.
The uniform prior gives
$\theta_j\le n_j\operatorname{Tr}W_j^{-1}$, so
$\operatorname{Tr}T_j\ge\Theta_{\mathcal C}/\nu$ for every $j$.
Scale the blocks down to this common trace.  Their Choi sum is
a feasible relative reset minorization, proving the bound.
For singular $J$ apply the same comparison to $J+\varepsilon I_{\mathcal H}$.
For each sector its uniform-prior inverse converges to the
fixed-$L_j$ inverse, by the kernel/compressed-inverse argument
used in the universal Choi theorem.  The feasible $T_j$ converge
and retain traces at least $\Theta_{\mathcal C}/\nu$; scaling
again proves the singular case.

If some $L_j=0$, the construction
\eqref{r14q:whole-choi-witness} has zero Schur complement at
both input and output.  Take a faithful prior in that sector.
Its bottom matrices $C_0,C$ have trace one and are faithful on
their own supports.  The zero-Schur metric lemma
\ref{r11q:zero-schur-metric} applies on these supports.
For $f(t)/t\to\infty$, first smooth the block bases faithfully,
then take the vanishing-kernel parameter to zero and finally
the rare-block parameter to zero.  The two limiting trace
energies are both one, so the metric quotient tends to one.
The tangent still has $\mathcal R_AH=0$.
For a finite limit of $f(t)/t$, the reversed endpoint block
construction already proves the same assertion.  Thus the
complete strictness claim holds for all Petz metrics; no exact
interior value for every nonregular metric is asserted.

For products, let $P_i$ be the support projections of the
reduced Choi operators.  On a sector pair $(j,k)$ the compressed
support is $(P_1)_{jj}\otimes(P_2)_{kk}$, a tensor product of
positive contractions.  The kernel of
\[
 \operatorname{Tr}_{A_{1j}A_{2k}}
 [I-(P_1)_{jj}\otimes(P_2)_{kk}]
\]
is $L_{1j}\otimes L_{2k}$: expand the positive operator as
$(I-(P_1)_{jj})\otimes I+(P_1)_{jj}\otimes(I-(P_2)_{kk})$
and diagonalize its two partial traces.
The compressed inverse is $M_{1j}\otimes M_{2k}$.
Product priors and product dual centers give the two opposite
inequalities and hence $\theta_{jk}=\theta_{1j}\theta_{2k}$.
Taking the minimum over sector pairs proves
\eqref{r14q:algebra-product}.
Sharpness of the dimension factor is exhibited below.
\end{proof}

\subsection{Exact decoherence and partial reset channels}

\begin{corollary}[Depolarization relative to a retained algebra]\label{index:corollary-1013}
\label{r14q:algebra-depolarization}
Suppose $A=B$, let $\tau_j>0$ be states on $A_j$, and set
\[
 S=\sum_j\operatorname{Tr}\tau_j^{-1}.
\]
If $S>1$, the channel
$\mathcal N_t=t\mathrm{id}+(1-t)\mathcal T_\tau$ is completely
positive exactly for $-1/(S-1)\le t\le1$.  Throughout this interval,
every exact coefficient in Theorem~\ref{r14q:algebra-main} and
Corollary~\ref{r14q:algebra-divergences} equals
\begin{equation}\label{r14q:algebra-depolarizing-formula}
 \boxed{\qquad
 \frac{(S-1)t^2}{1+(S-2)t}.
 \qquad}
\end{equation}
If $S=1$, the reduction retains the entire system and all these
coefficients are zero.

For uniform $\tau_j=I_{A_j}/n_j$, the number $S$ is
$\nu=\sum_j n_j^2$, the dimension of the noisy commutant
algebra.  In particular, for dephasing into $k\ge2$ arbitrary
nonzero blocks,
\[
 \mathcal P(X)=\sum_{j=1}^kP_jXP_j,\qquad
 \eta(t\mathrm{id}+(1-t)\mathcal P\mid\mathcal C)
       =\frac{(k-1)t^2}{1+(k-2)t},
 \quad -1/(k-1)\le t\le1.
\]
The sizes of the dephasing blocks do not affect the coefficient.
\end{corollary}
\begin{proof}
On $\mathcal H$ put $J_0=\bigoplus_j\tau_j\otimes I_{A_j}$
and $|\Omega\rangle=\bigoplus_j|\Omega_{A_j}\rangle$.
Then $J_t=(1-t)J_0+t|\Omega\rangle\langle\Omega|$ and
$\langle\Omega,J_0^{-1}\Omega\rangle=S$.
The rank-one update criterion gives the stated CP interval.
For an interior parameter, let
$c=t/[1+(S-1)t]$.  Sherman--Morrison yields in sector $j$
\[
 S_{j,\pi}=\frac1{1-t}
    (\tau_j^{-1}-c\tau_j^{-1}\pi^{\mathsf T}\tau_j^{-1}).
\]
Its trace-inverse objective is minimized at
$\pi^{\mathsf T}=\tau_j$ and equals $(1-t)/(1-c)$.
Indeed Cauchy--Schwarz gives
$\operatorname{Tr}[\tau_j(\tau_j-c\pi^{\mathsf T})^{-1}\tau_j]
\ge(\operatorname{Tr}\tau_j)^2/
       \operatorname{Tr}(\tau_j-c\pi^{\mathsf T})=1/(1-c)$,
with equality there.  This proves the formula in the interior.
At the negative endpoint the kernel is generated by
$J_0^{-1}\Omega$; its component in every sector has full Schmidt
rank $n_j$, so every $L_j=0$ and the coefficient is one.
At $t=1$ the channel is the identity and the nontrivial
information outside the retained algebra is preserved.

For sharpness in \eqref{r14q:algebra-doeblin}, take the uniform
reset and $-1/(\nu-1)<t<0$.  Averaging any feasible relative
reset minorization over independent unitary conjugations in
the noisy blocks makes every center uniform.  Thus
$\alpha_{\mathcal C}=1+(\nu-1)t$, the least eigenvalue of
$J_0^{-1/2}J_tJ_0^{-1/2}$.  The displayed formula gives
\[
 \frac{\Theta_{\mathcal C}}{\alpha_{\mathcal C}}
       =\frac{1-t}{1+(\nu-2)t}\longrightarrow\nu
       \quad\text{as }t\downarrow-1/(\nu-1).
\]
The constant one is attained by a reset.  If $\nu=1$, the two
constants coincide and every channel in the class is a reset.
\end{proof}

\begin{corollary}[Schur multipliers]\label{index:corollary-1014}
\label{r14q:schur-multiplier}
Let $C\succeq0$ be a $k\times k$ correlation matrix and let
$\mathcal N_C$ multiply the $(i,j)$ block of a matrix by $C_{ij}$,
retaining arbitrary nonzero block sizes.  Relative to the
block-diagonal retained algebra, if $C>0$ then
\[
 \Theta_{\mathcal C}(\mathcal N_C)
       =\min_j\frac1{(C^{-1})_{jj}},\qquad
 \eta(\mathcal N_C\mid\mathcal C)
       =1-\frac1{\max_j(C^{-1})_{jj}}.
\]
If $C$ is singular, every coefficient in
Theorem~\ref{r14q:algebra-main} and
Corollary~\ref{r14q:algebra-divergences} is one.  In the nonsingular
case the deficit is the smallest squared distance of a unit
Gram vector for $C$ from the span of all the other Gram vectors.
\end{corollary}
\begin{proof}
Every noisy factor has dimension one, and the reduced Choi
matrix on $\mathcal H$ is exactly $C$.  The formula follows
from \eqref{r14q:sector-theta}.  If $C$ is singular, some
coordinate vector is absent from its range, so the corresponding
$L_j=0$.  The squared-distance identity is the scalar Schur
complement, equivalently $1/(C^{-1})_{jj}$.
\end{proof}

The equal-retained-marginal and conditional constants above are
globally optimized \emph{two-state} constants.  They are not the
one-state-to-equilibrium complete SDPI constants of
Gao--Rouz\'e \cite[Section~4]{R14GaoRouze}, which have a
different tensorization law and can be strict even when the
two-state coefficient here equals one.  Nor does conservation
alone imply $L_j\ne0$: the support criterion is an additional,
necessary and sufficient condition for strict two-state
contraction.

\section{Exact max-relative-entropy contraction and a Choi order interval}
\label{r15q:max-section}

The max-relative entropy has a different exact contraction invariant
from relative entropy.  Its invariant is an order interval containing
a replacement map.  In particular, strict contraction requires the
whole effective Choi operator to be faithful.

Let $\mathcal N:\mathcal L(A)\to\mathcal L(B)$ be a channel,
$d=\dim A$, $b=\dim B$, and restrict $B$ to
$\operatorname{supp}\mathcal N(I_A)$.  Use the unnormalized Choi
operator $J$ of Section~\ref{r9cq:universal}.  For states define
\[
 D_{\max}(\rho\Vert\sigma)
 =\log\inf\{\lambda:\rho\preceq\lambda\sigma\}.
\]
The value is infinite when the support inclusion fails.  Define
$\eta_{\rm c}^{\max}$ using equal reference marginals and
$\eta_\Delta^{\max}$ by subtracting $D_{\max}$ of the reference
marginals.  Both optimize arbitrary finite references and both input
states.  Only finite values and positive denominators enter; empty
suprema are zero.

Define
\begin{equation}\label{r15q:kappa-sdp}
 \kappa(\mathcal N)
 =\max_{c\in\mathbb R,\,Y=Y^*}
 \{c:cJ\preceq Y\otimes I_A\preceq J\}.
\end{equation}
The value is in $[0,1]$.  Indeed $c=0,Y=0$ is feasible, and
partial trace over $B$ gives $c\le\operatorname{Tr}Y\le1$ for
every feasible pair.  A feasible nonnegative $c$ also has $Y\succeq0$.

This quantity is the reciprocal of an established resource measure.
If $\mathcal O_{\rm rep}$ denotes the replacement channels, their
projective robustness is
\begin{equation}\label{r15q:projective-identification}
 \Omega_{\rm rep}(\mathcal N)
 =\inf\{\gamma:J\preceq Z\otimes I_A\preceq\gamma J,\ Z\succeq0\}
 =\kappa(\mathcal N)^{-1}.
\end{equation}
Here $0^{-1}=+\infty$.  The first expression is the conic formulation
of channel projective robustness, specialized to replacement channels
\cite[Definition~1 and Theorem~1(v)]{R15ProjectiveRobustness}.
The equality follows by rescaling the center.  The theorem below
identifies this existing resource measure with exact complete and
conditional contraction.

\begin{theorem}[Exact complete and conditional max-relative entropy]\label{index:theorem-1012}
\label{r15q:max-exact}
Every finite channel satisfies
\begin{equation}\label{r15q:max-formula}
 \boxed{\qquad
 \eta_{\rm c}^{\max}(\mathcal N)
 =\eta_\Delta^{\max}(\mathcal N)
 =1-\kappa(\mathcal N).
 \qquad}
\end{equation}
Both coefficient values are unchanged by restricting the reference
dimension to $b$.  For nonconstant channels, faithful approaching
pairs can have equal reference marginals within this bound; a
reference of dimension $2b$ permits both input-system and reference
marginals to agree.

For any admissible pair write
$x=D_{\max}(\rho\Vert\sigma)-D_{\max}(\rho_Q\Vert\sigma_Q)$.
Then the stronger nonlinear inequality holds:
\begin{equation}\label{r15q:max-nonlinear}
 \Delta_{\max}(\Phi\rho\Vert\Phi\sigma)
 \le -\log\bigl[\kappa+(1-\kappa)e^{-x}\bigr]
 \le(1-\kappa)x,
 \qquad \Phi=\mathcal N\otimes\operatorname{id}_Q.
\end{equation}
Here $\Delta_{\max}$ denotes subtraction of the same reference
divergence.  The coefficient is sharp; no pointwise sharpness claim
for the nonlinear bound is needed.
\end{theorem}

\subsection{Duality, a fixed entangled test, and the proof}

\begin{lemma}[An order comparison dual]\label{index:lemma-1011}\label{r15q:kappa-dual}
One has
\begin{align}
 \kappa(\mathcal N)
 &=\min\{\operatorname{Tr}(JR):R,S\succeq0,\\
 &\hspace{24mm}\operatorname{Tr}_A R=\operatorname{Tr}_A S,
                      \ \operatorname{Tr}(JS)=1\}\label{r15q:kappa-primal}\\
 &=\inf_{\substack{\rho,\sigma\in\mathcal D(A\otimes Q)\\
                     \rho_Q=\sigma_Q,\ Q\ \mathrm{finite}}}
       \sup\{c:\Phi\rho\succeq c\Phi\sigma\}.
       \label{r15q:kappa-comparison}
\end{align}
The infimum in the second line is unchanged by requiring
$\dim Q\le b$ and taking faithful approximating states.  Equivalently,
\begin{equation}\label{r15q:max-diameter}
 -\log\kappa(\mathcal N)
 =\sup_{\rho_Q=\sigma_Q}
       D_{\max}(\Phi\rho\Vert\Phi\sigma),
\end{equation}
with $-\log0=+\infty$.  This is an output distinguishability
diameter under a fixed reference marginal, not an unrestricted
diameter in which the reference itself could distinguish the states.
\end{lemma}
\begin{proof}
The semidefinite dual of \eqref{r15q:kappa-primal} is
\eqref{r15q:kappa-sdp}.  Indeed a Hermitian multiplier $Y$ for
the partial-trace equality and a scalar $c$ for
$\operatorname{Tr}(JS)=1$ give the two inequalities
$J-Y\otimes I_A\succeq0$ and $Y\otimes I_A-cJ\succeq0$.
The primal has the strictly feasible point $R=S=I_{BA}/d$,
since $\operatorname{Tr}J=d$.  Its objective is nonnegative.
Finite-dimensional SDP duality therefore gives equality and
attainment of the dual optimum.  The primal minimum is attained
when $J>0$ by compactness.  If $J$ is singular, choose nonzero
$R\succeq0$ supported in $\ker J$ and put
$S=(\operatorname{Tr}_A R)\otimes I_A/d$.  The effective-output
assumption gives $\operatorname{Tr}(JS)>0$.  Rescaling gives
primal value zero, so the minimum is attained also in this case.

Let $\mathcal T_Y(X)=Y\operatorname{Tr}X$.  Feasibility is exactly
\[
 c\mathcal N\le_{\rm CP}\mathcal T_Y\le_{\rm CP}\mathcal N.
\]
Consequently, whenever $\rho_Q=\sigma_Q$,
\[
 \Phi\rho\succeq Y\otimes\rho_Q
              =Y\otimes\sigma_Q\succeq c\Phi\sigma.
\]
This proves that the infimum in \eqref{r15q:kappa-comparison}
is at least the SDP value.

For the reverse bound use $Q\cong B$, and let
$F:A\otimes Q\to B\otimes A$ swap the factors under this
identification.  If $X$ is an input operator and
$\Omega_{BQ}=\sum_{j=1}^b|j\rangle|j\rangle$, direct matrix
entries give
\begin{equation}\label{r15q:swap-transpose-test}
 \langle\Omega_{BQ}|\Phi(X)|\Omega_{BQ}\rangle
       =\operatorname{Tr}\bigl(J F X^{\mathsf T}F^*\bigr).
\end{equation}
The transpose is a full transpose.  It preserves positivity and
transposes the reference marginal.  Thus a primal pair $R,S$,
normalized by their common trace, gives states $\rho,\sigma$
with equal reference marginals whose output ratio in this one
positive test is $\operatorname{Tr}(JR)/\operatorname{Tr}(JS)$.
Adding the same positive multiple of $I_{BA}$ to $R,S$ and
renormalizing preserves the marginal equality and makes both
states faithful; their test ratio tends to the primal value.
Equation~\eqref{r15q:kappa-comparison} follows.  Interchanging
the names of the states gives \eqref{r15q:max-diameter}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r15q:max-exact}]
Put $\lambda=e^{D_{\max}(\rho\Vert\sigma)}$ and
$\mu=e^{D_{\max}(\rho_Q\Vert\sigma_Q)}$.  Data processing
gives $1\le\mu\le\lambda$.  The positive operator
$P=\sigma-\rho/\lambda$ satisfies
\[
 P_Q=\sigma_Q-\rho_Q/\lambda
       \succeq(1/\mu-1/\lambda)\rho_Q.
\]
For a feasible $(c,Y)$ in \eqref{r15q:kappa-sdp}, complete
positivity gives
\begin{align*}
 \Phi\sigma
 &=\Phi\rho/\lambda+\Phi P\\
 &\succeq\Phi\rho/\lambda+Y\otimes P_Q\\
 &\succeq\Phi\rho/\lambda
              +(1/\mu-1/\lambda)Y\otimes\rho_Q\\
 &\succeq\bigl((1-c)/\lambda+c/\mu\bigr)\Phi\rho.
\end{align*}
Taking max-relative entropy, subtracting $\log\mu$ and using
the maximizing $c=\kappa$ proves the first inequality in
\eqref{r15q:max-nonlinear}.  Its right-hand function is concave,
vanishes at zero and has right derivative $1-\kappa$ there.
This proves the second inequality, including $\kappa=0,1$.
No faithfulness was used: the proof applies directly to every
pair with finite max-relative entropy.

For sharpness take faithful same-marginal states $\rho,\sigma$
from Lemma~\ref{r15q:kappa-dual} and a positive test $E$ with
\[
 m=\frac{\operatorname{Tr}(E\Phi\rho)}
          {\operatorname{Tr}(E\Phi\sigma)}<1
\]
arbitrarily close to $\kappa$.  Let
$\sigma_\varepsilon=(1-\varepsilon)\sigma+\varepsilon\rho$.
Then
\[
 D_{\max}(\sigma\Vert\sigma_\varepsilon)
                       \le-\log(1-\varepsilon),
\quad
 D_{\max}(\Phi\sigma\Vert\Phi\sigma_\varepsilon)
                       \ge-\log(1-\varepsilon+\varepsilon m).
\]
Both denominators are positive.  The quotient is at least the
quotient of the displayed bounds, which tends to $1-m$ as
$\varepsilon\downarrow0$.  Sending $m\to\kappa$ proves the
complete lower bound; the conditional coefficient is at least
the complete coefficient.  Constant channels have $\kappa=1$
and coefficient zero directly.

To impose equality of the input-system marginals as well, add
a two-dimensional reference flag and replace $\sigma,\rho$ by
\[
 P=\tfrac12(\sigma\oplus\rho),\qquad
 R=\tfrac12(\rho\oplus\sigma).
\]
Their two marginals agree.  Compare $P$ with
$(1-\varepsilon)P+\varepsilon R$ and use the test $E$ in the
first flag block.  The same estimates prove the asserted
$2b$ bound with faithful pairs.
\end{proof}

\subsection{Products, support, and exact examples}

\begin{corollary}[Tensor law and strictness]\label{index:corollary-1015}\label{r15q:max-products}
For all finite channels,
\begin{equation}\label{r15q:kappa-product}
 \kappa(\mathcal N\otimes\mathcal M)
              =\kappa(\mathcal N)\kappa(\mathcal M).
\end{equation}
Thus the deficit $1-\eta^{\max}$ tensorizes exactly for both
coefficient conventions.  Moreover,
\[
 \eta^{\max}<1\quad\Longleftrightarrow\quad J>0.
\]
Equivalently, for some $\tau>0$, $a>0$ and $b_0<\infty$,
\[
 0<a\mathcal R_\tau\le_{\rm CP}\mathcal N
                         \le_{\rm CP}b_0\mathcal R_\tau.
\]
One also has $\kappa\le\Theta$, and $\kappa=1$ precisely
for replacement channels.
\end{corollary}
\begin{proof}
Tensor products of feasible dual centers give the inequality
$\ge$ in \eqref{r15q:kappa-product}; tensor products of primal
pairs in \eqref{r15q:kappa-primal} give the reverse inequality.
The product effective output is the tensor product of the
effective outputs.  Singularity gives $\kappa=0$ by the primal
kernel construction.  If $J>0$, a sufficiently small scalar
multiple of $I_B\otimes I_A$ lies below $J$ and dominates a
positive multiple of $J$, proving $\kappa>0$.  The CP sandwich
is the same elementary spectral comparison after normalizing
the center.  A feasible center has trace $a\ge c$ and supplies
a CP Doeblin minorization of mass $a$, so
$c\le a\le\Theta$ by the relative-entropy bound.  Taking the
maximum gives $\kappa\le\Theta$.  Finally, $c=1$ forces
$J=Y\otimes I_A$, and the converse is immediate.
\end{proof}

If $J>0$, an equivalent condition-number formula is
\begin{equation}\label{r15q:condition-number}
 \kappa^{-1}
 =\inf_{\tau\in\mathcal D(B),\,\tau>0}
  \frac{\lambda_{\max}[(\tau^{-1/2}\otimes I)J
                                      (\tau^{-1/2}\otimes I)]}
       {\lambda_{\min}[(\tau^{-1/2}\otimes I)J
                                      (\tau^{-1/2}\otimes I)]}.
\end{equation}
For fixed $\tau$, the largest lower comparison and smallest
upper comparison are its two displayed eigenvalues.  Optimizing
their ratio is exactly the sandwich program.

Suppose $\mathcal N(U_g XU_g^*)=V_g\mathcal N(X)V_g^*$ for
unitary representations of a compact group, with $V_g$ irreducible
on $B$.  Averaging the feasible center makes it scalar without
changing $c$.  Consequently
\begin{equation}\label{r15q:covariant-max}
 \kappa=\frac{\lambda_{\min}(J)}{\lambda_{\max}(J)},
\end{equation}
with zero numerator when $J$ is singular.  In particular, for
the $d$-dimensional depolarizing channel
$\mathcal D_t(X)=tX+(1-t)\operatorname{Tr}(X)I/d$, $d\ge2$,
\begin{equation}\label{r15q:depolarizing-max}
 \eta^{\max}(\mathcal D_t)=
 \begin{cases}
 \displaystyle\frac{d^2t}{1+(d^2-1)t},&0\le t\le1,\\[2mm]
 \displaystyle\frac{-d^2t}{1-t},&-1/(d^2-1)\le t\le0.
 \end{cases}
\end{equation}
This follows from the eigenvalues
$(1+(d^2-1)t)/d$ and $(1-t)/d$; their order reverses at zero.
For generalized Pauli channels, the reciprocal spectral formula
for projective robustness already appears in
\cite[Eqs.~(121)--(123)]{R15ChenChitambar}; the contraction
conclusion here follows from Theorem~\ref{r15q:max-exact}.

The same calculation extends to an arbitrary faithful reset
state $\tau$ for
$\mathcal N_t=t\operatorname{id}+(1-t)\mathcal R_\tau$.
Put $S=\operatorname{Tr}\tau^{-1}$, and assume $d\ge2$.
Throughout its CP interval $-1/(S-1)\le t\le1$,
\begin{equation}\label{r15q:biased-reset-max}
 \eta^{\max}(\mathcal N_t)=
 \begin{cases}
 \displaystyle\frac{St}{1+(S-1)t},&0\le t\le1,\\[2mm]
 \displaystyle\frac{-St}{1-t},&-1/(S-1)\le t\le0.
 \end{cases}
\end{equation}
To prove it, diagonalize $\tau$ and average $Y$ over all
diagonal phase conjugations.  For $0\le t<1$, the product
basis vectors $|i\rangle|j\rangle$, $i\ne j$, force
$Y\preceq(1-t)\tau$.  This largest possible diagonal center
is feasible as an upper minorant.  Its lower comparison with
$J=(1-t)\tau\otimes I+t|\Omega\rangle\langle\Omega|$
gives $c=(1-t)/(1+(S-1)t)$ by a rank-one congruence.
For $t\le0$, the lower comparison forces
$Y\succeq c(1-t)\tau$, and this smallest center is feasible
exactly when $(1-c)(1-t)\ge -tS$.  These arguments also give
the endpoints by direct substitution or continuity.

For a classical channel $W(y|x)$, deleting unreachable rows,
the SDP is diagonal and reduces to
\[
 \kappa(W)=\min_y
          \frac{\min_xW(y|x)}{\max_xW(y|x)}.
\]
Thus the quantum theorem recovers the classical max-order
contraction formula of \cite[Theorem~5]{R15VEG}, while the
semidefinite center and arbitrary quantum references retain
noncommuting information absent from that formula.

\subsection{Retaining a conserved observable algebra}

Use the setting and notation of Section~\ref{r14q:conserved-algebra},
including its \emph{whole} reduced Choi operator $J$ on
$\mathcal H=\bigoplus_j(B_j\otimes A_j)$.
Define
\begin{equation}\label{r15q:algebra-kappa}
 \kappa_{\mathcal C}
 =\max\left\{c:\ cJ\preceq
            \bigoplus_j(Y_j\otimes I_{A_j})\preceq J,
                         \quad Y_j=Y_j^*\right\}.
\end{equation}
Then all conclusions of Theorem~\ref{r15q:max-exact} hold
with the retained reduction replacing the reference marginal
and $\kappa_{\mathcal C}$ replacing $\kappa$.  A reference of
dimension at most $\sum_j\dim B_j$ suffices for the coefficient;
doubling this dimension permits both input-system and retained
marginals to agree.  The bound is independent of the noiseless
dimensions $\dim C_j$.  The invariant is positive exactly when
$J$ is faithful on $\mathcal H$, and it tensorizes under products
of such channels and their retained algebras.
The approaching-pair assertions apply when $\kappa_{\mathcal C}<1$.
When $\kappa_{\mathcal C}=1$, both relative coefficients are zero,
with the same empty-supremum convention; this includes channels
whose entire information is already retained by the reduction.

Here are the details needed for this extension.  The intervening
CP map is
\[
 \mathcal T_Y(X)=\bigoplus_jY_j\otimes
                      \operatorname{Tr}_{A_j}(P_jXP_j).
\]
The reduced Choi inequalities in \eqref{r15q:algebra-kappa}
are equivalent to $c\mathcal N\le_{\rm CP}\mathcal T_Y
\le_{\rm CP}\mathcal N$: restoring each noiseless multiplicity
is the same injective congruence by its maximally entangled
vector for all three Choi operators.  The upper proof uses only
$\mathcal R_A\rho\preceq\mu\mathcal R_A\sigma$, and therefore
applies verbatim.  The primal is \eqref{r15q:kappa-primal} on
$\mathcal H$, with the constraints
\[
 \operatorname{Tr}_{A_j}(R_{jj})
       =\operatorname{Tr}_{A_j}(S_{jj})\quad\text{for every }j.
\]
It has a strictly feasible scalar identity pair.  After swapping
and transposing, these are precisely the retained-marginal
constraints for inputs supported on
$\bigoplus_j(A_j\otimes B_j)$, with reference
$\bigoplus_jB_j$.  Choose one unit vector in each $C_j$ to
embed these inputs in the original system.  The maximally
entangled output test contains all sector coherences.  Adding
the same small faithful input state makes the pairs faithful
without changing their retained-marginal equality or the
limiting test ratio.  Thus the dual and lower proofs survive
without discarding any off-diagonal Choi blocks.  The product
argument is unchanged.  A kernel state and its blockwise
product marginal give zero primal objective for singular $J$,
whereas a faithful $J$ admits a small positive block-scalar center.

The low-order invariant $\Theta_{\mathcal C}$ and
$\kappa_{\mathcal C}$ should be distinguished: the former
requires one complete output row in each sector support;
the latter requires the entire reduced Choi support.

\section{A support transition at R\'enyi order one}
\label{r15q:renyi-section}

For $\alpha\in[1/2,1)\cup(1,\infty)$ write
\[
 \widetilde Q_\alpha(\rho\Vert\sigma)
 =\operatorname{Tr}\left(
       \sigma^{(1-\alpha)/(2\alpha)}\rho
       \sigma^{(1-\alpha)/(2\alpha)}\right)^\alpha,
 \qquad
 \widetilde D_\alpha
 =\frac{\log\widetilde Q_\alpha}{\alpha-1}.
\]
Use the usual support convention for $\alpha>1$, and define
the endpoints by $\widetilde D_1=D$ and
$\widetilde D_\infty=D_{\max}$.  Complete and conditional
coefficients have the same globally optimized, finite-value
conventions as in Theorem~\ref{r15q:max-exact}.  In particular
the conditional quantity here is the difference of two
divergences, not a separately optimized conditional R\'enyi entropy.

\begin{theorem}[Two support thresholds]\label{index:theorem-1013}\label{r15q:renyi-phase}
Let $J$ be the Choi operator after restricting to the effective
output, and let
$K=\{b:b\otimes A\subseteq\operatorname{supp}J\}$.
For each fixed $\alpha\in[1/2,1]$,
\begin{equation}\label{r15q:low-threshold}
 \eta_{{\rm c},\alpha}<1
 \quad\Longleftrightarrow\quad
 \eta_{\Delta,\alpha}<1
 \quad\Longleftrightarrow\quad K\ne\{0\}.
\end{equation}
For every fixed $\alpha\in(1,\infty]$,
\begin{equation}\label{r15q:high-threshold}
 \eta_{{\rm c},\alpha}<1
 \quad\Longleftrightarrow\quad
 \eta_{\Delta,\alpha}<1
 \quad\Longleftrightarrow\quad J>0.
\end{equation}
Thus the threshold above order one is that the Kraus operators
span all of $\mathcal L(A,B)$.  At and below order one it
suffices that their span contain
$\{|b\rangle\langle a|:a\in A\}$ for some nonzero output
vector $b$.

If $J$ is singular, the high-order coefficient one is approached
by faithful pairs on a reference of dimension $d=\dim A$,
with both marginals exactly maximally mixed.  For max-relative
entropy these pairs attain ratio one exactly at every member
of the family.  If $K=0$, the low-order coefficient one has
faithful approaching pairs with both marginals equal and
reference dimension at most $d^2$.
\end{theorem}

\subsection{A rare Choi-kernel event}

The singular-support argument has a useful formulation independent
of the chosen quantization of R\'enyi divergence.

\begin{lemma}[A universal high-order boundary witness]\label{index:lemma-1012}
\label{r15q:kernel-witness}
Fix $\alpha>1$.  Suppose a quantum divergence obeys data
processing and equals classical order-$\alpha$ R\'enyi
divergence on commuting states.  If the effective Choi operator
is singular, its complete and conditional coefficients are one.
The assertion includes sandwiched R\'enyi divergence for every
$\alpha>1$, measured R\'enyi divergence for every $\alpha>1$,
and Petz R\'enyi divergence for $1<\alpha\le2$.
\end{lemma}
\begin{proof}
The case $d=1$ cannot have a singular effective Choi operator.
For $d\ge2$ use $Q\cong A$, $D=d^2$, and
\[
 \rho=I_{AQ}/D,\qquad
 P=|\Omega\rangle\langle\Omega|/d,\qquad
 \sigma_\varepsilon=(1-\varepsilon)P+\varepsilon\rho,
 \quad0<\varepsilon<1.
\]
Both states are faithful, and both of their marginals are
$I/d$.  They commute.  Their classical R\'enyi power is
\begin{equation}\label{r15q:kernel-input-power}
 Q_\alpha(\rho\Vert\sigma_\varepsilon)
 =D^{-\alpha}(1-\varepsilon+\varepsilon/D)^{1-\alpha}
       +\frac{D-1}{D}\varepsilon^{1-\alpha}.
\end{equation}
In particular
\[
 D_\alpha(\rho\Vert\sigma_\varepsilon)
       \le-\log\varepsilon,
 \qquad
 D_\alpha(\rho\Vert\sigma_\varepsilon)
       =-\log\varepsilon+O(1).
\]
The output states are
\[
 R=\mathcal N(I_A)/d\otimes I_Q/d>0,
 \qquad S_\varepsilon=(1-\varepsilon)J/d+\varepsilon R.
\]
Let $P_0$ project onto $\ker J$ and set
$p=\operatorname{Tr}(P_0R)>0$.  The binary measurement
$\{P_0,I-P_0\}$ gives probabilities
$(p,1-p)$ and $(\varepsilon p,1-\varepsilon p)$.
Data processing and its first classical outcome imply
\begin{equation}\label{r15q:kernel-output-lower}
 D_\alpha(R\Vert S_\varepsilon)
 \ge-\log\varepsilon+\frac{\log p}{\alpha-1}.
\end{equation}
The quotient therefore tends to one.  Because the reference
marginals agree, the conditional quotient is identical.

For $D_{\max}$, the input value is exactly
$-\log\varepsilon$.  The same output measurement gives
this value as a lower bound, while
$S_\varepsilon\succeq\varepsilon R$ gives the matching upper
bound.  Hence equality holds for every $\varepsilon\in(0,1)$.
\end{proof}

The witness has a fixed reference dimension and contains no
infinite input divergence.  Its asymptotic parameter makes a
rare measurement outcome small in the second state.  This is
why pointwise continuity of R\'enyi divergence at order one
does not imply continuity of the globally optimized coefficient.

\subsection{A quantitative strict bound for faithful Choi operators}

\begin{lemma}[CP comparison, a nonlinear bound, and a uniform cap]\label{index:lemma-1013}
\label{r15q:high-upper}
Suppose
\begin{equation}\label{r15q:two-sided-reset}
 a\mathcal R_\tau\le_{\rm CP}\mathcal N
                 \le_{\rm CP}b_0\mathcal R_\tau,
 \qquad 0<a<1,\quad \tau>0.
\end{equation}
For $1<\alpha<\infty$ set $k=\alpha-1$ and
\[
 C_\alpha=\frac{\alpha\log b_0}{\alpha-1}-\log a,
 \qquad
 h_{\alpha,a}(x)=\frac1k\log[a+(1-a)e^{kx}].
\]
For every finite input pair, with
$x=\widetilde D_\alpha(\rho\Vert\sigma)
       -\widetilde D_\alpha(\rho_Q\Vert\sigma_Q)$,
\begin{equation}\label{r15q:finite-alpha-cap}
 0\le\Delta_\alpha(\Phi\rho\Vert\Phi\sigma)
       \le\min\{h_{\alpha,a}(x),C_\alpha\}.
\end{equation}
Consequently
\begin{equation}\label{r15q:finite-alpha-coefficient-bound}
 \eta_{{\rm c},\alpha}\le\eta_{\Delta,\alpha}
 \le
 \frac{\log(b_0^\alpha a^{1-\alpha})}
 {\log\bigl((b_0^\alpha a^{1-\alpha}-a)/(1-a)\bigr)}<1.
\end{equation}
These are bounds, not exact interior formulas.
\end{lemma}
\begin{proof}
The residual map
$\mathcal M=(\mathcal N-a\mathcal R_\tau)/(1-a)$ is a
channel.  Joint convexity of $\widetilde Q_\alpha$ and its
data processing give
\[
 \widetilde Q_\alpha(\Phi\rho\Vert\Phi\sigma)
 \le a\widetilde Q_\alpha(\rho_Q\Vert\sigma_Q)
        +(1-a)\widetilde Q_\alpha(\rho\Vert\sigma).
\]
We use the standard joint convexity of the power, not joint
convexity of its logarithm \cite[Proposition~3]{R15FrankLieb}.
Division by the positive reference power and taking logarithms
gives $h_{\alpha,a}$.

For completeness, the required order monotonicities of the
sandwiched power follow directly from its two representations:
\[
 \widetilde Q_\alpha(\rho\Vert\sigma)
 =\operatorname{Tr}(\sigma^{-\beta/2}\rho
                         \sigma^{-\beta/2})^\alpha
 =\operatorname{Tr}(\rho^{1/2}\sigma^{-\beta}
                         \rho^{1/2})^\alpha,
 \quad \beta=(\alpha-1)/\alpha\in(0,1).
\]
It is increasing in $\rho$ in positive order.  It is decreasing
in $\sigma$, since $t^{-\beta}$ is operator antitone.
In both steps we also use that $X\mapsto\operatorname{Tr}X^\alpha$
is increasing in positive order, which follows by eigenvalue
monotonicity.  No operator monotonicity of $t^\alpha$ is asserted.
By the CP comparisons,
\[
 \Phi\rho\preceq b_0\tau\otimes\rho_Q,
 \qquad
 \Phi\sigma\succeq a\tau\otimes\sigma_Q.
\]
Order and homogeneity therefore give
\[
 \widetilde Q_\alpha(\Phi\rho\Vert\Phi\sigma)
 \le b_0^\alpha a^{1-\alpha}
             \widetilde Q_\alpha(\rho_Q\Vert\sigma_Q).
\]
This proves the cap.  For a boundary pair with finite input
divergence, restrict $Q$ to $\operatorname{supp}\sigma_Q$.
The input support inclusion puts both states in this restricted
space, and the lower CP comparison makes the output second
state faithful there.  The same order proof applies directly.

The function $h_{\alpha,a}$ is increasing and convex, vanishes
at zero, and is strictly smaller than $x$ for $x>0$.
Thus $h_{\alpha,a}(x)/x$ is increasing, whereas $C_\alpha/x$
is decreasing.  Their maximum lower envelope occurs at
\[
 x_*=\frac1k\log\frac{e^{kC_\alpha}-a}{1-a}.
\]
Its value is $C_\alpha/x_*$, giving
\eqref{r15q:finite-alpha-coefficient-bound}.  Here
$e^{kC_\alpha}>1$, and
$(e^{kC_\alpha}-a)/(1-a)>e^{kC_\alpha}$, proving strictness.
\end{proof}

Every faithful $J$ admits \eqref{r15q:two-sided-reset}, for
example by taking $\tau=I_B/b$ and comparing extreme
eigenvalues.  A nonconstant channel has $a<1$; replacement
channels have coefficient zero directly.  Together with
Lemma~\ref{r15q:kernel-witness} and
Theorem~\ref{r15q:max-exact}, this proves the high-order part
of Theorem~\ref{r15q:renyi-phase}.

The high-order classification also holds for measured R\'enyi
divergence, defined by optimizing classical order-$\alpha$
divergence over POVMs.  Indeed its power for $\alpha>1$ is
the supremum of the classical powers.  It is jointly convex,
increasing in its first positive argument, decreasing in its
second, and homogeneous with exponents $\alpha,1-\alpha$.
Data processing is immediate from composition of measurements,
and adjoining a fixed state leaves it unchanged by data
processing in both directions.  The proof of
Lemma~\ref{r15q:high-upper} therefore applies without change,
as does the commuting-input kernel witness.  This statement
does not claim the same cap for Petz R\'enyi divergence above
one, whose first-argument order comparison is different.

\subsection{The lower-order threshold and an exact discontinuity}

For $1/2\le\alpha<1$, a CP minorization of mass $a$,
possibly with a singular reset state, yields by joint concavity
of $\widetilde Q_\alpha$ \cite[Proposition~3]{R15FrankLieb}
\begin{equation}\label{r15q:low-nonlinear}
 \Delta_\alpha(\Phi\rho\Vert\Phi\sigma)
 \le -\frac1{1-\alpha}
        \log\bigl[a+(1-a)e^{-(1-\alpha)x}\bigr]
 \le(1-a)x.
\end{equation}
The second inequality is concavity and the derivative at zero.
No inversion of the reset state is used in this argument.
Thus a positive CP Doeblin mass implies strict contraction.

To prove necessity and identify the local lower bound, expand
at a faithful state $R$ along a traceless Hermitian $H$:
\begin{equation}\label{r15q:sandwiched-hessian}
 \widetilde D_\alpha(R+uH\Vert R)
       =\frac{\alpha u^2}{2}\,\mathsf G_R^{f_\alpha}(H)
                                      +o(u^2),
 \qquad
 f_\alpha(t)=
 \frac{(\alpha-1)(t^{1/\alpha}-1)}
      {1-t^{(1-\alpha)/\alpha}}.
\end{equation}
The value at $t=1$ is defined continuously and equals one.
This is the normalized Petz metric of the sandwiched divergence
\cite[Lemma~4 and Theorem~1]{R15TakahashiFujiwara}; their divergence has an additional
factor $1/\alpha$, accounting for the factor $\alpha$ here.
One can verify the normalization directly: diagonalizing $R$
and differentiating
$\operatorname{Tr}(R^{1/\alpha}+uR^{(1-\alpha)/(2\alpha)}
HR^{(1-\alpha)/(2\alpha)})^\alpha$
gives the divided difference $1/[y f_\alpha(x/y)]$.
For $1/2\le\alpha<1$,
\[
 f_\alpha(0)=1-\alpha>0.
\]
Hence this local metric is regular.  The exact complete
regular-metric Theorem~\ref{r10q:regular-metrics} yields
\begin{equation}\label{r15q:low-bracket}
 1-\Theta(\mathcal N)
   \le\eta_{{\rm c},\alpha}(\mathcal N)
   \le\eta_{\Delta,\alpha}(\mathcal N)
   \le1-\alpha_+(\mathcal N).
\end{equation}
For nonconstant channels, the lower-bound witnesses can be
chosen faithful with both marginals equal and reference
dimension $d^2$.  Since
$\alpha_+>0$ exactly when $K\ne0$, this proves
\eqref{r15q:low-threshold}; at $\alpha=1$ it is the exact
relative-entropy theorem.  The bracket is not presented as
equality for arbitrary lower-order sandwiched divergences.

An explicit channel has an exact jump at order one.  Fix
$d\ge2$, a pure state $\tau=|0\rangle\langle0|$, and
\[
 \mathcal N_t=t\operatorname{id}+(1-t)\mathcal R_\tau,
                   \qquad 0<t<1.
\]
Its effective output is all of $A$, its Choi operator is
singular, and
$\alpha_+(\mathcal N_t)=\Theta(\mathcal N_t)=1-t$.
To check the last identity, split $A\otimes A$ into
$E=\mathbb C|0\rangle\otimes A$ and its orthogonal
complement.  The Choi operator is
$(1-t)P_E+t|\Omega\rangle\langle\Omega|$; the component
of $\Omega$ outside $E$ is nonzero.  Its Schur complement
onto $E$ is $(1-t)I_E$, so the compression of its
Moore--Penrose inverse to $E$ is $(1-t)^{-1}I_E$.
The rectangular support is exactly $\mathbb C|0\rangle$.
The Choi formula gives $\Theta=1-t$, while the displayed
reset decomposition and $\alpha_+\le\Theta$ give equality
for $\alpha_+$ as well.  Therefore, for both complete and
conditional coefficients,
\begin{equation}\label{r15q:pure-reset-phase}
 \boxed{\qquad
 \eta_\alpha(\mathcal N_t)=
 \begin{cases}
 t,&1/2\le\alpha\le1,\\
 1,&1<\alpha\le\infty.
 \end{cases}
 \qquad}
\end{equation}
The analogous classical order transition is already exhibited
by the Z-channel in \cite[Theorem~2 and Example~1]{R15VEG}.
Here the support theorem holds for every finite quantum channel
with arbitrary quantum side information, and the max-order
coefficient is determined exactly by a finite SDP.

\subsection{The same transition relative to a conserved algebra}

Theorem~\ref{r15q:renyi-phase} extends to the setting of
Section~\ref{r14q:conserved-algebra}.  Below and at order one,
strictness means every sector row space $L_j$ is nonzero.
Above order one, strictness means that the \emph{whole}
reduced Choi operator is faithful on
$\mathcal H=\bigoplus_j(B_j\otimes A_j)$.  The two CP
comparisons use normalized sector reset states, so their
R\'enyi divergence is exactly the divergence of the retained
direct-sum state.  The concavity, convexity and cap arguments
therefore apply unchanged.  Necessity below one follows from
the regular-metric part of Theorem~\ref{r14q:algebra-main}.

For completeness, the singular high-order witness must keep
the sector label in the retained state.  Put
$n=\sum_jn_j$, choose one unit vector in each noiseless
$C_j$, and let $Q=\bigoplus_jA_j$.  On
$\bigoplus_j(A_j\otimes A_j)$ define
\[
 \rho=\bigoplus_j\frac{I_{A_j}\otimes I_{A_j}}{n n_j},
 \qquad
 P=\frac1n\left|\bigoplus_j\Omega_{A_j}\right\rangle
                \left\langle\bigoplus_j\Omega_{A_j}\right|,
 \qquad \sigma_\varepsilon=(1-\varepsilon)P+\varepsilon\rho.
\]
Their retained reductions agree, as do their input-system
marginals.  Their outputs are $J/n$ and a state $R$ faithful
on $\mathcal H$ in the same mixture arrangement as before.
The input inequality $\sigma_\varepsilon\succeq\varepsilon\rho$
gives $\widetilde D_\alpha(\rho\Vert\sigma_\varepsilon)
\le-\log\varepsilon$.  A measurement onto $\ker J$ gives
\eqref{r15q:kernel-output-lower}.  If desired, add the same
small faithful state to both inputs, first fixing
$\varepsilon$ and then sending the smoothing parameter to
zero.  Taking the added state proportional to the full input
identity makes the matched support and its output support
reducing subspaces, so convergence of the finite divergences
is direct.  Finally send $\varepsilon\downarrow0$.
The preserved marginal constraints remain exact throughout.
This proves singular necessity without replacing the global
Choi operator by its separate diagonal sector blocks.

\section{Exact contraction of the quantum Chernoff divergence}
\label{r14c:sec:chernoff}

For two density operators define the Chernoff coefficient and divergence by
\[
 q(\rho,\sigma)=\inf_{0<s<1}\operatorname{Tr}\rho^s\sigma^{1-s},
 \qquad C(\rho,\sigma)=-\log q(\rho,\sigma).
\]
The infimum convention includes the one-sided endpoint limits when either
state is singular.  The quantum Chernoff theorem identifies $C$ with the
optimal asymptotic Bayesian error exponent for independent copies of the
two states, for any fixed nonzero prior probabilities
\cite{R14AudenaertChernoff,R14NussbaumSzkola}.  This operational
interpretation belongs to the existing quantum hypothesis-testing theorem.
Here we determine the exact complete contraction of this exponent.

For states on $A\otimes Q$ put
\[
 \Delta C(\rho,\sigma)=C(\rho,\sigma)-C(\rho_Q,\sigma_Q).
\]
Data processing makes this difference nonnegative whenever the displayed
quantities are finite.  Define $\eta_{\mathrm c,C}$ by the ratio of output
to input $C$ on pairs with equal reference marginals.  Define
$\eta_{\Delta,C}$ by the ratio of the corresponding $\Delta C$ values
on arbitrary pairs.  As before, all displayed divergences must be finite,
denominators positive, and an empty supremum has value zero.

\begin{theorem}[Exact complete and conditional Chernoff contraction]\label{index:theorem-1014}
\label{r14c:thm:chernoff-exact}
For every finite-dimensional channel $\mathcal N$,
\begin{equation}\label{r14c:eq:chernoff-exact}
 \eta_{\mathrm c,C}(\mathcal N)
 =\eta_{\Delta,C}(\mathcal N)=1-\Theta(\mathcal N).
\end{equation}
More precisely, writing $\Phi=\mathcal N\otimes\operatorname{id}_Q$,
every finite-divergence pair satisfies
\begin{equation}\label{r14c:eq:chernoff-nonlinear}
 \Delta C(\Phi\rho,\Phi\sigma)
 \le -\log\!\left[\Theta+(1-\Theta)
                          e^{-\Delta C(\rho,\sigma)}\right]
 \le (1-\Theta)\Delta C(\rho,\sigma).
\end{equation}
Both coefficient values are unchanged when $\dim Q\le (\dim A)^2$.
For a nonconstant channel, faithful approaching pairs may have both
input and reference marginals equal within this dimension bound.
\end{theorem}
\begin{proof}
Set $q_s(\rho,\sigma)=\operatorname{Tr}\rho^s\sigma^{1-s}$.
Apply Theorem~\ref{r10q:all-quasi-upper} to the operator-convex
function $g_s(x)=1-x^s+s(x-1)$.  Its quasi-entropy is $1-q_s$,
so, for every $0<s<1$,
\[
 q_s(\Phi\rho,\Phi\sigma)
 \ge \Theta q_s(\rho_Q,\sigma_Q)+(1-\Theta)q_s(\rho,\sigma).
\]
Every term on the right is bounded below by its own infimum in $s$.
Consequently
\begin{equation}\label{r14c:eq:chernoff-affinity}
 q(\Phi\rho,\Phi\sigma)
 \ge \Theta q(\rho_Q,\sigma_Q)+(1-\Theta)q(\rho,\sigma).
\end{equation}
For finite displayed divergences, divide by the positive reference
coefficient and take $-\log$.  This proves the first inequality in
\eqref{r14c:eq:chernoff-nonlinear}.  Concavity of $\log$ proves the
second.  The argument applies directly to singular states because the
power-trace inequalities hold for each interior $s$ and we take their
infima.  In particular no exchange of a boundary-state limit with an
optimizing Chernoff parameter is required.

For sharpness, let $R>0$ and let $H=H^*$ have trace zero.  In an
eigenbasis of $R$, with eigenvalues $\lambda_i>0$, the local expansion is
\begin{equation}\label{r14c:eq:chernoff-hessian}
 \begin{aligned}
 C(R+uH,R)&=\frac{u^2}{2}
     \sum_{i,j}\frac{|H_{ij}|^2}{(\sqrt{\lambda_i}+\sqrt{\lambda_j})^2}
        +O(u^3)\\
   &=\frac{u^2}{8}\mathsf G_R^{f_{\rm WY}}(H)+O(u^3),
 \qquad f_{\rm WY}(x)=\frac{(1+\sqrt x)^2}{4}.
 \end{aligned}
\end{equation}
This is the standard Chernoff--Wigner--Yanase metric identity
\cite[Section~V.A, Eq.~(47)]{R14CalsamigliaChernoff}.
For completeness, its uniformity in the optimizing parameter follows
from analytic matrix functional calculus on a common positive spectral
interval.  The quadratic expansion of $1-q_s(R+uH,R)$ is
\[
 \frac{u^2}{2}\sum_{i,j}|H_{ij}|^2
 \frac{\lambda_i+\lambda_j-
       \lambda_i^s\lambda_j^{1-s}-\lambda_j^s\lambda_i^{1-s}}
      {(\lambda_i-\lambda_j)^2},
\]
with the continuous diagonal value $s(1-s)/\lambda_i$ in the fraction.
The remainder is $O(u^3)$ uniformly for $0\le s\le1$.  The arithmetic--
geometric mean inequality shows that each off-diagonal fraction is
maximal at $s=1/2$; the same is true on the diagonal.  Taking the
maximum therefore gives \eqref{r14c:eq:chernoff-hessian}, including
its normalization, and $-\log(1-v)=v+O(v^2)$ supplies the logarithm.

The metric function $f_{\rm WY}$ is regular.  Take the faithful
metric witnesses of Theorem~\ref{r10q:regular-metrics}, whose tangents
satisfy $\operatorname{Tr}_A H=\operatorname{Tr}_Q H=0$, with
$\dim Q\le d^2$.  For each witness first let $u\to0$ in the pair
$(R+uH,R)$.  Both reference divergences vanish identically, and the
ratio of the Chernoff divergences tends to the ratio of the
Wigner--Yanase quadratic forms.  Then take the metric witness limit.
This gives $1-\Theta$ for both coefficients while preserving both
partial-trace constraints.  Constant channels give zero directly.
\end{proof}

\begin{corollary}[Products and repeated noise]\label{index:corollary-1016}
\label{r14c:cor:chernoff-products}
For any finite family of channels,
\[
 1-\eta_{\mathrm c,C}\!\left(\bigotimes_j\mathcal N_j\right)
 =1-\eta_{\Delta,C}\!\left(\bigotimes_j\mathcal N_j\right)
 =\prod_j\Theta(\mathcal N_j).
\]
The short-time orders and tensor-product cutoff profiles proved for
$\eta_{\rm c}$ in this paper therefore hold for these Chernoff
coefficients as well.
\end{corollary}
\begin{proof}
Combine Theorem~\ref{r14c:thm:chernoff-exact} with
Theorem~\ref{r9cq:product}.  The second assertion is equality of
the scalar coefficient functions, so it requires no additional
uniform limit over state pairs.
\end{proof}

\begin{remark}[Scope of the finite-gap estimate]
The linear coefficient in \eqref{r14c:eq:chernoff-exact} is exact.
The first expression in \eqref{r14c:eq:chernoff-nonlinear} is a
universal nonlinear upper bound; no claim of equality for every
prescribed positive input gap is made.  The difference $\Delta C$
subtracts the reference's Chernoff exponent.  It is not an optimized
conditional hypothesis-testing exponent for an additional operational
task.  Exactness here uses the previously proved regular-metric
formula and the established local quantum Chernoff metric identity; the
infimum inequality supplies the global conditional bound.
\end{remark}

\section{A strict-contraction criterion for every finite quantum channel}
\label{r8qd:section}

Let $\mathcal N:\mathcal L(A)\to\mathcal L(B)$ be any quantum
channel and let $d=\dim A$.  Its positive CP Doeblin coefficient is
\begin{equation}\label{r8qd:alpha}
 \alpha_+(\mathcal N)=
 \max\{\operatorname{Tr}T:T\succeq0,
          \ \mathcal N-\mathcal R_T\text{ is completely positive}\},
 \qquad \mathcal R_T(X)=\operatorname{Tr}(X)T.
\end{equation}
Equivalently, for its unnormalized Choi operator
$J_{BA}=(\mathcal N\otimes\operatorname{id}_A)
(|\Omega\rangle\langle\Omega|)$, where
$|\Omega\rangle=\sum_{j=1}^d|j\rangle|j\rangle$,
\begin{equation}\label{r8qd:choi-sdp}
 \alpha_+(\mathcal N)
 =\max\{\operatorname{Tr}T:T\succeq0,\ T\otimes I_A\preceq J_{BA}\}.
\end{equation}
This is the positive variant of the quantum Doeblin coefficient;
its standard upper bound on complete and conditional contraction
appears in \cite{R7Doeblin,R6HG}.  The converse and the sharp dimension factor follow directly from
the Choi formula.

\begin{theorem}[Universal quantum Doeblin criterion and sharp comparison]\label{index:theorem-1015}
\label{r8qd:main}
For every finite quantum channel with input dimension $d$,
\begin{equation}\label{r8qd:sharp-comparison}
 \boxed{\quad
 \alpha_+(\mathcal N)
 \le1-\eta_\Delta(\mathcal N)
 =1-\eta_{\rm c}(\mathcal N)
 \le d^2\alpha_+(\mathcal N).
 \quad}
\end{equation}
In particular,
\begin{equation}\label{r8qd:strict-criterion}
 \eta_{\rm c}(\mathcal N)<1
 \quad\Longleftrightarrow\quad
 \eta_\Delta(\mathcal N)<1
 \quad\Longleftrightarrow\quad
 \alpha_+(\mathcal N)>0.
\end{equation}
Both constants $1$ and $d^2$ in \eqref{r8qd:sharp-comparison} are
optimal.  If $\alpha_+(\mathcal N)=0$, a reference of dimension
at most $d^2$ suffices to approach coefficient one with strictly
positive state pairs, equal reference marginals, and both channel
input marginals exactly $I_A/d$.
\end{theorem}

\begin{proof}
A feasible $T$ of trace $0<a<1$ decomposes the channel as
$\mathcal N=a\mathcal R_{T/a}+(1-a)\mathcal M$.
Joint convexity and data processing give
\[
 D((\mathcal N\otimes\operatorname{id})(\rho)
   \Vert(\mathcal N\otimes\operatorname{id})(\omega))
 \le aD(\rho_Q\Vert\omega_Q)+(1-a)D(\rho\Vert\omega).
\]
Subtracting the reference term proves $\alpha_+\le\Theta$;
the cases $a=0$ and $a=1$ are immediate. The middle equality follows from
Theorem~\ref{r9cq:exact}.

For the opposite bound, first assume $J>0$ and put
$W=\operatorname{Tr}_A J^{-1}$. The elementary positive-operator
inequality
\begin{equation}\label{r10:qd:partial-trace-bound}
 X\preceq d\,\operatorname{Tr}_A(X)\otimes I_A
 \qquad(X\succeq0\text{ on }B\otimes A)
\end{equation}
follows by applying Cauchy--Schwarz to the $d$ components of a
vector in a Gram factorization of $X$. Equivalently, pinching in
an orthonormal basis of $A$ gives $X\preceq d\sum_a X_{aa}
\otimes|a\rangle\langle a|\preceq d\,\operatorname{Tr}_A X\otimes I_A$.
Inversion gives $d^{-1}W^{-1}\otimes I_A\preceq J$, so
\[
 \alpha_+\ge\frac1d\operatorname{Tr}W^{-1},\qquad
 \Theta\le\operatorname{Tr}S_{I_A/d}^{-1}
       =d\operatorname{Tr}W^{-1}\le d^2\alpha_+.
\]
For singular $J$, apply this argument to $J+\varepsilon I$.
The feasible matrices $d^{-1}(\operatorname{Tr}_A
(J+\varepsilon I)^{-1})^{-1}$ converge to a positive matrix
feasible for $J$. The fixed-support inverse limit proved in
Section~\ref{r9cq:universal}, at the faithful prior $I_A/d$,
gives the same inequality $\Theta\le d^2\alpha_+$.

The prescribed-input witness is the uniform-prior construction
in Proposition~\ref{r8qd:choi-lower}. If $\alpha_+=0$, then
$K=0$ and its limiting deficit is zero.

For sharpness of the first constant, an erasure channel with
erasure probability $a$ has $\alpha_+=a$ and $\Theta=a$.
For the second, take a Weyl basis with $n=d^2$ weights
$p_e=\varepsilon$ and $p_g=(1-\varepsilon)/(n-1)$ for $g\ne e$,
where $0<\varepsilon<1/n$.
The smallest Choi eigenvalue gives $\alpha_+=n\varepsilon$,
attained by $T=d\varepsilon I$. Theorem~\ref{r8audit:exact}
gives
\[
 \Theta=\frac{n^2\varepsilon(1-\varepsilon)}
 {1+n(n-2)\varepsilon},\qquad
 \frac{\Theta}{\alpha_+}\longrightarrow n=d^2.
\]
For $d=1$ both constants coincide and the statement is immediate.
\end{proof}

\begin{corollary}[Choi-support criterion]\label{index:corollary-1017}\label{r8qd:choi-support}
The equivalent strict-contraction conditions in
\eqref{r8qd:strict-criterion} hold if and only if there is a nonzero
subspace $L\subseteq B$ such that
\[
 L\otimes A\subseteq\operatorname{supp}J_{BA}.
\]
Equivalently, it suffices that there is a nonzero vector $b\in B$
with $b\otimes A\subseteq\operatorname{supp}J_{BA}$.
\end{corollary}
\begin{proof}
A positive feasible $T$ of nonzero trace has
$\operatorname{supp}T\otimes A\subseteq\operatorname{supp}J$.
Conversely, if $L\otimes A$ is contained in the support, then
a sufficiently small positive multiple of $P_L\otimes I_A$ is
dominated by $J$, because $J$ is strictly positive on its support.
It yields a nonzero feasible $T$ in \eqref{r8qd:choi-sdp}.
\end{proof}

\begin{corollary}[Small Kraus rank prevents strict complete contraction]\label{index:corollary-1018}
\label{r8qd:kraus-rank}
Every nonconstant quantum channel whose Kraus rank is at most its
input dimension $d$ satisfies
\[
 \eta_{\rm c}(\mathcal N)=\eta_\Delta(\mathcal N)=1.
\]
In particular, the qubit amplitude-damping channel with Kraus
operators
\[
 K_0=\begin{pmatrix}1&0\\0&\sqrt{1-\gamma}\end{pmatrix},
 \qquad
 K_1=\begin{pmatrix}0&\sqrt\gamma\\0&0\end{pmatrix}
\]
has both coefficients one for $0\le\gamma<1$, while they are zero
at $\gamma=1$.  Complete contraction is therefore discontinuous
at the complete-reset channel along this family.
\end{corollary}
\begin{proof}
The Kraus rank equals the rank of the Choi operator.  If
$\alpha_+>0$, Corollary~\ref{r8qd:choi-support} puts a
$d$-dimensional subspace $b\otimes A$ in its support.  Under the
rank assumption the support must equal that subspace.  Taking
$b$ of norm one, we then have
$J_{BA}=|b\rangle\langle b|\otimes C_A$; trace preservation
forces $C_A=I_A$.  The channel is the pure replacer at $b$.
Thus every nonconstant channel under the rank assumption has
$\alpha_+=0$, giving the claim.  The displayed amplitude-damping
channel has at most two Kraus operators, is nonconstant for
$\gamma<1$, and is a pure replacer when $\gamma=1$.
\end{proof}

\begin{proposition}[A uniform-prior bound with prescribed input marginals]\label{index:proposition-1001}
\label{r8qd:choi-lower}
Suppose $d\ge2$. If $J_{BA}>0$, then
\begin{equation}\label{r8qd:choi-harmonic}
 \eta_{\rm c}(\mathcal N)
 \ge1-d\operatorname{Tr}_B
       \left(\operatorname{Tr}_A J_{BA}^{-1}\right)^{-1}.
\end{equation}
The bound is approached by faithful state pairs with a reference
of dimension at most $d^2$, equal reference marginals, and both
channel-input marginals exactly $I_A/d$.
For singular $J$, the same statement holds with the deficit
$\operatorname{Tr}_K S_{I_A/d}^{-1}$, interpreted as zero if $K=0$.
\end{proposition}
\begin{proof}
Use the purified-Choi construction in the proof of
Theorem~\ref{r9cq:exact} with $\pi=I_A/d$, $r=d$, and
$v=d^{-1/2}\sum_a|a\rangle|a\rangle$. In its notation,
\[
 \operatorname{Tr}_F A_0'=\left(d-\frac1d\right)I_A,
 \qquad C_0=I_A/d.
\]
Consequently the partial trace of the base matrix
$\operatorname{diag}(A_0'+\delta I,\varepsilon I_A/d)$ is
\[
 \left(d-\frac1d+\delta(d^2-1)+\frac{\varepsilon}{d}\right)I_A.
\]
Normalization makes the input marginal exactly $I_A/d$.
Both partial traces of the tangent vanish. The inverse-energy
limit is precisely the uniform-prior objective, with reference
dimension $d^2$. Faithful output regularization gives the
singular case with the same input states and marginals.
\end{proof}

\section{Unitary error bases and explicit noise channels}
\label{r8audit:group-error-basis}

Let $d\ge2$ and $n=d^2$. An orthonormal unitary error basis is a
family $(U_g)_{g=1}^n$ of unitary matrices satisfying
\[
 \operatorname{Tr}(U_g^*U_h)=d\,\delta_{g,h}.
\]
These bases are the standard unitary bases of~\cite{R10Werner}.
For a probability vector $p$ put
$\mathcal N_p(X)=\sum_g p_gU_gXU_g^*$.
The exact formula below requires only orthonormality and unitarity.

\begin{theorem}[Contraction for every unitary error basis]\label{index:theorem-1016}
\label{r8audit:exact}
Every such channel satisfies
\begin{equation}\label{r8audit:formula}
 \eta_{\rm c}(\mathcal N_p)=\eta_\Delta(\mathcal N_p)
 =\begin{cases}
  \displaystyle 1-\frac{d^4}{\sum_g p_g^{-1}},
       &p_g>0\text{ for all }g,\\[5pt]
  1,&p_g=0\text{ for some }g.
 \end{cases}
\end{equation}
A quantum reference of dimension at most $d^2$ suffices. The
supremum is approached by faithful pairs with equal reference
marginals and both channel-input marginals exactly $I_A/d$.
For positive $p$, the Choi optimization has the explicit primal
and dual optimizers $\pi=I_A/d$ and $\tau=I_B/d$.
\end{theorem}
\begin{proof}
Put $P_g=d^{-1}|U_g\rangle\!\rangle\langle\!\langle U_g|$.
These rank-one projections are orthogonal and sum to the identity,
and $J=d\sum_g p_gP_g$. For positive $p$,
\[
 S_\pi=\frac1{d^2}\sum_g p_g^{-1}U_g\pi^{\mathsf T}U_g^*,
 \qquad
 \operatorname{Tr}S_\pi=\frac1{d^2}\sum_g p_g^{-1}.
\]
For every positive $d\times d$ matrix, Cauchy--Schwarz gives
$\operatorname{Tr}S^{-1}\ge d^2/\operatorname{Tr}S$.
Equality holds at $\pi=I_A/d$, because then $S_\pi$ is scalar.
Theorem~\ref{r9cq:exact} proves the formula and
Lemma~\ref{r9cq:dual} gives the stated dual optimizer.

If $p_h=0$, every $b\in K$ must satisfy
$\langle\!\langle U_h|b\otimes a\rangle=0$ for every $a\in A$.
Invertibility of $U_h$ forces $b=0$, so $K=0$ and the coefficient
is one. The uniform-prior witness construction of
Proposition~\ref{r8qd:choi-lower} gives the prescribed input
marginals and the $d^2$ reference bound, including the zero-weight
case by faithful output regularization.
\end{proof}

\subsection{Projective group laws and the associated classical channel}

Suppose additionally that the index set is a group $G$ of order
$n$, $U_e=I$, and $U_gU_h=\omega(g,h)U_{gh}$ with
$|\omega(g,h)|=1$. These are the standard nice-error-basis
hypotheses~\cite{R8Nice}. No commutativity is required.
Define the classical channels
\[
 K_p(g,k)=p_{g^{-1}k},\qquad L_p(g,k)=p_{gk^{-1}}.
\]
Inversion of the indices gives
\begin{equation}\label{r8audit:inversion}
 K_p(g^{-1},k^{-1})=L_p(g,k).
\end{equation}
The classical harmonic formula is convex in its input prior and
invariant under simultaneous left translation. Its minimum is
therefore attained at the uniform prior. Substitution gives
\[
 \eta_{\rm c}(K_p)=\eta_\Delta(K_p)
 =\eta_{\rm c}(\mathcal N_p)=\eta_\Delta(\mathcal N_p).
\]
When a weight vanishes, every row has a zero and the classical
harmonic deficit is zero. Appendix~\ref{r10:appendix:error-bases}
retains the independent operator-frame proof and the exact Bell
encoding used for comparisons between different channels.

\begin{corollary}[Depolarizing channel]\label{index:corollary-1019}
\label{r8audit:depolarizing}
For $d\ge2$ and $-1/(d^2-1)\le t\le1$, let
\[
 \mathcal D_t(X)=tX+(1-t)\operatorname{Tr}(X)I_d/d.
\]
Then
\begin{equation}\label{r8audit:depol-formula}
 \eta_{\rm c}(\mathcal D_t)=\eta_\Delta(\mathcal D_t)
    =\frac{(d^2-1)t^2}{1+(d^2-2)t}.
\end{equation}
\end{corollary}
\begin{proof}
Use a Weyl error basis and the probabilities
$p_e=(1+(n-1)t)/n$ and $p_g=(1-t)/n$ for $g\ne e$.
Substitution in \eqref{r8audit:formula} gives
\eqref{r8audit:depol-formula} in the interior. At either endpoint
some probability vanishes and both expressions equal one.
\end{proof}

\begin{corollary}[Product deficit]\label{index:corollary-1020}
For channels built from nice error bases,
\[
 1-\eta_{\rm c}(\mathcal N_p\otimes\mathcal N_q)
 =\bigl(1-\eta_{\rm c}(\mathcal N_p)\bigr)
  \bigl(1-\eta_{\rm c}(\mathcal N_q)\bigr),
\]
and the same statement holds with $\eta_\Delta$.
\end{corollary}
\begin{proof}
The tensor product is the nice error basis on the direct-product group,
with probabilities $p\otimes q$; the reciprocal sum factors.
The zero-probability cases have zero deficit on both sides.
\end{proof}

For qubit depolarizing channels the mutual-information and product-reference coefficients
are computed separately in Theorem~\ref{r9mi:exact}. These distinctions
follow the globally optimized conventions of~\cite{R6HG}; the
fixed-stationary-reference setting of~\cite{R8GaoZhao} uses a different
optimization.

\section{Symmetry reduces contraction to the Choi spectrum}
\label{r11q:covariant-spectrum}

Write $d=\dim A$, $m=\dim B$ and $n=dm$.
The Choi operator $J$ is unnormalized, so
$\operatorname{Tr}_B J=I_A$ and
$\omega=J/d$ is a density operator.
All contraction coefficients in this section use the globally
optimized complete and conditional conventions of
Theorem~\ref{r9cq:exact}.

\begin{lemma}[Balanced inverse marginals]\label{index:lemma-1014}
\label{r11q:balanced-inverse}
Suppose $J>0$ and both partial traces of $J^{-1}$ are scalar:
\[
 \operatorname{Tr}_A J^{-1}
   =\frac{\operatorname{Tr}J^{-1}}m I_B,
 \qquad
 \operatorname{Tr}_B J^{-1}
   =\frac{\operatorname{Tr}J^{-1}}d I_A.
\]
Then the uniform prior $\pi=I_A/d$ and uniform dual center
$\tau=I_B/m$ are optimal, and
\begin{equation}\label{r11q:spectral-deficit}
 \Theta(\mathcal N)
 =\frac{dm^2}{\operatorname{Tr}J^{-1}}
 =\frac{(dm)^2}{\operatorname{Tr}\omega^{-1}}.
\end{equation}
\end{lemma}
\begin{proof}
The uniform prior gives
$S_\pi=(\operatorname{Tr}J^{-1})I_B/(dm)$, hence primal
value $dm^2/\operatorname{Tr}J^{-1}$.
The uniform dual center gives
\[
 \operatorname{Tr}_B[J^{-1}(\tau^2\otimes I_A)]
 =\frac{\operatorname{Tr}J^{-1}}{dm^2}I_A.
\]
The primal and reciprocal-dual values agree, so
Lemma~\ref{r9cq:dual} proves optimality.
Since $\omega^{-1}=dJ^{-1}$, the two expressions in
\eqref{r11q:spectral-deficit} agree.
\end{proof}

\begin{theorem}[Irreducible covariance]\label{index:theorem-1017}
\label{r11q:irreducible-covariance}
Let a compact group have irreducible unitary representations
$U_g$ on $A$ and $V_g$ on $B$.  Suppose
\begin{equation}\label{r11q:covariance}
 \mathcal N(U_g XU_g^*)=V_g\mathcal N(X)V_g^*
 \qquad(g\in G).
\end{equation}
If $J>0$, then
\begin{equation}\label{r11q:covariant-coefficient}
 \boxed{\quad
 \eta_{\rm c}(\mathcal N)=\eta_\Delta(\mathcal N)
 =1-\frac{(dm)^2}{\operatorname{Tr}\omega^{-1}}.
 \quad}
\end{equation}
If $J$ is singular, both coefficients equal one.
The same values hold for every metric and quasi-entropy proved
exact in Theorems~\ref{r10q:regular-metrics} and
\ref{r11q:endpoint-exact} and
Corollaries~\ref{r10q:regular-quasi} and
\ref{r11q:endpoint-quasi}, and for all the Petz R\'enyi
orders in Theorem~\ref{r10q:renyi-exact}.
The common reference bound remains $d^2$.
In the singular case, the value one holds for every Petz
monotone metric and every nonaffine operator-convex Petz
quasi-entropy, by Theorem~\ref{r11q:all-metric-strictness}
and Corollary~\ref{r11q:all-quasi-strictness}.
\end{theorem}
\begin{proof}
Covariance is equivalent to commutation of $J$ with
$V_g\otimes\overline{U_g}$.
For $J>0$, its inverse has the same commutation property.
Its partial traces therefore commute with the respective
irreducible representations.  Schur's lemma makes them scalar,
and their full traces fix the scalar factors appearing in
Lemma~\ref{r11q:balanced-inverse}.  That lemma and
Theorem~\ref{r9cq:exact} prove
\eqref{r11q:covariant-coefficient}.

For singular $J$, its support is invariant under
$V_g\otimes\overline{U_g}$.  The rectangular support
$K=\{b:b\otimes A\subseteq\operatorname{supp}J\}$ is then
$V_g$-invariant: for $b\in K$ and $a\in A$,
\[
 V_gb\otimes a
 =(V_g\otimes\overline{U_g})
       (b\otimes\overline{U_g}^{\,*}a)
 \in\operatorname{supp}J.
\]
Output irreducibility makes $K$ either zero or all of $B$.
The latter would make $J$ faithful, so $K=0$.
The exact Choi theorem gives coefficient one.
The other assertions follow from their stated exact-coefficient
theorems.  If $d=1$ or $m=1$, covariance and trace preservation
force the nonsingular constant-channel case, with value zero.
\end{proof}

The spectral quantity in \eqref{r11q:covariant-coefficient}
depends only on the eigenvalues of the normalized Choi state.
The channel need not be a mixture of an orthonormal unitary
error basis, and the input and output dimensions need not agree.
The standard covariant-channel structure is prior work;
the conclusion here is its exact complete and conditional
contraction coefficient.
Ordinary metric and quasi-entropy coefficients for unital
qubit channels were computed in \cite[Theorem~6.1]{R7HR},
and Weyl-covariant comparison results appear in
\cite[Section~8.1]{R6HRF}.  The reference systems and marginal
constraints in the present formulas are therefore part of the
statement, not optional changes of convention.

\begin{corollary}[All irreducible $SU(2)$ channels]\label{index:corollary-1021}
\label{r11q:spin-coefficient}
Let the input and output carry spins $j$ and $k$, of dimensions
$d=2j+1$ and $m=2k+1$.  The normalized Choi state of an
$SU(2)$-covariant channel has the decomposition
\[
 \omega=\sum_{\ell=|j-k|}^{j+k}
             \frac{p_\ell}{2\ell+1}\Pi_\ell,
 \qquad p_\ell\ge0,\qquad\sum_\ell p_\ell=1,
\]
where $\Pi_\ell$ is the spin-$\ell$ projection in
$V_k\otimes\overline{U_j}$ and the index increases by one.
If every $p_\ell>0$, then
\begin{equation}\label{r11q:spin-formula}
 \eta_{\rm c}=\eta_\Delta
 =1-\frac{[(2j+1)(2k+1)]^2}
              {\displaystyle\sum_{\ell=|j-k|}^{j+k}
                    (2\ell+1)^2/p_\ell}.
\end{equation}
If any $p_\ell$ vanishes, the value is one.
\end{corollary}
\begin{proof}
The multiplicity-free Clebsch--Gordan decomposition gives the
displayed form by Schur's lemma.  Conversely, each such positive
operator has trace one and scalar input marginal, hence input
marginal $I_A/d$; it is the normalized Choi state of a channel.
This simplex description is standard
\cite[Section~1]{R11AschieriRubaSolovej}.
The inverse trace is $\sum_\ell(2\ell+1)^2/p_\ell$.
Apply Theorem~\ref{r11q:irreducible-covariance}.
\end{proof}

\begin{corollary}[Transpose-depolarizing channels]\label{index:corollary-1022}
\label{r11q:transpose-depolarizing}
For $d\ge2$ and
$-1/(d-1)\le t\le1/(d+1)$, set
\[
 \mathcal T_t(X)
   =tX^{\mathsf T}+(1-t)\operatorname{Tr}(X)I_d/d.
\]
Then
\begin{equation}\label{r11q:transpose-formula}
 \boxed{\qquad
 \eta_{\rm c}(\mathcal T_t)=\eta_\Delta(\mathcal T_t)
       =\frac{(d^2-1)t^2}{1-2t}.
 \qquad}
\end{equation}
\end{corollary}
\begin{proof}
This established channel family and its covariance are studied
in \cite{R11DattaHolevoSuhov}.
For completeness, its Choi operator is
$J_t=tF+(1-t)I_{d^2}/d$, where $F$ interchanges the two
tensor factors.  Its eigenvalues on the symmetric and
antisymmetric subspaces are
\[
 \lambda_+=\frac{1+(d-1)t}{d},\quad
       \text{multiplicity }\frac{d(d+1)}2,
 \qquad
 \lambda_-=\frac{1-(d+1)t}{d},\quad
       \text{multiplicity }\frac{d(d-1)}2.
\]
These eigenvalues prove the stated completely positive range.
The covariance relation holds with $V_U=\overline U$.
In the interior, substituting these eigenvalues into
\eqref{r11q:spectral-deficit} gives
\[
 \Theta(\mathcal T_t)
   =\frac{[1+(d-1)t][1-(d+1)t]}{1-2t}
   =1-\frac{(d^2-1)t^2}{1-2t}.
\]
The denominator is positive throughout the interval.
At the lower endpoint $\lambda_+=0$, while
$\lambda_-=2/(d-1)>0$; at the upper endpoint
$\lambda_-=0$, while $\lambda_+=2/(d+1)>0$.
Both are singular covariant channels, so their coefficient is
one.  Formula \eqref{r11q:transpose-formula} gives one at both
endpoints as well.  At $t=0$ the channel is constant and the
coefficient is zero.
\end{proof}

\begin{corollary}[Noise around a balanced Choi projection]\label{index:corollary-1023}
\label{r11q:balanced-projection}
Let $P$ be a projection of rank $1\le r<n=dm$ in $B\otimes A$
with
\[
 \operatorname{Tr}_B P=(r/d)I_A,
 \qquad \operatorname{Tr}_A P=(r/m)I_B.
\]
Let $\mathcal N_0$ have Choi operator $(d/r)P$, and define
\[
 \mathcal N_t=t\mathcal N_0
       +(1-t)\operatorname{Tr}(\,\cdot\,)I_B/m.
\]
Its completely positive range is
$-r/(n-r)\le t\le1$, and throughout this interval
\begin{equation}\label{r11q:projection-formula}
 \eta_{\rm c}(\mathcal N_t)=\eta_\Delta(\mathcal N_t)
 =\frac{(n-r)t^2}{r+(n-2r)t}.
\end{equation}
\end{corollary}
\begin{proof}
The normalized Choi state is
$\omega_t=tP/r+(1-t)I_n/n$.
Its two eigenvalues are
$[r+(n-r)t]/(nr)$ on $P$ and $(1-t)/n$ on $I-P$,
giving the stated interval.  In its interior, its inverse is
a linear combination of $I$ and $P$, so both inverse marginals
are scalar.  Lemma~\ref{r11q:balanced-inverse} yields
\[
 \Theta(\mathcal N_t)
 =\frac{(1-t)[r+(n-r)t]}{r+(n-2r)t}.
\]
The denominator is positive on the whole interval: its endpoint
values are $r^2/(n-r)>0$ and $n-r>0$.

At $t=1$, the support is $\operatorname{ran}P$.
If a unit vector $b$ belonged to its rectangular support, then
$P(b\otimes a)=b\otimes a$ for every $a\in A$, giving
$\langle b,\operatorname{Tr}_A P\,b\rangle=d$.
This contradicts $r/m<d$.  Thus $K=0$.
At the lower endpoint the same argument applies to $I-P$,
whose output marginal is $(n-r)I_B/m<dI_B$.
Both endpoint coefficients are one, in agreement with
\eqref{r11q:projection-formula}.
\end{proof}

For example, the Landau--Streater channel on spin $j>0$,
$d=2j+1$, is
\[
 \mathcal L_j(X)=\frac1{j(j+1)}
                    \sum_{a=1}^3 J_aXJ_a.
\]
The generator identities
$\sum_aJ_a^2=j(j+1)I$ and
$\operatorname{Tr}J_aJ_b=dj(j+1)\delta_{ab}/3$
make its Choi operator $(d/3)P$ for a rank-three balanced
projection.  The model and its covariance are established in
\cite{R11FilippovKuzhamuratova}.
Consequently, for $d\ge2$ and
$-3/(d^2-3)\le t\le1$,
\[
 \eta_{\rm c}\bigl(t\mathcal L_j+(1-t)\mathcal R_{I/d}\bigr)
 =\eta_\Delta\bigl(t\mathcal L_j+(1-t)\mathcal R_{I/d}\bigr)
 =\frac{(d^2-3)t^2}{3+(d^2-6)t}.
\]

\subsection{Noise generators and the order at which strict contraction begins}
\label{r8dyn:section}

The exact coefficient distinguishes loss of information under a single
noise step from convergence under repeated steps. A missing error label
forces complete coefficient one even when the channel has a unique
faithful stationary state and converges to it. For example,
\[
 \mathcal T(X)=\tfrac13(X+\mathsf X X\mathsf X+\mathsf Z X\mathsf Z)
\]
on a qubit, where $\mathsf X,\mathsf Z$ are the Pauli matrices,
has eigenvalues $1,1/3,-1/3,1/3$ on the Pauli operator basis.
Its powers converge to the completely depolarizing channel, but
Theorem~\ref{r8audit:exact} gives
$\eta_{\rm c}(\mathcal T)=\eta_\Delta(\mathcal T)=1$.
The two-step error distribution has full support, so the second
iterate does contract strictly.

Let $S\subset G\setminus\{e\}$ be a generating set of a nice-error-basis
index group, with rates $\gamma_a>0$, and let
\[
 \mathcal L=\sum_{a\in S}\gamma_a(\operatorname{Ad}_{U_a}-\mathrm{id}),
 \qquad \mathcal T_t=e^{t\mathcal L}.
\]
For $g\in G$, let $\ell(g)$ be the shortest length of a word in $S$
whose ordered product is $g$, with $\ell(e)=0$. Put
$D=\max_g\ell(g)$ and, for $g\ne e$,
\[
 c_g=\frac1{\ell(g)!}
       \sum_{\substack{a_1,\ldots,a_{\ell(g)}\in S\\
                       a_1\cdots a_{\ell(g)}=g}}
                  \gamma_{a_1}\cdots\gamma_{a_{\ell(g)}}.
\]
Set $c_e=1$. Every $c_g$ is positive.

\begin{corollary}[Cayley-distance onset of complete contraction]\label{index:corollary-1024}
\label{r8dyn:onset}
For every $t>0$, $\eta_{\rm c}(\mathcal T_t)=\eta_\Delta(\mathcal T_t)<1$.
As $t\downarrow0$, with $n=d^2$,
\begin{equation}\label{r8dyn:asymptotic}
 1-\eta_{\rm c}(\mathcal T_t)
 =\frac{n^2}{\displaystyle\sum_{\ell(g)=D}c_g^{-1}}\,t^D
     +O(t^{D+1}).
\end{equation}
If $S$ does not generate $G$, the coefficient is one for every finite
$t\ge0$. These conclusions also hold for the conditional coefficient.
\end{corollary}
\begin{proof}
The exponential of the generator is a convex combination of the
conjugations $\operatorname{Ad}_{U_g}$, with error distribution
\[
 p_t(g)=e^{-\lambda t}
   \sum_{j\ge0}\frac{t^j}{j!}
     \sum_{\substack{a_1,\ldots,a_j\in S\\a_1\cdots a_j=g}}
             \gamma_{a_1}\cdots\gamma_{a_j},
 \qquad \lambda=\sum_{a\in S}\gamma_a.
\]
All terms are nonnegative. A finite group's semigroup generated by $S$
is its generated subgroup. Thus all $p_t(g)$ are positive for $t>0$
exactly when $S$ generates $G$. In that case
$p_t(g)=c_gt^{\ell(g)}+O(t^{\ell(g)+1})$.
The reciprocal sum in Theorem~\ref{r8audit:exact} is therefore
\[
 \sum_g p_t(g)^{-1}
 =t^{-D}\left(\sum_{\ell(g)=D}c_g^{-1}+O(t)\right),
\]
which proves the formula. If the generated subgroup is proper, every
error distribution has a zero entry and the coefficient is one.
\end{proof}

For independent qubit bit and phase noise,
\[
 \mathcal L=\gamma_x(\operatorname{Ad}_{\mathsf X}-\mathrm{id})
           +\gamma_z(\operatorname{Ad}_{\mathsf Z}-\mathrm{id}),
 \qquad \gamma_x,\gamma_z>0,
\]
the parity distributions factor. Writing
$a=e^{-2\gamma_x t}$ and $b=e^{-2\gamma_z t}$, the four error
probabilities are $(1\pm a)(1\pm b)/4$. Hence
\begin{equation}\label{r8dyn:bit-phase}
 \boxed{\quad
 1-\eta_{\rm c}(\mathcal T_t)
 =(1-e^{-4\gamma_x t})(1-e^{-4\gamma_z t})
 =16\gamma_x\gamma_z t^2+O(t^3).
 \quad}
\end{equation}
Although every positive-time channel contracts strictly, there is
no $c>0$ such that $\eta_{\rm c}(\mathcal T_t)\le e^{-ct}$ for all
$t\ge0$: the left side has zero right derivative at zero.
This assertion concerns two jointly evolving comparison states and
the complete coefficient used here. It does not concern entropy
relative to a fixed stationary state.

\begin{research}\label{index:research-1002}
Does the Choi variational principle extend to normal channels between semifinite von Neumann algebras under an energy constraint, with convergence of the finite-dimensional optima?
\end{research}

\section{The exact uniform contraction rate of a Lindblad generator}
\label{r15d:rate-section}

Let $A=\mathbb C^d$, $d\ge2$, and write a Schr\"odinger-picture
Lindblad generator in the standard form
\cite{R12GKS,R12Lindblad} as
\[
 \mathcal L(X)=-i[H,X]
   +\sum_{j=1}^s\left(L_jXL_j^*
               -\tfrac12\{L_j^*L_j,X\}\right).
\]
Put $\mathcal N_t=e^{t\mathcal L}$.  The uniform rate is
\begin{equation}\label{r15d:rate-definition}
 \gamma_{\rm c}(\mathcal L)
 =\sup\{\gamma\ge0:\eta_{\rm c}(\mathcal N_t)
                         \le e^{-\gamma t}\text{ for every }t\ge0\}.
\end{equation}
Both state arguments and all finite quantum references are optimized
in $\eta_{\rm c}$.  Thus this is a two-state contraction rate, rather
than an entropy-to-equilibrium logarithmic Sobolev constant.
For comparison, complete logarithmic Sobolev inequalities control
the entropy relative to a fixed conditional expectation
\cite{R14GaoRouze,R12GaoJungeLaRacuenteLi}.  Short-time failure
and later exponential decay in a Hamiltonian-coupled unital setting
are studied in \cite[Proposition~1.1 and Theorem~1.2]{R15LaRacuente}.

Let $|\Omega\rangle=\sum_a|a,a\rangle$ and
\[
 P=I-|\Omega\rangle\langle\Omega|/d,\qquad
 C=PJ(\mathcal L)P\succeq0,\qquad
 \mathcal W=\operatorname{span}\{I,L_1,\ldots,L_s\}.
\]
Here $J$ uses the unnormalized output--input Choi convention.
Equivalently, if $V_j=L_j-\operatorname{Tr}(L_j)I/d$, then
$C=\sum_j|V_j\rangle\!\rangle\langle\!\langle V_j|$ and
$\operatorname{vec}\mathcal W=\mathbb C\Omega\oplus\operatorname{ran}C$.
Define the first-order row support
\begin{equation}\label{r15d:first-row}
 K_1=\{b\in A:b\otimes A\subseteq\operatorname{vec}\mathcal W\}.
\end{equation}
When $K_1\ne0$, set
\begin{equation}\label{r15d:rate-functional}
 M_1=\left.(P_{K_1}\otimes I)C^+(P_{K_1}\otimes I)
                                                   \right|_{K_1\otimes A},
 \qquad
 \mathfrak g(C)=\min_{\pi\in\mathcal D(A)}
   \operatorname{Tr}_{K_1}
       \left(\operatorname{Tr}_A[M_1(I\otimes\pi)]\right)^{-1}.
\end{equation}
If $K_1=0$, set $\mathfrak g(C)=0$.

\begin{theorem}[Exact generator rate]\label{index:theorem-1018}\label{r15d:exact-rate}
For every finite-dimensional Lindblad generator,
\begin{equation}\label{r15d:exact-rate-formula}
 \boxed{\quad
 \gamma_{\rm c}(\mathcal L)
 =\lim_{t\downarrow0}\frac{1-\eta_{\rm c}(e^{t\mathcal L})}{t}
 =\mathfrak g(C).
 \quad}
\end{equation}
The same rate and derivative hold for the conditional
relative-entropy coefficient and for every contraction coefficient
proved in this paper to equal $1-\Theta$ at each fixed channel.
The rate is positive exactly when $K_1\ne0$.

In particular, the optimal rate depends only on the conditional
Choi matrix $C$.  Adding an arbitrary Hamiltonian commutator does
not change it.  No faithful stationary state, detailed balance,
or primitivity assumption is needed.

When $K_1\ne0$, the reciprocal formula is
\begin{equation}\label{r15d:rate-radius}
 \mathfrak g(C)^{-1}
 =\min_{\tau\in\mathcal D(K_1)}
   \left\|\operatorname{Tr}_{\rm out}
           [C^+(\tau^2\otimes I)]\right\|_\infty.
\end{equation}
Consequently \eqref{r15d:rate-functional} is a finite semidefinite
program: writing $S_\pi=\operatorname{Tr}_A[M_1(I\otimes\pi)]$,
minimize $\operatorname{Tr}Z$ under
\begin{equation}\label{r15d:rate-sdp}
 \pi\succeq0,\quad\operatorname{Tr}\pi=1,\qquad
 \begin{pmatrix}S_\pi&I_{K_1}\\I_{K_1}&Z\end{pmatrix}\succeq0.
\end{equation}
\end{theorem}

The theorem replaces the dimension-dependent comparison between
the optimal rate and infinitesimal positive reset minorization by
an exact value.  Its proof also gives an optimal operator inequality.
The gradient form is the standard carr\'e du champ; see, for example,
\cite[Section~3]{R15MunchWirthZhang}.  We use the convention without
a factor $1/2$:
\begin{equation}\label{r15d:gradient-form}
 \Gamma_{\mathcal L}(Y)
 =\mathcal L^*(Y^*Y)-\mathcal L^*(Y^*)Y-Y^*\mathcal L^*(Y)
 =\sum_j[L_j,Y]^*[L_j,Y].
\end{equation}

\begin{theorem}[An optimal common variance center]\label{index:theorem-1019}
\label{r15d:optimal-center}
If $K_1\ne0$, an optimizer $\tau_*$ in
\eqref{r15d:rate-radius} satisfies, for every finite $Q$ and
every complex operator $Y$ on $A\otimes Q$,
\begin{equation}\label{r15d:complete-gradient-gap}
 (\Gamma_{\mathcal L}\otimes\operatorname{id}_Q)(Y)
 \succeq\mathfrak g(C)
    (Y-I_A\otimes E_{\tau_*}(Y))^*
    (Y-I_A\otimes E_{\tau_*}(Y)),
\end{equation}
where $E_\tau=\operatorname{Tr}_A[(\tau\otimes I_Q)\,\cdot]$.
More explicitly, the left side denotes
$\sum_j[L_j\otimes I_Q,Y]^*[L_j\otimes I_Q,Y]$.
The constant $\mathfrak g(C)$ is the largest possible constant
in such an inequality, even if one is allowed to choose a different
density operator as its common center.
\end{theorem}

\subsection{The finite frame and the variance flow}

First, $S_\pi$ in \eqref{r15d:rate-functional} is positive
definite for every density operator $\pi$, including singular ones.
Indeed, for $b\in K_1$ and $a\ne0$, the vector $b\otimes a$
lies in $\mathbb C\Omega\oplus\operatorname{ran}C$.
If its $C^+$ quadratic form vanishes, it is a multiple of
$\Omega$.  A nonzero product vector cannot be such a multiple
when $d\ge2$.  Applying this to an eigenvector in the support of
$\pi$ proves strict positivity.  Compactness gives a uniform
positive lower bound for $S_\pi$.
The proof of the reverse-radius duality in
Lemma~\ref{r9cq:dual} now applies verbatim, since it only uses
this positivity, linearity in $\pi$, and the derivative of
$\operatorname{Tr}S_\pi^{-1}$.  It proves
\eqref{r15d:rate-radius} and \eqref{r15d:rate-sdp}.
Both optimizers exist and $0<\mathfrak g(C)<\infty$.

Fix $\tau\in\mathcal D(K_1)$ and define matrices $A_j$ by
\begin{equation}\label{r15d:auxiliary-jumps}
 |A_j\rangle\!\rangle
       =(\tau\otimes I)C^+|V_j\rangle\!\rangle,
 \qquad q_\tau=\left\|\sum_jA_j^*A_j\right\|_\infty.
\end{equation}
The row-support condition implies
$P(\tau\otimes I)=\Pi_C(\tau\otimes I)$, where $\Pi_C$
projects onto $\operatorname{ran}C$.  Taking adjoints gives
$(\tau\otimes I)P=(\tau\otimes I)\Pi_C$.
Therefore
\begin{equation}\label{r15d:frame-identity}
 \sum_j|A_j\rangle\!\rangle\langle\!\langle V_j|
 =(\tau\otimes I)P
 =\tau\otimes I-|\tau\rangle\!\rangle
                         \langle\!\langle I|/d.
\end{equation}
Reading entries in the output--input convention yields
\[
 \sum_jV_j^*YA_j=\operatorname{Tr}(\tau Y)I-Y\tau/d,
 \qquad
 \sum_jV_j^*A_j=I-\tau/d.
\]
Subtracting $Y$ times the second identity from the first gives
\begin{equation}\label{r15d:commutator-factorization}
 \sum_j[V_j^*,Y]A_j=\operatorname{Tr}(\tau Y)I-Y.
\end{equation}
The same identity holds after every reference amplification,
with the scalar center replaced by $I_A\otimes E_\tau(Y)$.
The column formed by the $A_j$ has squared norm $q_\tau$.
Operator Cauchy--Schwarz in \eqref{r15d:commutator-factorization},
followed by replacing $Y$ by $Y^*$, proves
\eqref{r15d:complete-gradient-gap} with constant $q_\tau^{-1}$.
The trace removed in $V_j$ does not affect commutators.
Finally vectorization gives
\[
 \sum_j A_j^*A_j
 =\left(\operatorname{Tr}_{\rm out}
       [(\tau\otimes I)C^+(\tau\otimes I)]\right)^{\mathsf T}.
\]
Partial-trace cyclicity and invariance of the norm under transpose
identify $q_\tau$ with the objective in
\eqref{r15d:rate-radius}.  Choosing $\tau_*$ proves the asserted
gradient inequality.

Here is the passage to contraction, including the reference
conditional subtraction.  For a faithful operator $R$ on
$A\otimes Q$ define
\[
 \operatorname{Var}_R(Y)
 =\min_Z\operatorname{Tr}R(Y-I_A\otimes Z)^*(Y-I_A\otimes Z).
\]
Fix $t>0$, put $R_s=(\mathcal N_s\otimes\operatorname{id})(R)$
and $Y_s=(\mathcal N_{t-s}^*\otimes\operatorname{id})(Y)$,
and let $a(s)=\operatorname{Var}_{R_s}(Y_s)$.
The retained marginal $R_Q$ is constant in $s$.  Moreover all
cross terms containing $I_A\otimes Z$ are independent of $s$,
by the reference bimodule identity.  Thus the minimized mean
subtracted from $\operatorname{Tr}R_sY_s^*Y_s$ is constant, and
\begin{align*}
 a'(s)
 &=\operatorname{Tr}R_s
           (\Gamma_{\mathcal L}\otimes\operatorname{id})(Y_s)\\
 &\ge\mathfrak g(C)\operatorname{Tr}R_s
       (Y_s-I\otimes E_{\tau_*}(Y_s))^*
       (Y_s-I\otimes E_{\tau_*}(Y_s))
 \ge\mathfrak g(C)a(s).
\end{align*}
Consequently
\begin{equation}\label{r15d:variance-contraction}
 \operatorname{Var}_{R}
       ((\mathcal N_t^*\otimes\operatorname{id})(Y))
 \le e^{-t\mathfrak g(C)}
       \operatorname{Var}_{(\mathcal N_t\otimes\operatorname{id})(R)}(Y).
\end{equation}
Duality on the quotient by $I_A\otimes\mathcal L(Q)$ gives,
for every Hermitian $X$ with $\operatorname{Tr}_A X=0$,
\[
 \operatorname{Tr}
   [((\mathcal N_t\otimes\operatorname{id})(X))^2
                    ((\mathcal N_t\otimes\operatorname{id})(R))^{-1}]
 \le e^{-t\mathfrak g(C)}\operatorname{Tr}(X^2R^{-1}).
\]
This is the complete RLD-metric contraction inequality.  Its
coefficient equals the complete relative-entropy coefficient by
Corollary~\ref{r11q:adjoint-metrics}.  Therefore
\begin{equation}\label{r15d:rate-lower}
 \eta_{\rm c}(e^{t\mathcal L})\le e^{-t\mathfrak g(C)},
 \qquad \gamma_{\rm c}(\mathcal L)\ge\mathfrak g(C).
\end{equation}
The same argument shows that any constant in
\eqref{r15d:complete-gradient-gap}, with any fixed density
operator as center, is bounded above by
$\gamma_{\rm c}(\mathcal L)$.

\subsection{A matching infinitesimal upper bound}

Write $J_t=J(e^{t\mathcal L})$ and
$\theta_t=\Theta(e^{t\mathcal L})=1-\eta_{\rm c}(e^{t\mathcal L})$.
The expansion at the identity gives
\begin{equation}\label{r15d:conditional-choi-limit}
                 t^{-1}P J_tP\longrightarrow C.
\end{equation}
Suppose $t_n\downarrow0$ and $\theta_{t_n}/t_n$ is bounded
away from zero.  At these times choose an optimal density
operator $\tau_n$ in the channel reverse-radius formula
\eqref{r9cq:radius}, supported on the rectangular support of
$J_{t_n}$.  Put
\[
 B_n=\tau_n\otimes I,\qquad F_n=t_n B_nJ_{t_n}^+B_n.
\]
Then $F_n\succeq0$ and
\[
 \|\operatorname{Tr}_{\rm out}F_n\|_\infty=t_n/\theta_{t_n},
 \qquad\operatorname{Tr}F_n\le d\,t_n/\theta_{t_n}.
\]
After taking a subsequence, $\tau_n\to\tau$ and $F_n\to F$.
The range condition and generalized Schur complement give
\[
 \begin{pmatrix}J_{t_n}/t_n&B_n\\B_n&F_n\end{pmatrix}\succeq0.
\]
Compressing the first diagonal block by $P$ and using
\eqref{r15d:conditional-choi-limit} proves
\begin{equation}\label{r15d:limiting-block}
 \begin{pmatrix}C&P(\tau\otimes I)\\
                 (\tau\otimes I)P&F\end{pmatrix}\succeq0.
\end{equation}
In particular,
$\operatorname{ran}P(\tau\otimes I)\subseteq\operatorname{ran}C$.
This is precisely $\operatorname{supp}\tau\subseteq K_1$.
The other Schur-complement conclusion is
\[
                   F\succeq(\tau\otimes I)C^+(\tau\otimes I).
\]
It follows that
\begin{equation}\label{r15d:rate-upper}
 \liminf_n\frac{t_n}{\theta_{t_n}}
 \ge\left\|\operatorname{Tr}_{\rm out}
             [C^+(\tau^2\otimes I)]\right\|_\infty
 \ge\mathfrak g(C)^{-1}
\end{equation}
when $K_1\ne0$.  The positive lower bound from
\eqref{r15d:rate-lower} applies for all sufficiently small $t$,
so \eqref{r15d:rate-upper} and
$\theta_t\ge1-e^{-t\mathfrak g(C)}$ prove
$\theta_t/t\to\mathfrak g(C)$.
Every admissible rate in \eqref{r15d:rate-definition} is at most
this derivative.  This proves Theorem~\ref{r15d:exact-rate} and
the optimality assertion in Theorem~\ref{r15d:optimal-center}.

If $K_1=0$, the same compactness argument shows that no sequence
can have $\theta_t/t$ bounded away from zero: it would produce
a density operator supported on $K_1$ in
\eqref{r15d:limiting-block}.  Hence $\theta_t/t\to0$, and the
uniform rate is zero.  This also proves the zero case directly,
without using the higher-order noise-depth theorem.

\subsection{Noise comparison and time-dependent evolution}

\begin{corollary}[Homogeneity, superadditivity, and Hamiltonian invariance]\label{index:corollary-1025}
\label{r15d:rate-structure}
For Lindblad generators on the same matrix algebra and $a\ge0$,
\[
 \gamma_{\rm c}(a\mathcal L)=a\gamma_{\rm c}(\mathcal L),\qquad
 \gamma_{\rm c}(\mathcal L_1+\mathcal L_2)
       \ge\gamma_{\rm c}(\mathcal L_1)+\gamma_{\rm c}(\mathcal L_2).
\]
As a function of the positive conditional Choi matrix, the rate
is therefore positively homogeneous and concave.  In particular,
$C_1\succeq C_2$ implies $\mathfrak g(C_1)\ge\mathfrak g(C_2)$.
All these statements allow arbitrary Hamiltonian parts.
\end{corollary}
\begin{proof}
Homogeneity follows by time rescaling, and Hamiltonian invariance
has already been proved.  For the sum, add the two gradient
inequalities after taking the variance in an arbitrary faithful
state and reference.  Each centered square is at least its
minimum over reference centers, so the variance-flow proof gives
the sum of the two rates.  This proves superadditivity and hence
concavity.  Every positive matrix supported on $\Omega^\perp$
is the conditional Choi matrix of a Lindblad dissipator, by a
vector decomposition into traceless jumps.  Apply superadditivity
to $C_1=C_2+(C_1-C_2)$ for monotonicity.
\end{proof}

\begin{corollary}[A rate bound along a varying Lindblad evolution]\label{index:corollary-1026}
\label{r15d:nonautonomous}
Let $\mathcal L_s$ be a piecewise continuous family of bounded
finite-dimensional Lindblad generators, and let
$\mathcal U_{t,u}$ be its propagator from $u$ to $t$.
Then
\begin{equation}\label{r15d:nonautonomous-bound}
 \eta_{\rm c}(\mathcal U_{t,u})
 \le\exp\!\left[-\int_u^t\mathfrak g(C_s)\,ds\right],
 \qquad C_s=PJ(\mathcal L_s)P.
\end{equation}
This is a certified bound for the propagator, not an assertion
that its right side is the exact finite-time coefficient.
\end{corollary}
\begin{proof}
Use $R_s=\mathcal U_{s,u}(R)$ and
$Y_s=\mathcal U_{t,s}^*(Y)$ in the variance-flow proof.
The reference mean again remains constant, and the pointwise
gradient inequality gives
$a'(s)\ge\mathfrak g(C_s)a(s)$ almost everywhere.
Integrating and applying RLD duality gives the result.
The case $\mathfrak g(C_s)=0$ uses the ordinary gradient
positivity and needs no choice of a center.  The function
$\mathfrak g$ is measurable directly from its finite matrix
optimization on the finitely many support-rank strata.
\end{proof}

The new constant is compatible with the complete noise-depth
theorem: it is positive exactly at depth one.  Hamiltonian
coupling can change whether higher-order strict contraction
appears and can change that higher order, while leaving the
optimal uniform exponential rate unchanged.  No corresponding
identity for a fixed-point logarithmic Sobolev constant is asserted.

\section{The exact max-relative-entropy rate of a generator}
\label{r15m:sec:rate}

Use the Lindblad notation of Section~\ref{r15d:rate-section}:
$J_t=J(e^{t\mathcal L})$, $P=I-|\Omega\rangle\langle\Omega|/d$,
and $C=PJ(\mathcal L)P\succeq0$.  Define
\begin{equation}\label{r15m:eq:uniform-rate}
 \gamma_{\max}(\mathcal L)
  =\sup\{\gamma\geq0:\eta_{\rm c}^{\max}(e^{t\mathcal L})
                         \leq e^{-\gamma t}\text{ for all }t\geq0\}.
\end{equation}
The complete and conditional max-relative-entropy coefficients
coincide by Theorem~\ref{r15q:max-exact}, so either may be used.

\begin{theorem}[An infinitesimal order-interval program]\label{index:theorem-1020}
\label{r15m:thm:exact-rate}
For every Lindblad generator on $\mathcal L(\mathbb C^d)$,
$d\geq2$,
\begin{align}
 \gamma_{\max}(\mathcal L)
 &=\lim_{t\downarrow0}\frac{\kappa(e^{t\mathcal L})}{t}
       =\mathfrak h(C),\label{r15m:eq:rate}\\
 \mathfrak h(C)
 &=\max_{\substack{c\geq0,\ Z\succeq0}}
  \left\{c:
   c|\Omega\rangle\langle\Omega|\preceq Z\otimes I,
   \ P(Z\otimes I)P\preceq C\right\}.
       \label{r15m:eq:program}
\end{align}
This is a finite semidefinite program.  Its value is positive
if and only if $C$ is positive definite on $\Omega^\perp$.
It depends only on $C$, and adding an arbitrary Hamiltonian
commutator leaves it unchanged.

When $C|_{\Omega^\perp}>0$, one also has
\begin{equation}\label{r15m:eq:harmonic-program}
 \mathfrak h(C)=
 \max_{\substack{Z>0\\P(Z\otimes I)P\preceq C}}
                  \frac{1}{\operatorname{Tr}Z^{-1}}.
\end{equation}
The function $\mathfrak h$ is positively homogeneous, concave,
and monotone in the positive order on conditional Choi matrices.
\end{theorem}

\begin{proof}
The feasible set in \eqref{r15m:eq:program} contains $(0,0)$.
Taking traces of the second inequality gives
\begin{equation}\label{r15m:eq:trace-bound}
 \left(d-\frac1d\right)\operatorname{Tr}Z
   =\operatorname{Tr}\bigl(P(Z\otimes I)P\bigr)
   \leq\operatorname{Tr}C.
\end{equation}
The first inequality also gives $c\leq\operatorname{Tr}Z$.
Thus its feasible set is compact, and the maximum is attained.

If $c>0$ is feasible, $\Omega$ belongs to the range of
$Z\otimes I$.  Its Schmidt rank is $d$, so $Z$ is invertible.
Therefore $P(Z\otimes I)P$ is positive definite on
$\Omega^\perp$, which forces the asserted positivity of $C$.
Conversely, if $C|_{\Omega^\perp}>0$, a sufficiently small
$Z=\varepsilon I$ satisfies the second inequality, and
$c=\varepsilon/d>0$ satisfies the first.
For $Z>0$, the rank-one Schur criterion says exactly that
\[
 c|\Omega\rangle\langle\Omega|\preceq Z\otimes I
 \quad\Longleftrightarrow\quad
 c\leq\langle\Omega|(Z^{-1}\otimes I)|\Omega\rangle^{-1}
   =(\operatorname{Tr}Z^{-1})^{-1}.
\]
This proves \eqref{r15m:eq:harmonic-program}.

Write $\kappa_t=\kappa(e^{t\mathcal L})$ and choose an optimal
$Y_t\succeq0$ in \eqref{r15q:kappa-sdp}.  The expansion
\begin{equation}\label{r15m:eq:choi-expansion}
 J_t=|\Omega\rangle\langle\Omega|+tJ(\mathcal L)+O(t^2),
 \qquad PJ_tP=tC+O(t^2),
\end{equation}
and $P(Y_t\otimes I)P\preceq PJ_tP$ show, by the same trace
calculation as \eqref{r15m:eq:trace-bound}, that
$\operatorname{Tr}Y_t=O(t)$.  Hence $Z_t=Y_t/t$ is bounded.
The inequalities also give $0\leq\kappa_t\leq\operatorname{Tr}Y_t$,
so $\kappa_t/t$ is bounded.  Along a subsequence attaining its
limsup, take limits $Z_t\to Z$ and $\kappa_t/t\to c$.
Dividing $\kappa_tJ_t\preceq Y_t\otimes I$ by $t$ and
compressing $Y_t\otimes I\preceq J_t$ by $P$ gives
\[
 c|\Omega\rangle\langle\Omega|\preceq Z\otimes I,
 \qquad P(Z\otimes I)P\preceq C.
\]
Thus $\limsup_{t\downarrow0}\kappa_t/t\leq\mathfrak h(C)$.
If $C$ is singular on $\Omega^\perp$, the right side is zero
and this already proves the derivative assertion.

Suppose now that $C|_{\Omega^\perp}>0$.  For any
$0<c<\mathfrak h(C)$, scale a positive optimizer $Z_*$ slightly
down and decrease its corresponding scalar if necessary, obtaining
$Z>0$ and a scalar still greater than $c$ with
\[
 P(Z\otimes I)P<C\text{ on }\Omega^\perp,
 \qquad Z\otimes I-c|\Omega\rangle\langle\Omega|>0.
\]
It follows from \eqref{r15m:eq:choi-expansion} that
$Z\otimes I-cJ_t>0$ for small $t$.
Relative to $\mathbb C\Omega\oplus\Omega^\perp$,
the upper-left block of $J_t-tZ\otimes I$ is $d+O(t)$,
the off-diagonal block is $O(t)$, and its lower-right block is
\[
       t\bigl(C-P(Z\otimes I)P\bigr)+O(t^2).
\]
The Schur complement is positive for small positive $t$.
Consequently
\[
          tcJ_t\preceq tZ\otimes I\preceq J_t,
\]
so $\kappa_t\geq tc$.
Letting $c\uparrow\mathfrak h(C)$ proves the derivative formula.

Complete max-relative-entropy contraction is submultiplicative
under composition: the reference marginal stays fixed at each
step.  The same conclusion for the conditional coefficient follows
by subtracting the same reference divergence throughout.
The semigroup law therefore gives, for each $t>0$ and integer $r$,
\[
 \eta_{\rm c}^{\max}(e^{t\mathcal L})
 \leq\bigl(1-\kappa(e^{(t/r)\mathcal L})\bigr)^r
 \longrightarrow e^{-t\mathfrak h(C)}.
\]
Every admissible rate in \eqref{r15m:eq:uniform-rate} is bounded
above by the derivative at zero.  This proves
\eqref{r15m:eq:rate}.
Hamiltonian invariance follows from the definition of $C$.
Finally, adding feasible pairs in \eqref{r15m:eq:program} proves
superadditivity in $C$, rescaling proves homogeneity, and these
give concavity.  Enlarging $C$ enlarges the feasible set and
proves monotonicity.
\end{proof}

\begin{corollary}[Two exact generator rates]\label{index:corollary-1027}
\label{r15m:cor:two-rates}
For every Lindblad generator on $\mathbb C^d$ with $d\ge2$,
\[
 0\leq\gamma_{\max}(\mathcal L)
          \leq\gamma_{\rm c}(\mathcal L).
\]
Their positivity conditions are respectively
\[
 \operatorname{span}\{I,L_1,\ldots,L_s\}=\mathcal L(A),
 \qquad
 K_1\ne0.
\]
For uniform reset at rate $r>0$,
$\mathcal L(X)=r(\operatorname{Tr}(X)I/d-X)$, the exact values are
\begin{equation}\label{r15m:eq:reset-rates}
              \gamma_{\max}=\frac r{d^2},\qquad
              \gamma_{\rm c}=\frac{d^2r}{d^2-1}.
\end{equation}
\end{corollary}
\begin{proof}
The inequality follows from $\kappa(\mathcal N)\leq\Theta(\mathcal N)$
in Corollary~\ref{r15q:max-products}, followed by the two derivative
formulas.  The first positivity criterion is equivalent to
$C|_{\Omega^\perp}>0$; the second is
Theorem~\ref{r15d:exact-rate}.
For uniform reset $C=(r/d)P$.  Averaging the program over
$U\otimes\overline U$ makes an optimal $Z$ scalar, and
\eqref{r15m:eq:harmonic-program} gives $r/d^2$.
For the entropy rate, the optimizer in
\eqref{r15d:rate-functional} is $\pi=I/d$ by unitary symmetry
and convexity.  Since $C^+=(d/r)P$,
\[
 \operatorname{Tr}_A[C^+(I\otimes I/d)]
       =\frac d r\left(1-\frac1{d^2}\right)I.
\]
Taking the trace of its inverse gives the second value.
\end{proof}

\section{Reset minorization and explicit semigroup families}
\label{r12d:section}

We use Schr\"odinger-picture generators: $\mathcal N_t=e^{t\mathcal L}$
is a quantum channel for $t\geq0$.  The complete coefficient in this
section optimizes both state arguments and keeps their reference
marginals equal.  In particular its uniform exponential rate is
different from a modified logarithmic Sobolev constant, whose second
argument is an invariant-state or conditional-expectation output.
The latter distinction is also explicit in
\cite{R12GaoJungeLaRacuenteLi}.  All identities below for
$\eta_{\rm c}$ hold for $\eta_\Delta$ by Theorem~\ref{r9cq:exact}.

\subsection{A generator criterion for a positive exponential rate}

Let $d\geq2$, $|\Omega\rangle=\sum_i|i,i\rangle$, and
\[
 P=I-\frac{|\Omega\rangle\langle\Omega|}{d},\qquad
 C_{\mathcal L}=P J(\mathcal L)P.
\]
The conditional Choi matrix $C_{\mathcal L}$ is positive
semidefinite.  Define the finite semidefinite program
\begin{equation}\label{r12d:kappa}
 \alpha_1(\mathcal L)=\max\{\operatorname{Tr}Z:
       Z\succeq0,\ C_{\mathcal L}\succeq P(Z\otimes I)P\}.
\end{equation}
Also put
\begin{equation}\label{r12d:rate-definition}
 \gamma_{\rm c}(\mathcal L)
 =\sup\{\gamma\geq0:
       \eta_{\rm c}(\mathcal N_t)\leq e^{-\gamma t}
       \text{ for every }t\geq0\}.
\end{equation}
The normalization assigns rate one to the generator
$\mathcal R_\tau-\mathrm{id}$ when $\tau$ is pure.

\begin{theorem}[Infinitesimal minorization and uniform contraction]\label{index:theorem-1021}
\label{r12d:generator}
For every finite-dimensional quantum Markov generator,
\begin{equation}\label{r12d:derivative-and-bounds}
 \lim_{t\downarrow0}\frac{\alpha_+(\mathcal N_t)}t
       =\alpha_1(\mathcal L),\qquad
 \alpha_1(\mathcal L)\leq\gamma_{\rm c}(\mathcal L)
       \leq d^2\alpha_1(\mathcal L).
\end{equation}
The following conditions are equivalent:
\begin{enumerate}
 \item $\gamma_{\rm c}(\mathcal L)>0$;
 \item $\alpha_1(\mathcal L)>0$;
 \item $\mathcal L=\mathcal L'+c(\mathcal R_\tau-\mathrm{id})$
       for a quantum Markov generator $\mathcal L'$, a density
       operator $\tau$, and $c>0$;
 \item the space
       $W=\mathbb C\Omega+\operatorname{ran}C_{\mathcal L}$
       contains $b\otimes\mathbb C^d$ for some nonzero $b$.
\end{enumerate}
Both constants in \eqref{r12d:derivative-and-bounds} are sharp in
each fixed dimension $d\geq2$.  The criterion is independent of
the Hamiltonian part of the generator.  In a Lindblad presentation
with jump operators $L_j$, one may write
$W=\operatorname{span}\{|I\rangle\!\rangle,
|L_j\rangle\!\rangle:j\}$.
\end{theorem}

\begin{proof}
We recall the finite-dimensional conditional Choi criterion in a
form that fixes all conventions.  A Hermiticity-preserving,
trace-annihilating map $\mathcal A$ is a Markov generator exactly
when $P J(\mathcal A)P\succeq0$.  This is the usual
Gorini--Kossakowski--Sudarshan--Lindblad criterion
\cite{R12GKS,R12Lindblad}.  It also follows directly here:
factor the compressed matrix as
$\sum_j|F_j\rangle\!\rangle\langle\!\langle F_j|$, with
$\operatorname{Tr}F_j=0$.  Subtracting the corresponding completely
positive map leaves a Choi matrix of the form
$|G\rangle\!\rangle\langle\Omega|+
|\Omega\rangle\langle\!\langle G|$, hence a map
$X\mapsto GX+XG^*$.  Trace annihilation gives
$G+G^*=-\sum_jF_j^*F_j$, and its remaining skew-adjoint part
is a Hamiltonian commutator.  Conversely every such presentation
has the stated positive compression.

The generator $X\mapsto\operatorname{Tr}(X)Z-
(\operatorname{Tr}Z)X$ has conditional Choi matrix
$P(Z\otimes I)P$.  Thus a feasible $Z$ in \eqref{r12d:kappa},
with $c=\operatorname{Tr}Z>0$, gives (iii), with $\tau=Z/c$.
The feasible set is closed and bounded, since
\[
 (d-d^{-1})\operatorname{Tr}Z
 =\operatorname{Tr}P(Z\otimes I)P
 \leq\operatorname{Tr}C_{\mathcal L}.
\]
In particular the maximum is attained.

Write $\mathcal N'_t=e^{t\mathcal L'}$.  Variation of constants,
using $\mathcal R_\tau\mathcal N_s=\mathcal R_\tau$, gives the
exact completely positive decomposition
\begin{equation}\label{r12d:reset-decomposition}
 \mathcal N_t=e^{-ct}\mathcal N'_t+
       c\int_0^t e^{-cu}\mathcal R_{\mathcal N'_u(\tau)}\,du.
\end{equation}
The second term is a replacer of total weight $1-e^{-ct}$.
Consequently
$\alpha_+(\mathcal N_t)\geq1-e^{-ct}$ and
$\eta_{\rm c}(\mathcal N_t)\leq1-\alpha_+(\mathcal N_t)
\leq e^{-ct}$.  Taking an optimizer proves the lower rate bound
and the lower derivative bound.

For the reverse derivative bound choose an optimal $Z_t\succeq0$
in $J(\mathcal N_t)\succeq Z_t\otimes I$, so that
$\operatorname{Tr}Z_t=\alpha_+(\mathcal N_t)$.  Compressing gives
\[
 tC_{\mathcal L}+O(t^2)\succeq P(Z_t\otimes I)P.
\]
The trace identity above makes $Z_t/t$ bounded.  Every subsequential
limit is feasible in \eqref{r12d:kappa}, so
$\limsup\alpha_+(\mathcal N_t)/t\leq\alpha_1(\mathcal L)$.
This proves the derivative identity.  If $\gamma$ is feasible in
\eqref{r12d:rate-definition}, the sharp channel comparison from
Theorem~\ref{r8qd:main} gives
\[
 1-e^{-\gamma t}\leq\Theta(\mathcal N_t)
       \leq d^2\alpha_+(\mathcal N_t).
\]
Division by $t$ proves $\gamma\leq d^2\alpha_1$.

A nonzero feasible $Z$ contains a positive multiple of
$|b\rangle\langle b|$ for some $b\ne0$.  Its compressed support
therefore gives
$P(b\otimes\mathbb C^d)\subseteq\operatorname{ran}C_{\mathcal L}$,
which is equivalent to (iv).  Conversely that inclusion permits
a sufficiently small positive multiple of the compressed
$|b\rangle\langle b|\otimes I$ to be dominated by
$C_{\mathcal L}$, proving feasibility.  Hamiltonian commutators
have zero conditional Choi compression, and projecting the jump
vectors gives the displayed description of $W$.

For sharpness of the lower constant, take a pure $\tau$ and
$\mathcal L=\mathcal R_\tau-\mathrm{id}$.  Its semigroup is
$e^{-t}\mathrm{id}+(1-e^{-t})\mathcal R_\tau$.  The rectangular
support in Theorem~\ref{r9cq:exact} is $\operatorname{supp}\tau$;
compression of the Choi pseudoinverse to this support is
$(1-e^{-t})^{-1}I_d$.  Thus
$\Theta=1-e^{-t}$, $\gamma_{\rm c}=1$, and $\alpha_1=1$.
For the last assertion about $\alpha_1$, positivity of
$P((\tau-Z)\otimes I)P$ forces $\tau-Z\succeq0$: test it on
$b\otimes a$ with $\langle\Omega,b\otimes a\rangle=0$,
choosing a nonzero $a$ for each $b$.  The upper constant is proved
by the Weyl generators in Corollary~\ref{r12d:all-jumps} below.
\end{proof}

\begin{corollary}[Product evolutions have zero uniform rate]\label{index:corollary-1028}
\label{r12d:product-zero}
Let $\mathcal N_t^{(1)},\ldots,\mathcal N_t^{(m)}$ be quantum
Markov semigroups on spaces of dimensions at least two, with
$m\geq2$.  Then
\[
 1-\eta_{\rm c}\left(\bigotimes_{j=1}^m\mathcal N_t^{(j)}\right)
       =O(t^m)\quad(t\downarrow0),
 \qquad \gamma_{\rm c}\left(\sum_j\mathcal L_j\right)=0.
\]
This includes products of primitive reversible depolarizing
semigroups, which have strict complete contraction at every
positive time and a positive spectral gap.
\end{corollary}
\begin{proof}
Theorem~\ref{r12d:generator} and
$\Theta\leq d^2\alpha_+$ give $\Theta(\mathcal N_t^{(j)})=O(t)$.
Multiply the deficits using Theorem~\ref{r9cq:product}.
A positive exponential rate would require a deficit at least
$1-e^{-\gamma t}$, which has a nonzero linear term.
\end{proof}

\subsection{Word distance governs the first contraction term}

Let $(U_g)_{g\in G}$ be a projective unitary representation of a
finite group of order $d^2$, with $U_e=I$ and
$\operatorname{Tr}(U_g^*U_h)=d\,\mathbf1_{g=h}$.  For a nonempty
set $S\subseteq G\setminus\{e\}$ and rates $r_s>0$, let
\begin{equation}\label{r12d:random-unitary-generator}
 \mathcal L(X)=\sum_{s\in S}r_s(U_sXU_s^*-X).
\end{equation}
Assume $S$ generates $G$.  Let $\ell(g)$ be the least length of
a word in $S$ equal to $g$, set $D=\max_g\ell(g)$, and define
\[
 a_g=\frac1{\ell(g)!}
       \sum_{s_1\cdots s_{\ell(g)}=g}\prod_jr_{s_j},
 \qquad a_e=1.
\]

\begin{theorem}[The noise-depth formula]\label{index:theorem-1022}\label{r12d:word-depth}
The channel $\mathcal N_t$ has positive error probabilities
$p_t(g)$ for every $t>0$, and
\begin{equation}\label{r12d:word-formula}
 \eta_{\rm c}(\mathcal N_t)
   =1-\frac{d^4}{\sum_{g\in G}p_t(g)^{-1}},\qquad
 1-\eta_{\rm c}(\mathcal N_t)
   =\frac{d^4}{\sum_{\ell(g)=D}a_g^{-1}}\,t^D+O(t^{D+1}).
\end{equation}
In particular $D\geq2$ implies $\gamma_{\rm c}=0$.
If $S$ generates a proper subgroup, the complete coefficient
is one at every time.
\end{theorem}
\begin{proof}
Put $R=\sum_s r_s$ and let $a=\sum_s r_s\delta_s$ in the group
algebra.  The projective phases cancel under conjugation, so
\[
 p_t(g)=e^{-Rt}\sum_{j=0}^\infty\frac{t^j}{j!}a^{*j}(g),
 \qquad \mathcal N_t=\sum_gp_t(g)\operatorname{Ad}(U_g).
\]
The first nonzero coefficient is $a_gt^{\ell(g)}$.
Apply the error-basis formula, then collect the leading terms of
the reciprocal sum.  A missing group element has zero weight for
every time, so the singular error-basis conclusion gives the
last assertion.
\end{proof}

\begin{corollary}[Sharp infinitesimal rate comparison]\label{index:corollary-1029}
\label{r12d:all-jumps}
For the $d$-dimensional Weyl error basis, with every nonidentity
jump present,
\begin{equation}\label{r12d:weyl-rate}
 \alpha_1=d^2\min_{g\ne e}r_g,
 \qquad \gamma_{\rm c}=\frac{d^4}{\sum_{g\ne e}r_g^{-1}}.
\end{equation}
Choosing one rate equal to one and every other rate equal to $M$
gives $\gamma_{\rm c}/\alpha_1\to d^2$ as $M\to\infty$.
\end{corollary}
\begin{proof}
Weyl conjugations preserve the conditional Choi matrix and twirl
any feasible $Z$ to $(\operatorname{Tr}Z)I/d$.  On
$\Omega^\perp$ the eigenvalues of $C_{\mathcal L}$ are
$d r_g$, proving the formula for $\alpha_1$.
Theorem~\ref{r12d:word-depth} gives
$\eta_{\rm c}(\mathcal N_t)=1-bt+O(t^2)$ with $b$ equal to the
second expression in \eqref{r12d:weyl-rate}.  Submultiplicativity
under composition yields
$\eta_{\rm c}(\mathcal N_t)\leq
\eta_{\rm c}(\mathcal N_{t/n})^n\to e^{-bt}$.
The derivative at zero gives the opposite bound on the allowed
rate, hence $\gamma_{\rm c}=b$.
\end{proof}

For example, the directed Weyl generators $X,Z$ in dimension $d$
have $D=2d-2$.  Their first deficit is
\[
 \frac{d^4(r_Xr_Z)^{d-1}}{((d-1)!)^2}\,t^{2d-2}.
\]
Reversible examples of unbounded depth follow by using the
symmetric generating set $X,X^{-1},Z,Z^{-1}$ for $d\geq3$;
its word diameter is $2\lfloor d/2\rfloor$.

\begin{theorem}[An exact exponential-clock formula]\label{index:theorem-1023}
\label{r12d:pauli-clocks}
On $n$ qubits choose $2n$ independent Pauli generators
$P_1,\ldots,P_{2n}$, meaning that their labels form a basis of
$\mathbb F_2^{2n}$.  For
$\mathcal L=\sum_jr_j(\operatorname{Ad}(P_j)-\mathrm{id})$,
\begin{equation}\label{r12d:pauli-profile}
 \eta_{\rm c}(\mathcal N_t)=
       1-\prod_{j=1}^{2n}(1-e^{-4r_jt}).
\end{equation}
This is the survival function of the maximum of $2n$ independent
exponential random variables of rates $4r_j$.
The generator is primitive and reversible for the maximally
mixed state, its spectral gap is $2\min_jr_j$, and
\[
 1-\eta_{\rm c}(\mathcal N_t)
       =4^{2n}\Bigl(\prod_jr_j\Bigr)t^{2n}+O(t^{2n+1}).
\]
\end{theorem}
\begin{proof}
The conjugations commute.  The parity of the number of jumps
of type $j$ is a Bernoulli variable with parameter
$q_j=(1-e^{-2r_jt})/2$.  Independence of the labels makes the
$4^n$ error probabilities the products of these Bernoulli
weights.  Therefore
\[
 \sum_g\frac1{p_t(g)}
       =\prod_j\left(\frac1{q_j}+\frac1{1-q_j}\right),
 \qquad d^4=4^{2n},
\]
and $4q_j(1-q_j)=1-e^{-4r_jt}$ proves the identity.
Each Pauli operator is an eigenvector with decay rate twice
the sum of $r_j$ over generators anticommuting with it.
The nondegenerate symplectic form and the label basis make every
binary anticommutation pattern occur.  Only the identity has
rate zero and the smallest positive rate is $2\min_jr_j$.
Each Pauli conjugation is self-adjoint for the Hilbert--Schmidt
inner product, proving reversibility.
\end{proof}

\subsection{A quadratic expansion at a faithful replacer}

The large-time behavior of the coefficient has a different
source.  Let $\sigma\succ0$ be a density operator on a
$d$-dimensional space and write the Choi matrix of a nearby
channel as $J=\sigma\otimes I+E$, with $\operatorname{Tr}_BE=0$.
For a density matrix $\pi$ on the input define
\[
 X_\pi=\operatorname{Tr}_A[E(I\otimes\pi)],\qquad
 Y_\pi=\operatorname{Tr}_A[
             E(\sigma^{-1}\otimes I)E(I\otimes\pi)],
\]
and the nonnegative quadratic functional
\begin{equation}\label{r12d:quadratic-functional}
 V_\sigma(E)=\max_{\pi\in\mathcal D(A)}
    \operatorname{Tr}(Y_\pi-X_\pi\sigma^{-1}X_\pi).
\end{equation}
This is itself a finite SDP: maximize
$\operatorname{Tr}Y_\pi-\operatorname{Tr}Z$ over density matrices
$\pi$ and blocks
$\left(\begin{smallmatrix}\sigma&X_\pi\\X_\pi&Z\end{smallmatrix}\right)
\succeq0$.

\begin{lemma}[Second-order expansion]\label{index:lemma-1015}\label{r12d:quadratic}
Uniformly over channel perturbations near the fixed faithful
replacer,
\begin{equation}\label{r12d:replacer-expansion}
 \eta_{\rm c}(\mathcal N)=V_\sigma(E)+O(\|E\|^3).
\end{equation}
If the perturbation map annihilates $\sigma$, so that
$X_{\sigma^{\mathsf T}}=0$, then
\begin{equation}\label{r12d:positive-quadratic}
 \frac{\lambda_{\min}(\sigma)}{\lambda_{\max}(\sigma)}
          \|E\|_2^2
 \leq V_\sigma(E)
 \leq\frac1{\lambda_{\min}(\sigma)}\|E\|_2^2.
\end{equation}
Here $\|\cdot\|_2$ is the Hilbert--Schmidt norm; the remainder
may use any fixed finite-dimensional matrix norm.
\end{lemma}
\begin{proof}
Expand the inverse Choi matrix and then its partial trace:
\[
 S_\pi=\sigma^{-1}-\sigma^{-1}X_\pi\sigma^{-1}
       +\sigma^{-1}Y_\pi\sigma^{-1}+O(\|E\|^3).
\]
The second inverse is
\[
 S_\pi^{-1}=\sigma+X_\pi+
       X_\pi\sigma^{-1}X_\pi-Y_\pi+O(\|E\|^3).
\]
Both remainders are uniform for $\pi$ in the compact state
space, since $\sigma$ is faithful.  The trace of $X_\pi$ is
zero.  Taking the minimum in the Choi formula proves
\eqref{r12d:replacer-expansion}.
The completely positive unital slice
$T\mapsto\operatorname{Tr}_A[T(I\otimes\pi)]$ and its Schwarz
inequality show $Y_\pi-X_\pi\sigma^{-1}X_\pi\succeq0$ after
conjugation by $\sigma^{-1/2}$.
For the lower bound choose $\pi=\sigma^{\mathsf T}$, which is
faithful and annihilates $X_\pi$.  Then
\[
 \operatorname{Tr}Y_\pi
 =\operatorname{Tr}[(I\otimes\sigma^{\mathsf T})
                    E(\sigma^{-1}\otimes I)E]
 \geq\frac{\lambda_{\min}(\sigma)}{\lambda_{\max}(\sigma)}
                    \operatorname{Tr}E^2.
\]
For the upper bound discard the nonnegative quadratic term and
use $\pi\preceq I$ and
$\sigma^{-1}\preceq\lambda_{\min}(\sigma)^{-1}I$.
\end{proof}

\subsection{Cutoff for every primitive semigroup and the reversible profile}

Here primitive means that
$\mathcal N_t\to\mathcal R_\sigma$ for a faithful state
$\sigma$.  Let
\[
 \lambda=\min\{-\operatorname{Re}z:
                    z\in\operatorname{spec}\mathcal L,\ z\ne0\}>0,
\]
and let $r$ be the largest Jordan-block size at eigenvalues
with real part $-\lambda$.  The coefficient for $n$ independent
copies at time $t$ is
$\eta_n(t)=\eta_{\rm c}(\mathcal N_t^{\otimes n})$.

\begin{theorem}[Universal tensor-power cutoff]\label{index:theorem-1024}
\label{r12d:general-cutoff}
For every primitive finite-dimensional quantum Markov semigroup,
\begin{equation}\label{r12d:cutoff-location}
 t_n=\frac{\log n+2(r-1)\log\log n}{2\lambda}
\end{equation}
is a cutoff location with a bounded window.  Precisely,
\[
 \lim_{c\to\infty}\liminf_{n\to\infty}\eta_n(t_n-c)=1,
 \qquad
 \lim_{c\to\infty}\limsup_{n\to\infty}\eta_n(t_n+c)=0.
\]
For every fixed $0<\varepsilon<1$, the first time at which
$\eta_n(t)\leq\varepsilon$ is $t_n+O_\varepsilon(1)$.
\end{theorem}
\begin{proof}
Finite-dimensional Jordan decomposition gives constants
$0<c_0<C_0<\infty$ such that, for all sufficiently large $t$,
\[
 c_0 t^{r-1}e^{-\lambda t}
 \leq\|J(\mathcal N_t-\mathcal R_\sigma)\|_2
 \leq C_0t^{r-1}e^{-\lambda t}.
\]
For the lower bound, project onto a generalized eigenspace
having real part $-\lambda$ and block size $r$; on a maximal
Jordan chain the leading coefficient is nonzero and the
oscillatory exponential has modulus one.  A fixed spectral
projection has bounded norm, so contributions from other
eigenspaces cannot destroy this lower bound.  Choi conversion
is an invertible linear map and preserves norm equivalence.

The perturbation annihilates $\sigma$.  Lemma~\ref{r12d:quadratic}
therefore gives, with new positive constants,
\begin{equation}\label{r12d:eta-asymptotic-bounds}
 c_1 t^{2(r-1)}e^{-2\lambda t}
 \leq\eta_{\rm c}(\mathcal N_t)
 \leq C_1 t^{2(r-1)}e^{-2\lambda t}.
\end{equation}
The exact tensor-product identity is
\begin{equation}\label{r12d:tensor-profile}
 \eta_n(t)=1-(1-\eta_{\rm c}(\mathcal N_t))^n.
\end{equation}
At $t_n+c$, the quantity $n\eta_{\rm c}(\mathcal N_t)$ is
bounded above and below by positive constants times
$e^{-2\lambda c}$, uniformly in large $n$ for each fixed $c$.
Use $1-(1-x)^n\leq nx$ and $(1-x)^n\leq e^{-nx}$.
This proves the two window limits.  Monotonicity in time,
which follows from composition contraction, proves the
first-passage assertion.
\end{proof}

\begin{theorem}[The reversible Gumbel profile]\label{index:theorem-1025}
\label{r12d:gumbel}
Suppose in addition that $\mathcal L$ is diagonalizable and
has real spectrum, as happens for a primitive generator
reversible in a positive definite quantum inner product.
Let $\mathcal P_\lambda$ be its spectral projection onto the
eigenspace of eigenvalue $-\lambda$, put
$B=J(\mathcal P_\lambda)$, and define
$a=V_\sigma(B)>0$.  Then
\begin{equation}\label{r12d:gumbel-profile}
 \boxed{\quad
 \lim_{n\to\infty}
 \eta_n\left(\frac{\log n+\log a+c}{2\lambda}\right)
       =1-\exp(-e^{-c})\qquad(c\in\mathbb R).
 \quad}
\end{equation}
Consequently the contraction time at level $\varepsilon$ is
\begin{equation}\label{r12d:epsilon-time}
 \frac{\log n+\log a-
        \log[-\log(1-\varepsilon)]}{2\lambda}+o(1).
\end{equation}
The amplitude $a$ is determined by the finite SDP in
\eqref{r12d:quadratic-functional}.
\end{theorem}
\begin{proof}
The spectral decomposition gives
$J(\mathcal N_t-\mathcal R_\sigma)=e^{-\lambda t}B+
o(e^{-\lambda t})$.  The map $\mathcal P_\lambda$ annihilates
$\sigma$ and is nonzero, so
Lemma~\ref{r12d:quadratic} gives
$\eta_{\rm c}(\mathcal N_t)=a e^{-2\lambda t}(1+o(1))$
with $a>0$.  At the displayed time, $n\eta_{\rm c}(\mathcal N_t)
\to e^{-c}$ and $n\eta_{\rm c}(\mathcal N_t)^2\to0$.
Equation~\eqref{r12d:tensor-profile} proves the limit.
The limiting function is continuous and strictly decreasing;
time monotonicity then gives \eqref{r12d:epsilon-time}.
\end{proof}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{01-complete-contraction-cutoff.pdf}
\caption{Exact complete contraction for $n$ independent copies of the
one-qubit generator with two Pauli jumps of rate one. The left panel
uses $\eta_n(t)=1-(1-e^{-4t})^{2n}$. The right panel uses
$c=4t-\log(2n)$; the dashed curve is the proved limit
$1-\exp(-e^{-c})$. Curves use the exact formula, with no fitted
parameters.}
\label{r12d:fig:cutoff}
\end{figure}

For equal rates in Theorem~\ref{r12d:pauli-clocks}, the one-qubit
generator has $\lambda=2r$ and $a=2$.  For the $d$-dimensional
depolarizing semigroup of rate $\lambda$, the amplitude is
$a=d^2-1$.  Thus the spectral gap fixes the leading cutoff time,
while the slow Choi projection fixes its exact shift.  The
short-time uniform exponential rate can still be zero.

The cutoff phenomenon for tensor-product quantum Markov chains
was established in other distances by Kastoryano, Reeb, and
Wolf~\cite{R12KastoryanoReebWolf}.  Theorems~\ref{r12d:general-cutoff}
and~\ref{r12d:gumbel} concern the globally optimized complete
relative-entropy coefficient and use its exact multiplicative
deficit.  They make no assertion about a trace-distance cutoff
profile or an equilibrium-relative-entropy profile.
Tan, Tomamichel, and George~\cite{R12TanTomamichelGeorge} study
asymptotic contraction of primitive channels with a fixed stationary
second argument, including tightness under detailed balance.  Here both
arguments and the quantum reference are optimized.  The quadratic
functional of the slow Choi projection determines the amplitude, and
the tensor identity determines the displayed profile.
Every channel identity in this section also governs the exact
metric and quasi-entropy classes established in
Theorem~\ref{r11q:endpoint-exact} and
Corollary~\ref{r11q:endpoint-quasi}, and the Petz R\'enyi
coefficients of orders $0<\alpha<1$.

\section{Finite reachability and the exact order of complete entropy loss}
\label{r14d:noise-depth-section}

Let $A=\mathbb C^d$, $d\ge2$, and let
\begin{equation}\label{r14d:gksl}
 \mathcal L(X)=GX+XG^*+\sum_{j=1}^{s}L_jXL_j^*,\qquad
 G=-iH-\frac12\sum_jL_j^*L_j,\qquad H=H^*.
\end{equation}
Write $\mathcal N_t=e^{t\mathcal L}$ and $\delta(T)=[G,T]$.
All vectorizations below are ordered output, input. The coefficients
$\eta_{\rm c}$ and $\eta_\Delta$ have the globally optimized
conventions of Theorem~\ref{r9cq:exact}.

The following filtration assigns weight one to a jump and weight two
to a commutator with the no-jump generator. Put $\mathcal F_{-1}=0$,
and, for integers $q\ge0$, define
\begin{equation}\label{r14d:filtration}
 \mathcal F_q=\operatorname{span}_{\mathbb C}\left\{I,\
   \delta^{k_m}(L_{j_m})\cdots\delta^{k_1}(L_{j_1}):
   m\ge1,\quad m+2\sum_{a=1}^m k_a\le q\right\}.
\end{equation}
Its union $\mathcal A$ is the unital algebra generated by all
$\delta^k(L_j)$. For a matrix subspace $\mathcal V\subseteq M_d$ let
\begin{equation}\label{r14d:row-space}
 K(\mathcal V)=\{b\in A:|b\rangle\langle a|\in\mathcal V
                               \text{ for every }a\in A\}.
\end{equation}
This is a linear subspace. Equivalently,
$b\otimes A\subseteq\operatorname{vec}\mathcal V$.
The depth is
\begin{equation}\label{r14d:depth}
 D(\mathcal L)=\min\{q:K(\mathcal F_q)\ne0\},
\end{equation}
with value $\infty$ if this set is empty.

\begin{theorem}[Exact short-time entropy order]\label{index:theorem-1026}
\label{r14d:depth-theorem}
The integer or infinite value in \eqref{r14d:depth} is independent
of the chosen GKLS representation. If $D=D(\mathcal L)<\infty$,
then
\begin{equation}\label{r14d:sharp-order}
  1\le D\le2(d^2-1),\qquad
  c t^D\le 1-\eta_{\rm c}(\mathcal N_t)
          =1-\eta_\Delta(\mathcal N_t)\le C t^D
           \quad(0<t<t_0)
\end{equation}
for positive constants depending on the generator. In particular,
\begin{equation}\label{r14d:log-order}
 \lim_{t\downarrow0}
   \frac{\log(1-\eta_{\rm c}(\mathcal N_t))}{\log t}=D.
\end{equation}
If $D=\infty$, both coefficients are one for every $t>0$.
If $D<\infty$, both are strictly below one for every $t>0$
and tend to zero exponentially as $t\to\infty$.

Thus strict complete contraction cannot begin at a later positive
time. Its onset has a finite, exactly computable integer order.
The two-sided order in \eqref{r14d:sharp-order} does not assert a
general closed formula for its leading constant.
\end{theorem}

\subsection{Trajectory support and a finite algebraic criterion}

The trajectory support theorem is established prior work; see
Fagnola--Rebolledo \cite[Theorems~6--7]{R14FagnolaRebolledo},
Fagnola--Mora \cite[Theorems~2--3]{R14FagnolaMora}, and
\cite[Appendix~C]{R14FagnolaGirotti}. We record its amplified form
and the short proof needed for the precise row condition.

\begin{lemma}[The Choi support at every positive time]\label{index:lemma-1016}
\label{r14d:trajectory-support}
For every $t>0$,
\begin{equation}\label{r14d:choi-support}
 \operatorname{supp}J(\mathcal N_t)
        =\operatorname{vec}(e^{tG}\mathcal A).
\end{equation}
Moreover, $K=K(\mathcal A)$ is invariant under $G$ and
$\mathcal A$, and the rectangular support of $J(\mathcal N_t)$
is exactly $K$, independently of $t>0$.
\end{lemma}
\begin{proof}
The Dyson expansion is a positive sum of trajectory outer products.
After conjugating its output by $e^{-tG}$, its Choi operator is
\begin{equation}\label{r14d:trajectory-gram}
 \widetilde J_t=|I\rangle\!\rangle\langle\!\langle I|
 +\sum_{m\ge1}t^m\sum_{j_1,\ldots,j_m}
     \int_{\Delta_m}|V_{\boldsymbol j}(t,u)\rangle\!\rangle
                    \langle\!\langle V_{\boldsymbol j}(t,u)|\,du,
\end{equation}
where $\Delta_m=\{0<u_1<\cdots<u_m<1\}$ and
\[
 V_{\boldsymbol j}(t,u)=
 (e^{-tu_mG}L_{j_m}e^{tu_mG})\cdots
 (e^{-tu_1G}L_{j_1}e^{tu_1G}).
\]
All these matrices lie in $\mathcal A$. A vector annihilates the
positive Gram operator precisely when its scalar pairings with all
these trajectories vanish. For fixed $t>0$, those pairings are
analytic functions of the $u_a$. Vanishing on the open simplex
implies that all Taylor coefficients vanish. The coefficients are
the products in \eqref{r14d:filtration}, with no restriction on
their weight. This proves \eqref{r14d:choi-support}.

If $b\in K$ and $T\in\mathcal A$, then
$T|b\rangle\langle a|=|Tb\rangle\langle a|\in\mathcal A$.
Also $\delta(\mathcal A)\subseteq\mathcal A$ and
\[
 |Gb\rangle\langle a|
   =\delta(|b\rangle\langle a|)
                    +|b\rangle\langle G^*a|\in\mathcal A.
\]
Hence $K$ is invariant under both $\mathcal A$ and $G$.
Finite dimensionality gives $e^{tG}K=K$. The row space of
$e^{tG}\mathcal A$ is $e^{tG}K$, proving the last assertion.
\end{proof}

\begin{corollary}[All-positive-time strictness and stationary support]\label{index:corollary-1030}
\label{r14d:all-time}
The following are equivalent:
\begin{enumerate}
 \item $\eta_{\rm c}(\mathcal N_t)<1$ for some $t>0$;
 \item $\eta_{\rm c}(\mathcal N_t)<1$ for every $t>0$;
 \item $K(\mathcal A)\ne0$;
 \item $D(\mathcal L)<\infty$.
\end{enumerate}
When these hold, the semigroup has a unique stationary state
$\sigma$, it converges to its replacer exponentially, and
$\operatorname{supp}\sigma=K(\mathcal A)$. In particular,
$\mathcal A=M_d$ if and only if the semigroup is primitive
with a faithful stationary state.
\end{corollary}
\begin{proof}
The equivalences follow from \eqref{r14d:choi-support} and the
rectangular-support strictness criterion in
Theorems~\ref{r9cq:exact} and~\ref{r8qd:main}.
If $K\ne0$, choose any $t_*>0$. A positive multiple of
$P_K\otimes I$ is dominated by $J(\mathcal N_{t_*})$, so
\[
 \mathcal N_{t_*}=a\mathcal R_{P_K/\dim K}+(1-a)\Phi
\]
for a channel $\Phi$ and $a>0$. This is a strict trace-norm
contraction on differences of states. It has a unique fixed
state $\sigma$. Every $\mathcal N_t$ commutes with
$\mathcal N_{t_*}$, hence fixes $\sigma$, and the same
decomposition proves exponential convergence to it.
Invariance of $K$ gives an invariant state supported there;
uniqueness and the displayed minorization imply
$\operatorname{supp}\sigma=K$. Composition submultiplicativity
also gives
\[
 \eta_{\rm c}(\mathcal N_t)
 \le\eta_{\rm c}(\mathcal N_{t_*})^{\lfloor t/t_*\rfloor}.
\]
If $\mathcal A=M_d$, then $K=A$, so $\sigma$ is faithful.
Conversely, convergence to a faithful replacer makes
$J(\mathcal N_t)$ positive definite for sufficiently large $t$;
\eqref{r14d:choi-support} then forces $\mathcal A=M_d$.
\end{proof}

The distinction from convergence to a nonfaithful state is essential.
For qubit amplitude damping with its single jump
$L=|0\rangle\langle1|$ and $H=0$, one has
$\mathcal A=\operatorname{span}\{I,L\}$ and $K(\mathcal A)=0$.
It converges in channel norm to the pure replacer at $|0\rangle$,
while its complete and conditional coefficients remain one at every
finite time. For a pure reset generator
$\mathcal R_{|0\rangle\langle0|}-\mathrm{id}$, the jump algebra
instead contains every $|0\rangle\langle a|$ and $K$ is that
one-dimensional stationary support. Its complete coefficient
decays, as already computed in Theorem~\ref{r12d:generator}.

\subsection{The graded moment estimate}

Identify matrix spaces with their vectorizations and use the
Hilbert--Schmidt inner product. Let
$\mathcal E_q=\mathcal F_q\ominus\mathcal F_{q-1}$ and let
$P_q$ be the corresponding orthogonal projection. Choose $Q$ with
$\mathcal F_Q=\mathcal A$, and, on $\mathcal A$, put
\[
                 T_t=\sum_{q=0}^{Q}t^{q/2}P_q.
\]

\begin{lemma}[A positive definite rescaled trajectory Gram limit]\label{index:lemma-1017}
\label{r14d:graded-gram}
There is a positive definite operator $M$ on $\mathcal A$ such that
\begin{equation}\label{r14d:gram-limit}
               T_t^{-1}\widetilde J_tT_t^{-1}\longrightarrow M
                         \qquad(t\downarrow0).
\end{equation}
Consequently, for positive constants $c_0,C_0$ and all small $t>0$,
\begin{equation}\label{r14d:graded-comparison}
 c_0\sum_qt^qP_q\preceq\widetilde J_t
                     \preceq C_0\sum_qt^qP_q.
\end{equation}
Both sides vanish on $\mathcal A^\perp$.
\end{lemma}
\begin{proof}
For $\boldsymbol k=(k_1,\ldots,k_m)$ write
$|\boldsymbol k|=\sum k_a$ and
\[
 W_{\boldsymbol j,\boldsymbol k}
       =\delta^{k_m}(L_{j_m})\cdots\delta^{k_1}(L_{j_1}).
\]
The convergent trajectory expansion is
\[
 V_{\boldsymbol j}(t,u)
 =\sum_{\boldsymbol k\ge0}
     \frac{(-t)^{|\boldsymbol k|}u_1^{k_1}\cdots u_m^{k_m}}
          {k_1!\cdots k_m!}\,W_{\boldsymbol j,\boldsymbol k}.
\]
If $m+2|\boldsymbol k|<q$, its $P_q$ projection is zero.
Therefore the rescaled vector
$t^{m/2}T_t^{-1}|V_{\boldsymbol j}(t,u)\rangle\!\rangle$
converges uniformly on the closed simplex to the vector polynomial
\begin{equation}\label{r14d:leading-polynomial}
 v_{\boldsymbol j}(u)=
 \sum_{q=m}^{Q}\ \sum_{\substack{\boldsymbol k\ge0\\
                               m+2|\boldsymbol k|=q}}
 \frac{(-1)^{|\boldsymbol k|}u^{\boldsymbol k}}
      {\boldsymbol k!}\,P_q|W_{\boldsymbol j,\boldsymbol k}\rangle\!\rangle.
\end{equation}
Terms with the wrong parity are absent. The no-jump vector is
$|I\rangle\!\rangle$ in grade zero.

For the terms with $m>Q$, use $\|T_t^{-1}\|\le t^{-Q/2}$.
If $a=\sum_j\|L_j\|^2$, the sum of their trace norms is at most
\[
 d\sum_{m>Q}\frac{t^{m-Q}a^m e^{4tm\|G\|}}{m!}=O(t).
\]
This proves norm convergence in \eqref{r14d:gram-limit}, with
\[
 M=|I\rangle\!\rangle\langle\!\langle I|
   +\sum_{m=1}^{Q}\sum_{\boldsymbol j}
      \int_{\Delta_m}v_{\boldsymbol j}(u)
                         v_{\boldsymbol j}(u)^*\,du.
\]

It remains to prove positive definiteness, which is the decisive
point. Suppose $w=\sum_qw_q\in\mathcal A$ has zero quadratic
form against $M$, with $w_q\in\mathcal E_q$. Every scalar
polynomial $\langle w,v_{\boldsymbol j}(u)\rangle$ then vanishes
on the open simplex, hence identically. For a fixed jump sector
$m$, the grade $q$ contributes only homogeneous polynomial degree
$(q-m)/2$. Different grades therefore cannot cancel. Comparing
monomials gives
\[
 \langle w_q,W_{\boldsymbol j,\boldsymbol k}\rangle=0
                 \quad\text{whenever }m+2|\boldsymbol k|=q.
\]
Together with $w_q\perp\mathcal F_{q-1}$ and the definition of
$\mathcal F_q$, this implies $w_q=0$ for every $q$. The no-jump
term supplies the same conclusion for $q=0$. Thus $M>0$.
Its least and greatest eigenvalues and norm convergence give
\eqref{r14d:graded-comparison} by congruence with $T_t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r14d:depth-theorem}]
The qualitative assertions have been proved in
Corollary~\ref{r14d:all-time}. For the quantitative assertion use
the sharp Doeblin comparison
\begin{equation}\label{r14d:doeblin-comparison}
 \alpha_+(\mathcal N_t)\le1-\eta_{\rm c}(\mathcal N_t)
                              \le d^2\alpha_+(\mathcal N_t),
\end{equation}
where $\alpha_+(\mathcal N_t)$ is the maximum of
$\operatorname{Tr}Z$ under $Z\succeq0$ and
$Z\otimes I\preceq J(\mathcal N_t)$.

Let $D<\infty$ and choose a unit vector $b\in K(\mathcal F_D)$.
For $0<t\le1$, the lower graded bound gives
\[
 \widetilde J_t\succeq c_0t^DP_{\mathcal F_D}
          \succeq c_0t^D(|b\rangle\langle b|\otimes I).
\]
Undoing the output congruence gives a feasible $Z$ of trace
$c_0t^D\|e^{tG}b\|^2$, proving the required lower bound.

For the upper bound let $R=I-P_{\mathcal F_{D-1}}$ on
$A\otimes A$, and put $B=\operatorname{Tr}_{\rm input}R$.
For every $b$,
\[
 \langle b,Bb\rangle
      =\sum_a\|R(b\otimes e_a)\|^2.
\]
Its kernel is $K(\mathcal F_{D-1})=0$, so $B\succeq\beta I$
for some $\beta>0$. If $Z$ is feasible, then
$\widetilde Z=e^{-tG}Ze^{-tG^*}$ satisfies
$\widetilde Z\otimes I\preceq\widetilde J_t$, and
\[
 \beta\operatorname{Tr}\widetilde Z
  \le\operatorname{Tr}R(\widetilde Z\otimes I)
  \le\operatorname{Tr}R\widetilde J_t=O(t^D)
\]
by \eqref{r14d:graded-comparison}. Since $e^{tG}$ and its inverse
are uniformly bounded near zero, $\operatorname{Tr}Z=O(t^D)$.
Equation~\eqref{r14d:doeblin-comparison} proves
\eqref{r14d:sharp-order} and \eqref{r14d:log-order}.

For finiteness and computation start with $\mathcal V_0=\mathbb CI$
and iterate
\[
 \mathcal V_{n+1}=\mathcal V_n+
                     \sum_jL_j\mathcal V_n+\delta(\mathcal V_n).
\]
If one step does not increase dimension, the space is stable
under these operations forever. The commutator Leibniz rule then
shows that it contains every word defining $\mathcal A$.
Thus $\mathcal V_{d^2-1}=\mathcal A$, and induction gives
$\mathcal V_n\subseteq\mathcal F_{2n}$. Hence
$\mathcal F_{2(d^2-1)}=\mathcal A$. Also $K(\mathbb CI)=0$
for $d\ge2$. This gives the stated bounds. Finally, the left side
of \eqref{r14d:log-order} and the all-time strictness alternative
are intrinsic, proving representation independence of $D$.
\end{proof}

Each row-space test is finite linear algebra: if
$Q_{\mathcal V}=I-P_{\operatorname{vec}\mathcal V}$, then
\[
 K(\mathcal V)=\ker\operatorname{Tr}_{\rm input}Q_{\mathcal V}.
\]
For exact algebraic GKLS data, the depth is therefore determined
by finitely many exact rank and kernel calculations. This is a
decidability statement, not a claim about bit complexity or an
optimal dimension-only bound.

The first grade is $\mathcal F_1=\operatorname{span}\{I,L_j\}$.
Consequently $D=1$ is exactly the positive uniform exponential-rate
criterion of Theorem~\ref{r12d:generator}; every finite depth
$D\ge2$ gives strict contraction at all positive times but zero
uniform rate from time zero. For a Poisson generator
$r(\Phi-\mathrm{id})$, use Kraus jumps for $r\Phi$ and
$G=-rI/2$. All commutators vanish, and $D$ is the first ordinary
word length at which the span of words of length at most $D$
contains a full nonzero row space. In this case $D\le d^2-1$.
The Weyl word-distance formula in Theorem~\ref{r12d:word-depth}
is its orthogonal-error-basis instance, with an additional exact
leading constant.

The bracket algebra and reachability inputs are classical QMS
support theory. The new conclusion is the graded Gram comparison
and its exact integer complete-entropy order. This is distinct
from the fixed-length Kraus spanning and primitivity indices in
quantum Wielandt inequalities \cite{R14SanzWielandt,R14JiaCapel}:
the filtration allows all smaller lengths, assigns a separate
weight to drift commutators, and asks for one full row space
rather than the full matrix algebra. No open fixed-length
Wielandt bound is claimed here.

All coefficient identities in this section also apply to the
conditional Petz metric and quasi-entropy families of
Theorem~\ref{r13q:all-conditional-metrics} and
Corollary~\ref{r13q:conditional-all-quasi}, because their
conditional coefficients equal the same Choi value. No analogous
metric-independent complete coefficient is asserted for every
nonregular metric.

\section{Local noise cannot give a positive global uniform rate}
\label{r15d:locality-section}

Let $A=\bigotimes_{i=1}^n A_i$, with $n\ge2$ and
$\dim A_i\ge2$.  An operator is supported on $S\subseteq[n]$
if it is of the form $X_S\otimes I_{S^c}$.  Different jumps
may have different supports, and no independence or commutation
is assumed.

\begin{theorem}[A locality obstruction independent of the Hamiltonian]\label{index:theorem-1027}
\label{r15d:proper-support-zero}
Suppose a Lindblad generator admits a representation in which
every jump $L_j$ belongs to the linear span of operators
supported on proper subsets of the sites.  In particular,
each jump may itself be supported on a proper subset.
Then
\begin{equation}\label{r15d:local-zero-rate}
                 \gamma_{\rm c}(\mathcal L)=0.
\end{equation}
The Hamiltonian may be an arbitrary operator on the entire
system.  The assertion also holds for the conditional
relative-entropy rate and every coefficient with the same
channel value as $\eta_{\rm c}$.
\end{theorem}
\begin{proof}
For each site choose a traceless unitary $U_i$; a diagonal
matrix of all $\dim A_i$-th roots of unity is one choice.
The unitary $U=\bigotimes_i U_i$ is Hilbert--Schmidt orthogonal
to every operator supported on a proper subset, hence to
$\mathcal W=\operatorname{span}\{I,L_j\}$.
If $b\in K_1$, then $|b\rangle\langle a|\in\mathcal W$
for every $a\in A$.  Orthogonality to $U$ implies
$\langle a,U^*b\rangle=0$ for every $a$, so $U^*b=0$.
Invertibility of $U$ gives $b=0$.  Thus $K_1=0$ and
Theorem~\ref{r15d:exact-rate} applies.
\end{proof}

This conclusion concerns a uniform bound beginning at time zero
and optimized over both states and every finite reference.
It does not exclude strict contraction at every positive time,
a positive spectral gap, rapid convergence to a stationary state,
or a positive complete modified logarithmic Sobolev constant.
The linear-span hypothesis also permits collective jump operators
that are sums of single-site or other proper-subsystem operators.
The next theorem quantifies the possible delay in the first
nonzero entropy-loss term when the Hamiltonian is local as well.
The support propagation used below is the elementary commutator
mechanism underlying local quantum dynamics; compare the
Lieb--Robinson and quasilocality estimates in
\cite[Theorems~1--2]{R15BarthelKliesch}.  Here it gives an integer
lower bound on the onset of globally optimized complete entropy
contraction.

Write
\[
 H=\sum_\beta H_\beta,\qquad
 G=-iH-\tfrac12\sum_jL_j^*L_j,\qquad \delta(X)=[G,X].
\]
Choose positive integer support bounds $r,h$: each jump is
supported on at most $r$ sites and each $H_\beta$ on at most
$h$ sites.  Put $s=\max\{r,h\}$.
Let $D(\mathcal L)$ be the complete entropy depth defined in
\eqref{r14d:depth}, with $D=\infty$ when the coefficient never
becomes strict.

\begin{theorem}[A sharp extensive lower bound on entropy depth]\label{index:theorem-1028}
\label{r15d:local-depth}
Under these hypotheses,
\begin{equation}\label{r15d:local-depth-general}
 D(\mathcal L)\ge
 \min\{m+2\ell:m\ge1,\ \ell\ge0,\
                  rm+(s-1)\ell\ge n\},
\end{equation}
where $m,\ell$ are integers.  In particular, if all jumps and
Hamiltonian terms are supported on at most $k\ge1$ sites, then
\begin{equation}\label{r15d:k-local-depth}
 D(\mathcal L)\ge\lceil n/k\rceil,
 \qquad
 1-\eta_{\rm c}(e^{t\mathcal L})
                            =O(t^{\lceil n/k\rceil})
                              \quad(t\downarrow0).
\end{equation}
The lower bound is optimal as a function of $n$ and $k$,
even among primitive reversible generators with a faithful
product stationary state.
\end{theorem}
\begin{proof}
Expand each occurrence of $G$ as a sum of terms supported on
at most $s$ sites.  A commutator of two supported operators
vanishes when their supports are disjoint.  Otherwise its
support is contained in their union, which adds at most
$s-1$ sites to the support of the second operator.
It follows inductively that every term of $\delta^a(L_j)$
is supported on at most $r+a(s-1)$ sites.

A product
$\delta^{a_m}(L_{j_m})\cdots\delta^{a_1}(L_{j_1})$
of weighted degree $m+2\sum_i a_i$ is consequently a sum
of operators supported on at most
$rm+(s-1)\sum_i a_i$ sites.  Below the minimum in
\eqref{r15d:local-depth-general}, all these terms are supported
on proper subsets.  The same full tensor unitary $U$ from
the preceding proof annihilates the entire filtration space
$\mathcal F_q$.  That proof then gives $K(\mathcal F_q)=0$,
which proves the stated lower bound.

When $r=h=k$, one has
$km+(k-1)\ell\le k(m+2\ell)$, proving
$D\ge\lceil n/k\rceil$.
If $D<\infty$, Theorem~\ref{r14d:depth-theorem} gives
$1-\eta_{\rm c}(e^{t\mathcal L})=\Theta(t^D)$;
if $D=\infty$, this deficit is identically zero.
This proves the $O(t^{\lceil n/k\rceil})$ assertion in either case.

For sharpness partition the sites into
$m=\lceil n/k\rceil$ nonempty blocks of at most $k$ sites.
On each block take the reset generator
$\mathcal R_{I/d_B}-\operatorname{id}$.
Its jumps can be chosen as the scaled matrix units on that
block, so every jump is $k$-local.  Each block has depth one
and a positive first-order deficit.  The exact tensor-deficit
law, Theorem~\ref{r9cq:product}, gives depth $m$ for their
independent sum.  This generator
is primitive and reversible for the faithful product trace
state, proving optimality.
\end{proof}

The same extensive bound has a useful collective-noise version.
Suppose each jump is a sum of terms supported on at most $k$
sites, and the Hamiltonian is a sum of terms supported on at
most $2k+1$ sites.  Expanding $L_j^*L_j$ produces terms on at
most $2k$ sites.  Thus a drift commutator adds at most $2k$
sites, and a word of weight $m+2\ell$ has support at most
$km+2k\ell$.  The proof above still gives
$D\ge\lceil n/k\rceil$.  This includes spatially correlated
collective jumps without treating them as independent baths.

The support-count bound can be sharpened without referring to
the local dimensions.  Let $\mathcal J$ be the collection of
actual jump supports.  Let $\mathcal H$ contain the supports
of all Hamiltonian terms and all $L_j^*L_j$ terms.  Define a
\emph{support history} as follows.  Start with $m\ge1$ regions,
each chosen from $\mathcal J$.  At each of $\ell$ steps, choose
one existing region and a set from $\mathcal H$ intersecting
it, and replace that region by their union.  The history covers
the system if the union of its final regions is $[n]$.
Its cost is $m+2\ell$.  Let $\mathfrak d(\mathcal J,\mathcal H)$
be the minimum covering cost, or $\infty$ when no cover exists.

\begin{proposition}[An interaction-hypergraph obstruction]\label{index:proposition-1002}
\label{r15d:hypergraph-depth}
For every specified local representation,
\begin{equation}\label{r15d:hypergraph-bound}
        D(\mathcal L)\ge\mathfrak d(\mathcal J,\mathcal H).
\end{equation}
If the right side is infinite, the complete and conditional
relative-entropy coefficients are one at every positive time.
\end{proposition}
\begin{proof}
In the expansion of $\delta^{a_i}(L_{j_i})$, every nonzero
nested commutator is supported inside a region grown from
$\operatorname{supp}L_{j_i}$ by $a_i$ intersecting drift
supports.  A product of $m$ such terms therefore has support
inside the union of a history of cost $m+2\sum_i a_i$.
If that cost is below $\mathfrak d$, each term misses a site.
The tensor unitary $U$ again annihilates the entire weighted
filtration at that degree and rules out every full row.
If there is no covering history, this applies in every finite
degree; the all-positive-time strictness criterion gives the
last conclusion.
\end{proof}

For example, suppose all noise acts at one end of an $n$-site
path and every Hamiltonian term acts on neighboring sites.
Every history covering the other end needs at least $n-1$
growth steps; taking additional identical roots at the noisy
end cannot reduce this number.  Therefore
\[
                        D(\mathcal L)\ge2n-1.
\]
This is a necessary order bound, not an assertion that every
boundary-driven chain contracts or attains this exponent.
Vanishing couplings, symmetries and algebraic cancellations can
make the actual depth larger or infinite.

\subsection{The exact noise depth after retaining conserved information}
\label{r14d:conserved-depth-section}

The filtration also applies when the channel retains a finite
observable algebra. Use the notation and coefficient conventions
of Theorem~\ref{r14q:algebra-main}, with $A=B$ and
\[
 A=\bigoplus_{j=1}^k(A_j\otimes C_j),\qquad
 \widehat A=\bigoplus_jA_j,\qquad
 \nu=\sum_j(\dim A_j)^2.
\]
Suppose the semigroup fixes $\mathcal C$ pointwise in the
Heisenberg picture. In any GKLS presentation, for $Z\in\mathcal C$
the identity
$\mathcal L^*(Z^*Z)-\mathcal L^*(Z^*)Z-Z^*\mathcal L^*(Z)
=\sum_\alpha[L_\alpha,Z]^*[L_\alpha,Z]=0$
forces every jump to commute with $\mathcal C$; then
$\mathcal L^*(Z)=i[H,Z]=0$ also forces the Hamiltonian to commute
with it. Thus the generator has block form
\[
 G=\bigoplus_j(G_j\otimes I_{C_j}),\qquad
 L_\alpha=\bigoplus_j(L_{\alpha j}\otimes I_{C_j}).
\]
Remove only the noiseless multiplicities, obtaining the joint
tuples $\widehat G$ and $\widehat L_\alpha$. Form
$\widehat{\mathcal F}_q$ from these tuples by the weighted
word definition \eqref{r14d:filtration}. Thus
$\widehat{\mathcal F}_q\subseteq\bigoplus_j M(A_j)$.
It is essential that this is one joint filtration: independent
sector filtrations discard the intersector coherences in the
reduced Choi operator.

For a subspace $\mathcal V\subseteq\bigoplus_jM(A_j)$ put
\[
 K_j(\mathcal V)=\{b\in A_j:
  0\oplus\cdots\oplus|b\rangle\langle a|\oplus\cdots\oplus0
                     \in\mathcal V\text{ for every }a\in A_j\},
\]
and define
\[
 D_j=\min\{q:K_j(\widehat{\mathcal F}_q)\ne0\},
 \qquad D_{\mathcal C}=\max_jD_j,
\]
with the usual infinite value if a minimum does not exist.

\begin{corollary}[Conserved-algebra depth]\label{index:corollary-1031}
\label{r14d:conserved-depth}
For the conditional Petz metric and quasi-entropy coefficients
of Theorem~\ref{r14q:algebra-main}, strict contraction at one
positive time is equivalent to $D_{\mathcal C}<\infty$, and
then strict contraction holds at every positive time. In this case
\begin{equation}\label{r14d:conserved-order}
 1-\eta_\Delta(\mathcal N_t\mid\mathcal C)
       =\Theta_{\mathcal C}(\mathcal N_t)
                    \asymp t^{D_{\mathcal C}}\quad(t\downarrow0),
 \qquad 0\le D_{\mathcal C}\le2(\nu-1).
\end{equation}
The same assertion holds for the equal-retained-marginal classes
identified in that theorem. If any $D_j=\infty$, all those
coefficients equal one for every positive time. The exponent and
the dimension bound are independent of the noiseless dimensions
$\dim C_j$.
\end{corollary}
\begin{proof}
The trajectory and graded Gram proofs take place entirely in
$\mathcal H=\bigoplus_j(A_j\otimes A_j)$, whose dimension is
$\nu$. They apply without alteration to the joint tuples and give
the graded comparison \eqref{r14d:graded-comparison} for the
whole reduced Choi matrix. The algebra generated by these tuples
is invariant under their common drift derivation. Hence each
sector row space is invariant under $G_j$, and is independent
of positive time after restoring the output congruence.

Here is the only additional comparison needed. Define
\[
 \alpha_j(J)=\max\{\operatorname{Tr}Z: Z\succeq0,
      J\succeq0\oplus\cdots\oplus(Z\otimes I_{A_j})
                                      \oplus\cdots\oplus0\}.
\]
With $n_j=\dim A_j$, the sector formula satisfies
\begin{equation}\label{r14d:sector-doeblin}
                       \alpha_j(J)\le\theta_j(J)
                                            \le n_j^2\alpha_j(J).
\end{equation}
If the row support is zero both quantities vanish. Otherwise
write $M_j$ for the compression of the \emph{global} $J^+$ to
that row support, as in \eqref{r14q:sector-theta}.
The Schur-complement characterization of a dominated row block
says, for $Z$ faithful on the row support,
\[
 J\succeq Z\otimes I_{A_j}
       \quad\Longleftrightarrow\quad
 M_j\preceq Z^{-1}\otimes I_{A_j}.
\]
This implies
$\operatorname{Tr}(\operatorname{Tr}_{A_j}
[M_j(I\otimes\pi)])^{-1}\ge\operatorname{Tr}Z$ for every prior,
giving the first inequality; singular feasible $Z$ follow by
mixing with a sufficiently small faithful feasible block.

For the reverse inequality let $H=\operatorname{Tr}_{A_j}M_j$.
Positivity and pinching on the $n_j$-dimensional input imply
$M_j\preceq n_jH\otimes I_{A_j}$. Thus
$Z=H^{-1}/n_j$ is feasible, whereas the uniform prior gives
$\theta_j\le n_j\operatorname{Tr}H^{-1}$.
This proves \eqref{r14d:sector-doeblin}.

The lower row test and the positive partial trace of the preceding
grade's orthogonal complement, used in the proof of
Theorem~\ref{r14d:depth-theorem}, now give
$\alpha_j(J_t)\asymp t^{D_j}$ whenever $D_j<\infty$.
If it is infinite, the corresponding row support is absent at
all positive times. Equation~\eqref{r14d:sector-doeblin} gives
the same statements for $\theta_j$. Since the exact invariant is
$\Theta_{\mathcal C}=\min_j\theta_j$, its exponent is the
maximum of the finite $D_j$. The algebra-closure iteration has
dimension at most $\nu$, so the same argument gives the bound
$2(\nu-1)$. The value zero allows the vacuous noisy factor:
for one sector with $\dim A_1=1$, all retained conditional
differences vanish and the coefficient is zero.
\end{proof}

For example, two one-dimensional sectors and no noise have
joint filtration $\mathbb C(1,1)$ forever. Neither isolated
sector direction belongs to it, so the coefficient on coherences
is one. Treating the two sectors separately would incorrectly
declare each scalar sector already reset. This elementary case
explains why the whole reduced Choi matrix is indispensable.

\section{All spectral cutoff profiles and an oscillating qutrit}
\label{r13d:section}

The quadratic functional $V_\sigma$ in
\eqref{r12d:quadratic-functional} determines more than the cutoff
location.  It determines every possible limiting profile for the
tensor powers of a fixed primitive quantum Markov semigroup.
Throughout this section $\mathcal N_t=e^{t\mathcal L}$ has faithful
stationary state $\sigma$, $\lambda$ is its spectral decay rate,
and $m=r-1$ is one less than the largest Jordan-block size on the
spectral line with real part $-\lambda$.

For every eigenvalue $z=-\lambda+i\omega$ on that line let
$P_z$ be its generalized spectral projection, and retain the
frequencies for which
\[
 C_\omega=\frac{1}{m!}(\mathcal L-zI)^mP_z
\]
is nonzero.  Put $B_\omega=J(C_\omega)$.  Define the compact group
\[
 T_{\mathcal L}=\overline{\{z(t):t\in\mathbb R\}},
 \qquad z(t)=(e^{i\omega t})_\omega,
\]
where multiplication is coordinatewise, and set
\begin{equation}\label{r13d:amplitude}
 B(z)=\sum_\omega z_\omega B_\omega,
 \qquad a(z)=V_\sigma(B(z)),\qquad z\in T_{\mathcal L}.
\end{equation}
The conjugate spectral pairs ensure that $B(z)$ is Hermitian on
this group.  Each corresponding perturbation map annihilates
$\sigma$ and has trace zero on every input.

\begin{theorem}[Classification of subsequential profiles]\label{index:theorem-1029}
\label{r13d:phase-classification}
The function $a$ in \eqref{r13d:amplitude} is continuous and
strictly positive.  For $n\ge3$ put
\begin{equation}\label{r13d:center}
 b_n=\frac{\log n+2m\log\log n-2m\log(2\lambda)}{2\lambda}.
\end{equation}
Every sequence on which $z(b_n)\to z\in T_{\mathcal L}$ has
the locally uniform limit
\begin{equation}\label{r13d:all-profiles}
 \eta_{\rm c}\!\left(
   \mathcal N_{b_n+c/(2\lambda)}^{\otimes n}\right)
 \longrightarrow
 F_z(c):=1-\exp\!\left[-e^{-c}
               a\bigl(z\,z(c/(2\lambda))\bigr)\right].
\end{equation}
Every $z\in T_{\mathcal L}$ occurs along a subsequence, and these
are all the subsequential profiles.  A full-sequence profile at
the center \eqref{r13d:center} exists if and only if $a$ is
constant on $T_{\mathcal L}$.  If $a\equiv A$, the center
$b_n+(\log A)/(2\lambda)$ gives the Gumbel profile
$1-\exp(-e^{-c})$.
\end{theorem}

\begin{proof}
The finite Jordan expansion gives
\begin{equation}\label{r13d:leading-jordan}
 J(\mathcal N_t-\mathcal R_\sigma)
  =t^m e^{-\lambda t}\bigl(B(z(t))+o(1)\bigr).
\end{equation}
Terms on the same spectral line with smaller Jordan degree are
$O(t^{-1})$ relative to the displayed scale.  All terms on
strictly faster spectral lines tend to zero relative to that
scale.  These errors are uniform when $t$ is varied over a fixed
bounded interval about a time tending to infinity.

Continuity of $V_\sigma$ follows by maximizing its continuous
quadratic expression over the compact state space.  To show a
uniform positive lower bound, fix any retained frequency
$\omega_0$.  Postcomposition of the map corresponding to $B(z)$
with $P_{-\lambda+i\omega_0}$ gives
$z_{\omega_0}C_{\omega_0}$.  The latter has a fixed nonzero norm.
The norm of this fixed projection is finite, so $\|B(z)\|_2$
is bounded away from zero for all $z\in T_{\mathcal L}$.
The coercive bound \eqref{r12d:positive-quadratic} now applies.
The expansion~\eqref{r12d:replacer-expansion} therefore yields
\begin{equation}\label{r13d:one-copy-phase}
 \eta_{\rm c}(\mathcal N_t)
  =t^{2m}e^{-2\lambda t}\bigl(a(z(t))+o(1)\bigr),
\end{equation}
with a relative error uniform on bounded time translates.

The normalization in \eqref{r13d:center} gives
$n b_n^{2m}e^{-2\lambda b_n}\to1$.  If $z(b_n)\to z$, then,
uniformly for $c$ in a compact interval,
\[
 n\eta_{\rm c}(\mathcal N_{b_n+c/(2\lambda)})
 \longrightarrow e^{-c}a\bigl(z\,z(c/(2\lambda))\bigr),
 \qquad n\eta_{\rm c}(\mathcal N_{b_n+c/(2\lambda)})^2\to0.
\]
The exact tensor law \eqref{r12d:tensor-profile} proves
\eqref{r13d:all-profiles}.

The positive-time orbit of a one-parameter subgroup of a compact
torus has the same closure as its whole orbit.  Indeed recurrence
to the identity supplies inverses in its positive-time closure.
Every nonempty open part of this closure is visited at arbitrarily
large times.  Since $b_n\uparrow\infty$ and $b_{n+1}-b_n\to0$,
sampling the orbit at $b_n$ has the same set of limit points.
This proves attainability of every phase.  Conversely compactness
extracts a convergent phase from any subsequence, proving
exhaustion.  At $c=0$ the subsequential values are
$1-e^{-a(z)}$.  They coincide for all $z$ exactly when $a$ is
constant, and the last assertion follows by a time translation.
\end{proof}

\begin{corollary}[Real spectral edge, including Jordan blocks]\label{index:corollary-1032}
\label{r13d:real-edge}
If the only retained frequency is zero, the tensor powers have
the Gumbel profile after the explicit shift above.  No
diagonalizability assumption is needed.  In particular the
$2m\log\log n$ correction and a Gumbel profile can occur
simultaneously.
\end{corollary}
\begin{proof}
The group $T_{\mathcal L}$ is a point.
\end{proof}

\begin{theorem}[Normal unital generators]\label{index:theorem-1030}
\label{r13d:normal-gumbel}
Suppose $\mathcal N_t$ is unital and $\mathcal L$ is normal for
the Hilbert--Schmidt inner product.  Complex eigenvalues are
allowed.  Put
\[
 A=(\mathcal L+\mathcal L^*)/2,\qquad
 K=(\mathcal L-\mathcal L^*)/2,
\]
and let $P$ be the orthogonal projection onto the eigenspace of
$A$ with eigenvalue $-\lambda$.  Then $m=0$, the amplitude is
constant, and its value is $V_{I/d}(J(P))$.  Thus the full Gumbel
profile holds with this computable shift.
\end{theorem}
\begin{proof}
Normality implies $[A,K]=0$, and $U_t=e^{tK}$ is a
Hilbert--Schmidt isometry.  Both $K$ and $U_t$ preserve adjoints.
The leading map is $U_tP$.  For every adjoint-preserving
Hilbert--Schmidt isometry $U$ and every adjoint-preserving map
$M$, direct expansion of the Choi blocks gives
\[
 V_{I/d}(J(UM))=V_{I/d}(J(M)).
\]
To check the identity before the maximization, write
$J(M)=\sum_{ij}M(E_{ij})\otimes E_{ij}$.  The first term in
$V_{I/d}$ is a linear combination of pairings
$d\operatorname{Tr}(M(E_{ij})M(E_{kl}))$; the second is
$d\operatorname{Tr}(M(\pi^{\mathsf T})^2)$.
Both are preserved by $U$, since adjoint preservation and
Hilbert--Schmidt isometry preserve the bilinear trace pairing.
This proves constant amplitude along the orbit, and continuity
proves it on its closure.  Normality excludes nontrivial Jordan
blocks.  Apply Theorem~\ref{r13d:phase-classification}.
\end{proof}

\subsection{A rational qutrit with genuinely different limiting profiles}

The amplitude need not be constant.  All entries in the following
example are rational.  On the diagonal algebra of a qutrit set
\[
 \Pi=I-\frac{\boldsymbol1\boldsymbol1^{\mathsf T}}3,
 \qquad
 K=\begin{pmatrix}
  1/3&-2/3&1/3\\ 2/3&-1/3&-1/3\\ -1&1&0
 \end{pmatrix},\qquad
 Q=-3\Pi+K
  =\begin{pmatrix}
    -5/3&1/3&4/3\\5/3&-7/3&2/3\\0&2&-2
    \end{pmatrix}.
\]
Use column vectors for classical states.  The off-diagonal entries
$q_{ij}$ of $Q$ are nonnegative, its row and column sums vanish,
and its directed graph is irreducible.  Let $\mathcal D$ be
diagonal pinching and define the quantum generator
\begin{equation}\label{r13d:qutrit-generator}
 \mathcal L(X)=\sum_{i\ne j}q_{ij}
  \left(E_{ij}XE_{ji}-\tfrac12\{E_{jj},X\}\right)
                         +3(\mathcal D(X)-X).
\end{equation}
This is a primitive unital Lindblad generator with stationary
state $I/3$.  Its diagonal eigenvalues are $0,-3+i,-3-i$.
The three pairs of off-diagonal matrix units have decay rates
$5,29/6,31/6$, respectively.  Hence $\lambda=3$ and $m=0$.

\begin{proposition}[Cutoff without a single limiting profile]\label{index:proposition-1003}
\label{r13d:qutrit-nongumbel}
For \eqref{r13d:qutrit-generator}, the phase amplitude is
\begin{equation}\label{r13d:variance-amplitude}
 a(\theta)=3\max_{p\in\Delta_3}
 \left\{\sum_jp_j\|C_\theta e_j\|^2
                    -\|C_\theta p\|^2\right\},
 \qquad C_\theta=\Pi\cos\theta+K\sin\theta.
\end{equation}
It is positive, continuous and $\pi$-periodic, with
the explicit formula, for $x=\sin^2\theta$,
\begin{equation}\label{r13d:closed-amplitude}
 a(\theta)=
 \begin{cases}
  2+2x-2x^2+4x^3,&0\le x\le1/2,\\
  3/2+3x,&1/2\le x\le1.
 \end{cases}
\end{equation}
In particular,
\begin{equation}\label{r13d:two-amplitudes}
                       a(0)=2,\qquad a(\pi/2)=9/2.
\end{equation}
The tensor powers therefore have a bounded-window cutoff at
$(\log n)/6$, but have all the distinct subsequential profiles
\[
 F_\phi(c)=1-\exp\{-e^{-c}a(\phi+c/6)\}.
\]
There is no Gumbel limit after any bounded shift of this center
and any time window converging to a positive constant.
\end{proposition}
\begin{proof}
The identities $K\Pi=\Pi K=K$ and $K^2=-\Pi$ give the leading
classical map $e^{-3t}(\Pi\cos t+K\sin t)$ exactly.
Its Choi matrix is diagonal in the output--input product basis.
The functional $V_{I/3}$ consequently depends only on the
diagonal $p$ of the input prior and equals
\eqref{r13d:variance-amplitude}.

Here is the full optimization.  The maximum variance of finitely
many points equals the squared radius of their smallest enclosing
Euclidean ball.  In the three-point case used here this can also
be checked directly: for any proposed center $h$,
\[
 \sum_jp_j\|k_j\|^2-\Big\|\sum_jp_jk_j\Big\|^2
 =\sum_jp_j\|k_j-h\|^2
                         -\Big\|\sum_jp_jk_j-h\Big\|^2.
\]
The circumcenter of an acute triangle is a convex combination
of its vertices, giving equality with the circumradius bound.
For an obtuse triangle the midpoint of its longest side and
equal masses on its endpoints give the diameter-circle bound.
For the columns of $C_\theta$, put $c=\cos\theta$ and
$s=\sin\theta$.  Their squared pairwise distances are
\[
 D_{12}=2+4s^2,\qquad D_{23}=2-2cs,
 \qquad D_{31}=2+2cs.
\]
The only side that can be opposite an obtuse angle is side
$12$, and this happens exactly when $s^2\ge1/2$.
On the zero-sum plane $\det C_\theta=1$, so the triangle's
squared area remains $3/4$.  Its circumradius squared is
$D_{12}D_{23}D_{31}/12$.  Multiplication by three gives
$(2+4x)(1-x+x^2)$ in the acute case and
$3D_{12}/4$ in the obtuse case, which is
\eqref{r13d:closed-amplitude}.

At $\theta=0$ all three columns of $\Pi$ have squared norm
$2/3$.  Their mean at the uniform prior is zero, proving $a(0)=2$.
At $\theta=\pi/2$ denote the columns of $K$ by $k_1,k_2,k_3$.
Their first two columns satisfy $\|k_1-k_2\|^2=6$.
With $h=(k_1+k_2)/2=(-1/6,1/6,0)^{\mathsf T}$,
\[
 \|k_1-h\|^2=\|k_2-h\|^2=3/2,
 \qquad \|k_3-h\|^2=1/2.
\]
For any probability vector, its column variance is at most
$\sum_jp_j\|k_j-h\|^2\le3/2$.  The prior $(1/2,1/2,0)$
attains $3/2$, proving the second value in
\eqref{r13d:two-amplitudes}.  Periodicity follows because
$C_{\theta+\pi}=-C_\theta$ and $V$ is quadratic.

For the last assertion, suppose the centers are
$(\log n)/6+\delta_n$ with bounded $\delta_n$, and the windows
$w_n$ tend to $w>0$.  Extract a subsequence with
$\delta_n\to\delta$ and the phase at its center tending to
$\phi$.  The corresponding exponent of the product profile is
\[
                e^{-6\delta-6wc}a(\phi+wc).
\]
A Gumbel limit would require this to equal $e^{-c}$ for every
real $c$.  Boundedness above and below of the positive periodic
factor forces $6w=1$.  The resulting identity forces $a$ to be
constant, contrary to \eqref{r13d:two-amplitudes}.
\end{proof}

Spectral oscillations and omega-limit criteria for the existence
of a profile have predecessors in small-noise
Ornstein--Uhlenbeck theory; see Barrera--H\"ogele--Pardo
\cite{R13BarreraHogelePardo}.  The result here concerns the
globally optimized complete quantum relative-entropy contraction
coefficient.  Its amplitude is the finite semidefinite
optimization \eqref{r12d:quadratic-functional}, and its
tensor-power profile follows from the exact channel tensor law.
The rational qutrit example is also useful for separating a
cutoff location from the existence of a single profile.

\section{A driven qubit: exact contraction and all three cutoff regimes}
\label{r14d:qubit-section}

A two-dimensional system already displays the oscillatory obstruction
of Theorem~\ref{r13d:phase-classification}. It also connects the
short-time bracket filtration to a familiar Hamiltonian-assisted
noise mechanism. Let $X,Y,Z$ be the Pauli matrices, let $\gamma>0$,
and consider
\begin{equation}\label{r14d:driven-generator}
 \mathcal L_{\gamma,\omega}(\rho)
       =-\frac{i\omega}{2}[X,\rho]+\gamma(Z\rho Z-\rho),
       \qquad \omega\in\mathbb R\setminus\{0\}.
\end{equation}
The Hamiltonian and the dephasing axis are perpendicular. This
GKLS model and its irreducibility mechanism are standard; a
unitarily equivalent example appears in
\cite[Example~1]{R14FagnolaMora}. We calculate its globally
optimized complete and conditional entropy coefficient.

Put $q=\gamma^2-\omega^2$ and define the real entire function
\begin{equation}\label{r14d:h-function}
 h_q(t)=
 \begin{cases}
  \sinh(t\sqrt q)/\sqrt q,&q>0,\\
  t,&q=0,\\
  \sin(t\sqrt{-q})/\sqrt{-q},&q<0.
 \end{cases}
\end{equation}

\begin{theorem}[Exact driven-qubit coefficient]\label{index:theorem-1031}
\label{r14d:qubit-exact}
For every $t\ge0$,
\begin{equation}\label{r14d:qubit-coefficient}
 \boxed{\quad
 \eta_{\rm c}(e^{t\mathcal L_{\gamma,\omega}})
  =\eta_\Delta(e^{t\mathcal L_{\gamma,\omega}})
  =2e^{-2\gamma t}\bigl(1+2\gamma^2h_q(t)^2\bigr)
                                          -e^{-4\gamma t}.
 \quad}
\end{equation}
The semigroup is primitive with stationary state $I_2/2$, and
\begin{equation}\label{r14d:qubit-short-time}
 1-\eta_{\rm c}(e^{t\mathcal L_{\gamma,\omega}})
                  =\frac43\gamma^2\omega^2t^4+O(t^5).
\end{equation}
Its depth is $D=4$ and its uniform exponential rate from time zero
is zero, for every nonzero drive. All the conditional metric and
quasi-entropy coefficients identified in Theorem~\ref{r13q:all-conditional-metrics} have the same formula.
\end{theorem}
\begin{proof}
The Bloch matrix of the channel is
\[
 M_t=e^{-2\gamma t}\oplus B_t,\qquad
 B_t=e^{tA},\qquad
 A=\begin{pmatrix}-2\gamma&-\omega\\\omega&0\end{pmatrix}.
\]
Set $C=A+\gamma I$. Then $C^2=qI$, and
\[
 B_t=e^{-\gamma t}\bigl(c_q(t)I+h_q(t)C\bigr),
 \qquad c_q(t)^2-qh_q(t)^2=1.
\]
Here $c_q$ is the corresponding cosine or hyperbolic cosine,
and $c_0=1$. The eigenvalues of the generator on traceless
matrices are $-2\gamma$ and $-\gamma\pm\sqrt q$.
They have strictly negative real parts when $\omega\ne0$,
which proves primitivity.

Let $u,v>0$ be the two singular values of $B_t$. Its determinant
is $uv=e^{-2\gamma t}$. Since $\det M_t>0$, its real singular
value decomposition uses two rotations in $SO(3)$, hence unitary
pre- and postprocessing of the qubit channel. Its diagonal Bloch
form has singular values $uv,u,v$. Its four Pauli probabilities,
in a suitable order, are
\[
 \frac{(1+u)(1+v)}4,\quad
 \frac{(1-u)(1-v)}4,\quad
 \frac{(1+u)(1-v)}4,\quad
 \frac{(1-u)(1+v)}4.
\]
They are nonnegative because the channel is completely positive.
The harmonic error-basis formula therefore yields
\begin{equation}\label{r14d:qubit-singular-values}
 1-\eta_{\rm c}=(1-u^2)(1-v^2),\qquad
 \eta_{\rm c}=\operatorname{Tr}(B_tB_t^{\mathsf T})
                                            -e^{-4\gamma t}.
\end{equation}
The formula extends to zero probabilities by continuity or the
singular error-basis case. Direct multiplication, using
$\operatorname{Tr}C=0$ and
$\operatorname{Tr}(CC^{\mathsf T})=2(\gamma^2+\omega^2)$, gives
\[
 \operatorname{Tr}(B_tB_t^{\mathsf T})
      =2e^{-2\gamma t}\bigl(1+2\gamma^2h_q(t)^2\bigr).
\]
This proves \eqref{r14d:qubit-coefficient}.

Equivalently its deficit is
\[
 1-\eta_{\rm c}
    =4e^{-2\gamma t}
         \bigl[\sinh^2(\gamma t)-\gamma^2h_q(t)^2\bigr].
\]
The $t^2$ terms cancel; the $t^4$ coefficient in brackets is
$\gamma^2(\gamma^2-q)/3=\gamma^2\omega^2/3$, proving
\eqref{r14d:qubit-short-time}.

For the filtration, take $L=\sqrt\gamma Z$ and
$G=-\gamma I/2-i\omega X/2$. The successive spans are
\[
 \mathcal F_0=\mathbb CI,\qquad
 \mathcal F_1=\mathcal F_2=\operatorname{span}\{I,Z\},\qquad
 \mathcal F_3=\operatorname{span}\{I,Z,Y\},\qquad
 \mathcal F_4=M_2.
\]
Indeed $\delta(L)=-\omega\sqrt\gamma Y$, and its product
with $L$ supplies $X$ at weight four. No preceding space has
a nonzero full row: its orthogonal complement contains the
invertible matrix $X$. Thus $D=4$, consistently with the
exact leading term. The rate conclusion follows from
Theorem~\ref{r14d:depth-theorem}.
\end{proof}

\subsection{Overdamping, a Jordan point, and oscillating profiles}

Write
$\eta_n(t)=\eta_{\rm c}((e^{t\mathcal L_{\gamma,\omega}})^{\otimes n})$.
The tensor law gives the exact finite-$n$ identity
\begin{equation}\label{r14d:qubit-tensor}
                       \eta_n(t)=1-(1-\eta_1(t))^n.
\end{equation}

\begin{corollary}[The complete cutoff diagram]\label{index:corollary-1033}
\label{r14d:qubit-cutoff}
The following limits hold locally uniformly in $c\in\mathbb R$.
\begin{enumerate}
 \item If $0<|\omega|<\gamma$, put
 $\kappa=\sqrt{\gamma^2-\omega^2}$ and $\lambda=\gamma-\kappa$.
 Then
 \[
 \eta_n\left(\frac{\log n+\log(\gamma^2/\kappa^2)+c}
                         {2\lambda}\right)
                  \longrightarrow1-\exp(-e^{-c}).
 \]
 \item At the critical point $|\omega|=\gamma$,
 \[
 \eta_n\left(\frac{\log n+2\log\log n+c}{2\gamma}\right)
                  \longrightarrow1-\exp(-e^{-c}).
 \]
 The slow Bloch block is a nontrivial Jordan block. The exact
 $2\log\log n$ correction survives in the entropy cutoff.
 \item If $|\omega|>\gamma$, put
 $\Omega=\sqrt{\omega^2-\gamma^2}$ and
 $b_n=(\log n)/(2\gamma)$. Along every subsequence for which
 $\Omega b_n\to\theta\pmod\pi$,
 \begin{align}
 \eta_n\left(b_n+\frac{c}{2\gamma}\right)
 &\longrightarrow F_\theta(c),\label{r14d:qubit-phase-profile}\\
 F_\theta(c)
 &=1-\exp\!\left\{-e^{-c}
       \left[2+\frac{4\gamma^2}{\Omega^2}
          \sin^2\left(\theta+\frac{\Omega c}{2\gamma}\right)
       \right]\right\}.\notag
 \end{align}
 Every phase $\theta\in\mathbb R/\pi\mathbb Z$ occurs, and
 these are all subsequential profiles. There is a bounded-window
 cutoff at $b_n$, but no full-sequence profile there.
\end{enumerate}
In the third case no bounded recentering, together with a window
converging to a positive constant, produces any full-sequence
profile. In particular it cannot produce a Gumbel profile.
\end{corollary}
\begin{proof}
In the first case, \eqref{r14d:qubit-coefficient} gives
\[
 \eta_1(t)=\frac{\gamma^2}{\kappa^2}
                       e^{-2(\gamma-\kappa)t}(1+o(1)).
\]
In the second case,
$\eta_1(t)=4\gamma^2t^2e^{-2\gamma t}(1+o(1))$.
At the stated centers, $n\eta_1(t)\to e^{-c}$ in both cases.
In the third case the exact formula is
\[
 \eta_1(t)=e^{-2\gamma t}a(\Omega t)-e^{-4\gamma t},
 \qquad a(\theta)=2+\frac{4\gamma^2}{\Omega^2}\sin^2\theta.
\]
The phase subsequences give the exponent in
\eqref{r14d:qubit-phase-profile}. In all three cases
$n\eta_1(t)^2\to0$ uniformly on compact $c$ intervals, so
\eqref{r14d:qubit-tensor} proves the limits.
The phase sequence has increments tending to zero and runs
unboundedly around the circle, so every phase occurs.
Positivity and boundedness of $a$ give the bounded-window cutoff.
The last assertion follows from the next proposition.
\end{proof}

\begin{figure}[p]
\centering
\includegraphics[width=\linewidth]{01-driven-qubit-regimes.pdf}
\caption{Exact driven-qubit formulas at $\gamma=1$.
Panel (a) shows the fourth-order deficit for three nonzero drive strengths.
Panels (b) and (c) use the exact finite-$n$ coefficient at the centers
and windows in Corollary~\ref{r14d:qubit-cutoff}; the dashed curve is
$1-\exp(-e^{-c})$. Panel (d) shows three of the distinct subsequential
profiles at $\omega=\sqrt2$. The curves illustrate the proved
formulas and are not used as verification of their limits.}
\label{r14d:fig:qubit-regimes}
\end{figure}

\subsection{Bounded recentering cannot repair spectral oscillation}

The last conclusion is not limited to the qubit example. It
strengthens the centering qualification in the spectral-profile
classification.

\begin{proposition}[Rigidity of profile existence]\label{index:proposition-1004}
\label{r14d:recentering-rigidity}
Use the fixed primitive-generator notation of
Theorem~\ref{r13d:phase-classification}: canonical centers $b_n$,
slow rate $\lambda$, compact phase group $T_{\mathcal L}$,
phase flow $z(t)$, and positive continuous amplitude $a$.
There exist bounded real shifts $\delta_n$ and windows
$w_n\to w\in(0,\infty)$ for which
\[
 \eta_{\rm c}\bigl(\mathcal N_{b_n+\delta_n+w_nc}^{\otimes n}\bigr)
\]
has a full-sequence profile if and only if $a$ is constant.
When $a$ is constant the profile is an affine Gumbel profile.
\end{proposition}
\begin{proof}
The constant case is already part of
Theorem~\ref{r13d:phase-classification}. Conversely, extract any
subsequence with $\delta_n\to\delta$ and $z(b_n)\to z$.
Equation~\eqref{r13d:one-copy-phase} makes the profile exponent
\[
 -\log(1-F(c))
   =e^{-2\lambda\delta-2\lambda wc}
                       a\bigl(z\,z(\delta+wc)\bigr).
\]
If a full-sequence profile exists, the left side is independent
of the chosen subsequence. Multiply by $e^{2\lambda wc}$ and
take the Ces\`aro mean over $c\in[0,T]$ as $T\to\infty$.
The flow is dense in $T_{\mathcal L}$, so the mean is
\[
                e^{-2\lambda\delta}\int_{T_{\mathcal L}}a\,dm,
\]
where $m$ is normalized Haar measure. This familiar averaging
identity follows first for characters: every nonconstant character
has nonzero flow frequency and mean zero; uniform approximation
by finite linear combinations of characters gives it for $a$.
The integral is strictly positive. Thus every subsequential limit
of $\delta_n$ is the same, so $\delta_n\to\delta$.

Every $z\in T_{\mathcal L}$ is attained by $z(b_n)$ along a
subsequence. At $c=0$, full-sequence convergence now forces
$a(z\,z(\delta))$ to be independent of $z$. Hence $a$ is
constant on the group. In that case the displayed exponent is
a positive constant times $e^{-2\lambda wc}$, as asserted.
\end{proof}

The driven qubit realizes the exact coefficient, fourth-order onset,
cutoff regimes and recentering obstruction in the smallest nontrivial
quantum dimension.

\section{Two entropy scales and max-relative tensor cutoff}
\label{r15p:section}

The max-relative coefficient is linear to first order near a faithful
replacement channel.  The relative-entropy coefficient is quadratic
there.  This difference gives two distinct tensor-power contraction
times for every fixed primitive semigroup.

\subsection{A uniform order-interval expansion}

Fix a faithful output state $\sigma$ and write
$T=\sigma\otimes I_A$.  For a Hermitian matrix $H$ on $B\otimes A$
put
\[
 \widehat H=(\sigma^{-1/2}\otimes I_A)
                   H(\sigma^{-1/2}\otimes I_A).
\]
Define the finite semidefinite optimization
\begin{align}
 V^{\max}_\sigma(H)
 &=\min_{g\ge0,\,Z=Z^*}
       \{g:0\preceq H-Z\otimes I_A\preceq gT\}
                         \label{r15p:linear-functional}\\
 &=2\min_{Y=Y^*}
        \|\widehat H-Y\otimes I_A\|_\infty.
                         \label{r15p:quotient-norm}
\end{align}
The second expression shows that this is a seminorm, whose kernel
consists exactly of the replacement directions $Z\otimes I_A$.
The minima exist: centers in the operator-norm problem may be
restricted to a bounded set.

\begin{lemma}[Uniform first-order expansion]\label{index:lemma-1018}\label{r15p:linear-expansion}
Suppose $J=T+E$ is the Choi matrix of a channel $\mathcal N$ and
$r=\|\widehat E\|_\infty<1$.  Then
\begin{equation}\label{r15p:quantitative-sandwich}
 \frac{V^{\max}_\sigma(E)}{1+r}
 \le\eta_{\rm c}^{\max}(\mathcal N)
      =\eta_\Delta^{\max}(\mathcal N)
 \le\frac{V^{\max}_\sigma(E)}{1-r}.
\end{equation}
In particular,
\begin{equation}\label{r15p:uniform-remainder}
 \left|\eta_{\rm c}^{\max}(\mathcal N)-V^{\max}_\sigma(E)\right|
 \le\frac{rV^{\max}_\sigma(E)}{1-r}
 \le\frac{2r^2}{1-r}.
\end{equation}
For $J_\varepsilon=T+\varepsilon H$ with
$\operatorname{Tr}_B H=0$, this gives the two-sided expansion
\[
 \eta_{\rm c}^{\max}(\mathcal N_\varepsilon)
 =|\varepsilon|V^{\max}_\sigma(H)+O(\varepsilon^2).
\]
The remainder is uniform for $H$ in a bounded set, and all
sufficiently small real $\varepsilon$ give valid channels.

If the Hermiticity-preserving map $\mathcal E$ with Choi matrix
$H$ annihilates an input state $\omega$, then
\begin{equation}\label{r15p:coercivity}
 \|\widehat H\|_\infty
       \le V^{\max}_\sigma(H)
       \le2\|\widehat H\|_\infty.
\end{equation}
\end{lemma}
\begin{proof}
Whitening turns the order interval in
\eqref{r15p:linear-functional} into
$0\preceq\widehat H-Z'\otimes I\preceq gI$.
Its midpoint is $Y=Z'+(g/2)I_B$, proving one direction of
\eqref{r15p:quotient-norm}; conversely an operator-norm ball of
radius $q$ about $Y\otimes I$ gives this interval with
$Z'=Y-qI_B$ and $g=2q$.  In particular
$V^{\max}_\sigma(H)\le2\|\widehat H\|_\infty$.

Set $\delta=1-\kappa(\mathcal N)$ and whiten its optimal center
as $I_B+Z$.  The exact Choi order interval becomes
\[
 0\preceq\widehat E-Z\otimes I_A
                   \preceq\delta(I+\widehat E).
\]
Since $(1-r)I\preceq I+\widehat E\preceq(1+r)I$, this
implies $V^{\max}_\sigma(E)\le\delta(1+r)$.
Conversely a minimizing interval for $V^{\max}_\sigma(E)$
is bounded above by
$[V^{\max}_\sigma(E)/(1-r)](I+\widehat E)$ and so gives a
feasible center with that defect.  Theorem~\ref{r15q:max-exact}
proves \eqref{r15p:quantitative-sandwich}, and subtraction proves
\eqref{r15p:uniform-remainder}.  No optimizer is differentiated.
Faithfulness of $T$ and the partial-trace condition guarantee
positivity and trace preservation for both signs of small
$\varepsilon$.

For the last assertion, the weighted partial trace
\[
 F_\omega(X)=\operatorname{Tr}_A[X(I_B\otimes\omega^{\mathsf T})]
\]
is unital and completely positive, and
$F_\omega(\widehat H)
 =\sigma^{-1/2}\mathcal E(\omega)\sigma^{-1/2}=0$.
Hence for every Hermitian $Y$,
\[
 \|Y\|_\infty\le\|\widehat H-Y\otimes I_A\|_\infty,
 \qquad
 \|\widehat H\|_\infty
       \le2\|\widehat H-Y\otimes I_A\|_\infty.
\]
Minimizing proves \eqref{r15p:coercivity}.
\end{proof}

\subsection{Every primitive semigroup and all its phase profiles}

Let $\mathcal N_t=e^{t\mathcal L}$ act on a space of dimension
$d\ge2$ and converge to $\mathcal R_\sigma$ for a faithful
state $\sigma$.  Let $\lambda>0$ be the smallest decay rate
$-\operatorname{Re}\zeta$ among nonzero eigenvalues of
$\mathcal L$, and let $m\ge0$ be one less than the largest
Jordan-block size on the line $\operatorname{Re}\zeta=-\lambda$.
Use the retained spectral notation of
Theorem~\ref{r13d:phase-classification}:
\[
 z(t)=(e^{i\omega t})_\omega,\qquad
 T_{\mathcal L}=\overline{\{z(t):t\in\mathbb R\}},\qquad
 B(z)=\sum_\omega z_\omega B_\omega.
\]
Thus \eqref{r13d:leading-jordan} reads
\begin{equation}\label{r15p:leading-jordan}
 J(\mathcal N_t-\mathcal R_\sigma)
   =t^me^{-\lambda t}\bigl(B(z(t))+o(1)\bigr).
\end{equation}
Set
\[
 a_\infty(z)=V^{\max}_\sigma(B(z)),\qquad
 \eta_n^{\max}(t)=\eta_{\rm c}^{\max}(\mathcal N_t^{\otimes n}).
\]

\begin{theorem}[Universal max-relative tensor cutoff]\label{index:theorem-1032}
\label{r15p:max-cutoff}
The function $a_\infty$ is continuous and bounded above and below
by strictly positive constants.  Define, for all sufficiently
large $n$,
\begin{equation}\label{r15p:max-center}
 b_n^{\max}
 =\frac{\log n+m\log\log n-m\log\lambda}{\lambda}.
\end{equation}
The family $\eta_n^{\max}$ has a bounded-window cutoff at
$b_n^{\max}$.  More precisely, on every sequence with
$z(b_n^{\max})\to z\in T_{\mathcal L}$,
\begin{equation}\label{r15p:max-profiles}
 \eta_n^{\max}(b_n^{\max}+c)
 \longrightarrow
 F_z^{\max}(c)
 =1-\exp\!\left[-e^{-\lambda c}
                         a_\infty(z\,z(c))\right],
\end{equation}
locally uniformly in $c\in\mathbb R$.
Every $z\in T_{\mathcal L}$ occurs along a subsequence, and
these are all the subsequential profiles.  The conditional
max-relative coefficient has the same assertions.

For every fixed $\varepsilon\in(0,1)$, its contraction time is
\begin{equation}\label{r15p:max-mixing-time}
 T_n^{\max}(\varepsilon)
 :=\inf\{t:\eta_n^{\max}(t)\le\varepsilon\}
 =b_n^{\max}+O_\varepsilon(1).
\end{equation}
\end{theorem}
\begin{proof}
The map with Choi matrix $B(z)$ annihilates $\sigma$ for every
$z\in T_{\mathcal L}$.  Projecting it onto any retained
generalized eigenspace gives a fixed nonzero spectral map times
a unit complex phase.  Therefore $\|B(z)\|$ is bounded away
from zero throughout the compact phase group, as in the proof
of Theorem~\ref{r13d:phase-classification}.
The quotient-norm formula and \eqref{r15p:coercivity} make
$a_\infty$ continuous and uniformly positive.
Applying the uniform expansion gives
\begin{equation}\label{r15p:max-one-copy}
 \eta_{\rm c}^{\max}(\mathcal N_t)
 =t^me^{-\lambda t}\bigl(a_\infty(z(t))+o(1)\bigr),
\end{equation}
with an error uniform on bounded translates of $t$.

The normalization in \eqref{r15p:max-center} gives
$n(b_n^{\max})^me^{-\lambda b_n^{\max}}\to1$.
Along the stated phase sequence, uniformly for bounded $c$,
\[
 n\eta_{\rm c}^{\max}(\mathcal N_{b_n^{\max}+c})
       \longrightarrow e^{-\lambda c}a_\infty(z\,z(c)),
 \qquad
 n\eta_{\rm c}^{\max}(\mathcal N_{b_n^{\max}+c})^2\to0.
\]
The exact tensor law \eqref{r15q:kappa-product} gives
\[
 \eta_n^{\max}(t)
     =1-\bigl(1-\eta_{\rm c}^{\max}(\mathcal N_t)\bigr)^n,
\]
which proves \eqref{r15p:max-profiles}.
Since $b_n^{\max}\uparrow\infty$ and successive increments
tend to zero, its sampled phases have the full limit set
$T_{\mathcal L}$, by the same compact-group recurrence argument
as in Theorem~\ref{r13d:phase-classification}.  Compactness gives
the converse exhaustion of profiles.

The upper and lower bounds on $a_\infty$ imply
\begin{align*}
 \lim_{c\to\infty}\limsup_n\eta_n^{\max}(b_n^{\max}+c)&=0,\\
 \lim_{c\to\infty}\liminf_n\eta_n^{\max}(b_n^{\max}-c)&=1.
\end{align*}
These are the bounded-window cutoff assertions.  Monotonicity
under composition gives \eqref{r15p:max-mixing-time}.
\end{proof}

\begin{corollary}[A factor of two in the leading contraction time]\label{index:corollary-1034}
\label{r15p:two-scales}
Define $T_n^D(\varepsilon)$ as in
\eqref{r15p:max-mixing-time}, with the complete relative-entropy
coefficient in place of the max-relative coefficient.
For the same fixed primitive semigroup and fixed levels
$\varepsilon_D,\varepsilon_\infty\in(0,1)$,
\begin{align}
 T_n^D(\varepsilon_D)
   &=\frac{\log n+2m\log\log n}{2\lambda}+O(1),
                                      \label{r15p:kl-time}\\
 T_n^{\max}(\varepsilon_\infty)
   &=\frac{\log n+m\log\log n}{\lambda}+O(1).
                                      \label{r15p:max-time}
\end{align}
Consequently
\begin{align*}
 \frac{T_n^{\max}(\varepsilon_\infty)}{T_n^D(\varepsilon_D)}
       &\longrightarrow2,\\
 T_n^{\max}(\varepsilon_\infty)-2T_n^D(\varepsilon_D)
       &=-\frac m\lambda\log\log n+O(1).
\end{align*}
\end{corollary}
\begin{proof}
Combine Theorem~\ref{r12d:general-cutoff}, based on the
quadratic relative-entropy expansion, with
Theorem~\ref{r15p:max-cutoff}.  The displayed difference keeps
the Jordan correction; the two centers need not differ by a
bounded amount after doubling the relative-entropy center.
\end{proof}

\subsection{Exactly when a full profile exists}

\begin{proposition}[Profile existence and bounded recentering]\label{index:proposition-1005}
\label{r15p:profile-rigidity}
A full-sequence profile at \eqref{r15p:max-center} exists if
and only if $a_\infty$ is constant on $T_{\mathcal L}$.
More generally, bounded shifts $\delta_n$ and windows
$w_n\to w\in(0,\infty)$ can give a full-sequence profile for
$\eta_n^{\max}(b_n^{\max}+\delta_n+w_nc)$ only if
$a_\infty$ is constant.  If $a_\infty\equiv A$, the center
$b_n^{\max}+(\log A)/\lambda$ and window $1/\lambda$ give
the Gumbel profile $1-\exp(-e^{-c})$.
\end{proposition}
\begin{proof}
At the canonical center, evaluate \eqref{r15p:max-profiles}
at $c=0$ and use attainability of every phase.
For the general assertion, pass to a subsequence on which
$\delta_n\to\delta$ and $z(b_n^{\max})\to z$.  Its profile
exponent is
\[
 -\log(1-F(c))
 =e^{-\lambda\delta-\lambda wc}
                   a_\infty(z\,z(\delta+wc)).
\]
If a full-sequence profile exists, multiply by $e^{\lambda wc}$
and take the Ces\`aro mean over $c\in[0,T]$ as $T\to\infty$.
The dense compact-group flow gives
$e^{-\lambda\delta}\int a_\infty\,dm$, with $m$ normalized
Haar measure.  Its integral is positive, so every subsequential
limit of $\delta_n$ must coincide.  Thus $\delta_n\to\delta$.
All phases remain attainable; evaluating the common profile
at zero forces $a_\infty$ to be constant.  This is the same
averaging argument as Proposition~\ref{r14d:recentering-rigidity}.
The constant-amplitude formula follows by the stated shift.
\end{proof}

In particular a real spectral edge gives a Gumbel profile,
including nontrivial Jordan blocks.  The general phenomenon of
quantum tensor-product cutoff has prior treatments
\cite{R12KastoryanoReebWolf}; spectral phase criteria for profiles
also occur in other stochastic settings
\cite{R13BarreraHogelePardo}.  Here the exact max-relative
coefficient supplies the quotient-norm amplitude and the tensor
identity, and hence the displayed profiles and comparison of
contraction times.  These are globally optimized complete
two-state coefficients, with equal-valued conditional versions.

\begin{research}\label{index:research-1003}
Which interaction terms in a local quantum Markov generator change the order of vanishing of the complete contraction deficit as the number of sites grows?
\end{research}

\section{The product condition and a family of non-Gumbel profiles}
\label{r13p:section}

We now allow the factors, dimensions and decay rates to vary
with the row of a triangular array.  Let
$\mathcal N_{nj,t}$, $1\le j\le k_n$, be primitive quantum
Markov semigroups, with dimensions $2\le d_{nj}\le D$,
stationary states $\sigma_{nj}$ and spectral decay rates
$\lambda_{nj}>0$.  Assume that constants $s>0,C<\infty$
independent of $n,j$ satisfy
\begin{equation}\label{r13p:uniform-hypotheses}
 \sigma_{nj}\succeq sI,\qquad
 \|\mathcal N_{nj,t}-\mathcal R_{\sigma_{nj}}\|_{2\to2}
                     \le C e^{-\lambda_{nj}t}\quad(t\ge0).
\end{equation}
The norm is the operator norm induced by Hilbert--Schmidt norm.
For example these assumptions hold for uniformly faithful KMS
reversible factors of bounded dimension.  They also hold for
unital Hilbert--Schmidt normal factors of bounded dimension.
Rates need not be comparable and the number of factors may vary.

Write
\[
 \eta_n(t)=\eta_{\rm c}\left(\bigotimes_{j=1}^{k_n}
                                           \mathcal N_{nj,t}\right),
 \quad \lambda_n=\min_j\lambda_{nj},\quad
 S_n(t)=\sum_{j=1}^{k_n}e^{-2\lambda_{nj}t}.
\]
Assume $k_n\ge2$, and let $\tau_n>0$ be the unique solution
of $S_n(\tau_n)=1$.
A cutoff means that there are times $t_n>0$ such that
$\eta_n((1-\delta)t_n)\to1$ and
$\eta_n((1+\delta)t_n)\to0$ for every $0<\delta<1$.

\begin{lemma}[Uniform exponential comparison]\label{index:lemma-1019}
\label{r13p:comparison}
Under \eqref{r13p:uniform-hypotheses}, a constant
$C_0=C_0(D,s,C)$ satisfies, for every factor and all $t\ge0$,
\begin{equation}\label{r13p:single-bounds}
 e^{-2\lambda_{nj}t}
 \le\eta_{\rm c}(\mathcal N_{nj,t})
 \le C_0e^{-2\lambda_{nj}t}.
\end{equation}
Consequently
\begin{equation}\label{r13p:product-bounds}
       1-e^{-S_n(t)}\le\eta_n(t)\le C_0 S_n(t).
\end{equation}
\end{lemma}
\begin{proof}
For the lower bound, restrict the relative-entropy quotient to
infinitesimal traceless Hermitian perturbations of the stationary
state.  Its quadratic form is the positive definite
Bogoliubov--Kubo--Mori metric.  The resulting local quotient is
the squared operator norm of the channel on the real tangent
space in this same metric at input and output.  That norm is at
least its spectral radius $e^{-\lambda_{nj}t}$, also when the
dominant eigenvalues are a nonreal conjugate pair.  The complete
coefficient dominates this unassisted local quotient.

For the upper bound note that
\[
 \|J(\mathcal N_{nj,t}-\mathcal R_{\sigma_{nj}})\|_2
                     \le DCe^{-\lambda_{nj}t}.
\]
The inverse expansions in Lemma~\ref{r12d:quadratic} have
uniform constants when $d\le D$ and $\sigma\succeq sI$:
use the same Neumann radius below $s$ and then compactness of
the state spaces.  That lemma and its upper quadratic bound
therefore give the desired estimate when
$\lambda_{nj}t$ exceeds a constant depending only on $D,s,C$.
For smaller times enlarge the constant and use $\eta_{\rm c}\le1$.
Finally apply the exact tensor law, $1-x\le e^{-x}$, and the
union bound $1-\prod_j(1-x_j)\le\sum_jx_j$.
\end{proof}

\begin{theorem}[The product condition for complete contraction]\label{index:theorem-1033}
\label{r13p:product-condition}
Under \eqref{r13p:uniform-hypotheses}, the following are equivalent:
\begin{enumerate}
\item The product family has a cutoff.
\item $\lambda_n\tau_n\to\infty$.
\item For one fixed $\varepsilon\in(0,1)$, the contraction time
 $T_n(\varepsilon)=\inf\{t:\eta_n(t)\le\varepsilon\}$ satisfies
 $\lambda_nT_n(\varepsilon)\to\infty$.
\end{enumerate}
When these conditions hold, the third condition holds for every
$\varepsilon\in(0,1)$, the cutoff center can be chosen as
$\tau_n$, and the window is $O(1/\lambda_n)$.  More precisely,
\begin{align}
 &\lim_{c\to\infty}\limsup_n
                 \eta_n(\tau_n+c/\lambda_n)=0,\label{r13p:upper-window}\\
 &\lim_{c\to\infty}\liminf_n
                 \eta_n(\tau_n-c/\lambda_n)=1,\label{r13p:lower-window}\\
 &T_n(\varepsilon)=\tau_n+O_\varepsilon(1/\lambda_n).
                                      \label{r13p:mixing-time}
\end{align}
\end{theorem}
\begin{proof}
For $c>0$ the definition of $\tau_n$ implies
\[
 S_n(\tau_n+c/\lambda_n)\le e^{-2c},\qquad
 S_n(\tau_n-c/\lambda_n)\ge e^{2c},
\]
whenever the second time is nonnegative.  If condition 2 holds,
both times are nonnegative for every fixed $c$ and all large
$n$.  Bounds \eqref{r13p:product-bounds} prove
\eqref{r13p:upper-window}--\eqref{r13p:mixing-time}, hence 1
and 3, with the latter valid for every level.

If a cutoff occurs at $t_n$, the slowest factor and
\eqref{r13p:single-bounds} give
$\eta_n((1+\delta)t_n)\ge e^{-2\lambda_n(1+\delta)t_n}$.
Its convergence to zero implies $\lambda_nt_n\to\infty$.
Cutoff and monotonicity imply $T_n(\varepsilon)/t_n\to1$
for every fixed level, so condition 3 follows.

It remains to show that condition 3 implies 2.  At
$T=T_n(\varepsilon)$ all single-factor coefficients are at most
$C_0e^{-2\lambda_nT}=o(1)$.  At these late times their Choi
matrices lie in a common positive definite neighborhood of their
replacers.  The finite Choi optimization is continuous there,
and hence $\eta_n(T)=\varepsilon$.  Writing the exact tensor
identity in logarithmic form gives
\[
 \sum_j\eta_{\rm c}(\mathcal N_{nj,T})
                         \longrightarrow-\log(1-\varepsilon).
\]
By \eqref{r13p:single-bounds}, $S_n(T)$ stays between two
positive constants.  Since $S_n(\tau_n)=1$ and all its
exponents are at least $2\lambda_n$, it follows that
$|T-\tau_n|=O_\varepsilon(1/\lambda_n)$.  Therefore
$\lambda_n\tau_n\to\infty$.
\end{proof}

For the reversible example claimed above, equip observables with
\[
 \langle A,B\rangle_\sigma=
 \operatorname{Tr}(\sigma^{1/2}A^*\sigma^{1/2}B).
\]
When $\sigma\succeq sI$, this squared norm lies between
$s\|A\|_2^2$ and $\|A\|_2^2$.  Self-adjointness of the
Heisenberg generator gives decay $e^{-\lambda t}$ off its
stationary projection in that norm.  Norm comparison and duality
give \eqref{r13p:uniform-hypotheses} with $C=s^{-1/2}$.
For the unital normal example use the ordinary spectral theorem
with $C=1$.

The condition ``gap times mixing time tends to infinity'' is
the classical product condition.  Chen--Kumagai
\cite[Remark~5.2]{R13ChenKumagai} discuss its validity for classes
of product chains and give criteria through Hellinger distance.
The theorem above concerns complete relative-entropy contraction
for the explicitly specified quantum arrays.  It does not
assert a criterion for arbitrary classical total-variation
families or for quantum arrays without
\eqref{r13p:uniform-hypotheses}.

\subsection{Every compactly supported positive Laplace profile is attainable}

The existence of a cutoff does not force a Gumbel profile even
when every individual factor is a reversible qubit channel.
Let $\mu$ be a nonzero finite positive measure supported in an
interval $[a,b]\subset(0,\infty)$, and put
\begin{equation}\label{r13p:laplace-profile}
 F_\mu(c)=1-\exp\left[-\int_a^b e^{-uc}\,\mu(du)\right].
\end{equation}

\begin{theorem}[Reversible qubit realization of Laplace profiles]\label{index:theorem-1034}
\label{r13p:laplace-realization}
For every such $\mu$, there is a triangular array of reversible
qubit depolarizing semigroups whose complete contraction
coefficients have the locally uniform limit
\[
                    \eta_n(n+c)\longrightarrow F_\mu(c).
\]
The family has a cutoff with a bounded window.  Up to an affine
change of the variable $c$, its limiting profile is Gumbel if
and only if $\mu$ is supported at a single point.
\end{theorem}
\begin{proof}
For the qubit depolarizing semigroup with decay rate $u/2$,
the exact one-factor coefficient is
\[
          h_u(t)=\frac{3e^{-ut}}{1+2e^{-ut/2}}.
\]
Partition $[a,b]$ into at most $O(n^2)$ intervals of length
at most $n^{-2}$, choose $u_{nj}$ in each nonempty interval,
and let $\mu_{nj}$ be its mass.  Include
\[
                 m_{nj}=\left\lfloor
                       \mu_{nj}e^{nu_{nj}}/3\right\rfloor
\]
copies of that rate.  Zero multiplicities are omitted.
The weighted measures
$\sum_j3m_{nj}e^{-nu_{nj}}\delta_{u_{nj}}$ converge weakly
to $\mu$: rounding changes their total mass by at most
$O(n^2e^{-an})$, and the mesh tends to zero.  Their supports
stay in $[a,b]$, so their Laplace transforms converge uniformly
on compact real intervals.  Consequently
\[
 \sum_jm_{nj}h_{u_{nj}}(n+c)
                \longrightarrow\int_a^be^{-uc}\,\mu(du),
 \qquad \max_jh_{u_{nj}}(n+c)\longrightarrow0,
\]
uniformly on compact $c$-intervals.  The exact tensor identity
and the expansion of $\log(1-x)$ prove the stated profile.
The profile tends to one and zero at the two ends of the real
line, which yields the bounded-window cutoff.

Finally, the logarithm of the positive Laplace transform has
second derivative equal to the variance of $u$ under the
exponentially tilted normalized measure.  This derivative
vanishes for every $c$ exactly when $\mu$ is a point mass.
An affine Gumbel profile has a single exponential as its
inner exponent, so the equivalence follows.
\end{proof}

For example two atoms with different rates give
$1-\exp(-A e^{-ac}-B e^{-bc})$ with $A,B>0$ and $a\ne b$.
This example has no spectral oscillation.  The variable rates
alone produce a non-Gumbel profile.

\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Id}{\operatorname{id}}
\providecommand{\diag}{\operatorname{diag}}

\section{Exact mutual-information contraction of qubit depolarization}
\label{r9mi:section}

\begin{theorem}[Exact qubit depolarizing mutual-information coefficient]\label{index:theorem-1035}
\label{r9mi:exact}
Let
\[
 \mathcal D_t(X)=tX+(1-t)\Tr(X)\frac{I_2}{2},
 \qquad -\frac13\leq t\leq1.
\]
Then
\begin{equation}\label{r9mi:formula}
 \boxed{\displaystyle
 \eta_{\rm MI}(\mathcal D_t)=\eta_D^p(\mathcal D_t)
          =\frac{2t^2}{1+t}.}
\end{equation}
The supremum in \eqref{r9mi:definition} is unchanged if the reference
is restricted to a qubit and the input is restricted to separable
two-qubit states. For nontrivial noise the optimal value is approached
by faithful states with arbitrarily small positive mutual information.
\end{theorem}

The upper bound uses a quadratic contraction law for coherence between
two blocks. We give a proof independent of any contraction formula.

\begin{lemma}[Quadratic contraction between two blocks]\label{index:lemma-1020}
\label{r9mi:even-entropy}
Let $Z=Z^*=Z^{-1}$, let $\tau$ be a state, and let $H=H^*$ satisfy
$Z\tau Z=\tau$, $ZHZ=-H$, and $\tau\pm H\succeq0$.
Then for every $-1\leq x\leq1$,
\begin{equation}\label{r9mi:quadratic-coherence}
 D(\tau+xH\Vert\tau)\leq x^2D(\tau+H\Vert\tau).
\end{equation}
\end{lemma}
\begin{proof}
Work on the support of $\tau$ and first suppose that
$\tau\pm H$ are strictly positive there. Put
\[
 f(x)=D(\tau+xH\Vert\tau),\qquad
 K_u=(\tau+uI)^{-1/2}H(\tau+uI)^{-1/2}.
\]
The resolvent formula for the logarithmic derivative gives
\begin{equation}\label{r9mi:even-hessian}
 f''(x)=\int_0^\infty
       \Tr[K_u^2(I+xK_u)^{-2}]\,du.
\end{equation}
Since $ZK_uZ=-K_u$, the eigenvalues of $K_u$ occur in opposite
pairs. Integrating twice, with $f(0)=f'(0)=0$, gives
\begin{equation}\label{r10mi:logdet}
 D(\tau+xH\Vert\tau)
    =-\frac12\int_0^\infty\Tr\log(I-x^2K_u^2)\,du.
\end{equation}
All integrals converge: $\|K_u\|\le q<1$ uniformly and
$\Tr K_u^2=O(u^{-2})$ as $u\to\infty$.
For $0\le y\le1$, convexity of $-\log$ on the spectrum gives
\[
 -\log(I-yK_u^2)\preceq y[-\log(I-K_u^2)].
\]
Set $y=x^2$ and integrate to obtain the claimed quadratic bound.
The same identity also records the positive-coefficient expansion
\begin{equation}\label{r9mi:even-series}
 f(x)=\sum_{m=1}^\infty c_mx^{2m},\qquad
 c_m=\frac1{2m}\int_0^\infty\Tr(K_u^{2m})\,du\ge0.
\end{equation}
For boundary states, positivity of $\tau\pm H$ implies that $H$
is supported on $\operatorname{supp}\tau$. Replace $H$ by $rH$,
$0<r<1$, and let $r\uparrow1$, using continuity relative to the
positive reference on that support.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r9mi:exact}: upper bound]
Take a faithful state $\rho_{AR}$ and choose the eigenbasis of its
qubit marginal $\rho_A$. Let
\[
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}\otimes I_R,
 \qquad
 \tau=\frac12(\rho+Z\rho Z),\qquad H=\rho-\tau.
\]
The pinching preserves both marginals. Its relative-entropy chain
rule therefore gives
\begin{equation}\label{r9mi:pinching-mi}
 I(A:R)_\rho=I(A:R)_\tau+D(\rho\Vert\tau).
\end{equation}
Write
\[
 \tau=\begin{pmatrix}A&0\\0&B\end{pmatrix},\qquad
 H=\begin{pmatrix}0&C\\C^*&0\end{pmatrix},\qquad A+B=\rho_R.
\]
Set $a=(1+t)/2$, $b=(1-t)/2$, and
$\widetilde\tau=\diag(B,A)$. The output of the diagonal part is
\begin{equation}\label{r9mi:diagonal-mixture}
 \tau'=(\mathcal D_t\otimes\Id_R)\tau
       =\begin{pmatrix}aA+bB&0\\0&bA+aB\end{pmatrix}
       =a\tau+b\widetilde\tau.
\end{equation}
On the allowed parameter interval, $a>0$, $b\geq0$, $a+b=1$, and
\[
 \lambda:=\frac{t}{a}=\frac{2t}{1+t}\in[-1,1].
\]
The complete-positivity endpoint $t=-1/3$ is exactly the lower
endpoint required for this last inclusion. As $H$ is off diagonal,
\[
 (\mathcal D_t\otimes\Id_R)\rho
      =\tau'+tH=a(\tau+\lambda H)+b\widetilde\tau.
\]
Joint convexity of relative entropy and
Lemma~\ref{r9mi:even-entropy} give
\begin{align}
 D((\mathcal D_t\otimes\Id_R)\rho\Vert\tau')
 &\leq aD(\tau+\lambda H\Vert\tau)\notag\\
 &\leq a\lambda^2D(\rho\Vert\tau)
  =\frac{t^2}{a}D(\rho\Vert\tau).
 \label{r9mi:offdiagonal-bound}
\end{align}

On the diagonal blocks, $\mathcal D_t$ is the binary symmetric
classical channel with correlation $t$. Its complete relative-entropy
coefficient is $t^2$, by Corollary~\ref{r6b:bsc}; negative $t$ is
obtained by interchanging its outputs. Apply this inequality to
$\tau$ and $\tau_A\otimes\tau_R$ to obtain
\begin{equation}\label{r9mi:diagonal-bound}
 I(A:R)_{\tau'}\leq t^2 I(A:R)_\tau.
\end{equation}
The output qubit marginal remains diagonal in the chosen basis.
The output version of \eqref{r9mi:pinching-mi}, followed by
\eqref{r9mi:offdiagonal-bound} and \eqref{r9mi:diagonal-bound}, yields
\begin{align*}
 I(A:R)_{(\mathcal D_t\otimes\Id_R)\rho}
 &\leq t^2 I(A:R)_\tau+\frac{t^2}{a}D(\rho\Vert\tau)\\
 &\leq\frac{t^2}{a}I(A:R)_\rho,
\end{align*}
because $a\leq1$. This estimate is uniform in $\dim R$.
Mixing an arbitrary state with a faithful product state and using
continuity of mutual information proves the same bound without
faithfulness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r9mi:exact}: sharpness]
Let $A$ and $R$ both be qubits. For $0<\mu,\varepsilon<1$, put
\begin{equation}\label{r9mi:witness}
 \sigma_\mu=\diag(\mu,1-\mu),\qquad
 r_\varepsilon=\diag(1-\varepsilon,\varepsilon),\qquad
 T=\sigma_\mu\otimes r_\varepsilon,
 \qquad
 G=|00\rangle\langle11|+|11\rangle\langle00|.
\end{equation}
Both partial traces of $G$ vanish. For
$0<s<\sqrt{\mu(1-\mu)\varepsilon(1-\varepsilon)}$,
the state $\rho_s=T+sG$ is faithful and has the same marginals as
$T$. Consequently
\[
 \begin{aligned}
 I(A:R)_{\rho_s}&=D(T+sG\Vert T),\\
 I(A:R)_{(\mathcal D_t\otimes\Id_R)\rho_s}
   &=D(T'+stG\Vert T'),
 \end{aligned}
\]
where
\[
 T'=\sigma_{\mu_t}\otimes r_\varepsilon,
 \qquad \mu_t=t\mu+\frac{1-t}{2}.
\]
Define the logarithmic divided difference
\[
 L(x,y)=\begin{cases}
 (\log x-\log y)/(x-y),&x\ne y,\\
 1/x,&x=y.
 \end{cases}
\]
The Hessian of relative entropy at a diagonal reference gives
\begin{equation}\label{r9mi:witness-hessian}
 \lim_{s\downarrow0}
 \frac{I(A:R)_{(\mathcal D_t\otimes\Id_R)\rho_s}}
      {I(A:R)_{\rho_s}}
 =t^2\frac{L(\mu_t(1-\varepsilon),(1-\mu_t)\varepsilon)}
             {L(\mu(1-\varepsilon),(1-\mu)\varepsilon)}.
\end{equation}
For fixed $\mu\in(0,1)$, the logarithms in numerator and
denominator have the same leading term $\log(1/\varepsilon)$.
Thus
\begin{equation}\label{r9mi:nested-limits}
 \lim_{\mu\uparrow1}\lim_{\varepsilon\downarrow0}
 \lim_{s\downarrow0}
 \frac{I(A:R)_{(\mathcal D_t\otimes\Id_R)\rho_s}}
      {I(A:R)_{\rho_s}}
 =\lim_{\mu\uparrow1}\frac{t^2\mu}{\mu_t}
 =\frac{2t^2}{1+t}.
\end{equation}
The order of limits is intentional. The formula also covers
$t=-1/3$; the trivial endpoints $t=0$ and $t=1$ follow directly.

These witnesses are separable. To see this directly, set
$c=\sqrt{\mu(1-\mu)\varepsilon(1-\varepsilon)}$ and, for
$\theta\in\{0,\pi/2,\pi,3\pi/2\}$, define
\[
 |u_\theta\rangle=\sqrt\mu|0\rangle
                +e^{i\theta}\sqrt{1-\mu}|1\rangle,
 \qquad
 |v_\theta\rangle=\sqrt{1-\varepsilon}|0\rangle
                +e^{-i\theta}\sqrt\varepsilon|1\rangle.
\]
Direct expansion shows that
\begin{equation}\label{r9mi:separable}
 \Omega:=\frac14\sum_\theta
   |u_\theta\rangle\langle u_\theta|
       \otimes|v_\theta\rangle\langle v_\theta|
 =T+cG,
 \qquad
 \rho_s=(1-s/c)T+(s/c)\Omega.
\end{equation}
This proves sharpness within separable two-qubit states. Finally
$\eta_D^p=\eta_{\rm MI}$ gives the product-reference formula.
\end{proof}

\begin{corollary}[The depolarizing separation]\label{index:corollary-1035}
\label{r9mi:separation}
For every $-1/3\leq t<1$ with $t\ne0$, the qubit depolarizing channel
satisfies
\begin{equation}\label{r9mi:hierarchy}
 \eta_D(\mathcal D_t)=t^2
 <\eta_{\rm MI}(\mathcal D_t)=\eta_D^p(\mathcal D_t)
   =\frac{2t^2}{1+t}
 <\eta_D^c(\mathcal D_t)=\eta_D^\Delta(\mathcal D_t)
   =\frac{3t^2}{1+2t}.
\end{equation}
At $t=0$ all these coefficients are zero; at $t=1$ they are one.
In particular, at $t=1/2$ the three distinct levels are
$1/4$, $1/3$, and $3/8$.
\end{corollary}
\begin{proof}
The ordinary value $t^2$ is the known qubit formula
\cite[Eq.~(3.54)]{R6HRF}. For negative $t$, simultaneous spin flip
of the two output states preserves relative entropy and reduces
to the positive-$|t|$ formula. The complete and conditional values
are the established depolarizing formula of the preceding section.
The two strict gaps are
\[
 \frac{2t^2}{1+t}-t^2=\frac{t^2(1-t)}{1+t},\qquad
 \frac{3t^2}{1+2t}-\frac{2t^2}{1+t}
     =\frac{t^2(1-t)}{(1+t)(1+2t)}.
\]
All denominators are positive on the channel's complete-positivity
interval, so both gaps are positive in the stated range.
\end{proof}

In the parameter convention of \cite[Section 3.3]{R6HG},
$\mathcal D_p(\rho)=(1-p)\rho+pI_2/2$, one has $t=1-p$.
Thus the middle value is $2(1-p)^2/(2-p)$, and the common complete
and conditional value is $3(1-p)^2/(3-2p)$.
This determines all quantities in their Eq.~(3.66) for the qubit
depolarizing family: the first proposed separation is equality,
while the second is strict throughout the nontrivial range above.
The formula here concerns qubits; it makes no assertion that
$dt^2/[1+(d-1)t]$ is the exact mutual-information coefficient
in higher dimension.

\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Id}{\operatorname{id}}
\providecommand{\diag}{\operatorname{diag}}

\section{Pure outputs and mutual information at Kraus rank two}
\label{r10mi:section}

The coefficient $\eta_{\rm MI}$ in \eqref{r9mi:definition} can equal
one even when a channel severely degrades every ordinary
relative-entropy comparison. We establish two mechanisms for this
behavior. Together they determine $\eta_{\rm MI}$ for every
qubit-to-qubit channel with at most two Kraus operators. In all the
nonconstant cases, a qubit reference and faithful separable input
states suffice, and the input mutual information can tend to zero.
We use natural logarithms throughout. By
Lemma~\ref{r9mi:product-equality}, all the resulting formulas also
hold for the globally optimized product-reference coefficient
$\eta_D^p$.

\subsection{Two distinct pure outputs suffice}

\begin{theorem}[Two pure outputs]\label{index:theorem-1036}
\label{r10mi:two-pure}
Let $\mathcal N:A\to B$ be a finite-dimensional quantum channel.
Suppose its image contains two distinct pure states. Then
\begin{equation}\label{r10mi:two-pure-value}
 \eta_{\rm MI}(\mathcal N)=\eta_D^p(\mathcal N)=1.
\end{equation}
More precisely, for every $c<1$ and every $\delta>0$, there is a
faithful separable state $\rho_{AR}$, with $\dim R=2$, such that
\[
 0<I(A:R)_\rho<\delta,\qquad
 I(B:R)_{(\mathcal N\otimes\Id_R)\rho}>c\,I(A:R)_\rho.
\]
The two input states that produce the pure outputs need not be
orthogonal.
\end{theorem}

\begin{proof}
If $\mathcal N(\omega)=|b\rangle\langle b|$ is pure, every pure
state appearing with positive weight in a spectral decomposition
of $\omega$ has the same output. This follows from extremality
of a pure state in the state space. We may therefore choose
unit vectors $a_0,a_1,b_0,b_1$ with
\[
 \mathcal N(|a_i\rangle\langle a_i|)
    =|b_i\rangle\langle b_i|,\qquad
 c_A:=|\langle a_0,a_1\rangle|<1,\qquad
 c_B:=|\langle b_0,b_1\rangle|<1.
\]
Distinct outputs imply distinct input rays. Fix $0<p<1$ and set
\[
 |r_0\rangle=|0\rangle,\qquad
 |r_1^\varepsilon\rangle
      =\sqrt{1-\varepsilon}|0\rangle+\sqrt\varepsilon|1\rangle,
 \qquad 0<\varepsilon<1.
\]
Consider the separable state
\begin{equation}\label{r10mi:pure-witness}
 \rho^\varepsilon_{AR}
   =p|a_0\rangle\langle a_0|\otimes|r_0\rangle\langle r_0|
    +(1-p)|a_1\rangle\langle a_1|
                 \otimes|r_1^\varepsilon\rangle
                         \langle r_1^\varepsilon|.
\end{equation}

For $0\leq z\leq1$, define
\begin{equation}\label{r10mi:gram-entropy}
 F_p(z)=h_2\!\left(\frac{1-\Delta_p(z)}2\right),\qquad
 \Delta_p(z)=\sqrt{(2p-1)^2+4p(1-p)z^2},
\end{equation}
where $h_2(x)=-x\log x-(1-x)\log(1-x)$. The two eigenvalues
of the weighted Gram matrix for two pure states with weights
$p,1-p$ and overlap $z$ are $(1\pm\Delta_p(z))/2$. Applying this
Gram-matrix formula to the three entropies in mutual information
gives the exact identities
\begin{equation}\label{r10mi:pure-exact-mi}
 I_C(\varepsilon)
 =F_p(c_C)+F_p(\sqrt{1-\varepsilon})
                  -F_p(c_C\sqrt{1-\varepsilon}),
 \qquad C=A,B.
\end{equation}
Here $I_A$ is the input mutual information and $I_B$ is the
output mutual information.

Put $q=p(1-p)$. The smaller eigenvalue of the reference marginal
is
\[
 \frac{1-\sqrt{1-4q\varepsilon}}2
       =q\varepsilon+O(\varepsilon^2).
\]
Consequently,
\[
 F_p(\sqrt{1-\varepsilon})
       =q\varepsilon\log(1/\varepsilon)+O(\varepsilon).
\]
For each fixed $c<1$, the binary mixture defining $F_p(c)$ is
positive on its two-dimensional span. Its entropy is smooth
under the perturbation $c\mapsto c\sqrt{1-\varepsilon}$,
including the degenerate-spectrum case $p=1/2,c=0$.
Thus $F_p(c\sqrt{1-\varepsilon})=F_p(c)+O(\varepsilon)$.
Equation~\eqref{r10mi:pure-exact-mi} yields
\begin{equation}\label{r10mi:pure-asymptotic}
 I_A(\varepsilon)
   =q\varepsilon\log(1/\varepsilon)+O(\varepsilon),\qquad
 I_B(\varepsilon)
   =q\varepsilon\log(1/\varepsilon)+O(\varepsilon).
\end{equation}
Both are positive for all sufficiently small $\varepsilon$,
their ratio tends to one, and both tend to zero. Data processing
provides the matching upper bound.

For faithfulness on the full input space, fix a faithful product
state $\omega_A\otimes I_R/2$ and replace
$\rho^\varepsilon$ by
\[
 \widehat\rho^\varepsilon
  =(1-\varepsilon^2)\rho^\varepsilon
               +\varepsilon^2\omega_A\otimes I_R/2.
\]
This state is faithful and separable. Finite-dimensional entropy
continuity changes both mutual informations by at most
$O(\varepsilon^2\log(1/\varepsilon))$, which is negligible
relative to \eqref{r10mi:pure-asymptotic}. This proves the
strengthened statement. Finally
$\eta_D^p=\eta_{\rm MI}$ by
Lemma~\ref{r9mi:product-equality}.
\end{proof}

The hypothesis concerns distinct rays, and permits orthogonal
outputs. It cannot be replaced by two occurrences of the same
pure output: a pure replacer has coefficient zero. The limiting
argument is not uniform as the two output rays coalesce.

\begin{corollary}[Maximal separation for pure-state preparation]\label{index:corollary-1036}
\label{r10mi:preparation}
Every nonconstant pure-state preparation channel has
$\eta_{\rm MI}=\eta_D^p=1$. In particular, let $\mathcal P_c$ be
the binary preparation channel whose pure outputs have overlap
$0<c<1$. Then
\begin{equation}\label{r10mi:maximal-gap}
 \eta_D(\mathcal P_c)
     =\frac{1-c^2}{c}\operatorname{arctanh}c<1,\qquad
 \eta_{\rm MI}(\mathcal P_c)=\eta_D^p(\mathcal P_c)=1.
\end{equation}
As $c\uparrow1$, the ordinary coefficient tends to zero while
the mutual-information coefficient stays equal to one.
The reference dimension remains two and entanglement is
unnecessary.
\end{corollary}

\begin{proof}
Choose any two distinct pure outputs and apply
Theorem~\ref{r10mi:two-pure}; for a classical input the faithful
regularization can be chosen diagonal on that input.
The ordinary coefficient is \eqref{r8cq:ordinary-pure}.
Its limit follows from
$(1-c)\log(1/(1-c))\to0$.
\end{proof}

\subsection{Amplitude damping}

For $0<r<1$, the amplitude-damping channel has exactly one pure
output ray, so it requires a different witness. We use the
retention parameter $0\leq r\leq1$ and define
\begin{equation}\label{r10mi:ad-channel}
 \mathcal A_r
 \begin{pmatrix}x&z\\z^*&y\end{pmatrix}
 =
 \begin{pmatrix}x+(1-r)y&\sqrt r\,z\\
                 \sqrt r\,z^*&ry\end{pmatrix}.
\end{equation}

\begin{theorem}[Amplitude-damping mutual information]\label{index:theorem-1037}
\label{r10mi:ad}
For the channel \eqref{r10mi:ad-channel},
\begin{equation}\label{r10mi:ad-value}
 \eta_{\rm MI}(\mathcal A_r)=\eta_D^p(\mathcal A_r)
 =\begin{cases}0,&r=0,\\1,&0<r\leq1.\end{cases}
\end{equation}
For every $r>0$, faithful separable two-qubit states with
arbitrarily small positive mutual information approach the
optimal ratio.
\end{theorem}

\begin{proof}
The case $r=0$ is a replacer. Fix $r>0$ and constants
$0<\mu,\theta<1$. For $0<\varepsilon<1$, put
\begin{align}
 T_\varepsilon
  &=\diag(1-\mu,\mu)\otimes\diag(1-\varepsilon,\varepsilon),
       \notag\\
 G&=|10\rangle\langle01|+|01\rangle\langle10|,\qquad
 s_\varepsilon
     =\theta\sqrt{\mu(1-\mu)\varepsilon(1-\varepsilon)},\notag\\
 \rho^\varepsilon&=T_\varepsilon+s_\varepsilon G.
       \label{r10mi:ad-witness}
\end{align}
Both partial traces of $G$ vanish. The nontrivial $2$ by $2$
block of $\rho^\varepsilon$ has positive diagonal entries
and determinant
$\mu(1-\mu)\varepsilon(1-\varepsilon)(1-\theta^2)>0$,
so the state is faithful.

These states are separable. For
$\phi\in\{0,\pi/2,\pi,3\pi/2\}$, set
\[
 |u_\phi\rangle=\sqrt{1-\mu}|0\rangle
                     +e^{i\phi}\sqrt\mu|1\rangle,\qquad
 |v_\phi\rangle=\sqrt{1-\varepsilon}|0\rangle
                     +e^{i\phi}\sqrt\varepsilon|1\rangle.
\]
The phases have the same sign. Direct expansion gives
\begin{equation}\label{r10mi:ad-separable}
 \Omega_\varepsilon
 :=\frac14\sum_\phi |u_\phi\rangle\langle u_\phi|
                          \otimes|v_\phi\rangle\langle v_\phi|
 =T_\varepsilon+
        \sqrt{\mu(1-\mu)\varepsilon(1-\varepsilon)}G,\qquad
 \rho^\varepsilon=(1-\theta)T_\varepsilon+\theta\Omega_\varepsilon.
\end{equation}

The output state has the same form, with product part
\[
 T'_\varepsilon
 =\diag(1-r\mu,r\mu)\otimes\diag(1-\varepsilon,\varepsilon)
\]
and off-diagonal part $\sqrt r\,s_\varepsilon G$.
For clarity, we compute the entropy asymptotic directly.
If a positive $2$ by $2$ matrix has diagonal entries
$a+O(\varepsilon)$ and $b\varepsilon+O(\varepsilon^2)$,
where $a>0$, and squared off-diagonal modulus
$d\varepsilon+O(\varepsilon^2)$, its smaller eigenvalue is
\begin{equation}\label{r10mi:small-root}
       (b-d/a)\varepsilon+O(\varepsilon^2).
\end{equation}
This follows by dividing its determinant by its larger
eigenvalue, which tends to $a$.

For the input coupled block, take
$a=\mu$, $b=1-\mu$, and $d=\theta^2\mu(1-\mu)$.
Its small eigenvalue is
$(1-\mu)(1-\theta^2)\varepsilon+O(\varepsilon^2)$;
the remaining small eigenvalue of the full state is
$\mu\varepsilon$.
For the output coupled block, take
$a=r\mu$, $b=1-r\mu$, and
$d=r\theta^2\mu(1-\mu)$.
Its small eigenvalue is
\[
 [1-r\mu-\theta^2(1-\mu)]\varepsilon+O(\varepsilon^2);
\]
the other small eigenvalue is $r\mu\varepsilon$.
All these leading coefficients are positive. In both full
states the sum of the two small-eigenvalue coefficients is
\[
        1-\theta^2(1-\mu).
\]
The large eigenvalues stay positive and change by
$O(\varepsilon)$; their entropy contribution therefore changes
by $O(\varepsilon)$. Using the exact marginals in
\eqref{r10mi:ad-witness}, we obtain
\begin{align}
 I(A:R)_{\rho^\varepsilon}
   &=\theta^2(1-\mu)\varepsilon\log(1/\varepsilon)
                                      +O(\varepsilon),\notag\\
 I(B:R)_{(\mathcal A_r\otimes\Id_R)\rho^\varepsilon}
   &=\theta^2(1-\mu)\varepsilon\log(1/\varepsilon)
                                      +O(\varepsilon).
       \label{r10mi:ad-asymptotic}
\end{align}
Their ratio tends to one and their input value tends to zero.
Data processing and Lemma~\ref{r9mi:product-equality} finish
the proof.
\end{proof}

\subsection{Every nonconstant qubit channel of Kraus rank at most two}

\begin{theorem}[Complete rank-two qubit classification for mutual information]\label{index:theorem-1038}
\label{r10mi:rank-two}
Let $\mathcal N:M_2\to M_2$ be a channel with Choi rank at
most two, equivalently one admitting at most two Kraus
operators. Then
\begin{equation}\label{r10mi:rank-two-value}
 \eta_{\rm MI}(\mathcal N)=\eta_D^p(\mathcal N)
 =\begin{cases}
    0,&\mathcal N\text{ is constant},\\
    1,&\mathcal N\text{ is nonconstant}.
   \end{cases}
\end{equation}
In the second case the supremum is unchanged on faithful
separable two-qubit inputs with arbitrarily small positive
mutual information.
\end{theorem}

\begin{proof}
The needed geometry is consistent with the classification in
\cite[Sections 3.1--3.2 and Theorem 16]{R10RSW}; we give an
elementary proof to make the hypotheses explicit.
A rank-one qubit channel is unitary. For a channel with at
most two Kraus operators, take a Stinespring isometry
\[
       V:\mathbb C^2\longrightarrow
                         \mathbb C^2_B\otimes\mathbb C^2_E.
\]
Its range is a two-dimensional subspace $S$. Identify vectors
in $\mathbb C^2_B\otimes\mathbb C^2_E$ with $2$ by $2$
coefficient matrices. If $M_0,M_1$ are the matrices of the
orthonormal vectors $V|0\rangle,V|1\rangle$, define
\[
            q(z_0,z_1)=\det(z_0M_0+z_1M_1).
\]
A nonzero vector in $S$ is a product vector precisely at a
projective zero of this homogeneous quadratic.

If $q$ is identically zero, choose independent product vectors
$b_0\otimes e_0,b_1\otimes e_1$ spanning $S$. The determinant
of their sum vanishes only if $b_0,b_1$ are linearly dependent
or $e_0,e_1$ are linearly dependent. In the first case
$S=b\otimes\mathbb C^2_E$ and the channel is a pure replacer.
In the second case $S=\mathbb C^2_B\otimes e$ and the
channel is unitary.

If $q$ has two distinct projective zeros, the corresponding
independent product vectors span $S$. Their output factors
cannot be proportional, since that would make $q$ identically
zero. They therefore give two distinct pure outputs.
Theorem~\ref{r10mi:two-pure} applies.

It remains to consider a nonzero $q$ with a double projective
zero. Choose an input basis whose first vector gives that
product vector, and choose output and environment unitaries
so that $V|0\rangle=|00\rangle$. Orthogonality of the
isometry columns then gives
\[
       V|1\rangle=a|01\rangle+b|10\rangle+c|11\rangle.
\]
The determinant is now
\[
 \det\begin{pmatrix}z_0&a z_1\\b z_1&c z_1\end{pmatrix}
       =c z_0z_1-abz_1^2.
\]
A double zero at $z_1=0$, with this polynomial nonzero,
forces $c=0$ and $ab\ne0$. After local changes of phase,
$a=\sqrt{1-r}$ and $b=\sqrt r$ for some $0<r<1$.
Tracing out $E$ gives exactly the amplitude-damping channel
$\mathcal A_r$ in \eqref{r10mi:ad-channel}, up to input and
output unitaries.
Theorem~\ref{r10mi:ad} applies. Input and output unitaries
preserve mutual information and all the stated witness
restrictions. Constant channels have zero output mutual
information, completing all cases.
\end{proof}

The rank assumption is substantive. The qubit depolarizing
channel at $t=-1/3$ has Choi rank three, while
\eqref{r9mi:formula} gives $\eta_{\rm MI}=1/3$.
Likewise, the presence of one pure output alone does not
imply the two-pure-output theorem; amplitude damping uses
the additional rank-two structure proved above.

For the nonconstant channels in Theorems~\ref{r10mi:two-pure}
and \ref{r10mi:rank-two}, no constant smaller than one can
bound $I(B:R)$ by that constant times $I(A:R)$ uniformly,
even on faithful separable states and even arbitrarily near
zero mutual information. Thus the obstruction to a strict
mutual-information SDPI already occurs with a two-dimensional
reference and without entanglement. These are one-use
contraction statements; they do not assert equality at a
nonzero-information optimizer or a formula for channel
capacity.

\section{Preparation channels and the scalar harmonic formula}
\label{r10:sec:preparation-corollaries}

The Choi theorem specializes directly to preparation channels.
This gives a short route to the coefficient formulas. The
independent operator-frame and preparation proofs in
Appendices~\ref{r10:appendix:classical} and~\ref{r8cq:section}
provide smaller reference bounds and exact boundary witnesses.

\begin{corollary}[Operator harmonic formula for preparation]\label{index:corollary-1037}
\label{r10:cq:direct}
Let $\mathcal P$ prepare density operators $\sigma_1,\ldots,\sigma_n$.
Put $K=\bigcap_i\operatorname{supp}\sigma_i$ and, on $K$, put
$A_i=P_K\sigma_i^+P_K|_K$. If $K\ne0$, then
\[
 1-\eta_{\rm c}(\mathcal P)=1-\eta_\Delta(\mathcal P)
   =\min_{p\in\Delta_n}\operatorname{Tr}_K
                      \left(\sum_i p_iA_i\right)^{-1}.
\]
If $K=0$, both coefficients are one.
For a nonconstant preparation channel, write $b=\dim B$ and
$k=\dim K$. A reference of dimension at most
$\min\{n,k^2+b-k\}$ suffices when $k>0$, and at most
$\min\{n,b\}$ suffices when $k=0$.
The approaching pairs may have both marginals equal.
\end{corollary}
\begin{proof}
The Choi matrix is $J=\sum_i\sigma_i\otimes|i\rangle\langle i|$.
Its rectangular support is $K$, and its compressed inverse is
$\sum_i A_i\otimes|i\rangle\langle i|$. The objective in
Theorem~\ref{r9cq:exact} depends only on the diagonal entries
$p_i=\pi_{ii}$, proving the formula. The sharper reference
bound and marginal assertion are the boundary construction of
Theorem~\ref{r8cq:main} and Proposition~\ref{r8cq:dimension}.
\end{proof}

For a classical column-stochastic matrix $W=(W_{yi})$, let
$C=\{y:W_{yi}>0\text{ for every }i\}$ be its common positive rows.
Diagonal preparation states in the preceding corollary give
\begin{equation}\label{r10:classical:direct}
 \Theta(W)=\min_{p\in\Delta_n}\sum_{y\in C}
           \left(\sum_i\frac{p_i}{W_{yi}}\right)^{-1}.
\end{equation}
An empty sum is zero. The exact scalar formula thus includes
channels with zero entries without changing the support as the
prior varies. The operator-frame proof improves the reference
bound to $\min\{n,m\}$, where $m$ is the number of nonzero rows
(Theorem~\ref{r7f:harmonic-exact}).
The primal and dual conic programs, sharp support tests, binary
boundary cases, and short-time graph exponents are retained in
the supplementary proofs.

\section{Finite reference bounds for complete channel comparison}
\label{r8comp:section}

Let $W^{(1)},\ldots,W^{(r)}$ be classical channels on the same finite
input alphabet. Delete their zero output rows, and let $m_j$ be the
remaining output count, with $M=\sum_{j=1}^r m_j$.
For a positive operator partition $U_i>0$, $\sum_iU_i=I$, and vectors
$h_i$ satisfying $\sum_i h_i=0$, put
\[
 V_y^{(j)}=\sum_i W^{(j)}_{yi}U_i,
 \qquad k_y^{(j)}=\sum_i W^{(j)}_{yi}h_i,
 \qquad N_j(U,h)=\sum_y
       \langle k_y^{(j)},(V_y^{(j)})^{-1}k_y^{(j)}\rangle.
\]
Every $V_y^{(j)}$ is positive definite.

\begin{theorem}[Signed comparisons and finite witnesses]\label{index:theorem-1039}
\label{r8comp:signed}
For real numbers $a_1,\ldots,a_r$, the following are equivalent:
\begin{enumerate}
\item For every finite quantum reference and every admissible pair of
classical--quantum states,
\begin{equation}\label{r8comp:entropy-comparison}
 \sum_{j=1}^r a_j\,
 \mathfrak D\bigl((W^{(j)}\otimes\mathrm{id})(\rho)
       \Vert(W^{(j)}\otimes\mathrm{id})(\tau)\bigr)\ge0.
\end{equation}
\item For every such operator partition and centered vector tuple,
\begin{equation}\label{r8comp:frame-comparison}
  \sum_{j=1}^r a_jN_j(U,h)\ge0.
\end{equation}
\end{enumerate}
The equivalence is unchanged if the entropy test is restricted to
strictly positive pairs with equal quantum marginals and equal
classical marginals. Every failure has a strictly positive witness
with quantum-reference dimension at most $M+1$.
If $\sum_j a_j=0$, this bound improves to $M$, and
\eqref{r8comp:entropy-comparison} is also equivalent to the same
signed comparison of full relative entropies for arbitrary quantum
marginals. On the frame side the respective dimension bounds are
$M$ and $M-1$.
\end{theorem}

\begin{proof}
The normalized and recentered logarithmic Hessian construction in
Theorem~\ref{r7f:main} applies simultaneously to every output
channel. For a fixed $s\in[0,1]$, its $j$th output conditional Hessian
integrand is precisely $N_j(U,h)$ for the same input frame.
Consequently \eqref{r8comp:frame-comparison}, integrated first in $s$
and then along the segment between two input states, proves
\eqref{r8comp:entropy-comparison}. Common positive smoothing extends
the inequality to every finite-divergence pair.

Conversely, take any frame on a space $E$ and choose $p_i>0$ with
$\sum_i p_i=1$. The boundary construction in Theorem~\ref{r7f:main} uses the blocks
\[
 A_i^{\varepsilon}=U_i\oplus\varepsilon p_i,
 \qquad H_i=\begin{pmatrix}0&h_i\\h_i^*&0\end{pmatrix}
\]
on $E\oplus\mathbb C$, followed by a common trace normalization.
The pairs with blocks $A_i^\varepsilon$ and
$A_i^\varepsilon+tH_i$ are strictly positive for sufficiently small
$|t|$, and their classical and quantum marginals agree.
Taking first $t\to0$ and then $\varepsilon\downarrow0$, with the logarithmic normalization in that proof, yields $N_j(U,h)$ for every
$j$ simultaneously. A strict violation of
\eqref{r8comp:frame-comparison} therefore gives a strict entropy
violation with these marginal equalities. It remains to bound $\dim E$.

For an arbitrary frame set
$z_{j,y}=(V_y^{(j)})^{-1}k_y^{(j)}$.
First let $E$ be the span of all $M$ vectors $z_{j,y}$, and let $P$
be its orthogonal projection. Replace
\[
 U_i\longmapsto U_i'=PU_iP|_E,
 \qquad h_i\longmapsto h_i'=Ph_i.
\]
The partition remains positive and the vectors remain centered.
Because $z_{j,y}\in E$,
\[
 k_y^{(j)\prime}=Pk_y^{(j)}
   =PV_y^{(j)}Pz_{j,y}=V_y^{(j)\prime}z_{j,y}.
\]
Thus $N_j(U',h')=N_j(U,h)$ exactly for every $j$, and
$\dim E\le M$. A nonzero signed violation ensures that $E\ne\{0\}$.
The boundary construction adds one reference dimension.

For the sharper assertion, choose any one of the vectors $z_{j,y}$
as $z_0$, and take
\[
 E=\operatorname{span}\{z_{j,y}-z_0:j,y\},\qquad
 c=(I-P)z_0.
\]
Then $(I-P)z_{j,y}=c$ for every $j,y$ and $\dim E\le M-1$.
Use instead
\[
 U_i'=PU_iP|_E,\qquad h_i'=P(h_i-U_i c).
\]
Since $Pc=0$, the new vectors are centered. The new output dual
vectors are $Pz_{j,y}=z_{j,y}-c$. Hence, using
$\sum_yV_y^{(j)}=I$ and $\sum_yk_y^{(j)}=0$ for each channel,
\begin{align*}
 N_j(U',h')
 &=\sum_y\langle z_{j,y}-c,V_y^{(j)}(z_{j,y}-c)\rangle\\
 &=N_j(U,h)-2\operatorname{Re}\Bigl\langle c,
                       \sum_y k_y^{(j)}\Bigr\rangle
                  +\Bigl\langle c,\Bigl(\sum_yV_y^{(j)}\Bigr)c\Bigr\rangle\\
 &=N_j(U,h)+\|c\|^2.
\end{align*}
Every signed sum with $\sum_j a_j=0$ is preserved exactly.
If $E=\{0\}$ then all output dual vectors equal $c$; summing
$k_y^{(j)}=V_y^{(j)}c$ gives $c=0$, so no strict violation is lost.
Again the boundary realization adds one dimension.
Finally, when the coefficients sum to zero, the common marginal
relative entropy cancels from their signed sum.
\end{proof}

For two channels $W,V$ on the same classical input alphabet, define
their relative conditional coefficient by the extended infimum
\begin{equation}\label{r8comp:relative-definition}
 \kappa_\Delta(W\mid V)
 =\inf\{c\ge0:\mathfrak D(W\rho\Vert W\tau)
                    \le c\,\mathfrak D(V\rho\Vert V\tau)
                    \text{ for every finite reference and pair}\}.
\end{equation}
The infimum of the empty set is $+\infty$. Define
$\kappa_{\rm c}(W\mid V)$ with full relative entropies and pairs
having equal reference marginals. This definition covers zero
denominators without a convention for $0/0$.

\begin{corollary}[Relative coefficients and complete less-noisy order]\label{index:corollary-1038}
\label{r8comp:relative}
For arbitrary finite classical channels,
\[
 \kappa_{\rm c}(W\mid V)=\kappa_\Delta(W\mid V)
   =\inf\{c\ge0:N_W(U,h)\le cN_V(U,h)\text{ for all frames}\}.
\]
The reference dimension in these relative coefficients can be restricted
to $m_W+m_V+1$. Complete less-noisy domination of $W$ by $V$ is
equivalent to the finite-dimensional matrix inequality
\begin{equation}\label{r8comp:finite-order}
  N_W(U,h)\le N_V(U,h),\qquad
  \dim E=m_W+m_V-1,
\end{equation}
and it suffices to test this order on quantum references of dimension
at most $m_W+m_V$. A violation can always be chosen with both
classical and quantum input marginals equal.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{r8comp:signed} to the ordered pair $(W,V)$ with
coefficients $(-1,c)$ and then take the infimum over $c\ge0$.
For the order, use $(-1,1)$.
Smaller frame dimensions can be padded to the displayed dimension by
adding scalar positive partition effects on an orthogonal complement
and zero vector components; all output energies are unchanged.
\end{proof}

\begin{corollary}[Semialgebraic characterization]\label{index:corollary-1039}
\label{r8comp:decidability}
For finite classical channels with real algebraic entries, complete
less-noisy domination is decidable by real quantifier elimination.
Every finite value of $\kappa_\Delta(W\mid V)$ is a real algebraic
number. These statements assert decidability and algebraicity, not
an efficient algorithm.
\end{corollary}
\begin{proof}
Use the fixed dimension from Corollary~\ref{r8comp:relative}.
Real and imaginary parts of the entries of the Hermitian effects
$U_i$ and vectors $h_i$ are finitely many real variables.
The partition and centering conditions are polynomial equalities;
strict positivity is expressible by strict principal-minor
inequalities. Introduce auxiliary output vectors $z_y$ satisfying
$V_yz_y=k_y$. Then $N_W=\sum_yz_y^*V_yz_y$, and similarly for $V$.
This expresses every comparison as a first-order formula over the
real closed field of real algebraic numbers, with polynomial
equalities and inequalities. Real quantifier elimination decides
the order. With the comparison constant $c$ left free, the allowed
set of nonnegative constants is semialgebraic; if nonempty it is the
closed ray $[\kappa_\Delta(W\mid V),\infty)$. Its finite endpoint
is real algebraic.
\end{proof}

\begin{corollary}[Exact comparison transfer for group error bases]\label{index:corollary-1040}
\label{r8comp:quantum-transfer}
Let $\mathcal N_p,\mathcal N_q$ be built from the same nice error
basis in dimension $d$, and let $K_p,K_q$ be the classical channels
in Section~\ref{r8audit:group-error-basis}. Then
\[
 \kappa_\Delta(\mathcal N_p\mid\mathcal N_q)
 =\kappa_{\rm c}(\mathcal N_p\mid\mathcal N_q)
 =\kappa_\Delta(K_p\mid K_q).
\]
In particular, $\mathcal N_q$ completely less-noisy dominates
$\mathcal N_p$ if and only if $K_q$ completely less-noisy dominates
$K_p$. This quantum-channel order is decided by a finite matrix
inequality and can be tested on references of dimension at most
$2d^3$. Relative coefficients can be tested on references of dimension
at most $d(2d^2+1)$, and are algebraic when $p,q$ have algebraic entries.
\end{corollary}
\begin{proof}
If a conditional comparison holds for $K_p,K_q$,
Theorem~\ref{r8comp:signed} gives the corresponding inequality
between their frame energies. In the group-orbit construction of
Theorem~\ref{r8audit:exact}, the same input partition and vectors work
for both channels; their energies equal $n^2$ times the respective
conditional Hessian integrands. Integration gives the quantum
conditional comparison. Conversely, Bell encoding preserves input,
output and marginal relative entropies simultaneously for the two
channels. The inversion permutation in
\eqref{r8audit:inversion} is also the same for both channels.
Thus every classical equal-reference violation is a quantum
equal-reference violation. This proves the equality of all relative
coefficients, including infinite and zero cases.

For the order, the shared marginal term cancels, so the conditional
comparison is the unrestricted full-divergence comparison that
defines complete less-noisy order. The classical output count is
$d^2$ for each convolution channel, even when some probabilities
vanish. Corollary~\ref{r8comp:relative} gives a classical reference
bound $2d^2$, which the Bell factor multiplies by $d$.
The relative-coefficient bound follows in the same way from
$2d^2+1$. Algebraicity follows from
Corollary~\ref{r8comp:decidability}.
\end{proof}

\paragraph{Relation to existing comparison theorems.}
Complete less-noisy order and its tensorization are established in
\cite{R6HRF}. The finite bounds above characterize this order for
finite classical channels with quantum references and, by the exact
transfer, for channels built from a common nice error basis.
Hirche's recent hierarchy theorem
\cite[Theorem~3.2 and Appendix~A.1]{R8HircheEstimation} gives a
finite reference bound for Hermitian-smoothed measured
$\chi^2$ comparison and its signed-lift characterization.
That stronger comparison has a different test functional; the
present frame inequalities characterize the relative-entropy
comparison itself within the stated channel classes.

\appendix
\renewcommand{\thesection}{A\arabic{section}}

\providecommand{\C}{\mathbb C}
\providecommand{\R}{\mathbb R}
\providecommand{\one}{\mathbf1}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\diag}{\operatorname{diag}}

\section{The operator-frame formula and reference dimension}
\label{r10:appendix:classical}

Let $W=(W_{yi})$ be a classical channel with $n\ge2$ inputs and
$m\ge2$ nonzero output rows: $W_{yi}\ge0$ and $\sum_yW_{yi}=1$.
Zero output rows can be deleted. Channels with one input or one output
are constant and have all the coefficients below equal to zero.
Use the globally optimized complete and conditional relative-entropy
coefficients fixed above, with $\mathfrak D$ denoting conditional
relative entropy.

A positive operator partition is a tuple $U_1,\ldots,U_n>0$ on a
finite-dimensional complex Hilbert space $\mathcal H$, with
$\sum_iU_i=I$. For vectors $h_i\in\mathcal H$ satisfying
$\sum_i h_i=0$, define
\begin{align}
 V_y&=\sum_i W_{yi}U_i,& k_y&=\sum_iW_{yi}h_i,\notag\\
 F(U,h)&=\sum_i h_i^*U_i^{-1}h_i,&
 N_W(U,h)&=\sum_y k_y^*V_y^{-1}k_y.
 \label{r7f:forms}
\end{align}
Each $V_y$ is positive definite. Set
\begin{equation}\label{r7f:kappa}
 \kappa(W)=\sup_{\substack{\dim\mathcal H<\infty,\ U_i>0,\ \sum_iU_i=I\\
                         \sum_i h_i=0,\ F(U,h)>0}}
       \frac{N_W(U,h)}{F(U,h)}.
\end{equation}

\begin{theorem}[Complete contraction is an operator-frame quantity]\label{index:theorem-1040}
\label{r7f:main}
\label{r7e:frame}
For every finite classical channel with $n,m\ge2$,
\begin{equation}\label{r7f:identity}
 \eta_{\rm c}(W)=\eta_\Delta(W)=\kappa(W).
\end{equation}
The supremum in \eqref{r7f:kappa} is unchanged if
$\dim\mathcal H\le\min\{n,m\}-1$. The relative-entropy suprema are unchanged
if $\dim Q\le\min\{n,m\}$. Their common value is approached by strictly
positive classical--quantum pairs with equal quantum marginals and
equal classical marginals.
\end{theorem}

The dimension statement is a bound on the supremum, not an assertion
that a maximizing pair exists in the interior of state space.
It does not assert equality with the ordinary classical or
product-reference contraction coefficient.

\begin{lemma}[Operator Cauchy and compression]\label{index:lemma-1021}\label{r7f:cauchy}
For $A_j>0$ and vectors $x_j$,
\begin{equation}\label{r7f:operator-cauchy}
 \left(\sum_jx_j\right)^*\left(\sum_jA_j\right)^{-1}
                    \left(\sum_jx_j\right)
 \le\sum_jx_j^*A_j^{-1}x_j.
\end{equation}
For an orthogonal projection $P$ onto a nonzero subspace $E$,
\begin{equation}\label{r7f:compression}
 (Px)^*(PAP|_E)^{-1}(Px)\le x^*A^{-1}x.
\end{equation}
Consequently $0\le N_W(U,h)\le F(U,h)$.
\end{lemma}
\begin{proof}
Use the variational identity
\[
 x^*A^{-1}x=\sup_z\{2\operatorname{Re}(x^*z)-z^*Az\}.
\]
For the first assertion, replacing one common $z$ by independent
$z_j$ can only increase the supremum. For compression, restrict
$z$ to $E$. Apply the first assertion to
$A_j=W_{yj}U_j$ and $x_j=W_{yj}h_j$, omitting zero weights, and
sum over $y$.
\end{proof}

\subsection{Upper bound: conditional logarithmic Hessians}

On the complex Hilbert--Schmidt space write
$L_A(X)=AX$, $R_A(X)=XA$, and
\[
 C_s(A)=(1-s)L_A+sR_A,\qquad 0\le s\le1.
\]
For $A>0$, diagonalization gives
\begin{equation}\label{r7f:bkm}
 D\log(A)=\int_0^1 C_s(A)^{-1}\,ds.
\end{equation}
The integral representation and the reduction of relative-entropy
contraction to logarithmic Hessians are standard; see
\cite{R7LR,R7HR}. We use them on the conditional potential
\[
 \mathcal F(A_1,\ldots,A_n)
 =\sum_i\Tr A_i\log A_i-\Tr\Sigma\log\Sigma,
 \qquad\Sigma=\sum_iA_i.
\]
Its Bregman divergence is $\mathfrak D$. At a positive block tuple
and Hermitian variation $(H_i)$, its Hessian is
\[
 \sum_i\langle H_i,D\log(A_i)[H_i]\rangle
 -\left\langle H_{\rm tot},D\log(\Sigma)[H_{\rm tot}]\right\rangle,
 \qquad H_{\rm tot}=\sum_iH_i.
\]
Fix $s$ and put
\[
 S=C_s(\Sigma),\quad
 U_i=S^{-1/2}C_s(A_i)S^{-1/2},\quad h_i=S^{-1/2}H_i.
\]
Then the input Hessian integrand is
\[
 \sum_i h_i^*U_i^{-1}h_i-\|h\|^2,
 \qquad h=\sum_i h_i.
\]
Here the stars denote the Hilbert--Schmidt inner product, and these
vectors need not themselves be Hermitian. Recenter by
$z_i=h_i-U_i h$. Direct expansion gives
\begin{equation}\label{r7f:recenter}
 \sum_i z_i=0,\qquad
 \sum_i h_i^*U_i^{-1}h_i-\|h\|^2
       =\sum_i z_i^*U_i^{-1}z_i.
\end{equation}
The output normalized operators are $V_y=\sum_iW_{yi}U_i$;
the output recentered vectors are $\sum_iW_{yi}z_i$.
Thus the output conditional Hessian integrand is at most
$\kappa(W)$ times the input integrand. Integrate in $s$, then
along the segment joining two positive block states with weight
$1-t$. This proves
\begin{equation}\label{r7f:upper}
 \eta_{\rm c}(W)\le\eta_\Delta(W)\le\kappa(W).
\end{equation}
Mixing both states with a common positive block state and using joint
convexity and lower semicontinuity gives convergence of every finite
full and marginal relative entropy. Hence the assertion extends to
all the finite-divergence pairs in the definitions.

\subsection{Lower bound: every frame is a quantum boundary Hessian}

Fix a frame in dimension $d$, and choose positive probabilities $p_i$.
On $\mathcal H\oplus\C$ put
\begin{equation}\label{r7f:boundary}
 A_i^{(\varepsilon)}=U_i\oplus\varepsilon p_i,
 \qquad H_i=\begin{pmatrix}0&h_i\\h_i^*&0\end{pmatrix}.
\end{equation}
Their sums are $I\oplus\varepsilon$ and zero. Let $Z=d+\varepsilon$.
The block states with blocks $A_i^{(\varepsilon)}/Z$ and
$(A_i^{(\varepsilon)}+tH_i)/Z$ are strictly positive for all
sufficiently small $|t|$, by the Schur complement. They have equal
quantum marginals and equal classical marginals because each $H_i$
has trace zero.

For $u,b>0$, let
\[
 L(u,b)=\frac{\log u-\log b}{u-b},\qquad L(u,u)=1/u.
\]
Spectral calculus gives the exact input Hessian
\[
 \frac2Z\sum_i h_i^*L(U_i,\varepsilon p_i)h_i.
\]
The output Hessian is
\[
 \frac2Z\sum_y k_y^*L(V_y,\varepsilon q_y)k_y,
 \qquad q_y=\sum_iW_{yi}p_i>0.
\]
For any fixed positive definite $A$ and $q>0$,
\[
 \frac{L(A,\varepsilon q)}{\log(1/\varepsilon)}\longrightarrow A^{-1}
 \quad\text{in operator norm as }\varepsilon\downarrow0.
\]
First let $t\to0$ in the relative-entropy ratio at a fixed
$\varepsilon$, then let $\varepsilon\downarrow0$. The resulting
limit is $N_W(U,h)/F(U,h)$. Therefore
$\eta_{\rm c}(W)\ge\kappa(W)$, proving \eqref{r7f:identity}.

\subsection{Compressing to the number of outputs}

\begin{lemma}[Output-difference compression]\label{index:lemma-1022}\label{r7f:dimension}
\label{r7e:dimension}
Every positive frame with $N_W(U,h)>0$ has a frame in dimension
at most $m-1$ with no smaller quotient in \eqref{r7f:kappa}.
\end{lemma}
\begin{proof}
Write $z_y=V_y^{-1}k_y$ and let
$E=\operatorname{span}\{z_y-z_{y_0}:y\ne y_0\}$.
Let $P$ be its orthogonal projection. The vector
$c=(I-P)z_y$ is independent of $y$. Set
\[
 U_i'=PU_iP|_E,\qquad h_i'=P(h_i-U_i c).
\]
These effects are positive, their sum is $I_E$, and
$\sum_i h_i'=P(-c)=0$. If $E=0$, all $z_y$ coincide;
then $0=\sum_yk_y=\sum_yV_yz_y=z_y$, contradicting $N_W>0$.
Thus $E$ is nonzero and has dimension at most $m-1$.

Put $w_y=Pz_y=z_y-c$. The new output vectors satisfy
\[
 k_y'=P(k_y-V_yc)=PV_yP w_y=V_y'w_y.
\]
Since $\sum_yV_y=I$ and $\sum_yV_yz_y=\sum_yk_y=0$,
\begin{align*}
 N_W(U',h')
 &=\sum_y(z_y-c)^*V_y(z_y-c)\\
 &=N_W(U,h)+\|c\|^2.
\end{align*}
By \eqref{r7f:compression} and $\sum_i h_i=0$,
\[
 F(U',h')\le\sum_i(h_i-U_ic)^*U_i^{-1}(h_i-U_ic)
            =F(U,h)+\|c\|^2.
\]
As $0<N_W\le F$, it follows that
\[
 \frac{N_W(U',h')}{F(U',h')}
 \ge\frac{N_W(U,h)+\|c\|^2}{F(U,h)+\|c\|^2}
 \ge\frac{N_W(U,h)}{F(U,h)}.
\]
\end{proof}

The boundary construction \eqref{r7f:boundary} now uses at most $m$
quantum dimensions. If the coefficient is zero, any reference
dimension suffices. The input bound of $n$ quantum dimensions follows
from the weighted simplex construction in Theorem~\ref{r7f:harmonic-exact}
below, completing the dimension assertion of Theorem~\ref{r7f:main}.

\begin{corollary}[Finite algebraic description]\label{index:corollary-1041}\label{r7f:algebraic}
For fixed finite alphabets the common coefficient in
\eqref{r7f:identity} is a semialgebraic function of the transition
probabilities. If those probabilities are real algebraic numbers,
the coefficient is real algebraic. Its comparison with an algebraic
threshold is decidable by real quantifier elimination.
\end{corollary}
\begin{proof}
Use dimension exactly $m-1$: a smaller frame can be padded with
positive scalar effects on an orthogonal complement and zero
vectors, without changing its quotient. Write the real and
imaginary parts of all entries as real variables. Positivity,
$\sum_iU_i=I$, and $\sum_i h_i=0$ are semialgebraic constraints;
the quotient is rational in the entries on its domain. Its bounded
range and its supremum are therefore semialgebraically definable,
using real quantifier elimination. The same applies to parameter
values with zero rows after the finitely many row-support cases
are separated. A singleton semialgebraic set over the real
algebraic numbers consists of a real algebraic number.
\end{proof}

The next section strengthens this finite algebraic description to an
explicit scalar convex program with $n$ probability variables and at
most $m$ two-by-two semidefinite constraints.

\section{The exact scalar harmonic formula}

Let
\[
 S(W)=\{y:W_{yi}>0\text{ for every }i\}
\]
be the set of globally positive output rows. For an input probability
vector $p\in\Delta_n$, define
\begin{equation}\label{r7f:phi}
 \Phi_W(p)=\sum_{y\in S(W)}
       \left(\sum_{i=1}^n\frac{p_i}{W_{yi}}\right)^{-1}.
\end{equation}
The empty sum is zero. Every term in this sum is continuous and
convex on the closed probability simplex. The set $S(W)$ is fixed by
the channel: a row with a zero entry is omitted even if the corresponding
coordinate of $p$ is zero.
The weights $p$ parametrize frame energies; the relative-entropy
coefficient remains globally optimized over its reference states.

\begin{theorem}[Scalar formula for complete contraction]\label{index:theorem-1041}
\label{r7f:harmonic-exact}\label{r7e:harmonic}
For every finite classical channel,
\begin{equation}\label{r7f:scalar-formula}
 \theta(W):=1-\eta_{\rm c}(W)=1-\eta_\Delta(W)
       =\min_{p\in\Delta_n}\Phi_W(p).
\end{equation}
Weighted simplex frames on a space of dimension $n-1$ approach this
value. Consequently a reference of dimension at most
$\min\{n,m\}$ suffices in both relative-entropy suprema.
\end{theorem}
\begin{proof}
We first bound the defect of an arbitrary positive frame. Write
\[
 f_i=h_i^*U_i^{-1}h_i,\qquad F=\sum_i f_i>0,\qquad p_i=f_i/F,
 \qquad x_i=U_i^{-1/2}h_i.
\]
For a row with weights $r_i=W_{yi}$, its Cauchy defect has the exact
least-squares expression
\begin{equation}\label{r7f:row-defect}
 D_y:=\sum_i r_i f_i-k_y^*V_y^{-1}k_y
    =\min_z\sum_i r_i\|x_i-U_i^{1/2}z\|^2.
\end{equation}
Centering gives, for every $z$,
\[
 \sum_i\langle x_i,x_i-U_i^{1/2}z\rangle
   =F-\left\langle\sum_i h_i,z\right\rangle=F.
\]
If every $r_i>0$, weighted scalar Cauchy--Schwarz therefore yields
\[
 F^2\le
 \left(\sum_i\frac{f_i}{r_i}\right)
 \left(\sum_i r_i\|x_i-U_i^{1/2}z\|^2\right).
\]
Minimizing in $z$ proves
$D_y\ge F/(\sum_i p_i/r_i)$. Every other row has nonnegative
defect by Lemma~\ref{r7f:cauchy}. Since the columns of $W$ sum to one,
\[
 1-\frac{N_W(U,h)}{F(U,h)}
  =\frac1F\sum_y D_y
  \ge\Phi_W(p)\ge\min_{q\in\Delta_n}\Phi_W(q).
\]
Theorem~\ref{r7f:main} proves one direction of
\eqref{r7f:scalar-formula}.

For the other direction, fix an interior probability vector $p$ and
put $v=(\sqrt{p_i})_{i=1}^n$, $P=I-vv^*$, and
$\mathcal H=v^\perp$. With $w_i=Pe_i$, use the semidefinite frame
\begin{equation}\label{r7f:weighted-simplex}
 U_i=w_iw_i^*|_{\mathcal H},\qquad h_i=\sqrt{p_i}\,w_i.
\end{equation}
It satisfies $\sum_iU_i=I_{\mathcal H}$ and
$\sum_i h_i=Pv=0$. Inverse forms on the supports give $f_i=p_i$
and hence $F=1$. For a globally positive row $r$, set
\[
 V=P\diag(r)P|_{\mathcal H},\qquad k=P\diag(r)v,
 \qquad c=\left(\sum_i p_i/r_i\right)^{-1}.
\]
The vector $z=v-c\diag(r)^{-1}v$ belongs to $\mathcal H$,
satisfies $Vz=k$, and gives
\begin{equation}\label{r7f:weighted-row-energy}
 k^*V^{-1}k=k^*z=\sum_i p_i r_i-c.
\end{equation}
For a row with a zero entry, choose $z_i=v_i$ on its positive
support and choose the other coordinates so that $v^*z=0$.
This is possible because $p_i>0$ on every omitted coordinate.
Then $Vz=k$, and the inverse-on-support form is
$k^*V^+k=k^*z=\sum_i p_i r_i$. Thus its defect is exactly zero.
Summing over all rows gives
\[
 N_W(U,h)=1-\Phi_W(p).
\]
Replace $U_i$ by $(1-\varepsilon)U_i+\varepsilon I_{\mathcal H}/n$
and keep the vectors fixed. Each input and output vector belongs
to the range of its unregularized effect, so all inverse quadratic
forms converge to the support forms as $\varepsilon\downarrow0$.
These positive frames prove $\kappa(W)\ge1-\Phi_W(p)$.
Finally, interior probabilities are dense in $\Delta_n$ and
$\Phi_W$ is continuous there, including its boundary. This proves
\eqref{r7f:scalar-formula}. The frames have dimension $n-1$,
so \eqref{r7f:boundary} uses $n$ quantum dimensions. Combine this
with Lemma~\ref{r7f:dimension} for the claimed minimum bound.
\end{proof}

\subsection{A conic program and exact optimality certificates}

\begin{corollary}[Second-order-cone formulation]\label{index:corollary-1042}\label{r7f:socp}
If $S(W)\ne\varnothing$, the number $\theta(W)$ is the optimum of
\begin{equation}\label{r7f:sdp}
 \begin{aligned}
 \text{minimize}\quad &\sum_{y\in S(W)}z_y,\\
 \text{subject to}\quad &p_i\ge0,\quad\sum_i p_i=1,\\
 &\begin{pmatrix}
 z_y&1\\[1mm]1&\displaystyle\sum_i p_i/W_{yi}
 \end{pmatrix}\succeq0\qquad(y\in S(W)).
 \end{aligned}
\end{equation}
Each matrix constraint is equivalent to a rotated second-order-cone
constraint. The program has a strictly feasible point and no duality gap.
\end{corollary}
\begin{proof}
The lower-right entry is positive on $\Delta_n$. Its Schur
complement makes the matrix condition exactly
$z_y\ge(\sum_i p_i/W_{yi})^{-1}$. Positive $p_i$ and sufficiently
large $z_y$ give strict feasibility relative to $\sum_i p_i=1$.
The equivalence with \eqref{r7f:scalar-formula} follows, and
finite-dimensional conic strong duality applies.
\end{proof}

For direct verification, put
\[
 s_y=\sum_i p_i/W_{yi},\qquad u_y=s_y^{-1},\qquad
 g_i=\sum_{y\in S(W)}\frac{u_y^2}{W_{yi}}.
\]
A probability vector $p$ is minimizing if and only if
\begin{equation}\label{r7f:kkt}
 g_i\le\Phi_W(p)\quad\text{for every }i,
 \qquad g_i=\Phi_W(p)\quad\text{whenever }p_i>0.
\end{equation}
Indeed, $\partial_i\Phi_W=-g_i$ and
$\sum_i p_i g_i=\Phi_W(p)$; these are precisely the first-order
optimality conditions for a differentiable convex function on the
simplex. They give exact rational primal--dual certificates whenever
the channel and a minimizing probability vector are rational.

\subsection{The reverse R\'enyi radius}

For output probabilities $q$ and a channel column $W_i$, write
\[
 D_2(q\Vert W_i)=\log\sum_y\frac{q_y^2}{W_{yi}},
\]
with value $+\infty$ if $q$ assigns positive mass outside the
support of $W_i$; terms with $q_y=0$ are taken to be zero.
This is the classical R\'enyi divergence of
order two, with natural logarithms.

\begin{theorem}[Dual radius formula]\label{index:theorem-1042}\label{r7f:reverse-radius}
If $S(W)\ne\varnothing$, then
\begin{align}
 \theta(W)
 &=\max_{u\in\R_+^{S(W)}}
       \left\{2\sum_yu_y-\max_i\sum_y\frac{u_y^2}{W_{yi}}\right\}
       \label{r7f:dual}\\
 &=\left[\min_{q\in\Delta(S(W))}
                 \max_i\sum_y\frac{q_y^2}{W_{yi}}\right]^{-1}
       \label{r7f:radius-value}\\
 &=\exp\left[-\min_{q\in\Delta_m}\max_i D_2(q\Vert W_i)\right].
       \label{r7f:radius-exp}
\end{align}
If $S(W)=\varnothing$, the minimum radius is $+\infty$ and
\eqref{r7f:radius-exp} remains valid with $\theta(W)=0$.
\end{theorem}
\begin{proof}
The scalar identity
$a^{-1}=\max_{u\ge0}(2u-au^2)$ for $a>0$ gives
\[
 \Phi_W(p)=\max_{u\ge0}
   \left(2\sum_yu_y-\sum_i p_i\sum_yu_y^2/W_{yi}\right).
\]
This expression is affine in $p$ and concave in $u$.
The probability simplex is compact, so the convex--concave minimax
theorem interchanges its minimum in $p$ and maximum in $u$.
The result is \eqref{r7f:dual}. It can also be checked without
a minimax theorem: a minimizing $p$ and $u_y=s_y^{-1}$ satisfy
\eqref{r7f:kkt}, making the displayed dual objective exactly
$\Phi_W(p)$; weak duality gives the converse bound.

Write every nonzero $u$ as $tq$ with $t>0$ and
$q\in\Delta(S(W))$. For fixed $q$, let
$A(q)=\max_i\sum_y q_y^2/W_{yi}>0$. Maximizing
$2t-t^2A(q)$ over $t\ge0$ gives $1/A(q)$, proving
\eqref{r7f:radius-value}. Monotonicity of the logarithm gives
\eqref{r7f:radius-exp}, since a finite radius forces $q$ to be
supported on the intersection $S(W)$ of all column supports.
If this intersection is empty, no output probability has finite
divergence from every column.
\end{proof}

The radius in \eqref{r7f:radius-exp} is the left, or reverse,
R\'enyi information radius of the family of channel columns:
the optimized distribution is the first argument of the divergence.
The radius itself is established terminology; see
\cite[Section II-D, Eq.~(32)]{R7Radius}. The assertion here is
its exact identification with the deficit of complete and conditional
relative-entropy contraction.

\subsection{Exact tensorization of the contraction deficit}

\begin{theorem}[Product rule]\label{index:theorem-1043}\label{r7f:tensorization}\label{r7e:tensorization}
For any two finite classical channels $W$ and $T$,
\begin{equation}\label{r7f:product-rule}
 \theta(W\otimes T)=\theta(W)\theta(T).
\end{equation}
Equivalently,
\[
 \eta_{\rm c}(W\otimes T)
 =\eta_\Delta(W\otimes T)
 =1-(1-\eta_{\rm c}(W))(1-\eta_{\rm c}(T)).
\]
The quantum reference and the two channel inputs may be arbitrarily
correlated in these globally optimized coefficients.
\end{theorem}
\begin{proof}
The globally positive rows of the product channel are exactly
$S(W)\times S(T)$. If either set is empty, both sides of
\eqref{r7f:product-rule} are zero by Theorem~\ref{r7f:harmonic-exact}.
Otherwise, for input probabilities $p$ and $r$,
\[
 \Phi_{W\otimes T}(p\otimes r)=\Phi_W(p)\Phi_T(r).
\]
Minimizing the product on the right proves
$\theta(W\otimes T)\le\theta(W)\theta(T)$.

For the opposite direction, let
$A(W)=\min_q\max_i\sum_y q_y^2/W_{yi}$, with $q$ supported
on $S(W)$. For product output probabilities,
\[
 \max_{i,j}\sum_{y,z}
 \frac{q_y^2s_z^2}{W_{yi}T_{zj}}
 =\left(\max_i\sum_yq_y^2/W_{yi}\right)
  \left(\max_j\sum_zs_z^2/T_{zj}\right).
\]
Thus $A(W\otimes T)\le A(W)A(T)$. Taking reciprocals in
\eqref{r7f:radius-value} proves the other inequality.
\end{proof}

In particular, $1-\eta_{\rm c}(W^{\otimes k})=\theta(W)^k$.
This is a product-channel identity for globally optimized correlated
references; it is not a statement about fixed-prior entropy contraction
or about serial composition $W^k$.

\section{Harmonic overlap and the exact support criterion}

Define
\begin{equation}\label{r7f:overlaps}
 a(W)=\sum_y\min_iW_{yi},\qquad
 b(W)=n\sum_y\left(\sum_i\frac1{W_{yi}}\right)^{-1},
\end{equation}
where the inverse sum in a row is defined to be zero if that row
contains a zero entry. Thus $b(W)$ is the sum of the harmonic means
of the output rows, and
\begin{equation}\label{r7f:overlap-comparison}
 0\le a(W)\le b(W)\le\min\{n a(W),1\}.
\end{equation}
The coefficient $a(W)$ is the standard classical Doeblin mass.
Its contraction upper bound is established background
\cite{R7Doeblin,R6HG}; we include the short argument to distinguish
it from the new converse.

\begin{theorem}[Harmonic bounds and faithful Doeblin criterion]\label{index:theorem-1044}
\label{r7f:support}
\label{r7e:doeblin}
For every finite classical channel,
\begin{equation}\label{r7f:harmonic-bound}
 1-b(W)\le\eta_{\rm c}(W)=\eta_\Delta(W)\le1-a(W).
\end{equation}
Consequently
\begin{equation}\label{r7f:gap-bounds}
 a(W)\le1-\eta_{\rm c}(W)\le n a(W),
\end{equation}
and the following conditions are equivalent:
\begin{enumerate}
\item $\eta_{\rm c}(W)<1$;
\item $\eta_\Delta(W)<1$;
\item $a(W)>0$;
\item there is an output $y$ such that $W(y\mid i)>0$ for every input $i$.
\end{enumerate}
Both multiplicative constants in \eqref{r7f:gap-bounds} are best
possible for every fixed $n\ge2$.
\end{theorem}
\begin{proof}
Write $a=a(W)$. If $0<a<1$, put
$r_y=\min_iW_{yi}/a$ and
$T_{yi}=(W_{yi}-a r_y)/(1-a)$. Then
$W=aR+(1-a)T$, where $R$ replaces its input by $r$.
Joint convexity of relative entropy gives
\[
 D(W\rho\Vert W\tau)
 \le aD(\rho_Q\Vert\tau_Q)+(1-a)D(T\rho\Vert T\tau).
\]
Subtracting $D(\rho_Q\Vert\tau_Q)$ and applying conditional
data processing proves the upper bound. The cases $a=0,1$
are immediate.

For the lower bound, work on
$\mathcal H=\one^\perp\subset\C^n$ and let
$P=I-\one\one^*/n$, $v_i=Pe_i$. The effects and vectors
\[
 U_i=v_iv_i^*,\qquad h_i=v_i
\]
satisfy $\sum_iU_i=I_{\mathcal H}$ and $\sum_i h_i=0$.
They are initially singular. Their inverse forms are interpreted on
their supports, and each input form equals one, so $F=n$.

For a strictly positive row $r_i=W_{yi}$, its output effect on
$\mathcal H$ is $V=P\diag(r)P$ and its output vector is
$k=Pr$. Set $s=\sum_i1/r_i$. The vector
\[
 z_i=1-\frac{n}{s r_i}
\]
lies in $\mathcal H$ and satisfies $Vz=k$. Therefore
\begin{equation}\label{r7f:row-energy}
 k^*V^{-1}k=\sum_i r_i-\frac{n^2}{\sum_i1/r_i}.
\end{equation}
If the row has a zero entry, its positive support is a proper
subset of $[n]$. Choose a vector $z\in\mathcal H$ with $z_i=1$
on that support; this is possible since at least one coordinate
remains free. Again $Vz=k$, and the inverse-on-support quadratic
form equals $\sum_i r_i$. Thus \eqref{r7f:row-energy} holds in
every row with the convention in \eqref{r7f:overlaps}.
Summing and using $\sum_{y,i}W_{yi}=n$ gives
\[
 \frac{N_W}{F}=1-n\sum_y\left(\sum_i\frac1{W_{yi}}\right)^{-1}
             =1-b(W).
\]
To make the effects positive definite, replace $U_i$ by
$(1-\theta)U_i+\theta I/n$, keep $h_i$ fixed, and let
$\theta\downarrow0$. Each $h_i$ lies in the range of $U_i$,
and each output vector lies in its output effect's range.
The corresponding inverse quadratic forms therefore converge to
the displayed support forms. Theorem~\ref{r7f:main} proves the
lower bound for the relative-entropy coefficient.

For a nonnegative row with minimum $r_{\min}$, its harmonic mean
lies between $r_{\min}$ and $n r_{\min}$. Its harmonic mean is
also at most its arithmetic mean. These give
\eqref{r7f:overlap-comparison}, hence the deficit estimate and
the support equivalences.

An $n$-input erasure channel with erasure probability $a$ has
complete coefficient $1-a$, by direct decomposition into the
retained identity branch and the replacer branch. Thus the first
constant is sharp. For
$W_{n,\delta}=(1-\delta)(J_n-I_n)/(n-1)+\delta J_n/n$,
with $0<\delta<1$,
$a(W_{n,\delta})=\delta$. Here is a direct upper bound matching
the simplex lower bound. Write its entries as
$W_{yi}=\alpha-d\mathbf1_{y=i}$, where
$d=(1-\delta)/(n-1)$, $\beta=\delta/n$, and $\alpha=\beta+d$.
For a positive frame, operator Cauchy and $\sum_i h_i=0$ give
\[
 \sum_i h_i^*(I-U_i)^{-1}h_i\le(n-1)F.
\]
On the disjoint union of the spectra of the $U_i$, assign probability
weights proportional to the squared spectral components of
$U_i^{-1/2}h_i$, divided by $F$. For $r=(1-u)^{-1}$, the last
inequality says $\mathbb E r\le n$. The output-to-input quotient is
\[
 d^2\mathbb E\frac{r-1}{\beta r+d}
 \le d^2\frac{n-1}{n\beta+d}
 =\frac{(1-\delta)^2}{1+(n-2)\delta},
\]
because the displayed function of $r$ is increasing and concave.
The harmonic lower bound is exactly the last expression. Therefore
\[
 1-\eta_{\rm c}(W_{n,\delta})
 =\frac{n\delta-\delta^2}{1+(n-2)\delta}.
\]
Its ratio to $a(W_{n,\delta})$ tends to $n$ as
$\delta\downarrow0$. Thus the factor $n$ is sharp.
\end{proof}

The criterion depends on the intersection of all column supports.
Pairwise intersections suffice for strict ordinary classical
relative-entropy contraction, but need not suffice with quantum
side information. The exclusion channels are one instance of this
general obstruction.

\section{Consequences for finite Markov chains}

\begin{corollary}[Exact onset of strict contraction]\label{index:corollary-1043}\label{r7f:onset}
For a finite classical Markov kernel $P$, its complete coefficient
after $k$ steps is strictly below one if and only if some row of
$P^k$ is positive in every column. Thus the first such time is
determined exactly by the support of the transition graph.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{r7f:support} to $W=P^k$.
\end{proof}

\begin{theorem}[The short-time exponent is a directed graph radius]\label{index:theorem-1045}
\label{r7f:radius}
Let $L$ be a generator on $n\ge2$ states in the column convention,
and put $P_t=e^{tL}$. Draw an edge $i\to j$ when $i\ne j$ and
$L_{ji}>0$, and let $d(i,j)$ be the shortest directed path length,
with $d(i,i)=0$ and $d(i,j)=\infty$ when no path exists. Put
\[
 r=\min_y\max_i d(i,y).
\]
If $r=\infty$, then $\eta_{\rm c}(P_t)=\eta_\Delta(P_t)=1$
for every $t>0$. If $r<\infty$, then $r\ge1$ and
\begin{equation}\label{r7f:radius-order}
 1-\eta_{\rm c}(P_t)=1-\eta_\Delta(P_t)=\Theta(t^r)
 \qquad(t\downarrow0).
\end{equation}
In particular, when $r\ge2$ there is no constant $c>0$ such that
$\eta_{\rm c}(P_t)\le e^{-ct}$ for all sufficiently small $t>0$.
\end{theorem}
\begin{proof}
Choose $q>\max_i(-L_{ii})$ and write
$P_t=e^{-qt}\sum_{k\ge0}(qt)^kR^k/k!$ with
$R=I+L/q$ a stochastic matrix with positive diagonal. For any
reachable pair $(i,y)$, the first nonzero summand has
$k=d(i,y)$, and its coefficient is positive. Hence
$P_t(y\mid i)=c_{yi}t^{d(i,y)}(1+O(t))$ with $c_{yi}>0$.
An unreachable pair has transition probability identically zero.
Taking a minimum within each row and then summing the rows yields
$a(P_t)=\Theta(t^r)$ when $r<\infty$; it is identically zero
when $r=\infty$. Now apply \eqref{r7f:gap-bounds}.
If $r\ge2$, then $1-\eta_{\rm c}(P_t)=o(t)$, whereas
$1-e^{-ct}=ct+O(t^2)$ for every $c>0$.
\end{proof}

\begin{remark}[Reference convention matters]
The last statement concerns contraction between two arbitrary
correlated states, both evolved by the channel. It is not a
vanishing assertion for a modified log-Sobolev constant with a
fixed stationary or product reference. Such stationary constants
and their complete versions are distinct.
\end{remark}

\section{Comparison with conditional contraction and Doeblin bounds}
Hirche--George--Nuradha--Wilde \cite{R6HG} introduce the conditional
coefficient used here, prove its conditional-mutual-information
interpretation, and give the general inequality
$\eta_{\rm c}\le\eta_\Delta$. They explicitly permit an unbounded
finite reference dimension. Their separation between the two
coefficients for hockey-stick divergences does not contradict
the relative-entropy identity for classical channels proved here.
The ordinary versus product-reference versus complete distinctions
also remain: Theorem~\ref{r7f:main} identifies the complete and
conditional conventions, not the ordinary or product-reference
coefficients.

The known Doeblin upper bounds, including complete versions, are
developed in \cite{R7Doeblin,R6HG}; left divergence radii are
established objects, as reviewed in \cite{R7Radius}. The new argument
identifies complete contraction first with an operator-frame quotient
and then with a scalar harmonic convex program. The boundary
logarithmic-Hessian realization makes the upper bound exact. The
radius identity and product rule follow from this formula, together
with the reference-dimension bound and converse support criterion.

\section{Exact complete contraction of quantum preparation channels}
\label{r8cq:section}

Let $\sigma_1,\ldots,\sigma_n$ be density operators on a
finite-dimensional Hilbert space $B$.  The associated quantum
preparation channel is
\[
 \mathcal N(X)=\sum_{i=1}^n\langle i|X|i\rangle\sigma_i.
\]
Its complete and conditional relative-entropy coefficients use
arbitrary finite quantum references, with the same conventions as
in the classical-channel theorem.  The output states need not commute.
We may replace $B$ by the span of their supports and write $d=\dim B$.
Set
\[
 K=\bigcap_{i=1}^n\operatorname{supp}\sigma_i,
 \qquad k=\dim K.
\]
When $k>0$, let $P_K$ denote orthogonal projection onto $K$ and define
the strictly positive operators on $K$
\begin{equation}\label{r8cq:compressed-inverses}
 A_i=(P_K\sigma_i^+P_K)|_K.
\end{equation}
Here $\sigma_i^+$ is the Moore--Penrose inverse.  Define
\begin{equation}\label{r8cq:theta}
 \theta(\mathcal N)=
 \begin{cases}
 \displaystyle\min_{p\in\Delta_n}
   \operatorname{Tr}_K\left(\sum_i p_i A_i\right)^{-1},&k>0,\\[2mm]
 0,&k=0.
 \end{cases}
\end{equation}
The common support in this definition is fixed before optimizing
$p$.  In particular, a zero coordinate of $p$ does not remove the
corresponding support constraint.

\begin{theorem}[Exact contraction of preparation channels]\label{index:theorem-1046}
\label{r8cq:main}
For every finite quantum preparation channel,
\begin{equation}\label{r8cq:exact}
 \boxed{\quad\eta_{\rm c}(\mathcal N)
       =\eta_\Delta(\mathcal N)=1-\theta(\mathcal N).\quad}
\end{equation}
For faithful output states, this reduces to
\begin{equation}\label{r8cq:faithful-formula}
 \eta_{\rm c}(\mathcal N)=\eta_\Delta(\mathcal N)
 =1-\min_{p\in\Delta_n}
   \operatorname{Tr}\left(\sum_i p_i\sigma_i^{-1}\right)^{-1}.
\end{equation}
Both coefficient values are unchanged if the reference dimension
is restricted to $\min\{n,d^2\}$.  For nonconstant preparation
channels, the suprema can be approached within this bound by
strictly positive input pairs with both input and reference
marginals equal.  Constant preparation channels have coefficient
zero; any empty supremum is assigned the value zero.
\end{theorem}

The right side is a finite convex optimization: inversion is
operator convex, and trace preserves convexity.  An SDP formulation
for $k>0$ is
\begin{equation}\label{r8cq:sdp}
 \theta(\mathcal N)=\min_{p\in\Delta_n,\,Z=Z^*}
 \left\{\operatorname{Tr}Z:
 \begin{pmatrix}\sum_i p_i A_i&I_K\\I_K&Z\end{pmatrix}
 \succeq0\right\}.
\end{equation}
The Schur complement proves this formulation without a relaxation.
Thus the optimization over an unrestricted quantum reference has
been replaced by an SDP determined by the preparation states.

\subsection{The reverse left order-two radius}

The auxiliary state is the first argument of the divergence, so the
radius below is a reverse left information radius.  For density
operators $\tau,\sigma$, write
\[
 D_2(\tau\Vert\sigma)=
 \log\operatorname{Tr}(\tau^2\sigma^+)
\]
when $\operatorname{supp}\tau\subseteq\operatorname{supp}\sigma$,
and $D_2(\tau\Vert\sigma)=+\infty$ otherwise.  This is the Petz
R\'enyi divergence of order two.  All logarithms are natural.

\begin{proposition}[Radius duality]\label{index:proposition-1006}\label{r8cq:radius}
If $K\ne\{0\}$, then
\begin{equation}\label{r8cq:radius-formula}
 \theta(\mathcal N)^{-1}
  =\min_{\tau\in\mathcal D(K)}\max_i
       \operatorname{Tr}(\tau^2\sigma_i^+).
\end{equation}
Consequently, with the value $e^{-\infty}=0$,
\begin{equation}\label{r8cq:renyi}
 1-\eta_{\rm c}(\mathcal N)
 =\exp\left[-\min_{\tau\in\mathcal D(B)}
                  \max_i D_2(\tau\Vert\sigma_i)\right].
\end{equation}
If $p$ minimizes \eqref{r8cq:theta}, set
$H=(\sum_i p_i A_i)^{-1}$ and $\theta=\operatorname{Tr}H$.
Then $\tau=H/\theta$, embedded in $B$, minimizes
\eqref{r8cq:radius-formula}.
\end{proposition}

\begin{proof}
For any $p\in\Delta_n$ and $\tau\in\mathcal D(K)$,
Hilbert--Schmidt Cauchy--Schwarz gives
\[
 1=(\operatorname{Tr}\tau)^2
 \le\operatorname{Tr}\left(\sum_i p_i A_i\right)^{-1}
       \operatorname{Tr}\left(\tau^2\sum_i p_i A_i\right)
 \le\operatorname{Tr}\left(\sum_i p_i A_i\right)^{-1}
       \max_i\operatorname{Tr}(\tau^2 A_i).
\]
This proves that the radius is at least $1/\theta$.
At a minimizing $p$, define $g_i=\operatorname{Tr}(H A_i H)$.
The directional derivative toward the $i$th simplex vertex is
$\theta-g_i$, so $g_i\le\theta$ for every $i$.  Moreover,
\[
 \sum_i p_i g_i
 =\operatorname{Tr}\left(H\left(\sum_i p_i A_i\right)H\right)
 =\operatorname{Tr}H=\theta.
\]
Thus $\max_i g_i=\theta$ and
$\max_i\operatorname{Tr}((H/\theta)^2 A_i)=1/\theta$.
Since $\tau$ is supported on $K$, this is the claimed radius.
If $K=\{0\}$, every density operator has infinite divergence to
at least one $\sigma_i$, so the reverse radius is infinite.
\end{proof}

\subsection{The complete upper bound}

For a positive operator $C$, put
\[
 \mathcal C_s(C)=(1-s)L_C+sR_C,
 \qquad 0\le s\le1,
\]
on the Hilbert space of Hilbert--Schmidt operators.  Here
$L_C(X)=CX$ and $R_C(X)=XC$.  We use the exact logarithmic Hessian
representation
\begin{equation}\label{r8cq:bkm-integral}
 \operatorname{Tr}\bigl(H\,D\log_C(H)\bigr)
 =\int_0^1\langle H,\mathcal C_s(C)^{-1}H\rangle_{\rm HS}\,ds.
\end{equation}

\begin{lemma}[Rank-one minorization]\label{index:lemma-1023}\label{r8cq:rank-one}
Let $\tau\in\mathcal D(K)$ and
$R=\max_i\operatorname{Tr}(\tau^2\sigma_i^+)$.
Writing $|\tau\rangle$ for $\tau$ as a Hilbert--Schmidt vector,
\begin{equation}\label{r8cq:minorization}
 L_{\sigma_i}\succeq R^{-1}|\tau\rangle\langle\tau|,
 \qquad
 R_{\sigma_i}\succeq R^{-1}|\tau\rangle\langle\tau|
 \quad\text{for every }i.
\end{equation}
\end{lemma}
\begin{proof}
For a positive semidefinite operator $T$ and a vector $v$ in its
range, $T\succeq c|v\rangle\langle v|$ is equivalent to
$c\langle v,T^+v\rangle\le1$.
The support condition puts $\tau$ in the ranges of both
$L_{\sigma_i}$ and $R_{\sigma_i}$.  Their inverse quadratic forms
at $\tau$ are both $\operatorname{Tr}(\tau^2\sigma_i^+)$.
\end{proof}

\begin{lemma}[Conditional Hessian inequality]\label{index:lemma-1024}\label{r8cq:hessian}
Let $C_i>0$ and $H_i=H_i^*$ act on a finite-dimensional reference
$Q$, and set $C=\sum_i C_i$, $H=\sum_i H_i$,
$B_C=\sum_i\sigma_i\otimes C_i$, and
$B_H=\sum_i\sigma_i\otimes H_i$.
For $\theta=\theta(\mathcal N)$ and every $s\in[0,1]$,
\begin{align}
 \langle B_H,\mathcal C_s(B_C)^{-1}B_H\rangle_{
 \rm HS}
 &\le(1-\theta)\sum_i
       \langle H_i,\mathcal C_s(C_i)^{-1}H_i\rangle_{
       \rm HS}\notag\\
 &\hspace{8mm}+\theta
       \langle H,\mathcal C_s(C)^{-1}H\rangle_{
       \rm HS}.
 \label{r8cq:conditional-hessian}
\end{align}
\end{lemma}

\begin{proof}
The case $\theta=0$ is the ordinary data-processing inequality
for the inverse forms, also obtained by the inverse-sum argument
below with no rank-one term.  Suppose $\theta>0$ and choose the
radius minimizer $\tau$ from Proposition~\ref{r8cq:radius}.
On $\operatorname{HS}(Q)$ write $T_i=\mathcal C_s(C_i)$ and
$T=\sum_i T_i=\mathcal C_s(C)$.  On
$\operatorname{HS}(B)\otimes\operatorname{HS}(Q)$ set
\[
 M_i=(1-s)L_{\sigma_i}\otimes L_{C_i}
       +sR_{\sigma_i}\otimes R_{C_i},
 \qquad
 J_i=\theta|\tau\rangle\langle\tau|\otimes T_i.
\]
Lemma~\ref{r8cq:rank-one} implies $Z_i:=M_i-J_i\succeq0$.
Define $E:\operatorname{HS}(Q)\longrightarrow
\operatorname{HS}(B)\otimes\operatorname{HS}(Q)$ by
$Ev=I_B\otimes v$.  Since $\operatorname{Tr}\sigma_i=1$ and
$\operatorname{Tr}\tau=1$,
\begin{equation}\label{r8cq:intertwiners}
 E^*M_iE=T_i,\qquad M_iE=|\sigma_i\rangle\otimes T_i,
 \qquad E^*J_iE=\theta T_i.
\end{equation}
Let $y_i=ET_i^{-1}H_i$.  Then
\[
 M:=\sum_iM_i=\mathcal C_s(B_C),\quad
 B_H=\sum_iM_i y_i,\quad
 a:=\sum_iJ_i y_i=\theta|\tau\rangle\otimes H.
\]
For positive semidefinite $V_j$ and $x_j\in\operatorname{ran}V_j$,
the inverse-sum Cauchy inequality states
\[
 \left\langle\sum_jx_j,
       \left(\sum_jV_j\right)^+\sum_jx_j\right\rangle
 \le\sum_j\langle x_j,V_j^+x_j\rangle.
\]
It follows either by completing a square or by minimizing the
right side over all decompositions of the sum.  Apply it to the
single common term $J=\sum_iJ_i$ with vector $a$, and the terms
$Z_i$ with vectors $Z_i y_i$.  We obtain
\begin{align*}
 \langle B_H,M^{-1}B_H\rangle
 &\le\langle a,J^+a\rangle+\sum_i\langle y_i,Z_i y_i\rangle\\
 &=\theta\langle H,T^{-1}H\rangle
     +(1-\theta)\sum_i\langle H_i,T_i^{-1}H_i\rangle,
\end{align*}
using \eqref{r8cq:intertwiners}.  This is exactly
\eqref{r8cq:conditional-hessian}.
\end{proof}

Integrating first over $s$ in \eqref{r8cq:bkm-integral}, and then
along the affine segment between two positive CQ states, proves
\begin{equation}\label{r8cq:conditional-relative-entropy}
 D((\mathcal N\otimes\operatorname{id})(\rho)
   \Vert(\mathcal N\otimes\operatorname{id})(\omega))
 -D(\rho_Q\Vert\omega_Q)
 \le(1-\theta)\bigl[D(\rho\Vert\omega)
                     -D(\rho_Q\Vert\omega_Q)\bigr].
\end{equation}
Indeed, the conditional divergence is the Bregman divergence of
$\sum_i\operatorname{Tr}C_i\log C_i-
\operatorname{Tr}C\log C$; its Hessian is precisely the difference
appearing in \eqref{r8cq:conditional-hessian}.  A common faithful
regularization extends the inequality to finite divergences on the
boundary.  Finally, dephasing the input of $\mathcal N$ leaves
its output and the reference marginal unchanged and cannot increase
the input relative entropy.  Hence the same bound holds for general
quantum inputs to the displayed measure-and-prepare channel.
This proves $\eta_\Delta(\mathcal N)\le1-\theta$.

\subsection{Sharpness through a boundary logarithmic Hessian}

Constant preparation channels have both coefficients zero directly;
this includes $n=1$, with the empty-supremum convention above.
We therefore assume that the channel is nonconstant, and hence
$n\ge2$, in the construction.
We first suppose that every $\sigma_i$ is faithful.  Let
$U_i>0$ on a finite-dimensional space $F$, with $\sum_iU_i=I_F$,
and choose vectors $h_i\in F$ satisfying $\sum_i h_i=0$.
Define
\begin{equation}\label{r8cq:frame-quantities}
 \mathcal E=\sum_i h_i^*U_i^{-1}h_i,\qquad
 V=\sum_i\sigma_i\otimes U_i,\qquad
 Z=\sum_i\sigma_i\otimes h_i.
\end{equation}
Here $Z:B\longrightarrow B\otimes F$.
For a strictly positive probability vector $q$, set, on
$Q=F\oplus\mathbb C$,
\[
 C_i^\varepsilon=U_i\oplus\varepsilon q_i,
 \qquad
 H_i=\begin{pmatrix}0&h_i\\h_i^*&0\end{pmatrix}.
\]
The sums satisfy $\sum_iH_i=0$, and each $H_i$ has trace zero.
After division by $\dim F+\varepsilon$, the pairs
$(C_i^\varepsilon)_i$ and $(C_i^\varepsilon+tH_i)_i$ are
positive CQ density operators for sufficiently small nonzero $t$.
They have both marginals equal.

Taking $t\to0$ turns their entropy ratio into a logarithmic
Hessian ratio.  Spectral decompositions in the two diagonal blocks
give
\begin{align}
 \frac{\sum_i\operatorname{Tr}
      (H_iD\log_{C_i^\varepsilon}(H_i))}
      {2\log(1/\varepsilon)}&\longrightarrow\mathcal E,
 \label{r8cq:input-boundary}\\
 \frac{\operatorname{Tr}
      (B_HD\log_{B_{C^\varepsilon}}(B_H))}
      {2\log(1/\varepsilon)}
      &\longrightarrow\operatorname{Tr}(Z^*V^{-1}Z).
 \label{r8cq:output-boundary}
\end{align}
For completeness, if $a>0$ and $b>0$ are eigenvalues of the
upper and unscaled lower blocks, the divided difference is
$(\log a-\log(\varepsilon b))/(a-\varepsilon b)$; division by
$\log(1/\varepsilon)$ makes it tend to $a^{-1}$.
Thus
\begin{equation}\label{r8cq:frame-lower}
 \eta_{\rm c}(\mathcal N)
 \ge\frac{\operatorname{Tr}(Z^*V^{-1}Z)}{\mathcal E}.
\end{equation}

Fix an interior probability vector $p$, let
$v=(\sqrt{p_1},\ldots,\sqrt{p_n})^\mathsf T$, and set
$P=I-vv^*$ and $F=v^\perp$.  Put
\[
 w_i=Pe_i,\qquad U_i=w_iw_i^*,\qquad h_i=\sqrt{p_i}\,w_i.
\]
These semidefinite effects sum to $I_F$; the vectors sum to zero;
and $h_i^*U_i^+h_i=p_i$, so $\mathcal E=1$.
They are limits of faithful frames
$(1-r)U_i+rI_F/n$ as $r\downarrow0$.

Let $D=\operatorname{diag}(\sigma_1,\ldots,\sigma_n)$ on
$\mathbb C^n\otimes B$, and let $E_v:B\to\mathbb C^n\otimes B$
be $E_v b=v\otimes b$.  Relative to
$(v^\perp\otimes B)\oplus(v\otimes B)$, the upper block of
$D$ is $V$ and its off-diagonal block is $Z$, after the natural
tensor reordering.  The block inverse formula gives
\begin{equation}\label{r8cq:schur-harmonic}
 E_v^*DE_v-Z^*V^{-1}Z
 =(E_v^*D^{-1}E_v)^{-1}
 =\left(\sum_i p_i\sigma_i^{-1}\right)^{-1}.
\end{equation}
Since $\operatorname{Tr}(E_v^*DE_v)=1$,
\eqref{r8cq:frame-lower} yields
\[
 \eta_{\rm c}(\mathcal N)
 \ge1-\operatorname{Tr}\left(\sum_i p_i\sigma_i^{-1}\right)^{-1}.
\]
Approximating a minimizing boundary prior by interior priors proves
the lower bound for faithful outputs.  The constructed reference has
dimension $(n-1)+1=n$.

For arbitrary outputs apply the common postprocessing
\[
 \mathcal R_\delta(X)=
 \frac{X+\delta\operatorname{Tr}(X)I_B}{1+d\delta},
 \qquad\delta>0.
\]
The regularized states
$\sigma_i^\delta=(\sigma_i+\delta I_B)/(1+d\delta)$ are faithful,
and postprocessing cannot increase a contraction coefficient.
For a fixed interior $p$,
\begin{equation}\label{r8cq:singular-limit}
 \left(\sum_i p_i(\sigma_i+\delta I_B)^{-1}\right)^{-1}
 \longrightarrow
 \begin{cases}
 P_K(\sum_i p_i A_i)^{-1}P_K,&K\ne\{0\},\\
 0,&K=\{0\}.
 \end{cases}
\end{equation}
To verify the limit, expand the inverse sum as
\[
 \delta^{-1}\sum_i p_iP_{\ker\sigma_i}
       +\sum_i p_i\sigma_i^++O(\delta).
\]
The first coefficient has kernel exactly $K$ and is strictly
positive on $K^\perp$.  Block inversion on $K\oplus K^\perp$
now gives \eqref{r8cq:singular-limit}.
Apply the faithful lower bound at this fixed $p$, let
$\delta\downarrow0$, and then minimize over interior $p$.
The function on $K$ is continuous on the closed simplex, so its
infimum over the interior is \eqref{r8cq:theta}.
This proves $\eta_{\rm c}\ge1-\theta$ for all outputs and
completes \eqref{r8cq:exact}.  Common faithful perturbations of the
input pairs preserve both marginal equalities and their limiting
ratios.

\subsection{Reference dimension and product channels}

\begin{proposition}[A finite subensemble suffices]\label{index:proposition-1007}\label{r8cq:dimension}
If $k>0$, there is a subensemble of at most
$\min\{n,k^2+d-k\}$ states with the same complete coefficient.
If $k=0$, at most $\min\{n,d\}$ states suffice.  In particular,
the reference dimension bound in Theorem~\ref{r8cq:main} can be
replaced by $\min\{n,d^2\}$.
\end{proposition}
\begin{proof}
Starting with $B$, successively intersect with a support whenever
the current intersection is larger than $K$.  Each step decreases
dimension, so at most $d-k$ selected states enforce intersection
exactly $K$.  This already proves the assertion for $k=0$.

When $k>0$, take a minimizing $p$ and the operator $H$ from
Proposition~\ref{r8cq:radius}.  Every active $A_i$ lies in the affine
hyperplane $\operatorname{Tr}(H^2 A_i)=\theta$, by the derivative
condition proved there.  The real space of Hermitian operators on
$K$ has dimension $k^2$, so Carath\'eodory's theorem expresses
$\sum_i p_i A_i$ as a convex combination of at most $k^2$ active
$A_i$.  Retain those states and the at most $d-k$ support-enforcing
states.  The resulting ensemble has common support $K$ and the
same minimum in \eqref{r8cq:theta}: removing states can only raise
that minimum, while the retained convex combination attains its
original value.  Apply the $n$-dimensional construction to this
subensemble when the original channel is nonconstant.  Its
coefficient is positive, so this subensemble is also nonconstant.
Since $k^2+d-k\le d^2$ for $1\le k\le d$, the last assertion
follows.  Unused input labels can be assigned an arbitrarily small
common positive perturbation without increasing the reference
dimension or changing either marginal equality.  For a constant
channel, both coefficient values are zero already with a
one-dimensional reference, using the empty-supremum convention
when $n=1$; no equal-input-marginal witness is asserted in that case.
\end{proof}

\begin{theorem}[Exact product law]\label{index:theorem-1047}\label{r8cq:products}
For any two quantum preparation channels,
\begin{equation}\label{r8cq:tensorization}
 \theta(\mathcal N_1\otimes\mathcal N_2)
 =\theta(\mathcal N_1)\theta(\mathcal N_2).
\end{equation}
Equivalently,
\[
 \eta_{\rm c}(\mathcal N_1\otimes\mathcal N_2)
 =1-(1-\eta_{\rm c}(\mathcal N_1))
       (1-\eta_{\rm c}(\mathcal N_2)),
\]
and the same identity holds for $\eta_\Delta$.
\end{theorem}
\begin{proof}
The common support of the product ensemble is $K_1\otimes K_2$.
If either factor has zero common support, both sides of
\eqref{r8cq:tensorization} vanish.  Otherwise the compressed
inverse matrices are $A_i\otimes B_j$.
Product minimizing priors in \eqref{r8cq:theta} give
$\theta(\mathcal N_1\otimes\mathcal N_2)
\le\theta(\mathcal N_1)\theta(\mathcal N_2)$.
Product minimizing states in \eqref{r8cq:radius-formula} give
the reverse inequality, since
\[
 \max_{i,j}\operatorname{Tr}
   ((\tau_1\otimes\tau_2)^2(A_i\otimes B_j))
 =\left(\max_i\operatorname{Tr}(\tau_1^2 A_i)\right)
  \left(\max_j\operatorname{Tr}(\tau_2^2 B_j)\right).
\]
\end{proof}

\subsection{Support, pure states, and sharp Doeblin comparison}

\begin{corollary}[Exact support criterion]\label{index:corollary-1044}\label{r8cq:support}
For a preparation channel,
\[
 \eta_{\rm c}(\mathcal N)<1
 \quad\Longleftrightarrow\quad
 \eta_\Delta(\mathcal N)<1
 \quad\Longleftrightarrow\quad
 \bigcap_i\operatorname{supp}\sigma_i\ne\{0\}.
\]
Every nonconstant pure-state preparation channel therefore satisfies
$\eta_{\rm c}=\eta_\Delta=1$.  A qubit reference suffices for this
last assertion, by using any two distinct output states.
\end{corollary}

In particular, for
$\sigma_0=|0\rangle\langle0|$ and
$\sigma_t=|\psi_t\rangle\langle\psi_t|$, where
$|\psi_t\rangle=\cos t\,|0\rangle+\sin t\,|1\rangle$,
the complete coefficient is one whenever $\sin t\ne0$ and is
zero when $\sin t=0$.  Thus complete contraction is discontinuous
at the constant pure-state channel, even along channels whose output
states become arbitrarily close.  The witnesses have both marginals
equal; the value one does not arise from information stored in an
unequal reference marginal.

For a direct binary check, let $\sigma_0,\sigma_1$ be distinct
pure states and $0<u<1$.  Congruence by the matrix with their two
state vectors as columns gives
\[
 u(1-u)\operatorname{Tr}
 \left((\sigma_0-\sigma_1)
       (u\sigma_0+(1-u)\sigma_1)^{-1}
       (\sigma_0-\sigma_1)\right)=1,
\]
where the inverse is on their two-dimensional span.  This is the
boundary quotient \eqref{r8cq:frame-lower} with scalar effects,
so it gives the qubit-reference witness directly.

\begin{proposition}[Maximal separation at fixed qubit dimensions]\label{index:proposition-1008}
\label{r8cq:binary-pure-separation}
For a binary pure-state preparation channel with overlap
$c=|\langle\psi_0,\psi_1\rangle|\in[0,1)$, its ordinary
relative-entropy contraction coefficient is
\begin{equation}\label{r8cq:ordinary-pure}
 \eta_D(\mathcal N)=
 \frac{1-c^2}{c}\operatorname{arctanh}c,
\end{equation}
with continuous value one at $c=0$, whereas
$\eta_{\rm c}(\mathcal N)=\eta_\Delta(\mathcal N)=1$.
As $c\uparrow1$, the ordinary coefficient tends to zero.
Thus the difference between ordinary and complete contraction can
approach one with a binary input, a qubit output, and a qubit reference.
\end{proposition}
\begin{proof}
Dephasing reduces arbitrary input states to diagonal states: the
preparation channel ignores input coherence, while dephasing can
only decrease the input relative entropy.
The orthogonal case $c=0$ is immediate, so suppose $0<c<1$.
The two output states can be represented by Bloch vectors
$(\sqrt{1-c^2},0,c)$ and $(-\sqrt{1-c^2},0,c)$.
For $\sigma_p=p\sigma_0+(1-p)\sigma_1$, write
\[
 t=\sqrt{c^2+(1-c^2)(2p-1)^2},\qquad
 F(p)=p\log p+(1-p)\log(1-p),\quad
 G(p)=\operatorname{Tr}(\sigma_p\log\sigma_p).
\]
Input and output relative entropies are the respective Bregman
divergences of $F$ and $G$.  Integrating second derivatives along
an interval and taking coincident-input limits therefore gives
$\eta_D=\sup_{0<p<1}G''(p)/F''(p)$.  The output eigenvalues
are $(1\pm t)/2$, and differentiation yields
\[
 \frac{G''(p)}{F''(p)}
 =1-c^2\frac{t-(1-t^2)\operatorname{arctanh}t}{t^3}.
\]
For $0<t<1$,
\[
 \frac{t-(1-t^2)\operatorname{arctanh}t}{t^3}
 =\sum_{m=1}^{\infty}
       \frac{2t^{2m-2}}{(2m-1)(2m+1)}
\]
is increasing in $t$.  The ratio is thus largest at $t=c$,
equivalently $p=1/2$, and its value there is
\eqref{r8cq:ordinary-pure}.  This expression tends to zero as
$c\uparrow1$, while Corollary~\ref{r8cq:support} gives complete
coefficient one for every $c<1$ and qubit-reference witnesses.
\end{proof}

\begin{corollary}[A noncommuting mixed-qubit family]\label{index:corollary-1045}
\label{r8cq:binary-mixed}
For
\[
 \sigma_\pm=
 \begin{pmatrix}a&\pm b\\\pm b&1-a\end{pmatrix},
 \qquad 0<a<1,\quad b^2<a(1-a),
\]
the complete and conditional coefficients are
\begin{equation}\label{r8cq:binary-mixed-formula}
 \eta_{\rm c}=\eta_\Delta=\frac{b^2}{a(1-a)}.
\end{equation}
\end{corollary}
\begin{proof}
For prior $(p,1-p)$ the harmonic trace is
\[
 \operatorname{Tr}(p\sigma_+^{-1}+(1-p)\sigma_-^{-1})^{-1}
 =\frac{a(1-a)-b^2}{a(1-a)-(2p-1)^2b^2}.
\]
Its minimum occurs at $p=1/2$ and gives the stated formula.
The outputs fail to commute when $b(2a-1)\ne0$.
\end{proof}

Let
\[
 \alpha_+(\mathcal N)
 =\max\{\operatorname{Tr}T:0\preceq T\preceq\sigma_i
                        \text{ for every }i\}.
\]
This is the positive quantum Doeblin coefficient for a preparation
channel.  The positive condition is essential: the version optimized
over arbitrary Hermitian lower bounds is a different quantity.
The known Doeblin upper bound on conditional contraction follows
from a common replacer component
\cite{R6HG,R7Doeblin}.
The exact formula yields the reverse comparison as well.

\begin{corollary}[Sharp dimension-free comparison in the input size]\label{index:corollary-1046}
\label{r8cq:doeblin}
For an $n$-input preparation channel,
\begin{equation}\label{r8cq:doeblin-comparison}
 \alpha_+(\mathcal N)\le1-\eta_{\rm c}(\mathcal N)
 =1-\eta_\Delta(\mathcal N)\le n\alpha_+(\mathcal N).
\end{equation}
Both constants are sharp already for classical preparation states.
\end{corollary}
\begin{proof}
A feasible common substate $T$, of trace $a$, decomposes the
channel as an $a$-weighted replacer and a $(1-a)$-weighted channel.
Joint convexity gives $\eta_\Delta\le1-a$, proving the first
inequality after maximizing $a$.
For the reverse, use the uniform prior and put
$H_\delta=(n^{-1}\sum_i(\sigma_i+\delta I)^{-1})^{-1}$.
The order reversal of inversion gives
$H_\delta/n\preceq\sigma_i+\delta I$ for every $i$.
Its limit $H_0/n$ is therefore a feasible common substate.
Equation~\eqref{r8cq:theta} and \eqref{r8cq:singular-limit} yield
$\theta\le\operatorname{Tr}H_0\le n\alpha_+$.

For $n=1$ the comparison is equality.  For $n\ge2$, sharpness of
the first constant follows from an erasure preparation
channel: a shared output of mass $a$ and disjoint identifying
outputs of mass $1-a$.  Then $\theta=\alpha_+=a$.
For the second, use the classical $n$-ary family with diagonal
entry $\varepsilon$ and off-diagonal entry
$(1-\varepsilon)/(n-1)$, where $0<\varepsilon<1/n$.
Symmetry and convexity give
\[
 \alpha_+=n\varepsilon,\qquad
 \theta=\frac{n^2\varepsilon(1-\varepsilon)}
               {1+n(n-2)\varepsilon}.
\]
Hence $\theta/\alpha_+\to n$ as $\varepsilon\downarrow0$.
\end{proof}

\begin{remark}[Relation to the classical formula and current literature]
When the states commute, diagonalization turns $K$ into the set
of output coordinates positive at every input, and
\eqref{r8cq:theta} becomes the scalar harmonic formula of the
classical-channel theorem.  The present proof also supplies a
different upper-bound argument in that case.  The definitions of
the complete and conditional coefficients and their relation to
conditional mutual information are those of
\cite{R6HG}; the new assertion here is
their exact value for arbitrary preparation ensembles, including
noncommuting outputs.  The upper Doeblin comparison alone is
already known.  Equations~\eqref{r8cq:exact},
\eqref{r8cq:tensorization}, and the converse support criterion
are the stronger conclusions established above.
\end{remark}

\section{Operator frames and Bell encodings for error-basis channels}
\label{r10:appendix:error-bases}

The following independent proof of Theorem~\ref{r8audit:exact} applies
when the error basis has a projective group law. It also records the
Hessian and Bell-encoding identities used in channel comparisons.
Its $d^3$ reference bound is sufficient for this alternate proof;
the direct Choi argument in the main text improves that bound to $d^2$.

\begin{proof}
\emph{Twirl and logarithmic Hessian.}
Orthogonality of the error basis implies the exact unitary twirl
\begin{equation}\label{r8audit:twirl}
 \frac1n\sum_{g\in G}(U_g\otimes I)X(U_g^*\otimes I)
       =\frac{I_A}{d}\otimes\operatorname{Tr}_A X.
\end{equation}
For completeness, the matrix-entry completeness relation is
$\sum_g(U_g)_{ab}\overline{(U_g)_{cd}}
=d\,\delta_{ac}\delta_{bd}$; substitution proves
\eqref{r8audit:twirl}, also with a reference system.

Fix $A=A_{AQ}>0$ and a Hermitian tangent $H=H_{AQ}$; put
$\Sigma=\operatorname{Tr}_A A$, $H_Q=\operatorname{Tr}_A H$,
$R=I_A/d\otimes\Sigma$, and $\overline H=I_A/d\otimes H_Q$.
On the complex Hilbert--Schmidt space, for $s\in[0,1]$ set
\[
 C_s(X)=(1-s)L_X+sR_X,\qquad S=C_s(R).
\]
The superscript $R_X$ here denotes right multiplication, independently
of the previously defined state $R$.
Write $A_g=(U_g\otimes I)A(U_g^*\otimes I)$ and similarly $H_g$.
Define a positive operator partition and vectors by
\[
 E_g=\frac1n S^{-1/2}C_s(A_g)S^{-1/2},\qquad
 h_g=S^{-1/2}H_g,\qquad h=\sum_g h_g.
\]
By the twirl, $\sum_gE_g=I$ and $h=nS^{-1/2}\overline H$.
Set $z_g=h_g-E_gh$, so that $\sum_gz_g=0$.
Since $S$ commutes with conjugation by every $U_g\otimes I$,
\begin{align}
 \sum_g\langle z_g,E_g^{-1}z_g\rangle
 &=\sum_g\langle h_g,E_g^{-1}h_g\rangle-\|h\|^2\notag\\
 &=n^2\bigl(
   \langle H,C_s(A)^{-1}H\rangle
    -\langle H_Q,C_s(\Sigma)^{-1}H_Q\rangle\bigr).
 \label{r8audit:input-hessian}
\end{align}
The marginal term has no hidden factor of $d$: explicitly,
\[
 S^{-1}\overline H
   =I_A\otimes C_s(\Sigma)^{-1}H_Q,
 \qquad
 \langle\overline H,S^{-1}\overline H\rangle
   =\langle H_Q,C_s(\Sigma)^{-1}H_Q\rangle.
\]

\emph{Output frame.}
Projective phases cancel under conjugation. Hence, for every $g$,
\[
 \sum_k K_p(g,k)A_k
   =\sum_{a\in G}p_a A_{ga}
   =(U_g\otimes I)(\mathcal N_p\otimes\mathrm{id})(A)
        (U_g^*\otimes I),
\]
and the identical relation holds for $H$.
Let
\[
 F_g=\sum_kK_p(g,k)E_k,\qquad
 \widetilde h_g=\sum_kK_p(g,k)h_k.
\]
Since $K_p$ is doubly stochastic, $\sum_g\widetilde h_g=h$.
The recentered output vectors are therefore
$\widetilde z_g=\widetilde h_g-F_gh=\sum_kK_p(g,k)z_k$.
Writing $A'=(\mathcal N_p\otimes\mathrm{id})(A)$ and
$H'=(\mathcal N_p\otimes\mathrm{id})(H)$, the same calculation gives
\begin{align}
 \sum_g\langle\widetilde z_g,F_g^{-1}\widetilde z_g\rangle
   =n^2\bigl(
   \langle H',C_s(A')^{-1}H'\rangle
    -\langle H_Q,C_s(\Sigma)^{-1}H_Q\rangle\bigr).
 \label{r8audit:output-hessian}
\end{align}
This step uses the group law, but does not require
$\mathcal N_p$ to commute with conjugation by $U_g$; that distinction
is essential for a nonabelian index group.

The operator-frame theorem, applied to $K_p$, bounds
\eqref{r8audit:output-hessian} by
$\eta_{\rm c}(K_p)$ times \eqref{r8audit:input-hessian}.
Integrating $s$ uses
$D\log A=\int_0^1C_s(A)^{-1}\,ds$.
Integrating the resulting Hessian inequality along the segment between
two states, with weight $1-t$, proves
\[
 \mathfrak D_{B|Q}((\mathcal N_p\otimes\mathrm{id})(\rho)
          \Vert(\mathcal N_p\otimes\mathrm{id})(\tau))
 \le\eta_{\rm c}(K_p)\,
       \mathfrak D_{A|Q}(\rho\Vert\tau).
\]
Here the potential is
$\operatorname{Tr}A\log A-\operatorname{Tr}\Sigma\log\Sigma$.
Common strictly positive smoothing and convergence of each finite
relative entropy extend the inequality to the full domain in the
definitions. Thus
\begin{equation}\label{r8audit:upper}
 \eta_{\rm c}(\mathcal N_p)\le\eta_\Delta(\mathcal N_p)
       \le\eta_{\rm c}(K_p).
\end{equation}

\emph{Bell encoding.}
Let $Q_0\simeq\mathbb C^d$ and
$|\Omega\rangle=d^{-1/2}\sum_{a=1}^d|a\rangle|a\rangle$.
The rank-one projections
\[
 P_g=(U_g\otimes I)|\Omega\rangle\langle\Omega|(U_g^*\otimes I)
\]
are mutually orthogonal and sum to the identity on $A Q_0$.
Moreover $\operatorname{Tr}_A P_g=I_{Q_0}/d$ and
\[
 (\mathcal N_p\otimes\mathrm{id})(P_k)
       =\sum_g L_p(g,k)P_g.
\]
For arbitrary classical--quantum block states $(\rho_k)_k$ and
$(\tau_k)_k$ on an additional reference $T$, define
\[
 \widehat\rho=\sum_kP_k\otimes\rho_k,
 \qquad\widehat\tau=\sum_kP_k\otimes\tau_k.
\]
Their input and output full relative entropies are exactly those of
the corresponding classical--quantum states and their images under
$L_p$. Their reference marginals are
$I_{Q_0}/d\otimes\sum_k\rho_k$ and
$I_{Q_0}/d\otimes\sum_k\tau_k$, so their marginal relative entropy
is also exactly the original one. Consequently this encoding preserves
conditional relative entropy and preserves the equal-reference condition.
Together with \eqref{r8audit:inversion}, it gives
$\eta_{\rm c}(\mathcal N_p)\ge\eta_{\rm c}(K_p)$.
The classical harmonic theorem supplies the lower witnesses with $\dim T\le n$;
hence $\dim Q_0T\le dn=d^3$. Full-rank blocks give full-rank encoded
states. This proves all the equalities except the scalar expression.

\emph{Scalar value.}
When all $p_g>0$, the harmonic variational formula of Theorem~\ref{r7f:harmonic-exact} is convex
in the probability vector on the input alphabet. Simultaneous left
translation of the input and output indices preserves $K_p$.
Averaging the input variational distribution over these translations
therefore shows that the uniform distribution minimizes it. At that
distribution its value is
\[
 \sum_{g\in G}\left(\frac1n\sum_{k\in G}
             \frac1{p_{g^{-1}k}}\right)^{-1}
       =\frac{n^2}{\sum_{a\in G}p_a^{-1}}.
\]
If some $p_a=0$, every row of $K_p$ has a zero entry and the set of
strictly positive rows in the harmonic formula of Theorem~\ref{r7f:harmonic-exact} is empty.
The contraction deficit is then zero. This proves
\eqref{r8audit:formula} in all cases.
\end{proof}

\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\Id}{\operatorname{id}}
\providecommand{\E}{\mathbb E}
\providecommand{\R}{\mathbb R}

\begin{research}\label{index:research-1004}
For a prescribed positive input Chernoff gap, what is the exact upper envelope of the output gap among channels with fixed complete coefficient?
\end{research}

\section{The binary conditional contraction theorem}

Let $W$ be a classical channel with input alphabet $\{0,1\}$. Write
$a_y=W(y\mid0)$, $b_y=W(y\mid1)$, and discard outputs with $a_y=b_y=0$.
For $0<u<1$, set
\begin{equation}\label{r6b:profile}
 q_y(u)=ua_y+(1-u)b_y,\qquad
 c_W(u)=u(1-u)\sum_y\frac{(a_y-b_y)^2}{q_y(u)},\qquad
 c_W=\sup_{0<u<1}c_W(u).
\end{equation}
The quantity $c_W$ lies in $[0,1]$.

For classical--quantum states
$\rho=\diag(A_0,A_1)$ and $\tau=\diag(B_0,B_1)$, define
\[
 \mathfrak D(\rho\Vert\tau)
   =D(\rho\Vert\tau)-D(\rho_Q\Vert\tau_Q).
\]
We first take strictly positive blocks; the statements extend whenever
the displayed relative entropies are finite, by regularization.
The conditional convention is that of \cite{R6HG}.

\begin{theorem}[Exact conditional contraction for binary inputs]\label{index:theorem-1048}
\label{r6b:conditional}
For every binary-input classical channel $W$ and every finite quantum
register $Q$,
\begin{equation}\label{r6b:conditionalineq}
 \mathfrak D((W\otimes\Id_Q)\rho\Vert(W\otimes\Id_Q)\tau)
 \leq c_W\,\mathfrak D(\rho\Vert\tau).
\end{equation}
The coefficient is optimal, already for one-dimensional $Q$.
Consequently the globally optimized ordinary classical, conditional
quantum, equal-marginal complete, and product-reference contraction
coefficients of $W$ all equal \eqref{r6b:profile}.
\end{theorem}

We give a direct proof, including the scalar optimization.
All superoperators below act on the complex Hilbert--Schmidt space
of matrices. For $X>0$, let $L_X(H)=XH$, $R_X(H)=HX$, and put
\[
 C_s(X)=(1-s)L_X+sR_X,\qquad 0\leq s\leq1.
\]
These are positive definite self-adjoint superoperators.
Diagonalizing $X$ gives the exact representation
\begin{equation}\label{r6b:bkm}
 \mathcal T_X:=D\log(X)=\int_0^1 C_s(X)^{-1}\,ds.
\end{equation}
Indeed its coefficient on a matrix unit with eigenvalues $x_i,x_j$ is
$\int_0^1[(1-s)x_i+sx_j]^{-1}ds
=(\log x_i-\log x_j)/(x_i-x_j)$, with the continuous diagonal value.

\begin{lemma}[Binary scalar conditional Hessian]\label{index:lemma-1025}\label{r6b:scalar}
Let $v_y=(a_y,b_y)^{\mathsf T}$ and define
\[
 R(u)=
 \begin{pmatrix}u^{-1}&0\\0&(1-u)^{-1}\end{pmatrix}
 -\begin{pmatrix}1&1\\1&1\end{pmatrix},
 \quad
 Q_W(u)=\sum_y\frac{v_yv_y^{\mathsf T}}{q_y(u)}
 -\begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
Then
\begin{equation}\label{r6b:rankone}
 Q_W(u)=c_W(u)R(u),\qquad R(u)\succeq0.
\end{equation}
In particular $Q_W(u)\preceq c_WR(u)$.
\end{lemma}
\begin{proof}
Both matrices annihilate $(u,1-u)^{\mathsf T}$, and both are symmetric.
The nonzero direction is therefore the same one-dimensional subspace.
On $(1,-1)^{\mathsf T}$ the ratio of their quadratic forms is
$u(1-u)\sum_y(a_y-b_y)^2/q_y(u)$.
For a scalar variation of a two-point probability, the input Fisher
quadratic form is $h^2/[u(1-u)]$, and the output is
$h^2\sum_y(a_y-b_y)^2/q_y(u)$. Scalar conditional expectation, or weighted
Cauchy--Schwarz, bounds this ratio by one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r6b:conditional}]
Define the smooth convex conditional potential on positive block pairs
\[
 \mathcal F(A_0,A_1)=\Tr A_0\log A_0+\Tr A_1\log A_1
                    -\Tr(A_0+A_1)\log(A_0+A_1).
\]
Its Bregman divergence is exactly $\mathfrak D$; the linear trace
terms cancel. At a fixed point put $\Sigma=A_0+A_1$. For a variation
$(H_0,H_1)$, its Hessian is
\begin{equation}\label{r6b:inputhessian}
 \sum_{i=0}^1\langle H_i,\mathcal T_{A_i}H_i\rangle_{\rm HS}
 -\langle H_0+H_1,\mathcal T_\Sigma(H_0+H_1)\rangle_{\rm HS}.
\end{equation}
Fix $s\in[0,1]$, set $S=C_s(\Sigma)$, and normalize
\[
 U=S^{-1/2}C_s(A_0)S^{-1/2},\qquad
 I-U=S^{-1/2}C_s(A_1)S^{-1/2},\qquad
 h_i=S^{-1/2}H_i.
\]
Here $0<U<I$. The integrand of \eqref{r6b:inputhessian} is
\[
 \langle h_0,U^{-1}h_0\rangle+
 \langle h_1,(I-U)^{-1}h_1\rangle-\|h_0+h_1\|^2.
\]
The $y$th output block and variation are
$a_yA_0+b_yA_1$ and $a_yH_0+b_yH_1$. Their normalized denominator is
$a_yU+b_y(I-U)$.
Thus the conditional output Hessian integrand is the block quadratic
form $Q_W(U)$ on $(h_0,h_1)$, while the input is $R(U)$.
Every block is a scalar function of the same self-adjoint $U$.
Applying \eqref{r6b:rankone} on each spectral subspace of $U$ proves
$Q_W(U)\preceq c_WR(U)$.
Integrate in $s$ using \eqref{r6b:bkm}, and then integrate the Hessian
along the line segment from $(B_0,B_1)$ to $(A_0,A_1)$, with weight
$1-t$. This proves \eqref{r6b:conditionalineq}.

For optimality, choose scalar input probabilities $u$ and $u+\varepsilon$.
The ratio of output and input relative entropies tends to $c_W(u)$.
Taking the supremum over $u$ gives the lower bound $c_W$, and the
scalar specialization of the proved inequality gives the upper bound.
The other coefficient classes lie between this scalar class and the
conditional class, so they have the same value.

For finite-divergence singular states, mix both states with the same
strictly positive block state. Joint convexity and lower semicontinuity
imply convergence of both the full and marginal relative entropies
to their original finite values. Passing to the limit proves the stated
extension. The proof never assumes equal quantum marginals.
\end{proof}

\begin{corollary}[Binary symmetric and erasure channels]\label{index:corollary-1047}\label{r6b:bsc}
For a binary symmetric channel with correlation parameter
$0\leq\lambda\leq1$, all the coefficients in
Theorem~\ref{r6b:conditional} equal $\lambda^2$.
For a binary erasure channel with retention probability $\gamma$,
they equal $\gamma$.
\end{corollary}
\begin{proof}
For the symmetric channel the rows are
$((1+\lambda)/2,(1-\lambda)/2)$ and its reversal, and
\[
 c_W(u)=
 \frac{\lambda^2u(1-u)}
      {(1-\lambda^2)/4+\lambda^2u(1-u)}
 \leq\lambda^2,
\]
with equality at $u=1/2$ (including the limiting trivial endpoints).
For erasure, substitution in \eqref{r6b:profile} gives the constant
$c_W(u)=\gamma$.
\end{proof}

\begin{corollary}[Channels with collinear probability columns]\label{index:corollary-1048}
\label{r6b:collinear}
Suppose all columns of a finite classical channel $W$ lie on an affine
line. Then its globally optimized ordinary classical, conditional,
equal-marginal complete, and product-reference relative-entropy
contraction coefficients coincide. In particular this holds for every
binary-output classical channel, with no restriction on its input
alphabet.
\end{corollary}
\begin{proof}
If the columns coincide, all four coefficients vanish. Otherwise let
$a,b$ be the two extreme columns of their line segment. Factor
$W=B\circ L$, where $L$ outputs a binary latent variable and $B$ has
columns $a,b$. The conditional data-processing inequality for $L$
followed by Theorem~\ref{r6b:conditional} for $B$ gives
$\eta_{\mathrm{conditional}}(W)\leq c_B$.
Both extreme columns occur among the columns of $W$, so restricting to
those two inputs gives $\eta_{\mathrm{classical}}(W)\geq c_B$.
The intermediate coefficient classes are sandwiched between these two.
Every binary-output probability simplex is a line segment.
\end{proof}

\begin{theorem}[Binary less-noisy comparisons lift completely]\label{index:theorem-1049}
\label{r6b:lessnoisy}
Let $V,W$ be classical channels with the same binary input alphabet.
The following are equivalent:
\begin{enumerate}
\item $D(Vp\Vert Vq)\geq D(Wp\Vert Wq)$ for all strictly positive
      binary probabilities $p,q$.
\item $c_V(u)\geq c_W(u)$ for every $0<u<1$.
\item In every finite quantum dimension and for all positive
      classical--quantum input pairs,
      \[
      D((V\otimes\Id)\rho\Vert(V\otimes\Id)\tau)
      \geq D((W\otimes\Id)\rho\Vert(W\otimes\Id)\tau).
      \]
\end{enumerate}
The comparison in the third assertion permits distinct quantum
marginals. It implies the corresponding quantum mutual-information
less-noisy comparison.
\end{theorem}
\begin{proof}
The first assertion implies the second by second-order perturbation.
Conversely the scalar Hessian comparison integrates along a segment,
so the second implies the first. For the matrix implication replace
$c_WR(U)-Q_W(U)$ in the proof above by $Q_V(U)-Q_W(U)$.
It is positive semidefinite by \eqref{r6b:rankone}. After integrating,
the identical marginal-divergence terms cancel. The scalar case of
the third assertion proves the first.
For the mutual-information statement use the reference
$\rho_Q\otimes\rho_X$.
\end{proof}

\begin{corollary}[An elementary order-versus-degradation gap]\label{index:corollary-1049}
\label{r6b:erasure-symmetric}
Let $E_\gamma$ be the binary erasure channel with retention $\gamma$,
and let $B_\lambda$ be the binary symmetric channel with correlation
$0\leq\lambda\leq1$.
Then $E_\gamma$ dominates $B_\lambda$ in the complete relative-entropy
less-noisy order if and only if $\gamma\geq\lambda^2$.
The channel $B_\lambda$ is a physical post-processing of $E_\gamma$
if and only if $\gamma\geq\lambda$.
Thus $\lambda=1/2$, $\gamma=1/4$ gives complete less-noisy domination
without degradation.
\end{corollary}
\begin{proof}
The erasure profile is identically $\gamma$, while the symmetric
profile has maximum $\lambda^2$. Apply Theorem~\ref{r6b:lessnoisy}.
For degradation, total variation between the two input-conditioned
output distributions is $\gamma$ for erasure and $\lambda$ for the
symmetric channel, proving necessity. If $\gamma\geq\lambda>0$,
randomize the retained bit with correlation $\lambda/\gamma$ and
replace an erasure by an independent fair bit. This simulates
$B_\lambda$. The zero-correlation case is immediate.
\end{proof}

\begin{remark}[Optimization convention and related work]
The coefficient in \eqref{r6b:profile} is optimized over the classical
prior. The fixed-uniform-prior matrix entropy coefficient for the
doubly symmetric binary source was obtained in
\cite[Proposition~3]{R3WangGohari}. Conditional conventions are discussed
in \cite{R6HG}; the comparison with physical degradation belongs to
the order-theoretic framework of \cite{R6HRF,R6ZW}.
\end{remark}

\end{document}